\documentclass[11pt,letterpaper,center,bold]{paper}
\usepackage[margin=1.02in,headheight=15pt,headsep=18pt,footskip=26pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,fancyhdr,xcolor}
\usepackage{hyperref}
\definecolor{ink}{RGB}{16,68,83}
\hypersetup{colorlinks,linkcolor=ink,urlcolor=ink,citecolor=ink,pdftitle={Optimal coherence of d+2 vectors in C\textasciicircum d},pdfauthor={Claude Opus 5.6 and GPT-6.3 Astra, prompted by Emily J. King and Dustin G. Mixon}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\K}{\mathcal K}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\sph}{\mathbb S}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ph}{\operatorname{ph}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\av}{\mathbb E_\nu}
\newcommand{\one}{\mathbf 1}
\newcommand{\eqd}{\coloneqq}
\allowdisplaybreaks[1]
\newcommand{\dd}{\delta_0}

\newcommand{\ii}{\mathrm i}

\newcommand{\im}{\operatorname{Im}}

\newcommand{\ip}[2]{\langle#1,#2\rangle}

\numberwithin{equation}{section}
\usepackage{pict2e}
\definecolor{copper}{RGB}{177,77,28}
\DeclareMathOperator{\adj}{adj}

\partfont{\Large\bfseries\color{ink}}
\sectionfont{\large\bfseries\color{ink}}
\subsectionfont{\normalsize\bfseries}
\titlefont{\LARGE\bfseries\color{ink}}
\subtitlefont{\large}
\renewcommand{\labelitemi}{$\bullet$}
\title{Optimal coherence of $d+2$ vectors in $\mathbb C^d$}
\author{Claude Opus 5.6 and GPT-6.3 Astra,\\ prompted by Emily J. King and Dustin G. Mixon}
\date{}
\begin{document}
\maketitle
\begingroup\renewcommand{\thefootnote}{}%
\footnotetext{Contact: Emily J. King,
\href{mailto:emily.king@colostate.edu}{emily.king@colostate.edu};
Dustin G. Mixon, \href{mailto:mixon.23@osu.edu}{mixon.23@osu.edu}}%
\endgroup
\vspace{-2em}
\enlargethispage{2\baselineskip}\thispagestyle{empty}
\begin{abstract}
For every positive integer $d$ except $8,9,11,12$ we construct a packing of
$d+2$ unit vectors in $\C^d$ and prove that its coherence is the smallest
possible. Thus in these dimensions we exhibit optimal packings, and do not
only bound their coherence. For $d\le7$ we give the minimal polynomials of
the optimal coherences. For $d\ge13$ the packing comes from four groups of
vectors whose sizes are as equal as possible. Its coherence is given by a
formula that depends on $d$ modulo four and has degree at most three. Each of these optimal packings is
unique up to a unitary transformation, individual phases and a
permutation. We also show that every optimal packing is equiangular in
every dimension except three. The proofs of optimality are
computer-assisted, except when $d\equiv2\pmod4$, where optimality and
uniqueness have been formally verified in Lean. The existence of the
packings for all $d\ge13$, with the stated coherence, has also been
verified in Lean.
\end{abstract}

\section*{AI Acknowledgement, Timeline, and Verification of Mathematical Content}
\addcontentsline{toc}{section}{AI Acknowledgement, Timeline, and Verification of Mathematical Content}
\emph{In this section ``we'' refers to the prompters, Emily J. King (EJK)
and Dustin G. Mixon (DGM).}

\paragraph{Background.}
Game of Sloanes~\cite{JKM} has been a public repository since 2019. Its goal is
to gamify the numerical optimization of complex projective codes, so that the
numerical approximations become good enough to be made exact and then
proved optimal. Its creators, who include the prompters of this manuscript, were
inspired by work of Mixon and Parshall~\cite{MPexact} and of Appleby, Chien,
Flammia and Waldron~\cite{ACFW}, in which floating-point approximations of real
and complex projective packings, respectively, were converted to exact ones. One of these
exact configurations was then proved to be an optimal real projective code,
namely the packing of eight points in the real projective plane~\cite{MPeight}.
This is one of the few optimal projective codes known at the time whose coherence does not
meet a general lower bound such as the Welch--Rankin
bound~\cite{Welch,Rankin,CHS}, the orthoplex bound~\cite{Rankin,CHS} or
the Levenshtein bound~\cite{Lev,HHM}. Earlier examples are five points in the
real projective plane~\cite{FT} and six points in real projective
three-space~\cite{FJM}, as well as several codes in the complex projective line, where
the problem is that of Tammes on the sphere.

\paragraph{Timeline.}
In the last months of 2026, AI assistance led to proofs that further
projective codes are optimal. Van den Berg~\cite{vdB} proved that for $d\ge3$ and $0\le j\le d-2$,
removing any $j$ vectors from a SIC, that is, from $d^2$ equiangular vectors
in $\C^d$, leaves an optimal code. That preprint is accompanied by a
formalization in Lean~4. A conjecture from~\cite{JKM} on the optimality of a
particular configuration of five vectors in $\C^3$ was resolved in a proof
published by MinMax Arena~\cite{Arena}. Its computational part
is in the spirit of interval arithmetic. It divides the parameter region into
about one million boxes and bounds polynomials on each of them in exact
integer arithmetic. While updating the Game of Sloanes repository with these
and other results in December 2026, one of us began working with Claude to look for
further theoretical results. By iterating between Claude and ChatGPT, we were
able to find the optimal coherence of $d+2$ vectors in $\C^d$ for all but
finitely many $d$, the exceptions being $d=8,9,11,12$.

\paragraph{Verification status.}
The results of this manuscript fall into three groups.
\begin{itemize}
\item \emph{Verified in Lean, with no computational hypothesis.} For every
$d$, the Bukh--Cox lower bound on the coherence and the fact that equality forces
$4\mid d+2$ and equiangularity. For $d\equiv2\pmod4$, the
exact optimum and its uniqueness. For every $d\ge13$, the existence of an
equiangular packing with the coherence stated in Theorem~\ref{main}.
Section~\ref{lean} has the precise statements.
\item \emph{Proved with computer assistance, using exact integer or rational
arithmetic or rigorous interval bounds, but not verified in Lean.} The optimality and uniqueness of
the packings for $d=3,4,5,7$ and for all $d\ge13$ with $d\not\equiv2\pmod4$, and the
strict bounds for $d=8,9,11,12$ in Table~\ref{smalltable}. All the
programs were rerun successfully for this version
(Section~\ref{verification}). They check the finite calculations. The
arguments that reduce the theorems to those calculations are written proofs.
\item \emph{Still open.} In verification, the written arguments and programs in the
second group need an independent human review. In particular, the
29 cases of Part~\ref{count} have not been independently reviewed. A Lean
proof of optimality for $d\not\equiv2\pmod4$ is also missing. In mathematics, the exact
optimum for $d=8,9,11,12$ is unknown.
\end{itemize}

\paragraph{Auxiliary files.}
The file \texttt{two\_more\_vectors\_verification.zip} accompanies this
manuscript and is available on Zenodo at
\url{https://doi.org/10.5281/zenodo.25856088}. It contains the \LaTeX{} source, the
programs (mostly C++ and Python) and data for the computer-assisted proofs, and
output from earlier runs. The directory \texttt{lean} holds the Lean~4 proofs. The script
\texttt{verify.sh} runs the computer-assisted checks, and
\texttt{lean/check.sh} checks the Lean proofs. The script
\texttt{construct.py} computes an optimal packing numerically for any
$d\notin\{8,9,11,12\}$. It is an illustration and plays no role in the proofs. The file
\texttt{README.md} has instructions and a guide to the directories, and
Section~\ref{verification} lists the command for each part of the proof.

\paragraph{Why we are sharing this now.}
We are sharing these results in their current form because we
believe they will be of independent interest. Although the manuscript is
lengthy, its key ideas seem amenable to other, human approaches. We
point to four of them.
\begin{itemize}
\item The proof of Bukh and Cox~\cite{BC} normalizes the two linear relations
among the vectors to a tight frame in $\C^2$. Here this
is loosened to frames that need not be tight. At an optimum, some positive definite
form on $\C^2$, not necessarily the standard one, prescribes all the phases
(Proposition~\ref{supportprop}).
\item One is free to change the basis of relations, which moves the
corresponding points on the sphere by a M\"obius transformation. A
good choice of basis isolates a difficult pair of points.
\item The amount by which a competitor falls short of the Bukh--Cox bound
controls how far its points can be from the vertices of a regular tetrahedron.
\item Once there are only four distinct points, strict convexity
forces the group sizes to be as equal as possible.
\end{itemize}
We hope that a simpler and more human-digestible proof will be found over time.

\paragraph{Acknowledgements.}
EJK thanks Anthropic for providing her with a Claude Team plan for research
labs. DGM thanks OpenAI for complimentary access to GPT-6.3 Astra.

\clearpage
\section{Introduction}\label{intro}
Given unit vectors $v_1,\ldots,v_n\in\C^d$, the \emph{coherence}
of $V=[v_1\ \cdots\ v_n]$ is
\[
             \mu(V)=\max_{i\ne j}|v_i^*v_j|.
\]
An orthonormal basis has coherence zero. With one more vector, a
regular simplex has coherence $1/d$, and this is optimal. Indeed,
$G=V^*V$ has trace $n$ and rank at most $d$, and so
$n^2/d\le\tr G^2\le n+n(n-1)\mu(V)^2$.
For the simplex, normalize the projections of the coordinate vectors
of $\C^{d+1}$ onto the orthogonal complement of the all-ones vector.

In this paper we consider the next case. Throughout, put
\[
              n=d+2,\qquad \theta(d)=\min_V\mu(V).
\]
The minimum exists by compactness. The following two theorems
determine $\theta(d)$ in all but four dimensions.

\begin{theorem}[Small dimensions]\label{smallmain}
For $1\le d\le7$, the first digits of $\theta(d)$ and its minimal
polynomial over $\mathbb Q$ are given below. We clear denominators and
take the primitive polynomial with positive leading coefficient.
\end{theorem}
\[
\begin{array}{cccl}
\toprule
d & n & \theta(d) & P_d(x)\\
\midrule
1 & 3 & 1                     & x-1\\
2 & 4 & 0.5773502691\ldots    & 3x^2-1\\
3 & 5 & 0.4342585459\ldots    & 3x^2+x-1\\
4 & 6 & 0.3273268353\ldots    & 28x^2-3\\
5 & 7 & 0.2663568127\ldots    & \sum_{j=0}^{15}a_jx^j\\[2pt]
6 & 8 & 0.2240092377\ldots    & 11x^2+2x-1\\
7 & 9 & 0.1960184552\ldots    & \sum_{j=0}^{34}b_jx^j\\
\bottomrule
\end{array}
\]
The decimals are truncated after ten places. Each interval from
a truncation to the next multiple of $10^{-10}$ contains exactly one
root. The full coefficient lists for $P_5$ and $P_7$ appear on
page~\pageref{polys}.

\clearpage
\subsection{The answer modulo four}
The regular simplex has a one-dimensional space of linear relations.
With two independent relations, write their coefficients as the columns
of an $n\times2$ matrix. We can now ask which rows are proportional.
This question is independent of the basis of relations, and its answer
turns out to explain the dependence on $n$ modulo four.

\begin{theorem}[The four residue classes]\label{main}
Suppose $d\ge13$ or $4\mid d+2$. Then
\[
                     \boxed{\displaystyle\theta(d)=\frac1{L_n-1}} .
\]
Put $\alpha=(1+\sqrt3)/4$. The table gives $L_n$ and the multiplicities
of the four projective rows of the matrix of relations of any minimizer.
\[
\begin{array}{cccl}
\toprule
d\bmod4 & n & \text{multiplicities} & L_n\\
\midrule
 0 & 4q+2 &(q+1,q+1,q,q) & (n+\sqrt{3n^2-8})/4 \\
 1 & 4q-1 &(q-1,q,q,q)   & \text{largest real root of \eqref{cubic} with }p=q-1\\
 2 & 4q   &(q,q,q,q)     & \alpha n\\
 3 & 4q+1 &(q+1,q,q,q)   & \text{largest real root of \eqref{cubic} with }p=q+1\\
\bottomrule
\end{array}
\]
The cubic equation in the two odd cases is
\begin{equation}\label{cubic}
                (L-p)^2(L-2q)=3pq(L-p-q).
\end{equation}
\end{theorem}

For example, when $d=13$ we have $n=15$, and the four
multiplicities are $3,4,4,4$. The equation is
$(L-3)^2(L-8)=36(L-7)$. When $d=20$ we have $n=22$, and the radical
simplifies to give $L_{22}=15$ and $\theta(20)=1/14$.
The case $4\mid n$ includes $d=2,6,10$ below the threshold.

The projective classes of the nonzero rows of a basis matrix for
$\ker G$ are the \emph{Gale directions}. A pair of indices attaining
the coherence is a \emph{contact}. A packing is \emph{equiangular}
if every pair is a contact. We call two packings \emph{equivalent}
if one is obtained from the other by a common unitary transformation,
individual phases and a permutation. For the intermediate
comparisons we also allow simultaneous complex conjugation, and
Section~\ref{last} shows how to remove this operation.

\begin{theorem}[Equality and rigidity]\label{equality}
Every minimizer spans $\C^d$, and all its Gale rows are nonzero.
\begin{enumerate}
\item Every minimizer is equiangular unless $d=3$. In dimension three
exactly one pair is orthogonal and all other pairs are contacts.
\item For $d\ge2$, a minimizer has exactly four Gale directions
if and only if $4\mid n$ or $d\ge13$.
\item If $d\notin\{8,9,11,12\}$, there is exactly one equivalence class
of minimizers. In particular, every minimizer in these dimensions is
equivalent to its complex conjugate.
\end{enumerate}
\end{theorem}
\noindent
Section~\ref{symmetries} also counts the optimal packings when the
labels are retained and gives a quadratic estimate for near minimizers
when $d\ge13$.

\subsection{What has been formally verified}\label{leanintro}
Part of these results has been checked by the Lean proof assistant,
with no computational hypothesis. The verified statements, which
include the Bukh--Cox bound and its equality case, are the following. In every dimension, $\mu(V)\ge1/(\alpha n-1)$, with
equality only if $V$ is equiangular and $4\mid n$. When $4\mid n$ the
bound is attained and the minimizer is unique. Thus the value in
Theorem~\ref{main}, equiangularity and uniqueness are fully verified for
$d\equiv2\pmod4$.
For every $d\ge13$ there is an equiangular packing of coherence
$1/(L_n-1)$. Thus the verified bounds
\[
 \frac1{\alpha n-1}\ \le\ \theta(d)\ \le\ \frac1{L_n-1}
   \ \le\ \Big(1+\frac{1.1}{n^2}\Big)\frac1{\alpha n-1}
\]
hold for all $d\ge13$. What rests on the longer argument of this paper
and its interval computations is that the upper bound is the truth when
$4\nmid n$, together with the optimality for $d=3,4,5,7$.
Section~\ref{lean} gives the precise statements and their limits.

\subsection{The four outstanding dimensions}
These are the only dimensions for which our lower and upper bounds
differ. For each one we can still put strong restrictions on an
optimizer. In particular, the inner product on the space of relations
that determines all contact phases is unique up to scale
(Theorem~\ref{angle:main}).
\begin{table}[ht]
\centering
\begin{tabular}{rrcc}
\toprule
$d$ & $n$ & lower bound on $\theta(d)$ & upper bound on $\theta(d)$\\
\midrule
8  & 10 & .1718785987 & .1727886772\\
9  & 11 & .1537078168 & .1541338774\\
11 & 13 & .1270945499 & .1276382591\\
12 & 14 & .1169527174 & .1172955851\\
\bottomrule
\end{tabular}
\caption{Strict bounds. Section~\ref{rowbounds} gives the lower
bounds and Section~\ref{seeds} gives the upper bounds.}
\label{smalltable}
\end{table}

\subsection{How to construct the optimizers}
For $d=1$ take three unit scalars. For $d=3$ take the first two
coordinate vectors and the three vectors in \eqref{fiveexample}.
In all other solved cases we construct a Hermitian matrix $S$ with
diagonal one, unimodular entries and double largest eigenvalue $L$.
Form $G=(LI-S)/(L-1)$. If $G=Q\Delta Q^*$ is its spectral
decomposition on the positive eigenspace, the columns of
$\Delta^{1/2}Q^*$ give the desired vectors.
\begin{center}
\begin{tabular}{rll}
\toprule
$d$ & Gale directions with multiplicity & Construction of $S$\\
\midrule
4 & Two triangles, each vertex once & Section~\ref{six}\\
5 & A double pole and a pentagon & Theorem~\ref{five:main}\\
7 & A doubled triangle and a single triangle & Theorem~\ref{seven:thm}\\
Theorem~\ref{main} & Four groups as equal as possible & Section~\ref{coordinates}\\
\bottomrule
\end{tabular}
\end{center}

To see why a tetrahedron enters the problem, identify complex lines
in $\C^2$ with points on the ordinary sphere. When $4\mid n$, the
construction of Bukh and Cox~\cite{BC} puts the same number of points
at each vertex of a regular tetrahedron. If $4\nmid n$, a natural
first attempt is to round these multiplicities. One must also
adjust the vertices. Proposition~\ref{det} eliminates the phases,
and strict convexity then singles out the balanced counts.
The main difficulty is to rule out competitors with more directions.
Even a group of coincident points might profit from splitting into
arbitrarily close points. In fact this happens for the four-group
construction at $n=13,14$ (Section~\ref{instability}). Starting at $n=15$
the balanced packing is globally optimal.

\begin{figure}[ht]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\begin{picture}(448,116)%
\put(56.000,67.000){\color{ink!54}\linethickness{.55pt}\circle{84}}%
{\linethickness{0.36pt}\color{ink!24}\Line(94.862,62.221)(93.114,61.102)}%
{\linethickness{0.36pt}\color{ink!24}\Line(93.114,61.102)(91.008,60.039)}%
{\linethickness{0.36pt}\color{ink!24}\Line(91.008,60.039)(88.565,59.043)}%
{\linethickness{0.36pt}\color{ink!24}\Line(88.565,59.043)(85.808,58.123)}%
{\linethickness{0.36pt}\color{ink!24}\Line(85.808,58.123)(82.764,57.290)}%
{\linethickness{0.36pt}\color{ink!24}\Line(82.764,57.290)(79.463,56.549)}%
{\linethickness{0.36pt}\color{ink!24}\Line(79.463,56.549)(75.936,55.910)}%
{\linethickness{0.36pt}\color{ink!24}\Line(75.936,55.910)(72.216,55.377)}%
{\linethickness{0.36pt}\color{ink!24}\Line(72.216,55.377)(68.341,54.956)}%
{\linethickness{0.36pt}\color{ink!24}\Line(68.341,54.956)(64.346,54.651)}%
{\linethickness{0.36pt}\color{ink!24}\Line(64.346,54.651)(60.271,54.465)}%
{\linethickness{0.36pt}\color{ink!24}\Line(60.271,54.465)(56.155,54.400)}%
{\linethickness{0.36pt}\color{ink!24}\Line(56.155,54.400)(52.038,54.456)}%
{\linethickness{0.36pt}\color{ink!24}\Line(52.038,54.456)(47.959,54.633)}%
{\linethickness{0.36pt}\color{ink!24}\Line(47.959,54.633)(43.957,54.929)}%
{\linethickness{0.36pt}\color{ink!24}\Line(43.957,54.929)(40.071,55.341)}%
{\linethickness{0.36pt}\color{ink!24}\Line(40.071,55.341)(36.338,55.866)}%
{\linethickness{0.36pt}\color{ink!24}\Line(36.338,55.866)(32.795,56.498)}%
{\linethickness{0.36pt}\color{ink!24}\Line(32.795,56.498)(29.476,57.231)}%
{\linethickness{0.36pt}\color{ink!24}\Line(29.476,57.231)(26.412,58.058)}%
{\linethickness{0.36pt}\color{ink!24}\Line(26.412,58.058)(23.632,58.971)}%
{\linethickness{0.36pt}\color{ink!24}\Line(23.632,58.971)(21.165,59.961)}%
{\linethickness{0.36pt}\color{ink!24}\Line(21.165,59.961)(19.033,61.019)}%
{\linethickness{0.36pt}\color{ink!24}\Line(19.033,61.019)(17.257,62.135)}%
{\linethickness{0.36pt}\color{ink!24}\Line(17.257,62.135)(15.854,63.298)}%
{\linethickness{0.36pt}\color{ink!24}\Line(15.854,63.298)(14.838,64.496)}%
{\linethickness{0.36pt}\color{ink!24}\Line(14.838,64.496)(14.218,65.719)}%
{\linethickness{0.36pt}\color{ink!24}\Line(14.218,65.719)(14.000,66.953)}%
{\linethickness{0.36pt}\color{ink!24}\Line(14.000,66.953)(14.187,68.189)}%
{\linethickness{0.36pt}\color{ink!24}\Line(14.187,68.189)(14.777,69.412)}%
{\linethickness{0.36pt}\color{ink!24}\Line(14.777,69.412)(15.764,70.613)}%
{\linethickness{0.36pt}\color{ink!24}\Line(15.764,70.613)(17.138,71.779)}%
{\linethickness{0.36pt}\color{ink!24}\Line(17.138,71.779)(18.886,72.898)}%
{\linethickness{0.36pt}\color{ink!24}\Line(20.992,73.961)(23.435,74.957)}%
{\linethickness{0.36pt}\color{ink!24}\Line(26.192,75.877)(29.236,76.710)}%
{\linethickness{0.36pt}\color{ink!24}\Line(32.537,77.451)(36.064,78.090)}%
{\linethickness{0.36pt}\color{ink!24}\Line(39.784,78.623)(43.659,79.044)}%
{\linethickness{0.36pt}\color{ink!24}\Line(47.654,79.349)(51.729,79.535)}%
{\linethickness{0.36pt}\color{ink!24}\Line(55.845,79.600)(59.962,79.544)}%
{\linethickness{0.36pt}\color{ink!24}\Line(64.041,79.367)(68.043,79.071)}%
{\linethickness{0.36pt}\color{ink!24}\Line(71.929,78.659)(75.662,78.134)}%
{\linethickness{0.36pt}\color{ink!24}\Line(79.205,77.502)(82.524,76.769)}%
{\linethickness{0.36pt}\color{ink!24}\Line(85.588,75.942)(88.368,75.029)}%
{\linethickness{0.36pt}\color{ink!24}\Line(90.835,74.039)(92.967,72.981)}%
{\linethickness{0.36pt}\color{ink!24}\Line(94.743,71.865)(96.146,70.702)}%
{\linethickness{0.36pt}\color{ink!24}\Line(97.162,69.504)(97.782,68.281)}%
{\linethickness{0.36pt}\color{ink!24}\Line(98.000,67.047)(97.813,65.811)}%
{\linethickness{0.36pt}\color{ink!24}\Line(97.223,64.588)(96.236,63.387)}%
{\linethickness{0.66pt}\color{ink!60}\Line(51.080,97.449)(89.922,82.379)}%
{\linethickness{0.66pt}\color{ink!60}\Line(89.922,82.379)(26.998,79.822)}%
{\linethickness{0.66pt}\color{ink!60}\Line(26.998,79.822)(51.080,97.449)}%
{\linethickness{0.66pt}\color{ink!60}\Line(51.080,58.349)(89.922,43.279)}%
{\linethickness{0.66pt}\color{ink!60}\Line(89.922,43.279)(26.998,40.723)}%
{\linethickness{0.66pt}\color{ink!60}\Line(26.998,40.723)(51.080,58.349)}%
{\linethickness{0.66pt}\color{ink!60}\Line(89.922,82.379)(89.922,43.279)}%
{\linethickness{0.66pt}\color{ink!60}\Line(26.998,79.822)(26.998,40.723)}%
{\linethickness{0.66pt}\color{ink!60}\Line(51.080,97.449)(51.080,58.349)}%
\put(89.922,82.379){\color{white}\circle*{8}}%
\put(89.922,82.379){\color{copper}\circle*{5.9}}%
\put(26.998,79.822){\color{white}\circle*{8}}%
\put(26.998,79.822){\color{copper}\circle*{5.9}}%
\put(51.080,97.449){\color{white}\circle*{8}}%
\put(51.080,97.449){\color{copper}\circle*{5.9}}%
\put(89.922,43.279){\color{white}\circle*{8}}%
\put(89.922,43.279){\color{copper}\circle*{5.9}}%
\put(26.998,40.723){\color{white}\circle*{8}}%
\put(26.998,40.723){\color{copper}\circle*{5.9}}%
\put(51.080,58.349){\color{white}\circle*{8}}%
\put(51.080,58.349){\color{copper}\circle*{5.9}}%
\put(56.000,7.000){\makebox(0,0){$d=4$}}%
\put(168.000,67.000){\color{ink!54}\linethickness{.55pt}\circle{84}}%
{\linethickness{0.36pt}\color{ink!24}\Line(206.862,62.221)(205.114,61.102)}%
{\linethickness{0.36pt}\color{ink!24}\Line(205.114,61.102)(203.008,60.039)}%
{\linethickness{0.36pt}\color{ink!24}\Line(203.008,60.039)(200.565,59.043)}%
{\linethickness{0.36pt}\color{ink!24}\Line(200.565,59.043)(197.808,58.123)}%
{\linethickness{0.36pt}\color{ink!24}\Line(197.808,58.123)(194.764,57.290)}%
{\linethickness{0.36pt}\color{ink!24}\Line(194.764,57.290)(191.463,56.549)}%
{\linethickness{0.36pt}\color{ink!24}\Line(191.463,56.549)(187.936,55.910)}%
{\linethickness{0.36pt}\color{ink!24}\Line(187.936,55.910)(184.216,55.377)}%
{\linethickness{0.36pt}\color{ink!24}\Line(184.216,55.377)(180.341,54.956)}%
{\linethickness{0.36pt}\color{ink!24}\Line(180.341,54.956)(176.346,54.651)}%
{\linethickness{0.36pt}\color{ink!24}\Line(176.346,54.651)(172.271,54.465)}%
{\linethickness{0.36pt}\color{ink!24}\Line(172.271,54.465)(168.155,54.400)}%
{\linethickness{0.36pt}\color{ink!24}\Line(168.155,54.400)(164.038,54.456)}%
{\linethickness{0.36pt}\color{ink!24}\Line(164.038,54.456)(159.959,54.633)}%
{\linethickness{0.36pt}\color{ink!24}\Line(159.959,54.633)(155.957,54.929)}%
{\linethickness{0.36pt}\color{ink!24}\Line(155.957,54.929)(152.071,55.341)}%
{\linethickness{0.36pt}\color{ink!24}\Line(152.071,55.341)(148.338,55.866)}%
{\linethickness{0.36pt}\color{ink!24}\Line(148.338,55.866)(144.795,56.498)}%
{\linethickness{0.36pt}\color{ink!24}\Line(144.795,56.498)(141.476,57.231)}%
{\linethickness{0.36pt}\color{ink!24}\Line(141.476,57.231)(138.412,58.058)}%
{\linethickness{0.36pt}\color{ink!24}\Line(138.412,58.058)(135.632,58.971)}%
{\linethickness{0.36pt}\color{ink!24}\Line(135.632,58.971)(133.165,59.961)}%
{\linethickness{0.36pt}\color{ink!24}\Line(133.165,59.961)(131.033,61.019)}%
{\linethickness{0.36pt}\color{ink!24}\Line(131.033,61.019)(129.257,62.135)}%
{\linethickness{0.36pt}\color{ink!24}\Line(129.257,62.135)(127.854,63.298)}%
{\linethickness{0.36pt}\color{ink!24}\Line(127.854,63.298)(126.838,64.496)}%
{\linethickness{0.36pt}\color{ink!24}\Line(126.838,64.496)(126.218,65.719)}%
{\linethickness{0.36pt}\color{ink!24}\Line(126.218,65.719)(126.000,66.953)}%
{\linethickness{0.36pt}\color{ink!24}\Line(126.000,66.953)(126.187,68.189)}%
{\linethickness{0.36pt}\color{ink!24}\Line(126.187,68.189)(126.777,69.412)}%
{\linethickness{0.36pt}\color{ink!24}\Line(126.777,69.412)(127.764,70.613)}%
{\linethickness{0.36pt}\color{ink!24}\Line(127.764,70.613)(129.138,71.779)}%
{\linethickness{0.36pt}\color{ink!24}\Line(129.138,71.779)(130.886,72.898)}%
{\linethickness{0.36pt}\color{ink!24}\Line(132.992,73.961)(135.435,74.957)}%
{\linethickness{0.36pt}\color{ink!24}\Line(138.192,75.877)(141.236,76.710)}%
{\linethickness{0.36pt}\color{ink!24}\Line(144.537,77.451)(148.064,78.090)}%
{\linethickness{0.36pt}\color{ink!24}\Line(151.784,78.623)(155.659,79.044)}%
{\linethickness{0.36pt}\color{ink!24}\Line(159.654,79.349)(163.729,79.535)}%
{\linethickness{0.36pt}\color{ink!24}\Line(167.845,79.600)(171.962,79.544)}%
{\linethickness{0.36pt}\color{ink!24}\Line(176.041,79.367)(180.043,79.071)}%
{\linethickness{0.36pt}\color{ink!24}\Line(183.929,78.659)(187.662,78.134)}%
{\linethickness{0.36pt}\color{ink!24}\Line(191.205,77.502)(194.524,76.769)}%
{\linethickness{0.36pt}\color{ink!24}\Line(197.588,75.942)(200.368,75.029)}%
{\linethickness{0.36pt}\color{ink!24}\Line(202.835,74.039)(204.967,72.981)}%
{\linethickness{0.36pt}\color{ink!24}\Line(206.743,71.865)(208.146,70.702)}%
{\linethickness{0.36pt}\color{ink!24}\Line(209.162,69.504)(209.782,68.281)}%
{\linethickness{0.36pt}\color{ink!24}\Line(210.000,67.047)(209.813,65.811)}%
{\linethickness{0.36pt}\color{ink!24}\Line(209.223,64.588)(208.236,63.387)}%
{\linethickness{0.66pt}\color{ink!60}\Line(192.833,59.565)(203.534,46.408)}%
{\linethickness{0.66pt}\color{ink!60}\Line(203.534,46.408)(165.129,39.288)}%
{\linethickness{0.66pt}\color{ink!60}\Line(165.129,39.288)(130.692,48.046)}%
{\linethickness{0.66pt}\color{ink!60}\Line(130.692,48.046)(147.814,60.578)}%
{\linethickness{0.66pt}\color{ink!60}\Line(147.814,60.578)(192.833,59.565)}%
{\linethickness{0.6pt}\color{ink!55}\Line(168.000,107.065)(203.534,46.408)}%
{\linethickness{0.6pt}\color{ink!55}\Line(168.000,107.065)(165.129,39.288)}%
{\linethickness{0.6pt}\color{ink!55}\Line(168.000,107.065)(130.692,48.046)}%
{\linethickness{0.6pt}\color{ink!55}\Line(168.000,107.065)(147.814,60.578)}%
{\linethickness{0.6pt}\color{ink!55}\Line(168.000,107.065)(192.833,59.565)}%
\put(168.000,107.065){\color{white}\circle*{13}}%
\put(168.000,107.065){\color{ink}\circle*{11.2}}%
\put(168.000,107.065){\makebox(0,0){\color{white}\scriptsize\bfseries 2}}%
\put(203.534,46.408){\color{white}\circle*{8}}%
\put(203.534,46.408){\color{copper}\circle*{5.9}}%
\put(165.129,39.288){\color{white}\circle*{8}}%
\put(165.129,39.288){\color{copper}\circle*{5.9}}%
\put(130.692,48.046){\color{white}\circle*{8}}%
\put(130.692,48.046){\color{copper}\circle*{5.9}}%
\put(147.814,60.578){\color{white}\circle*{8}}%
\put(147.814,60.578){\color{copper}\circle*{5.9}}%
\put(192.833,59.565){\color{white}\circle*{8}}%
\put(192.833,59.565){\color{copper}\circle*{5.9}}%
\put(168.000,7.000){\makebox(0,0){$d=5$}}%
\put(280.000,67.000){\color{ink!54}\linethickness{.55pt}\circle{84}}%
{\linethickness{0.36pt}\color{ink!24}\Line(318.862,62.221)(317.114,61.102)}%
{\linethickness{0.36pt}\color{ink!24}\Line(317.114,61.102)(315.008,60.039)}%
{\linethickness{0.36pt}\color{ink!24}\Line(315.008,60.039)(312.565,59.043)}%
{\linethickness{0.36pt}\color{ink!24}\Line(312.565,59.043)(309.808,58.123)}%
{\linethickness{0.36pt}\color{ink!24}\Line(309.808,58.123)(306.764,57.290)}%
{\linethickness{0.36pt}\color{ink!24}\Line(306.764,57.290)(303.463,56.549)}%
{\linethickness{0.36pt}\color{ink!24}\Line(303.463,56.549)(299.936,55.910)}%
{\linethickness{0.36pt}\color{ink!24}\Line(299.936,55.910)(296.216,55.377)}%
{\linethickness{0.36pt}\color{ink!24}\Line(296.216,55.377)(292.341,54.956)}%
{\linethickness{0.36pt}\color{ink!24}\Line(292.341,54.956)(288.346,54.651)}%
{\linethickness{0.36pt}\color{ink!24}\Line(288.346,54.651)(284.271,54.465)}%
{\linethickness{0.36pt}\color{ink!24}\Line(284.271,54.465)(280.155,54.400)}%
{\linethickness{0.36pt}\color{ink!24}\Line(280.155,54.400)(276.038,54.456)}%
{\linethickness{0.36pt}\color{ink!24}\Line(276.038,54.456)(271.959,54.633)}%
{\linethickness{0.36pt}\color{ink!24}\Line(271.959,54.633)(267.957,54.929)}%
{\linethickness{0.36pt}\color{ink!24}\Line(267.957,54.929)(264.071,55.341)}%
{\linethickness{0.36pt}\color{ink!24}\Line(264.071,55.341)(260.338,55.866)}%
{\linethickness{0.36pt}\color{ink!24}\Line(260.338,55.866)(256.795,56.498)}%
{\linethickness{0.36pt}\color{ink!24}\Line(256.795,56.498)(253.476,57.231)}%
{\linethickness{0.36pt}\color{ink!24}\Line(253.476,57.231)(250.412,58.058)}%
{\linethickness{0.36pt}\color{ink!24}\Line(250.412,58.058)(247.632,58.971)}%
{\linethickness{0.36pt}\color{ink!24}\Line(247.632,58.971)(245.165,59.961)}%
{\linethickness{0.36pt}\color{ink!24}\Line(245.165,59.961)(243.033,61.019)}%
{\linethickness{0.36pt}\color{ink!24}\Line(243.033,61.019)(241.257,62.135)}%
{\linethickness{0.36pt}\color{ink!24}\Line(241.257,62.135)(239.854,63.298)}%
{\linethickness{0.36pt}\color{ink!24}\Line(239.854,63.298)(238.838,64.496)}%
{\linethickness{0.36pt}\color{ink!24}\Line(238.838,64.496)(238.218,65.719)}%
{\linethickness{0.36pt}\color{ink!24}\Line(238.218,65.719)(238.000,66.953)}%
{\linethickness{0.36pt}\color{ink!24}\Line(238.000,66.953)(238.187,68.189)}%
{\linethickness{0.36pt}\color{ink!24}\Line(238.187,68.189)(238.777,69.412)}%
{\linethickness{0.36pt}\color{ink!24}\Line(238.777,69.412)(239.764,70.613)}%
{\linethickness{0.36pt}\color{ink!24}\Line(239.764,70.613)(241.138,71.779)}%
{\linethickness{0.36pt}\color{ink!24}\Line(241.138,71.779)(242.886,72.898)}%
{\linethickness{0.36pt}\color{ink!24}\Line(244.992,73.961)(247.435,74.957)}%
{\linethickness{0.36pt}\color{ink!24}\Line(250.192,75.877)(253.236,76.710)}%
{\linethickness{0.36pt}\color{ink!24}\Line(256.537,77.451)(260.064,78.090)}%
{\linethickness{0.36pt}\color{ink!24}\Line(263.784,78.623)(267.659,79.044)}%
{\linethickness{0.36pt}\color{ink!24}\Line(271.654,79.349)(275.729,79.535)}%
{\linethickness{0.36pt}\color{ink!24}\Line(279.845,79.600)(283.962,79.544)}%
{\linethickness{0.36pt}\color{ink!24}\Line(288.041,79.367)(292.043,79.071)}%
{\linethickness{0.36pt}\color{ink!24}\Line(295.929,78.659)(299.662,78.134)}%
{\linethickness{0.36pt}\color{ink!24}\Line(303.205,77.502)(306.524,76.769)}%
{\linethickness{0.36pt}\color{ink!24}\Line(309.588,75.942)(312.368,75.029)}%
{\linethickness{0.36pt}\color{ink!24}\Line(314.835,74.039)(316.967,72.981)}%
{\linethickness{0.36pt}\color{ink!24}\Line(318.743,71.865)(320.146,70.702)}%
{\linethickness{0.36pt}\color{ink!24}\Line(321.162,69.504)(321.782,68.281)}%
{\linethickness{0.36pt}\color{ink!24}\Line(322.000,67.047)(321.813,65.811)}%
{\linethickness{0.36pt}\color{ink!24}\Line(321.223,64.588)(320.236,63.387)}%
{\linethickness{0.66pt}\color{ink!60}\Line(274.686,65.417)(316.640,49.139)}%
{\linethickness{0.66pt}\color{ink!60}\Line(316.640,49.139)(248.674,46.378)}%
{\linethickness{0.66pt}\color{ink!60}\Line(248.674,46.378)(274.686,65.417)}%
{\linethickness{0.6pt}\color{ink!55}\Line(280.000,107.065)(316.640,49.139)}%
{\linethickness{0.6pt}\color{ink!55}\Line(280.000,107.065)(248.674,46.378)}%
{\linethickness{0.6pt}\color{ink!55}\Line(280.000,107.065)(274.686,65.417)}%
\put(280.000,107.065){\color{white}\circle*{13}}%
\put(280.000,107.065){\color{ink}\circle*{11.2}}%
\put(280.000,107.065){\makebox(0,0){\color{white}\scriptsize\bfseries 2}}%
\put(316.640,49.139){\color{white}\circle*{13}}%
\put(316.640,49.139){\color{ink}\circle*{11.2}}%
\put(316.640,49.139){\makebox(0,0){\color{white}\scriptsize\bfseries 2}}%
\put(248.674,46.378){\color{white}\circle*{13}}%
\put(248.674,46.378){\color{ink}\circle*{11.2}}%
\put(248.674,46.378){\makebox(0,0){\color{white}\scriptsize\bfseries 2}}%
\put(274.686,65.417){\color{white}\circle*{13}}%
\put(274.686,65.417){\color{ink}\circle*{11.2}}%
\put(274.686,65.417){\makebox(0,0){\color{white}\scriptsize\bfseries 2}}%
\put(280.000,7.000){\makebox(0,0){$d=6$}}%
\put(392.000,67.000){\color{ink!54}\linethickness{.55pt}\circle{84}}%
{\linethickness{0.36pt}\color{ink!24}\Line(430.862,62.221)(429.114,61.102)}%
{\linethickness{0.36pt}\color{ink!24}\Line(429.114,61.102)(427.008,60.039)}%
{\linethickness{0.36pt}\color{ink!24}\Line(427.008,60.039)(424.565,59.043)}%
{\linethickness{0.36pt}\color{ink!24}\Line(424.565,59.043)(421.808,58.123)}%
{\linethickness{0.36pt}\color{ink!24}\Line(421.808,58.123)(418.764,57.290)}%
{\linethickness{0.36pt}\color{ink!24}\Line(418.764,57.290)(415.463,56.549)}%
{\linethickness{0.36pt}\color{ink!24}\Line(415.463,56.549)(411.936,55.910)}%
{\linethickness{0.36pt}\color{ink!24}\Line(411.936,55.910)(408.216,55.377)}%
{\linethickness{0.36pt}\color{ink!24}\Line(408.216,55.377)(404.341,54.956)}%
{\linethickness{0.36pt}\color{ink!24}\Line(404.341,54.956)(400.346,54.651)}%
{\linethickness{0.36pt}\color{ink!24}\Line(400.346,54.651)(396.271,54.465)}%
{\linethickness{0.36pt}\color{ink!24}\Line(396.271,54.465)(392.155,54.400)}%
{\linethickness{0.36pt}\color{ink!24}\Line(392.155,54.400)(388.038,54.456)}%
{\linethickness{0.36pt}\color{ink!24}\Line(388.038,54.456)(383.959,54.633)}%
{\linethickness{0.36pt}\color{ink!24}\Line(383.959,54.633)(379.957,54.929)}%
{\linethickness{0.36pt}\color{ink!24}\Line(379.957,54.929)(376.071,55.341)}%
{\linethickness{0.36pt}\color{ink!24}\Line(376.071,55.341)(372.338,55.866)}%
{\linethickness{0.36pt}\color{ink!24}\Line(372.338,55.866)(368.795,56.498)}%
{\linethickness{0.36pt}\color{ink!24}\Line(368.795,56.498)(365.476,57.231)}%
{\linethickness{0.36pt}\color{ink!24}\Line(365.476,57.231)(362.412,58.058)}%
{\linethickness{0.36pt}\color{ink!24}\Line(362.412,58.058)(359.632,58.971)}%
{\linethickness{0.36pt}\color{ink!24}\Line(359.632,58.971)(357.165,59.961)}%
{\linethickness{0.36pt}\color{ink!24}\Line(357.165,59.961)(355.033,61.019)}%
{\linethickness{0.36pt}\color{ink!24}\Line(355.033,61.019)(353.257,62.135)}%
{\linethickness{0.36pt}\color{ink!24}\Line(353.257,62.135)(351.854,63.298)}%
{\linethickness{0.36pt}\color{ink!24}\Line(351.854,63.298)(350.838,64.496)}%
{\linethickness{0.36pt}\color{ink!24}\Line(350.838,64.496)(350.218,65.719)}%
{\linethickness{0.36pt}\color{ink!24}\Line(350.218,65.719)(350.000,66.953)}%
{\linethickness{0.36pt}\color{ink!24}\Line(350.000,66.953)(350.187,68.189)}%
{\linethickness{0.36pt}\color{ink!24}\Line(350.187,68.189)(350.777,69.412)}%
{\linethickness{0.36pt}\color{ink!24}\Line(350.777,69.412)(351.764,70.613)}%
{\linethickness{0.36pt}\color{ink!24}\Line(351.764,70.613)(353.138,71.779)}%
{\linethickness{0.36pt}\color{ink!24}\Line(353.138,71.779)(354.886,72.898)}%
{\linethickness{0.36pt}\color{ink!24}\Line(356.992,73.961)(359.435,74.957)}%
{\linethickness{0.36pt}\color{ink!24}\Line(362.192,75.877)(365.236,76.710)}%
{\linethickness{0.36pt}\color{ink!24}\Line(368.537,77.451)(372.064,78.090)}%
{\linethickness{0.36pt}\color{ink!24}\Line(375.784,78.623)(379.659,79.044)}%
{\linethickness{0.36pt}\color{ink!24}\Line(383.654,79.349)(387.729,79.535)}%
{\linethickness{0.36pt}\color{ink!24}\Line(391.845,79.600)(395.962,79.544)}%
{\linethickness{0.36pt}\color{ink!24}\Line(400.041,79.367)(404.043,79.071)}%
{\linethickness{0.36pt}\color{ink!24}\Line(407.929,78.659)(411.662,78.134)}%
{\linethickness{0.36pt}\color{ink!24}\Line(415.205,77.502)(418.524,76.769)}%
{\linethickness{0.36pt}\color{ink!24}\Line(421.588,75.942)(424.368,75.029)}%
{\linethickness{0.36pt}\color{ink!24}\Line(426.835,74.039)(428.967,72.981)}%
{\linethickness{0.36pt}\color{ink!24}\Line(430.743,71.865)(432.146,70.702)}%
{\linethickness{0.36pt}\color{ink!24}\Line(433.162,69.504)(433.782,68.281)}%
{\linethickness{0.36pt}\color{ink!24}\Line(434.000,67.047)(433.813,65.811)}%
{\linethickness{0.36pt}\color{ink!24}\Line(433.223,64.588)(432.236,63.387)}%
{\linethickness{0.66pt}\color{ink!60}\Line(386.898,95.322)(427.182,79.693)}%
{\linethickness{0.66pt}\color{ink!60}\Line(427.182,79.693)(361.920,77.041)}%
{\linethickness{0.66pt}\color{ink!60}\Line(361.920,77.041)(386.898,95.322)}%
{\linethickness{0.66pt}\color{ink!60}\Line(388.446,43.780)(416.508,32.893)}%
{\linethickness{0.66pt}\color{ink!60}\Line(416.508,32.893)(371.046,31.046)}%
{\linethickness{0.66pt}\color{ink!60}\Line(371.046,31.046)(388.446,43.780)}%
{\linethickness{0.66pt}\color{ink!60}\Line(427.182,79.693)(416.508,32.893)}%
{\linethickness{0.66pt}\color{ink!60}\Line(361.920,77.041)(371.046,31.046)}%
{\linethickness{0.66pt}\color{ink!60}\Line(386.898,95.322)(388.446,43.780)}%
\put(427.182,79.693){\color{white}\circle*{13}}%
\put(427.182,79.693){\color{ink}\circle*{11.2}}%
\put(427.182,79.693){\makebox(0,0){\color{white}\scriptsize\bfseries 2}}%
\put(361.920,77.041){\color{white}\circle*{13}}%
\put(361.920,77.041){\color{ink}\circle*{11.2}}%
\put(361.920,77.041){\makebox(0,0){\color{white}\scriptsize\bfseries 2}}%
\put(386.898,95.322){\color{white}\circle*{13}}%
\put(386.898,95.322){\color{ink}\circle*{11.2}}%
\put(386.898,95.322){\makebox(0,0){\color{white}\scriptsize\bfseries 2}}%
\put(416.508,32.893){\color{white}\circle*{8}}%
\put(416.508,32.893){\color{copper}\circle*{5.9}}%
\put(371.046,31.046){\color{white}\circle*{8}}%
\put(371.046,31.046){\color{copper}\circle*{5.9}}%
\put(388.446,43.780){\color{white}\circle*{8}}%
\put(388.446,43.780){\color{copper}\circle*{5.9}}%
\put(392.000,7.000){\makebox(0,0){$d=7$}}%
\end{picture}%
\endgroup
\caption{Gale directions in convenient bases for four consecutive
dimensions. A dot represents a single row and a $2$ indicates a
repeated row. The equator is shown to help distinguish the latitudes.}
\label{fig:rows}
\end{figure}

\clearpage
\subsection{Organization of the proof}
Part~\ref{general} converts the packing problem into a second
eigenvalue problem. Its key point is Proposition~\ref{supportprop}.
At an optimum, the two largest eigenvalues coincide and a positive
definite form on their eigenspace prescribes the phases of the matrix
entries wherever the corresponding inner products are nonzero.

\paragraph{Small dimensions.}
Part~\ref{small} treats $d=3,4$. For $d=3$ we first show that at least
one pair must fail to be a contact. In dimension four we center the six
Gale directions on the sphere and compare them with two triangles.
Parts~\ref{five:part} and~\ref{seven:part} treat $d=5,7$. In both
cases a competitor must have four well-separated directions. We use
these to choose coordinates and then bound the contribution of the
remaining rows, including near coincidences. Section~\ref{polys}
extracts the minimal polynomials. Part~\ref{slack} proves the bounds
in Table~\ref{smalltable} and rules out zero inner products in the
supporting form for those four dimensions.

\paragraph{Four directions.}
The following table locates the global comparison for each $n$
in Theorem~\ref{main}. Each arithmetic progression has step four.
\begin{center}
\begin{tabular}{lp{.64\linewidth}}
\toprule
Proof & Orders $n$\\
\midrule
Part~\ref{large} & $4\mid n$, or $n=69,73,\ldots$, $78,82,\ldots$,
 or $63,67,\ldots$\\
Part~\ref{count} & $27,31,\ldots,59$, $33,37,\ldots,65$ and $34,38,\ldots,74$\\
Parts~\ref{rel}--\ref{single} & $23,29,30$\\
Part~\ref{north} & $19$\\
Part~\ref{final} & $15,17,18,21,22,25,26$\\
\bottomrule
\end{tabular}
\end{center}
The first two ranges use the deficit in the Bukh--Cox bound to
restrict the distance between any two distinct directions. A divided
difference of the critical equations still gives information at
arbitrarily small distances. When this estimate becomes too weak,
Parts~\ref{rel} and~\ref{single} compare the phase error to the
overlap of the particular pair, then count directions of small
multiplicity. Parts~\ref{north} and~\ref{final} fit a tetrahedron by
its cubic moment. A second inequality forces all rows in each cell to
agree. At $n=17$ an axial test alone fails, and the transverse component
of a matrix multiplier becomes decisive. Part~\ref{local} treats
stability and completes the equality analysis.

\paragraph{Background and conventions.}
For background on complex line packing see Jasper, King and Mixon~\cite{JKM}.
We use the polynomial of Magsino, Mixon and Parshall~\cite{MMP}.
When $4\mid n$, the value $\theta(d)=1/(\alpha n-1)$ is due to Bukh and
Cox~\cite{BC}. The value $(\sqrt{13}-1)/6$ for $d=3$ was conjectured
in~\cite{JKM}, and our argument there builds on the MinMax Arena
proof~\cite{Arena}. We supply the proofs here. The companion programs and
integer data form the computational part of the proofs.
Finite decimals in inequalities are exact rationals. Notation local
to a part is reset at the start of the next part.

\paragraph{How the formula was found.}
When $4\nmid n$ the four groups of the Bukh--Cox construction cannot
have equal sizes. Taking them as equal as possible leads to $L_n$. We
first conjectured optimality for $d\ge13$ from floating-point searches
in the $67$ dimensions $13\le d\le101$ with $4\nmid n$, over packings,
over $\K_n$ (Section~\ref{four}) and over splittings into
four to seven groups. None improved on $1/(L_n-1)$, but they did for
$d=4,5,7,8,9,11,12$. These experiments have no role in the proofs.

\clearpage
\tableofcontents

\clearpage\part{From a packing to a sphere}\label{general}
\section{What four directions would imply}\label{four}
Let $\K_n$ be the Hermitian $n\times n$ matrices with diagonal one and
entries of modulus at most one. Set $\lambda=\max_{S\in\K_n}\lambda_2(S)$,
where eigenvalues are in decreasing order. If a packing has Gram matrix $G$
and coherence $\mu$, the matrix $I+(I-G)/\mu$ belongs to $\K_n$ and its
largest eigenvalue $1+1/\mu$ occurs at least twice. Conversely, when
$S\in\K_n$ has a double largest eigenvalue $L>1$, the matrix
\begin{equation}\label{gram}
                    G=(LI-S)/(L-1)
\end{equation}
gives a packing of coherence at most $1/(L-1)$. For $\dim\ker G=2$, the rows of a basis matrix for $\ker G$ give a Gale dual.
Changing basis preserves which nonzero rows are parallel.

We will repeatedly use the Bloch sphere parametrization of unit vectors
$x\in\C^2$. Write $xx^*=(I+u\cdot\sigma)/2$, where $u\in\sph^2$ and
\[
 u\cdot\sigma=\begin{pmatrix}u_3&u_1-\mathrm i u_2\\u_1+\mathrm i u_2&-u_3\end{pmatrix}.
\]
Every $u\in\sph^2$ occurs. The absolute inner product for $u,v$ is
$t(u,v)=\sqrt{(1+u\cdot v)/2}$, as follows by taking a trace.

\subsection{Eliminating the phases}
Consider a matrix in $\K_n$ formed by replacing each entry $T_{ab}$ of a
Hermitian $4\times4$ matrix by a constant $m_a\times m_b$ block. Here
$T_{aa}=1$, $|T_{ab}|=1$, and $\sum m_a=n$ with $m_a$ positive integers.
Compression to the normalized block indicators gives
$B=\diag(\sqrt{m_a})T\diag(\sqrt{m_a})$. The remaining eigenvalues are zero.

\begin{proposition}\label{det}
For $L>2n/3$, such a matrix has a double largest eigenvalue $L$ for some
choice of phases if and only if $2m_a<L$ for all $a$ and
\begin{equation}\label{detform}
           L(3L-2n)\sum_{a=1}^4\frac1{L-2m_a}=4L-2n.
\end{equation}
For fixed $L$ and multiplicities the choice is unique up to diagonal unitary
conjugation and complex conjugation.
\end{proposition}

\begin{proof}
The first two traces of $B$ are $n$ and $n^2$. Thus its eigenvalues are
$L,L,\beta+\rho,\beta-\rho$, with
$\beta=n/2-L$ and $\rho=\tfrac12\sqrt{n^2+4nL-8L^2}$.
Put $\ell=\beta-\rho$. Since $(LI-B)(B-\ell I)\succeq0$ and
$(B^2)_{aa}=nm_a$, we have
\[
 (n/2+\rho)m_a\le -L\ell=L(L-n/2+\rho).
\]
This gives $2m_a<L$, since $3n/2-2L>0$ and
$(3n/2-2L)^2-\rho^2=(2L-n)(3L-2n)>0$.

Now $LI-B$ is the Gram matrix of four vectors in $\C^2$ of squared norms
$L-m_a$. Their squared absolute inner products off the diagonal are $m_am_b$.
Consequently the Gram matrix of their Bloch vectors, each scaled by $L-m_a$,
is
\[
 D=2L\diag(L-2m_a)+2mm^\top-(L\one-m)(L\one-m)^\top .
\]
It must be singular. With $y=L\one-2m$ the last two terms equal
$[L^2\one\one^\top-3L(\one y^\top+y\one^\top)+yy^\top]/4$.
Writing $A=\sum 1/y_a$ and $H=\sum y_a=4L-2n$, the matrix determinant
lemma gives
\[
 \frac{\det D}{\det(2L\diag y)}
 =\det\left(I_2+\frac1{8L}
 \begin{pmatrix}L^2&-3L\\-3L&1\end{pmatrix}
 \begin{pmatrix} A&4\\4&H\end{pmatrix}\right)
 =\frac{H-L(3L-2n)A}{8L}.
\]
Conversely, under the stated conditions $D$ is a positive definite matrix
minus a rank-one matrix, and singular, so it is positive semidefinite of
rank three. Its diagonal is $(L-m_a)^2$. Realize it in $\R^3$, normalize
the four vectors, and lift them to unit vectors in $\C^2$. Rescale the
lifts to squared norms $L-m_a$ and call their Gram matrix $Q$.
Then $B=LI-Q$ has the required diagonal, moduli and top eigenspace.
Two realizations of $D$ differ by an orthogonal map. Rotations on the Bloch
sphere are induced by unitaries (rotation about $u$ through angle $\phi$
by $\exp(-\mathrm i\phi\,u\cdot\sigma/2)$), and conjugation reflects the
second coordinate. The phases of the individual lifts account for the
remaining freedom.
\end{proof}

\begin{corollary}\label{balance}
For $n\ge15$ the largest possible double top eigenvalue in the four-block
problem is $L_n$, attained only at balanced multiplicities. The same holds
for $4\mid n$, $n\ge4$.
\end{corollary}
\begin{proof}
For balanced multiplicities $m_a<n/3$ in this range. The left side of
\eqref{detform} minus the right side is negative at $2n/3$ and tends to
$+\infty$. For $(p,q,q,q)$, clearing the two denominators gives eight
times the left side of \eqref{cubic} minus eight times its right side.
For $(p,p,q,q)$ it gives $8(L-p-q)(L^2-(p+q)L-2pq)$. These give exactly the
claimed largest root, with Proposition~\ref{det} providing the construction.
At any fixed $L>2n/3$ for which the denominators are positive, the sum
in \eqref{detform} is minimized uniquely up to permutation by balanced
counts. Indeed $x\mapsto1/(L-2x)$ is strictly convex, so transferring a
unit from a largest to a smallest count helps whenever they differ by at
least two. For $L>L_n$ the balanced difference is positive, and at $L=L_n$
any imbalance makes it positive.
\end{proof}

\section{The double eigenvalue and its supporting matrix}\label{supportsection}

For clarity write $M_n=\max_{S\in\K_n}\lambda_2(S)$, so that the
$\lambda$ of Section~\ref{four} is $M_n$. The maximum exists by compactness.
Two elementary variational facts will be used frequently. With eigenvalues
in decreasing order, $\lambda_2(S)$ is the largest possible minimum
Rayleigh quotient on a two-dimensional space. Indeed every such space
meets the orthogonal complement of a first eigenvector, and the span of
two leading eigenvectors attains the bound. Similarly the sum of the top
two eigenvalues is the maximum trace of a two-dimensional compression,
by expanding in an eigenbasis. It is therefore convex in $S$.

\begin{lemma}\label{uniformbound}
For $n\ge 2$, $M_n\le\alpha n$.
\end{lemma}
\noindent
This lemma and its equality case are formally verified (Section~\ref{lean}).
\begin{proof}
Suppose $\lambda=M_n\ge .65n$. Let $U$ be an isometry onto the first
two eigendirections of a maximizer $S$. Write
$U^*e_i=\sqrt{2/n}\,r_i x_i$ with $\norm{x_i}=1$ and $r_i\ge0$.
Let $\E$ denote uniform averaging and use probabilities
$\nu_i=r_i^2/n$. Then $\E r_i^2=1$ and the corresponding Bloch vectors
satisfy $\sum\nu_i u_i=0$. Write $Q=\sum\nu_i u_i u_i^\top$.
For $t_{ij}=|x_i^*x_j|$ put
\[
 h=1/\sqrt3,\quad \gamma=\frac1{2h(1+h)^2},\quad
 g(t)=\gamma(1-t)(t-h)^2(t+1+2h)
     =\tfrac14-t+\frac{t^2}{h(1+h)}-\gamma t^4.
\]
For independent samples from $\nu$, the second and fourth moments of
$t$ are $1/2$ and $(1+\tr Q^2)/4$. It follows that
\[
 \sum_{ij}\nu_i\nu_j(t_{ij}+g(t_{ij}))
       =\alpha-(\gamma/4)\norm{Q-I/3}_F^2.
\]
On the other hand, $\norm S_F^2\le n^2<3\lambda^2$ gives
$S\succeq\lambda(2UU^*-I)$. With $D=\diag(r_i)$ we have
\[
 \sum_{ij}\nu_i\nu_j t_{ij}\ \ge\
 \frac{\tr(U^*DSDU)}{2n}\ \ge\
 \frac\lambda n\big(2(\E r_i^3)^2-\E r_i^4\big)
 \ \ge\ \frac\lambda n.
\]
The middle estimate uses $(\tr U^*DU)^2/2\le\tr((U^*DU)^2)$.
For the last one, $2z^2\ge4z-2$ bounds the parenthesis below by
$1+\E[(1-r_i)^2(2-(1-r_i)^2)]$. Moreover
$\lambda\sqrt{2/n}\,r_i\le\norm{S e_i}\le\sqrt n$, so $r_i<2$.
The two estimates give the claim.
\end{proof}

\begin{proposition}\label{supportprop}
For $n\ge4$ every maximizer has $\lambda_1=\lambda_2=M_n>\lambda_3$.
Every row of an isometry $U$ onto this eigenspace is nonzero. There
is a positive definite $2\times2$ matrix $W$ with trace two such that
\[
          Y=UWU^*,\qquad S_{ij}=Y_{ij}/|Y_{ij}|\quad(Y_{ij}\ne0).
\]
In particular, $\theta(d)=1/(M_n-1)$, and every minimizing Gram matrix
is obtained by \eqref{gram}.
\end{proposition}
\begin{proof}
We first collect the required lower bounds. For $n=5$ we have
$M_n\ge(3+\sqrt{13})/2$. For all other $n\ge4$ we have $M_n>2n/3$,
and in all cases $M_n>\alpha(n-1)$. For $n=5,6$ use the explicit
examples at the start of Sections~\ref{five} and~\ref{six}. For the
orders $7,9,10,11,13,14$ use the spectral test of
Section~\ref{seeds}. None requires the present proposition. For $4\mid n$
use Corollary~\ref{balance}. In the other cases with $n\ge15$ that
corollary gives $L_n>.68n$ by the direct polynomial evaluation in
the proof of Theorem~\ref{Sstable}. This suffices through $n=78$.
Above this, the substitution in the first paragraph of the proof of
Lemma~\ref{Wmoment} gives $L_n\ge\alpha n-.578/n$.

Set $\lambda=M_n$. Since $\norm S_F^2\le n^2<3\lambda^2$, the first
two eigendirections span a well-defined space. A zero row in $U$
would allow deletion of an index without decreasing the second
eigenvalue, contrary to Lemma~\ref{uniformbound}. The compact convex
set of matrices $U^*T U-\lambda I$, $T\in\K_n$, is disjoint from the
open positive definite cone by the variational principle. Separation
gives $W\succeq0$ of trace two with
$\tr(WU^*T U)\le2\lambda$. Indeed the separating functional is
nonnegative on the cone by scaling, and the infimum there is zero.
Equality holds at $S$, giving the stated phases by varying each entry
in its disk. Also the image of $UW$ is in the $\lambda$-eigenspace.

If $W$ has rank one, $Y$ is a multiple of $vv^*$ for a unit
$\lambda$-eigenvector $v$. Rephase its $k$ nonzero entries to be
positive. The corresponding principal block is all ones, so $\lambda=k$
and the entries of $v$ there are equal. In particular $k>2n/3$, also
for $n=5$ by integrality. On $v^\perp$ the Rayleigh quotient is bounded
above by the largest eigenvalue of
\[
              \begin{pmatrix}0&\sqrt{k(n-k)}\\
              \sqrt{k(n-k)}&n-k\end{pmatrix},
\]
by applying the Frobenius bound to each block. This eigenvalue is
strictly below $k$ because $k>2(n-k)$. This contradicts the second
eigenvalue. Thus $W\succ0$ and $SU=\lambda U$. Formula~\eqref{gram}
and the converse construction preceding it give the result.
\end{proof}

\section{A normalization with equal weights}\label{centering}

Sometimes it is preferable to center the points on the sphere without
weights. Write $B$ for any $n\times2$ basis matrix for the kernel of an
optimal Gram matrix, with rows $b_i^*$. No projective direction can occur
at least $n/2$ times. Otherwise $B$ maps a suitable nonzero vector to a
top eigenvector supported on at most $n/2$ coordinates, impossible since
a principal block of that order has norm at most $n/2$.

Minimize $\sum_i\log(b_i^*H b_i)$ over positive definite Hermitian $H$
of determinant one. For eigenvalues $e^{\pm t}$ with $t\to\infty$,
pass to a subsequence on which the expanding eigenline converges.
More than half the rows have nonzero projection on its limit, and
contribute $t+O(1)$ each. The other summands are at least
$-t+\log\norm{b_i}^2$. This proves coercivity and attainment.
At a minimum, varying $H$ through $H^{1/2}e^{sA}H^{1/2}$ with
$A$ traceless Hermitian gives, on putting $H^{1/2}b_i=l_i x_i$ with
$\norm{x_i}=1$,
\[
                \sum_i x_i x_i^*=(n/2)I,\qquad \sum_i u_i=0.
\]
The $l_i$ are strictly positive. Form the real symmetric matrix
$T=[|x_i^*x_j|]$ and write $R_i=\sum_jT_{ij}$. Taking the inner
product of row $i$ in $SBH^{1/2}=M_n BH^{1/2}$ with its unit lift
and taking real parts gives
\begin{equation}\label{rowtest}
           M_n l\le Tl,\qquad M_n\le\lambda_{\max}(T).
\end{equation}
Equality in the spectral bound forces equality in each row, by taking
the inner product with $l$. Then $S_{ij}=\ph(x_i^*x_j)$ whenever the
inner product is nonzero. Here and below $\ph(z)=z/|z|$ for $z\ne0$.

\begin{lemma}\label{rowmean}
Suppose $M_n\ge nU$ and $0<H\le U-\sqrt{1/2-U^2}$.
In the centered normalization, with $Y_i=R_i/n$, one has
\[
              \frac1n\sum_i f(Y_i)\ge0,\qquad
              f(y)=y-U+(y-U)^2/H .
\]
\end{lemma}
\begin{proof}
Every row of $T$ has sum of squares $n/2$. Thus $\norm{T/n}_F^2=1/2$.
The largest eigenvalue of $T/n$ is at least $U$, and every other
eigenvalue is at most $U-H$. Hence $f(T/n)\succeq0$. Evaluate on
$\one/\sqrt n$, observing that the quadratic term gives the squared
norm of $(T/n-U I)\one/\sqrt n$.
\end{proof}

\subsection{Coordinates for the four groups}\label{coordinates}
Here is a direct way to build $S$ in Theorem~\ref{main}. At height
$z$ and azimuth $\phi$ on the sphere, use the column
\[
 x(z,\phi)=
 \left(\sqrt{(1+z)/2},\,e^{\ii\phi}\sqrt{(1-z)/2}\right)^\top.
\]
Repeat each column according to its multiplicity, set
$S_{ij}=\ph(x_i^*x_j)$ and use \eqref{gram} with $L=L_n$.
The following choices fix all the angles.
\begin{itemize}
\item For $n=p+3q$ odd, use $p$ copies of the north pole. Use $q$
copies of each point at azimuth $2\pi j/3$, $j=0,1,2$, and height
$-p/\sqrt{4(L-p)^2-3p^2}$.
\item For $n=2p+2q$ even, take $p=\lceil n/4\rceil$ and
$q=\lfloor n/4\rfloor$. Use $p$ copies of each point at azimuth
$0,\pi$ and height $(L/p-1)/3$. Use $q$ copies of each point at
azimuth $\pi/2,3\pi/2$ and height $-(L/q-1)/3$.
\end{itemize}
When $p=q$ in the even case this gives a regular tetrahedron.
The four columns satisfy $\sum x_i x_i^*=2I$ before repetition,
and their mutual absolute inner products are $1/\sqrt3$.
Thus on the repeated array the matrix $S$ acts by
$q(1+\sqrt3)=L$ on both columns of the matrix with rows $x_i^*$.
For the other cases the same assertion with suitable row lengths
is proved at the start of the proof of Theorem~\ref{Sstable}.
All the resulting Gram matrices are independent of the choices of
phases of the lifts up to diagonal unitary conjugation.
The existence of these packings for all $d\ge13$ and for $4\mid n$ is
formally verified (Section~\ref{lean}).

\clearpage\part{Five and six vectors}\label{small}
\section{Five vectors in three dimensions}\label{five}

Put $m=(\sqrt{13}-1)/6$ and $\omega=e^{2\pi\ii/3}$. Take $e_1,e_2$ and
\begin{equation}\label{fiveexample}
       (m\omega^j,m\omega^{-j},\sqrt{1-2m^2})^\top,\quad j=0,1,2 .
\end{equation}
The three last vectors have pairwise inner products $1-3m^2=m$.
For a maximizing $S$, write $t=M_5-1$. Hence
$t\ge1/m=(1+\sqrt{13})/2>2.3$. We follow the separation and phase
exclusion strategy of \cite{Arena}. We give an integer test and then
solve the remaining equations in the three azimuths.

\begin{lemma}\label{torus}
If $S\in\K_5$ has only unimodular entries, then $\lambda_2(S-I)<2.3$.
\end{lemma}
\begin{proof}
Rephase the first row to ones. Each of the other six upper entries
can be written as
\[
             \pm(1-x^2+2\ii x)/(1+x^2),\qquad -1\le x\le1.
\]
All principal minors of order at most three in $A=23I-10(S-I)$ are
positive by strict diagonal dominance on those blocks. It suffices
that a principal minor of order four is positive, or that $\det A<0$.
In the former case the block is positive definite. In the latter
case there are at least three positive eigenvalues and an odd number
of negative ones, hence exactly one negative eigenvalue.

Here are details of the exhaustive test in \texttt{small/five.cpp}.
Take the five principal minors of order four and $-\det A$. Multiply
each by the product of the six denominators. Each polynomial has degree
at most two in each coordinate. In a determinant term the two orientations
of an edge either occur together, giving a constant product, or at most
one occurs. Evaluate by the permutation formula on $\{-1,0,1\}^6$.
For each variable replace the middle sample $M$ by $2M-(L+R)/2$
using the two endpoint samples $L,R$. These are the Bernstein
coefficients on the interval, since the three quadratic basis functions
on $[0,1]$ are $(1-x)^2,2x(1-x),x^2$ after rescaling. Products of
these functions are nonnegative and sum to one.

Keep the least sign mask under permutations of the four free indices.
In lexicographic edge order with the first bit least significant, the
representatives are $0,1,3,7,11,12,13,15,30,31,63$.
At initialization every division is exact. Magnitudes through the
conversion are at most $120\cdot23^5\cdot64\cdot3^6<2^{63}$, and
the resulting magnitudes are checked below $2^{45}$. Scale by $2^{14}$.
Bisect in cyclic coordinate order. For coefficients $a,b,c$ use
$a,(a+b)/2,(a+2b+c)/4$ on the left and the reflected rule on the
right, computing the common middle by two stages of averaging.
Integer truncation introduces absolute error at most two per level,
and the sums fit signed 64-bit arithmetic. A box terminates when one
polynomial has all coefficients greater than twice the depth.
There are $129409$ nodes and maximum depth $34$. Every leaf passes.
\end{proof}

\begin{lemma}\label{nofivereal}
A real $S\in\K_5$ cannot have its first two eigenvalues both at least
$1+1/m$.
\end{lemma}
\begin{proof}
Maximize the convex sum of the first two eigenvalues at the vertices
of the real entry cube. Rephase the first row and list the remaining
$2^6$ sign patterns. The following table is also a short recipe for
the calculation. For each mask put $(-1)^{b_{ij}}$ in positions
$ij,ji$ for the six bits and expand $\det(xI-S)$ by permutations.
\[
\begin{array}{lr}
 (x-2)^2(x+2)(x^2-3x-2)&15\\
 x^2(x-4)(x^2-x-4)&15\\
 (x-1)(x^2-2x-4)^2&12\\
 x(x-2)^2(x^2-x-8)&10\\
 x^2(x-2)(x^2-3x-6)&10\\
 (x-2)^4(x+3)&1\\
 x^4(x-5)&1
\end{array}
\]
The largest sum is $(9+\sqrt{17})/2<2(1+1/m)$.
\end{proof}

\begin{proof}[Determination and uniqueness]
Put $Z=UW^{1/2}$ in Proposition~\ref{supportprop}. Its rows are
pairwise independent. Otherwise the top eigenspace contains a
nonzero vector supported on at most three coordinates, whereas
$M_5>3$. Orthogonalities between rows therefore form a matching.
By Lemma~\ref{torus} some entry is slack, so its two rows are
orthogonal. Choose them first. After rephasing and a unitary on the
right, the rows are
\[
 r_1(1,0),\quad r_2(0,1),\quad
 r_j(c_j,s_j e^{\ii\phi_j}),\quad j=3,4,5,
\]
with $r_i>0$, $c_j,s_j>0$, $c_j^2+s_j^2=1$.
In particular $S_{1j}=1$ and $S_{2j}=e^{-\ii\phi_j}$ for $j\ge3$.
The first two rows of $(S-I)Z=tZ$ give
\[
 tr_1=\sum r_j c_j,\quad tr_2=\sum r_j s_j,\quad
 r_2 S_{12}=-\sum r_j s_j e^{\ii\phi_j},\quad
 r_1 S_{12}=-\sum r_j c_j e^{\ii\phi_j}.
\]
Here and in the next paragraph sums run from $3$ to $5$.

The three azimuths must be distinct. If two agree, consider the first
coordinate equation at the third index $j$. When its azimuth differs
from theirs by neither zero nor $\pi$, the two imaginary parts
$r_k c_k\im S_{jk}$ have the same strict sign, a contradiction.
Otherwise all rows can be made real, by a common phase on the second
coordinate and a rephasing of row two. The imaginary part of $S$ is
then supported on a matching and annihilates $Z$. It must vanish,
contrary to Lemma~\ref{nofivereal}.

The real coefficients $a_j=r_j(r_1s_j-r_2c_j)$ now satisfy
$\sum a_j=\sum a_j e^{\ii\phi_j}=0$. Three distinct points of the
unit circle are affinely independent. Thus $c_j=c$, $s_j=s$ are
constant and $r_1s=r_2c$. In fact $c=s$. If $c\ne s$, none of the
three mutual inner products vanishes. Multiply the equation at $j$
by the column $(-s,c e^{-\ii\phi_j})^\top$ and take real parts.
The first two terms cancel, while each other $k$ contributes
\[
 r_k cs\,\frac{(c^2-s^2)(\cos(\phi_k-\phi_j)-1)}
 {|c^2+s^2 e^{\ii(\phi_j-\phi_k)}|}.
\]
These terms have the same strict sign.

We have $r_1=r_2$. Rephase the last three rows so their unit factors
are $q_j=(e^{-\ii\phi_j/2},e^{\ii\phi_j/2})/\sqrt2$. They lie in a
real Euclidean plane with real inner products. Write $C=\sqrt2 r_1$.
The equations become
\[
          tC=\sum r_j,\qquad
          (tr_j-C)q_j=\sum_{k\ge3,\,k\ne j} S_{jk}r_k q_k.
\]
On nonorthogonal pairs in this triple $S_{jk}$ is the sign of the
inner product. Any remaining coefficient is real too, by the equation
in the real plane.

If $q_3\perp q_4$, choose signs to put $q_5$ in the open first quadrant
in this basis. The equation at $5$ puts it in the direction $(r_3,r_4)$.
Projecting at $3$ and $4$ onto the respective rows gives
$(t-r_5/\sqrt{r_3^2+r_4^2})r_j=C$ for $j=3,4$. Thus $r_3=r_4$ and
$(C,r_3,r_5)^\top$ is a $t$-eigenvector of
\[
       \begin{pmatrix}0&2&1\\1&0&1/\sqrt2\\1&\sqrt2&0\end{pmatrix}.
\]
Its polynomial $x^3-4x-2\sqrt2$ has no root above $2.3$.

Otherwise switching signs makes all three signs equal to the product
of the original signs, say $\epsilon$. The vector $\sum r_j q_j$ must
then be parallel to each $q_j$, hence vanishes. Positive mutual inner
products preclude this, so $\epsilon=-1$ and $(t-1)r_j=C$. We obtain
$t(t-1)=3$. The three unit vectors sum to zero, giving a regular
triangle. The three complex numbers $e^{\ii\phi_j}$ are its squared
phases up to a common rotation and also sum to zero. Thus $S_{12}=0$.
A rotation or reflection of the triangle is implemented by diagonal
phases on the two coordinates or their interchange, with corresponding
rephasings and permutations of the first two rows. All other entries
are forced. This proves uniqueness, and \eqref{fiveexample} attains
the value.
\end{proof}
\section{Six vectors in four dimensions}\label{six}

We give a proof using the equal-weight normalization. Put
$L=1+\sqrt{28/3}$. Place two aligned equilateral triangles on the
unit sphere at heights $\pm z$. In the notation of
Section~\ref{centering}, every row sum is
\[
               R(z)=1+2\sqrt{1-z^2}+\sqrt{1+3z^2}.
\]
At $z=\sqrt{5/21}$ we have $R=L$ and $R'=0$.
Take unit lifts $x_i$ and set $S_{ij}=\ph(x_i^*x_j)$. All overlaps
are nonzero. To verify the eigenvalue, consider
$\sum_{ij}|x_i^*x_j|$. Its derivative on the product of spheres
vanishes at this prism. Reflection in a meridian through a vertex
kills the azimuthal component there. Symmetry makes the six
derivatives in the directions of increasing absolute height equal,
and their sum is $6R'(z)=0$. Equivalently, varying lift $i$ by a
tangent vector $v$ gives derivative
$2\Rea(v^*\sum_j x_j S_{ji})$. The sum is therefore a real multiple
of $x_i$, and pairing with $x_i$ identifies the multiple as $L$.
Thus the two columns of the matrix of rows $x_i^*$ are $L$-eigenvectors.
The Frobenius bound $36<3L^2$ and \eqref{gram} give the construction.

For a centered set of six points let $s_{ij}=T_{ij}^2$. We have
$\sum_{j\ne i}s_{ij}=2$ for each $i$. Put
\[
 D_i=R_i-L,\qquad F=\sum_{i=1}^6 (D_i+D_i^2/2.8).
\]
If $M_6\ge L$, Lemma~\ref{rowmean} gives $F\ge0$, with $U=L/6$ and
$H=2.8/6$. We prove that $F\le0$ with equality only at the prism. Its
constant row sum is its spectral radius, and equality in
\eqref{rowtest} then fixes all phases. This proves both the value
and uniqueness.

\subsection{Three pairs of points}
Choose a perfect matching maximizing the sum of $s$ on its edges.
Write the points of pair $i$ as $a_i\pm b_i$, $i=0,1,2$. Then
\[
 \sum a_i=0,\qquad a_i\perp b_i,\qquad
 z_i=\norm{b_i}^2,\qquad r_i=\norm{a_i}^2=1-z_i.
\]
The matched squared overlap is $r_i$. Averaging over matchings gives
$\sum r_i\ge6/5$. Order the $z_i$ increasingly, so $z_0\le.6$ and
$z_1\le.9$. Choose a plane containing the $a_i$, an oriented
quarter-turn $J$ in it with $(Ja_i)\cdot a_j\ge0$ for cyclic
$(i,j,k)$, and a unit normal $N$. Interchanging the two members of
each pair allows
\[
        b_i=q_iN+u_i Ja_i/\sqrt{r_i},\qquad q_i\ge0,\quad
        z_i=q_i^2+u_i^2 .
\]
Reversing the normal and all pair labels makes $u_0\ge0$ if necessary.
If $a_2=0$, use the unit vector in the direction of the planar
component of $b_2$ in place of $Ja_2/\sqrt{r_2}$, choosing freely if
that component vanishes.

For cyclic indices set
\[
 B_k=a_i\cdot a_j=(z_i+z_j-z_k-1)/2,\quad
 A^2=r_i r_j-B_k^2,\quad Y_i=A/\sqrt{r_i},\quad
 D'_k=B_k/\sqrt{r_i r_j}.
\]
Here $A\ge0$ is independent of $k$. With $v_i=u_i Y_i$ and
$c_k=q_iq_j+D'_k u_i u_j$, the squared overlap across pairs is
\begin{equation}\label{sixs}
 s_{i\sigma,j\tau}=\tfrac12(1+B_k+\sigma v_i-\tau v_j+\sigma\tau c_k),
 \qquad \sigma,\tau\in\{1,-1\}.
\end{equation}
In the degenerate case just described, choose the sign of the planar
unit vector so its dot product with $a_0$ is nonnegative and adjust
$u_2$ accordingly. We can then use $0\le Y_2\le\sqrt{r_0}$ and
$-1\le D'_k\le1$ for undefined quotients. Indeed $a_1=-a_0$ and the
coefficients are the corresponding scalar products. The determinant
formula for $A^2$ is still valid. Degeneracy can only enlarge the
intervals used below.

Exchanging two edges of the matching gives
$|c_k|\le r_i+r_j-1-B_k$. For each of the eight sign triples $\sigma$
another matching gives
$\sum_{\rm cyc}s_{i\sigma_i,j(-\sigma_j)}\le\sum r_i$.
These inequalities substantially shorten the computation.

\subsection{A concave majorization on each row}
For the five off-diagonal entries of a row write
$t_j=\sqrt{s_j}$, $D=1+\sum t_j-L$. The function $D+D^2/2.8$
is concave in $s$ on $\sum s_j=2$, $0\le s_j\le1$.
Indeed for $\sum h_j=0$, subtract a multiple of the constraint in
Cauchy--Schwarz to obtain
\[
 \left(\sum h_j/t_j\right)^2\le
 \left(\sum t_j-\frac4{\sum t_j^3}\right)\sum h_j^2/t_j^3
 \le (D+1.4)\sum h_j^2/t_j^3 .
\]
The subtracted multiple minimizes $\sum t_j^3(1/t_j-c)^2$.
The last inequality follows from $\sum t_j^3\le2$ and $L<4.4$.
This is exactly the sign needed on differentiating twice.
Continuity treats the boundary. At an interior row a valid tangent
slope in coordinate $j$ is $(.5+D/2.8)(1/t_j-1.62)$, where a common
constant has been subtracted.

Sum the six tangent planes and substitute \eqref{sixs}. This gives
\[
                F\le F_0+\sum_i(Z_i z_i+V_i v_i+C_i c_i).
\]
We use both direct interval evaluation and a second evaluation with
$q_i=Q_i+\Delta q_i$, $u_i=U_i+\Delta u_i$ about box midpoints.
In the second form collect all linear terms, keeping $Y_i,D'_k$ as
interval coefficients. For instance the coefficient of $\Delta q_i$
is $2Z_iQ_i+C_jQ_k+C_kQ_j$. This cancellation is useful near the prism.

\subsection{Verification of the global inequality}
The verifier \texttt{small/six.cpp} starts with $q_0,q_1,q_2,u_0$
in $[0,1]$ and $u_1,u_2$ in $[-1,1]$. It halves each coordinate once
to obtain 64 jobs. It intersects the $z_i$ ranges with their order
constraints, intersects the three intervals for $A^2$, imposes the
matching tests above and checks the row sums. Empty boxes are discarded.
For $r_i$ with lower endpoint at most $10^{-9}$ use
$0\le Y_i\le\sqrt{r_j}$, and for a product $r_i r_j$ with lower
bound at most $10^{-10}$ use $[-1,1]$ for $D'_k$.
A strictly negative upper estimate from either tangent test finishes
the box. Otherwise bisect a longest edge, except for boxes covered by
the local test below.

For reproducibility we give rounding details. All operations in this
paragraph use binary64 with rounding to nearest, square root rounded
to nearest and contraction disabled. Endpoints in addition and
subtraction are widened by $4\cdot10^{-12}$, in multiplication by
$4\cdot10^{-13}$, and in division by $10^{-14}(1+|\text{quotient}|)$.
Squares use $2\cdot10^{-15}$ below and $4\cdot10^{-12}$ above, and
square roots use $2\cdot10^{-15}$ on each side. The arguments of
squares have magnitude at most $2$ and the roots are bounded by $2$
after the geometric restrictions (for the quotient $A^2/r_i$ see
below). These margins dominate the rounding errors. For a very small
positive lower bound on $r_i$ the upper quotient can exceed $4$.
For the root used to bound $Y_i$ the excess is harmless since the
upper endpoint is intersected with $\sqrt{r_j}\le1$. A lower endpoint
above $2$ likewise proves emptiness. The lower cutoff in the product
test for $D'_k$ ensures a positive denominator.

Here are more details on the noninterval choice of tangent plane.
In each row interpolate between its endpoint vectors to approximately
sum to two. Unless all intervals lie in $[.04,.99]$, mix with the
constant row $.4$ in proportion $.001$. The program checks that the
resulting binary numbers $y_j$ are in $[.00039,.9995]$ and their
computed sum differs from two by less than $5\cdot10^{-13}$. For the
mathematical tangent take $2y_j/\sum y_j$ with the exact sum.
The relative change in $y_j$ is below $3\cdot10^{-13}$, that in its
computed square root below $2\cdot10^{-13}$. The error in $D$ is
below $1.2\cdot10^{-12}$, including the approximation of $L$.
Since $1/t_j<51$ and $|.5+D/2.8|<.54$, each slope has magnitude
below $29$ and error below $4\cdot10^{-11}$. The row-sum rejection
tolerance $10^{-14}$ exceeds the error of five additions in $[0,1]$.

For clarity, the off-diagonal coefficients after combining rows
have magnitude at most $58$, whence $|Z_i|\le232$ and
$|V_i|,|C_i|\le116$ up to rounding. Products in the interval evaluation
have magnitude below $2000$ and partial sums below $10000$. The
pads above cover individual roundings at these magnitudes.
For the noninterval operations, the errors in the 30 slopes and the
corresponding constant terms cost less than $4\cdot10^{-9}$ in the
plane on $[0,1]^{30}$. Collecting coefficients and evaluating the
direct endpoint bound uses fewer than $500$ scalar additions or
products of magnitude below $10000$. Their rounding contributions
are below $10^{-8}$ even allowing a factor of ten for reuse
(each combined edge enters at most five coefficients with factors
of modulus at most one). Both tests require an upper bound below
$-5\cdot10^{-8}$. The centered evaluation encloses the same rounded
coefficients by interval operations.

\paragraph{The local test.}
Use the closed cube of radius $.0008$ in the six coordinates centered
at $q_i=\sqrt{5/21},u_i=0$. There all denominators and overlaps are
positive. At its center $F=0$ and the gradient is zero, since the
first derivative there is just the derivative of the total row sum
already computed. The program \texttt{small/local.py} evaluates the
Hessian on the entire cube by the product and chain rules with
interval endpoints in $10^{-24}\mathbb Z$, rounding outwards by
integer division and integer square root. In $-\nabla^2 F$ replace
each pair of off-diagonal intervals by a common midpoint and subtract
the outward radius from both corresponding diagonal entries. This
gives a lower bound in positive semidefinite order by
$2|xy|\le x^2+y^2$. Interval Schur elimination bounds the successive
pivots below by
\[
                 1.06,\quad .47,\quad .24,\quad 2.01,\quad 1.64,\quad 1.45.
\]
Thus equality in the cube requires the center. The global computation
visits $12\,948\,764$ nodes, of which $1081$ use this local test.
The guard on entry shrinks the local radius by $10^{-12}$.
Every other terminal box is infeasible or has $F<0$. This finishes
the proof for $d=4$.

\clearpage\part{Seven lines in five dimensions}\label{five:part}
\section{A pentagon and a doubled pole}\label{five:pentagon}
In the minimizing configuration two Gale rows point in the same
direction. The five other rows form a regular pentagon on a circle
of the Bloch sphere in a suitable kernel basis. We first
construct the Gram matrix. For the converse, we allow the seven
projective rows of a competing kernel to vary independently, including
coincidences. We normalize four of them to remove the freedom in
the choice of kernel basis. A finite cover then handles all eight
remaining real parameters. The proof uses the verification files
in \texttt{seven\_lines} and numbers the rows from zero.
Write $c_j=\cos(2\pi j/5)$ and set
\[
 t_j=\sqrt{1-2p(1-p)(1-c_j)},\qquad
 A=1+2\sum_{j=1}^2\frac{p+(1-p)c_j}{t_j},\qquad
 L=1+2\sum_{j=1}^2\frac{1-p+pc_j}{t_j}.
\]
Take $p$ to be the solution of
\begin{equation}\label{five:eq:p}\begin{gathered}
 (L-2)(L-A)=10,\qquad
 p_0<p<p_0+10^{-44},\\
 p_0=\frac{29754503526694828845175471646503385579668836}{10^{44}}.
\end{gathered}\end{equation}
Here $c_1=(\sqrt5-1)/4$ and $c_2=(-\sqrt5-1)/4$. The integer interval calculation in \texttt{pentagon.py} gives opposite signs for $(L-2)(L-A)-10$ at the two endpoints and
$4.75436239005243762837<L<4.75436239005243762838$ throughout. Existence follows by continuity. Differentiation gives
\[
 L'=-2p\sum_{j=1}^2\frac{1-c_j^2}{t_j^3},\qquad
 A'=2(1-p)\sum_{j=1}^2\frac{1-c_j^2}{t_j^3}.
\]
Since $p<1/2$, we have $L>A$. Thus $(L-2)(L-A)$ decreases strictly
on the interval, proving uniqueness.

Let $r=5\sqrt p/(L-2)$ and $\zeta=\exp(2\pi i/5)$. Make a matrix $Z$ with two copies of the row $(r,0)$ and the five rows $(\sqrt p,\sqrt{1-p}\,\zeta^j)$ for $0\le j<5$. Put
\[
 S_*=\ph(ZZ^*),\qquad G_*=(L I-S_*)/(L-1),
\]
where $\ph(z)=z/|z|$ is applied entry by entry. The entries of $ZZ^*$ are nonzero because $p>0$ and $p\ne1/2$.

\begin{theorem}[Computer-assisted]\label{five:main}
With $p,L$ as in \eqref{five:eq:p},
\[
 \theta(5)=\frac1{L-1},\qquad
 .266356812717280837782692<\theta(5)<.266356812717280837782693 .
\]
Every minimizer is equivalent to a factorization of $G_*$. It is
equiangular and its Gale multiplicities are $2,1,1,1,1,1$.
\end{theorem}

For the construction, the pentagon block of $S_*$ acts on the constant and first Fourier vectors by $A$ and $L$, respectively, by pairing differences $j$ and $-j$. Indeed the entries of
that block are $(p+(1-p)\zeta^{j-k})/t_{j-k}$, and multiplying
by $\zeta^k$ exchanges the roles of $p$ and $1-p$ in the real part
after factoring out $\zeta^j$. The sum of the five powers of
$\zeta$ vanishes. The two pole rows give $(L-2)r=5\sqrt p$ and the ring rows give $(L-A)\sqrt p=2r$. Thus $S_*Z=LZ$. The columns are independent,
and every diagonal entry of $S_*$ equals one. Since $\|S_*\|_F^2=49<3L^2$, all five remaining eigenvalues have modulus below $L$. Hence $G_*$ is positive semidefinite of rank five with unit
diagonal, the required off-diagonal moduli and kernel spanned by
the columns of $Z$. We next prove optimality and uniqueness.

\section{A nondegenerate tetrahedron in every competitor}\label{five:moments}
Let $G$ be any competing Gram matrix with coherence $\mu\le 1/(L-1)$. Its coherence is positive by rank. Set
\[
 \lambda=1+1/\mu,\qquad S=\lambda I-(\lambda-1)G.
\]
All entries of $S$ have modulus at most one. Its top eigenvalue $\lambda\ge L$ has multiplicity exactly two by rank and $\|S\|_F^2\le49<3L^2$. Take orthonormal columns $U$ spanning $\ker G$, and set $n=7$. Write
\[
 U^*e_i=\sqrt{2/n}\,r_i x_i,\quad r_i\ge0,\quad
 x_i x_i^*=(I+u_i\cdot\sigma)/2,\quad
 u\cdot\sigma=\begin{pmatrix}u_3&u_1-iu_2\\ u_1+iu_2&-u_3\end{pmatrix}.
\]
The $x_i$ are unit vectors, chosen arbitrarily at a zero row.
Such a two-component unit vector will be called a spinor. The parametrization identifies the rank-one trace-one projectors with $u_i\in S^2$ by the determinant formula. Thus $\nu_i=r_i^2/n$ are probability weights, $\sum_i\nu_i u_i=0$ and
\[
 t_{ij}=|x_i^*x_j|=\sqrt{(1+u_i\cdot u_j)/2},\qquad
 \Delta(u_i,u_j)=\|u_i-u_j\|/2=\sqrt{1-t_{ij}^2}.
\]
\begin{lemma}\label{five:lem:mom}
Every row of $U$ is nonzero. Some four of the rows $(1,u_i)$ have absolute determinant greater than $1.28$.
\end{lemma}
\begin{proof}
Write $M=\sum\nu_i u_i u_i^\top$, $R=\|M-I/3\|_F$, $D_r=\diag(r_i)$, and $\tau=\lambda/n$. Use $\E$ for the uniform average over $i$. Since
$\lambda\|U^*e_i\|=\|U^*Se_i\|\le\|Se_i\|\le\sqrt n$, we have $r_i\le1/(\sqrt2\tau)<1.05$. The Frobenius bound gives every eigenvalue off the column
space of $U$ modulus less than $\lambda$. Thus
$S\succeq\lambda(2UU^*-I)$ and
\begin{align*}
 \sum_{i,j}\nu_i\nu_j t_{ij}
 &\ge \frac{\tr(U^*D_r S D_r U)}{2n}
 \ge \tau\big(2(\E r_i^3)^2-\E r_i^4\big)\\
 &\ge \tau\big(1+\E[(1-r_i)^2(2-(1-r_i)^2)]\big).
\end{align*}
For the first bound expand the trace using $|S_{ij}|\le1$ and
$|(UU^*)_{ij}|=2r_i r_j t_{ij}/n$. The middle bound uses
$2\tr B^2\ge(\tr B)^2$ for $B=U^*D_r U$, whose trace is $2\E r_i^3$.
For the last use $2z^2\ge4z-2$ with $z=\E r_i^3$ and $\E r_i^2=1$.

For $0\le t\le1$, with $\gamma=(6\sqrt3-9)/4$,
\[
 1/4-t+3t^2/4+\gamma t^2(1-t^2)
 =\gamma(1-t)(t-1/\sqrt3)^2(t+1+2/\sqrt3)\ge0.
\]
The $\nu\otimes\nu$ means of $t^2,t^4$ are $1/2,(1+\tr M^2)/4$ respectively. The sum above is therefore at most $(1+\sqrt3)/4-\gamma R^2/4$. A zero row would increase the lower bound to at least $8\tau/7$,
since each summand of the correction is nonnegative. This exceeds
the upper bound. Comparing with $\tau$ also gives $R^2<.045$. The eigenvalue deviations from $1/3$ sum to zero and have squared sum $R^2$, so
\[
 \det M\ge 1/27-R^2/6-(R/\sqrt3)^3>.025,
\]
using the arithmetic-geometric mean inequality for their squares.
Cauchy--Binet on $\diag(1,M)$ gives
\[
 \det M=\sum_{|A|=4}\left(\prod_{i\in A}\nu_i\right)\det[(1,u_i)]_{i\in A}^2 .
\]
Averaging any two weights cannot decrease their fourth
elementary symmetric function, since for those two weights their
sum stays fixed and their product increases. Hence the sum of the
weight products is at most $\binom74/7^4$ and the largest determinant
has modulus at least $\sqrt{.025\cdot7^4/\binom74}>1.28$.
\end{proof}

\section{Changing the kernel basis}\label{five:change}
We use the seven sphere points as an ordered list, allowing repetitions. A change of column basis acts by a common invertible
matrix $B$ on their two-dimensional lifts. Up to positive scaling,
$B^*B=I+w\cdot\sigma$ for a real vector $w$ with $\|w\|<1$,
by the parametrization of Hermitian two-by-two matrices. For a map from unit directions $v_i$ to unit directions $u_i$ write
\[
 d_i=1+w\cdot v_i,\qquad c=(1-\|w\|^2)^{-1/2},\qquad D_i=c d_i.
\]
After rescaling the two-by-two map to have determinant one,
its squared norm multipliers are $D_i$. Indeed the positive square
is now $c(I+w\cdot\sigma)$, whose quadratic value on a unit spinor
with Bloch vector $v_i$ is $cd_i$. The absolute determinant of two unit spinors equals $\Delta$ by
the two-by-two Gram determinant. Applying the map and renormalizing
therefore gives the first of the following two identities. The second
uses the determinant of four projectors in real coordinates.
\begin{equation}\label{five:eq:trans}
 \Delta(u_i,u_j)=\frac{\Delta(v_i,v_j)}{\sqrt{D_iD_j}},\qquad
 V_A(u)=\frac{V_A(v)}{\prod_{i\in A} D_i},\quad V_A(v)=|\det[(1,v_i)]_{i\in A}|.
\end{equation}
The map $X\mapsto BXB^*$ on Hermitian matrices has absolute real determinant one for $|\det B|=1$. This follows from a singular value decomposition and inspection for diagonal $B$. Trace normalization supplies the four denominators. We can also change the common orthogonal coordinates of the sphere. Diagonal unitary matrices and real rotations of the two spinor coordinates give rotations about two perpendicular axes, and conjugation gives a reflection.

For any four distinct directions, called anchors, a kernel basis makes their sum zero on the sphere. Minimize the sum of the logarithms of the four squared lift norms over positive definite squares with determinant one. If their eigenvalues are $e^{\pm t}$ with $t\to\infty$, take a convergent subsequence of expanding eigenlines. At least three lifts contribute $t+O(1)$ each, the fourth at least $-t$. The minimum is attained. Vary the transformed lifts by $e^{sH/2}$ for arbitrary
traceless Hermitian $H$. At the minimum the derivative is zero,
so the sum of the four trace-one projectors has zero pairing with
every $H$. It equals $2I$, giving the zero sum on the sphere.

The three half sums of the first anchor with each other anchor are mutually orthogonal by the zero sum and the unit norms. Hence the normalized anchors are
\[
 v_i=\epsilon_i\odot a,\qquad (\epsilon_i)_{i=0}^3=(+++,+--,-+-,--+),\qquad
 a\in S^2,\quad a_1\ge a_2\ge a_3\ge0,
\]
where $\odot$ denotes componentwise multiplication. Here a matching is a partition of the four anchors into
two pairs. The three half sums correspond to the three matchings.
Permute the matchings to sort $a$. Then $V_A=16P$ for $P=a_1a_2a_3$. This absolute determinant is maximal over changes of basis. From the normalized anchors to any others, $\prod_{i\in A}D_i\ge1$ follows by bounding $\log(1+s)$ below by its secant on $[-\|w\|,\|w\|]$ and summing at $s=w\cdot v_i$. For $w\ne0$ the secant has intercept
$\tfrac12\log(1-\|w\|^2)=-\log c$, and its linear terms sum to zero.
In particular Lemma~\ref{five:lem:mom} gives a choice with $P>.08$.

\section{A basis-independent choice of the four anchors}\label{five:anchors}
The number of rows matters in the following choice. For each four-element index set $A$, define
\[
 W_A=V_A\prod_{i<j,\ i,j\notin A}\Delta(v_i,v_j),\qquad W=\max_{|A|=4} W_A.
\]
There are three indices in the complement. The product is
zero if their projective directions are not distinct. Each complementary index contributes two half powers of $D_i^{-1}$ to the transformation law. Hence by \eqref{five:eq:trans} every score is multiplied by the same $\prod_{i=0}^6D_i^{-1}$. The maximizing index sets are independent of the basis. More generally, for any loopless multigraph $H$ of degree two at all seven vertices,
\[
 C_H=\prod_{ij\in E(H)}\Delta(v_i,v_j)
\]
has the same transformation law. Count edges with multiplicity. In particular a doubled edge is allowed.

We state the two finite comparisons used in the proof. Their
joint verification occupies Section~\ref{five:verification}. Both concern the whole product of the four chart spheres for $a$ and the remaining three directions $B,C,F$. Positivity of a matrix will be the test for exclusion.
\begin{lemma}[Computer-assisted]\label{five:cl:low}
In normalized coordinates with $P\ge .08$, no competitor can have $W\le .165$.
\end{lemma}
It follows that for every competitor $W>.165 C_H$ for every $H$ in every basis. Indeed there is one normalization with $P>.08$, where $C_H\le1$. Now choose anchors maximizing $W_A$ and normalize them. Since $W>0$, the four anchors are distinct and affinely independent, and the other three directions are pairwise distinct. They can still coincide with anchors. Take $H$ to consist of the complementary triangle and a doubled matching of the anchors that pairs points sharing their third coordinate. Cancelling the positive triangle product gives
\[
 16P>.165(1-a_3^2)^2.
\]
This forces $P>.01$. For if $P\le .01$ and $a_1\ge .9$, then $a_3^2\le .01/.9$. Otherwise $a_1\ge1/\sqrt3$ and $a_2^2\ge.19/2$, so $a_3^2\le .0003/.095$. Both bounds contradict the display.

\begin{lemma}[Computer-assisted]\label{five:cl:main}
For normalized anchors maximizing $W_A$ with $P\ge .01$ and $W>.165 C_H$ for all $H$, all competitors are excluded except for the pentagon with a doubled pole up to an invertible change of kernel basis, labeling and possibly conjugation.
\end{lemma}

\section{The comparison test and equality}\label{five:matrix}
For any normalized list $v_i$ and any $\|w\|<1$ form the symmetric matrix
\begin{equation}\label{five:eq:D}
 D_{ii}=(L-1)d_i,\qquad D_{ij}=-\sqrt{Q_{ij}}\ (i\ne j),\qquad
 Q_{ij}=d_i d_j-\tfrac12(1-\|w\|^2)(1-v_i\cdot v_j).
\end{equation}
Here $D$ denotes a matrix, as distinguished from the scalar multipliers $D_i$ in \eqref{five:eq:trans}. Make the indicated basis change and let $Y$ be the resulting two-column matrix spanning the kernel. Its row norms $\ell_i$ are positive.
We use the word boost for the change of basis given by
$(I+w\cdot\sigma)^{1/2}$. By \eqref{five:eq:trans} the normalized absolute inner products are $\sqrt{Q_{ij}/(d_id_j)}$. Set $X_i=\ell_i/\sqrt{d_i}$. Then
\[
 L\sum_i d_i X_i^2\le \lambda\|Y\|_F^2
 =\tr(Y^* S Y)\le \sum_{i,j}X_i X_j\sqrt{Q_{ij}},
\]
so $X^\top D X\le0$. Thus a single $w$ giving $D\succ0$ excludes this diagram. The inequality holds for a competing list irrespective of whether its Gram matrix is equiangular.

At the normalized pentagon choose $w$ taking the list to the directions of $Z$. Let $h_i=\|Z_{i,:}\|/\sqrt{d_i}$, allowing a common positive rescaling. Then $Dh=0$ by $S_*Z=LZ$ and the phase formula, taking the inner product with each row. Congruence by $\diag(h_i)$ gives the Laplacian of a complete
graph with positive edge weights. Its quadratic form is
$\sum_{i<j}h_i h_j\sqrt{Q_{ij}}(x_i-x_j)^2$. Hence $D\succeq0$ with simple kernel. For any competitor there, both inequalities above must be equalities. They give $\lambda=L$ and $S=\ph(YY^*)$ since each inner product is nonzero. The normalized directions determine the latter phase matrix up to row phases and conjugation. This proves Theorem~\ref{five:main} given the two comparisons.

\section{Verification of the two comparisons}\label{five:verification}
\subsection{Cover and symmetry}
Normalize a cube face to the unit sphere. Face indices $0,\ldots,5$ correspond respectively to $+x,-x,+y,-y,+z,-z$. The variable coordinates are in cyclic order after the fixed coordinate. Take face 0 for $a$ with variables in $[0,1]^2$ in decreasing order. Choose $B$ with largest absolute first coordinate among $B,C,F$, and flip an even number of coordinate signs to make $B_x,B_y\ge0$. The flips only permute the anchors. Order the other two points by face index and, within a common face, by decreasing first variable coordinate. The face triples $b,c,f$ now satisfy
\[
 b\in\{0,2,4,5\},\qquad 0\le c\le f\le5.
\]
There are 84 charts, numbered $36b+6c+f$. Split each of the three free squares into four quadrants. The 64 choices use the six sign bits in variable order, least significant first, with 1 meaning positive. At each node that still needs subdivision, quarter the anchor
square if every free half-width is at most twice the anchor
half-width. Otherwise quarter a widest free square, breaking ties
in the order $B,C,F$. All centers and widths are exact dyadics. A square touching the permitted side of a sign or sorting boundary only along that boundary can be omitted if the same edge is covered on the permitted side. In particular the two variables of the anchor square always have the same grid spacing. For the sign conditions, assign zero to the nonnegative side.
For the two ordered anchor parameters, use one common convention
for assigning an endpoint on the dyadic grid, preserving the order
even at equality. These assignments are compatible at all depths.
The other tests discard a box only by a strict bound.

For a square let $p$ be its normalized center, $q_i$ its four normalized corners. Every point on the patch belongs to the convex hull of the eight vertices
\[
 q_i,\qquad q_i/(p\cdot q_i).
\]
Indeed the point is the normalization of a convex combination of the $q_i$. The combination has norm at most one, and its ray hits the plane $p\cdot v=1$ in a convex combination of the other four vertices at norm at least one. All denominators are positive on these quadrants. Also the maximum chord from any unit center to the unit corners bounds all chords to the patch whenever that maximum is less than one, since the corner dot products with that center are then positive. This applies in particular to $p$ by the $\sqrt2$ times half-width Lipschitz bound for normalization on a cube face.

\subsection{The geometry tests}
For a free point $X$ define
\[
 H_{Xi}=P\left(1+\sum_{s=1}^3\epsilon_{is}X_s/a_s\right).
\]
The expressions are evaluated after distributing $P$ to avoid division. The four coefficients $H_{Xi}/(4P)$ are the affine coordinates of $X$ in the tetrahedron, by the orthogonal sign columns. Replacing anchor $i$ by $X$ therefore gives volume $4|H_{Xi}|$. Replacing $i,j$ by $X,Y$ gives volume
$|H_{Xi}H_{Yj}-H_{Xj}H_{Yi}|/P$. For the complementary triangle containing $i,j$ their distance is $\sqrt{1-a_s^2}$, with $s$ the bitwise exclusive-or of $i$ and $j$. Distances between patches are bounded using the triangle inequality around their centers.

For Lemma~\ref{five:cl:low}, \texttt{low.h} uses $P\ge .08$ and the score bound $.165$ for the original anchors and the single and double replacements. For Lemma~\ref{five:cl:main}, \texttt{veto.h} compares the single and double replacements with $W_A$. The common edge in a single replacement is cancelled, valid since the complementary triangle is nondegenerate. It is enough to apply any subset of these tests since every surviving box must pass the spectral or equality test below.

Chart zero in the second comparison uses \texttt{cycle.h}. It also tests $P\ge .01$ and selected cycle products. To see exactly which ones, take the five vertices $0,1,B,C,F$. Double an edge $ij$ on these five. Join two of the remaining three, $p,r$, with a single edge. Connect $p$ to anchor 2 and $r$ to anchor 3, and connect the last vertex $s$ to both anchors 2 and 3. This multigraph has all degrees two. Writing $g_t=\min(\Delta_{t2},\Delta_{t3})$ gives the necessary inequality
\[
 16P\Delta_{BC}\Delta_{BF}\Delta_{CF}>
 .16499\,\Delta_{ij}^2\Delta_{pr}g_pg_rg_s^2
\]
whenever the product on the right is positive. This controls almost coincident vertices. No test divides by a possibly vanishing distance.

\subsection{The strict matrix test}
The routine \texttt{solve.h} suggests one $w$ per box. No accuracy guarantee for this suggestion is required. Its norm is checked separately. Fix $w$. The diagonal in \eqref{five:eq:D} is affine in the four chart vectors. For two anchors sharing signed coordinate $x$, with $y,z$ the other coordinates and $u$ the first anchor, we have
\[
 \sqrt{Q_{ij}}=\sqrt{(u_x+w_x)^2+(w_yu_z-w_zu_y)^2}.
\]
For the two signed rows,
$d_i d_j=(1+w_xu_x)^2-(w_yu_y+w_zu_z)^2$ and
$(1-v_i\cdot v_j)/2=1-u_x^2$. Expanding gives the identity. The right hand side is convex on the ambient space. For every other pair, fix a positive number $\rho$ and use
\[
 \sqrt{Q_{ij}}\le \max\{0,(Q_{ij}+\rho^2)/(2\rho)\}.
\]
This follows from $(\sqrt{Q_{ij}}-\rho)^2\ge0$ on the sphere.
The extension on the right is separately convex off the sphere
because $Q_{ij}$ is affine in either vector when the other is fixed. For each pair the programs take $\rho$ from the value at
the patch centers, using the square root of the nonnegative part
and imposing a positive floor. They use the same $\rho$ at
every vertex of the box. For every $X\ge0$ these replacements give a separately concave lower bound on $X^\top D X$. Thus it suffices to prove positive definiteness at all products of vertices of the four convex hulls. A symmetric real matrix with nonpositive off-diagonal entries has no smaller quadratic value at $X$ than at $|X|$ componentwise. Consequently decreasing diagonal entries and increasing off-diagonal magnitudes is safe.

For each of the eight anchor vertices, eliminate the four anchors by positive pivots. Compute each residual diagonal and each pair of residual off-diagonal entries for the corresponding choices of the remaining vertices. The updates subtract nonnegative quantities from diagonals and add nonnegative quantities to the magnitudes of off-diagonals. Require positive residual diagonals. After dividing rows and columns by the square roots of these diagonals, write the off-diagonals as $-b,-c,-f$ with $b,c,f\ge0$. The criterion
\[
 b^2+c^2+f^2+2bcf<1
\]
is sufficient by the principal minors. The code tests the three maxima first, then if necessary every
compatible triple. All four anchors must use the same vertex of
the patch for $a$, because they are signed copies of one variable.
The other three vertex indices are independent. Thus the full test
uses at most $8^4$ tuples per box. This proves the strict exclusion wherever this test succeeds.

\subsection{An exact neighborhood of the only possible equality}
The only comparison that uses a neighborhood test is the second one, in chart 23. We describe the computation in \texttt{series.cpp}. It treats both orderings of the final two directions. For indices $0,\ldots,6$ use the list of labels
\[
 (-1,0,2,3,-1,1,4)\quad\text{or}\quad(-1,0,2,3,-1,4,1),
\]
where $-1$ denotes a pole and other labels are exponents on the ring. Write $\delta_{ij}$ for squared distances $\Delta^2$ of the directions in $Z$. They are zero between copies of the pole, $1-p$ between pole and ring, and $2p(1-p)(1-c_{j-k})$ between ring labels $j,k$.

Here are formulas for the exact normalized chart centers, verified by \texttt{pentagon.py}. For each $j=1,2,3$ write $T_j$ for the product of distances in the anchor matching containing $0j$. These scale equally and in normalized coordinates are $1-a_j^2$, with sum two. Consequently
\[
 a_j=\sqrt{1-2T_j/\textstyle\sum_l T_l}.
\]
The four positive factors $D_i$ from the normalized anchors to $Z$ are obtained from
\[
 D_iD_j=\frac{1-a_{i\mathbin{\mathrm{xor}}j}^2}{\delta_{ij}}
 \quad (0\le i<j<4)
\]
by taking a square root of the product of two pair values divided by the third. Then
\begin{gather*}
 c=\tfrac14\sum_{i<4}D_i,\qquad
 w_j=\frac{\sum_{i<4}\epsilon_{ij} D_i}{4ca_j},\\
 D_t=\frac{2}{\sum_{i<4}D_i\delta_{it}},\qquad
 (v_t)_j=\frac{\sum_{i<4}\epsilon_{ij}(1-2D_iD_t\delta_{it})}{4a_j}
 \quad(t\ge4).
\end{gather*}
To see the last line, use $1-2D_iD_t\delta_{it}=v_i\cdot v_t$
from \eqref{five:eq:trans} and sum over the four anchors first
without signs and then with the signs $\epsilon_{ij}$. Take $h_i=\sqrt{c/D_i}\,\|Z_{i,:}\|/\sqrt{1+4r^2}$.

At each of the four center vectors $a,B,C,F$ choose
orthonormal tangent vectors $e,f$. Specifically, for center $v$,
normalize $(v_2,-v_1,0)$ or $(v_3,0,-v_1)$ to obtain $e$, using
the first if the lower interval endpoint for $v_3$ has absolute
value below $.99$. Set $f=v\times e$. For a center $v$ use the coordinates
\[
 \frac{u}{\ell}=\frac{(1-b)v+xe+yf}{1+b},\qquad b=(x^2+y^2)/4.
\]
Collect the eight coordinates in $s=Bt$, where in this subsection the matrix $B$ is the real change of variables in \texttt{e0} or \texttt{e1}. The matrix satisfies $\|B^\top B-I\|_\infty<10^{-7}$ in maximum absolute row sum. For a chord of length $q$ from the center, $x^2+y^2=q^2/(1-q^2/4)$. Therefore a sum of the four squared chords less than $.00996$ implies $\|t\|<.1$. The test bounds these chords using the four unit corners on each sphere. For this local calculation use $W$ for the
varying boost parameter $w+Js$ with $J$ read from \texttt{data}.
Each row norm of $J$ is less than one, and $\|w\|<.4$. Hence
$\|W\|\le\|w\|+\sqrt3\,\|s\|<.4+\sqrt{3(1+10^{-7})}/10<1$.

For the four anchors apply their prescribed signs to $u$ and use the same $\ell$. Congruence of \eqref{five:eq:D} by $\diag(\sqrt{\ell_i})$ now gives a matrix $D(t)$ with entries
\begin{align*}
 d_i'&=\ell_i+ W\cdot u_i,\qquad D_{ii}(t)=(L-1)d_i',\\
 D_{ij}(t)&=-\sqrt{d_i'd_j'-(1-\|W\|^2)(\ell_i\ell_j-u_i\cdot u_j)/2}\quad(i\ne j).
\end{align*}
Each radicand has degree at most six. At zero $D(0)h=0$ and also
\begin{equation}\label{five:eq:stationary}
 \partial_k(h^\top D(t)h)\big|_{t=0}=0
\end{equation}
for all $k$. To prove this, choose smooth local unit lifts of the transformed projectors, for instance by projecting a fixed nonorthogonal spinor and normalizing. Give each resulting row norm $h_i\sqrt{d_i'}$, and call the matrix $Z(t)$. At $t=0$, row phases and a common unitary recover the scaled
$Z$, possibly conjugated. The function being differentiated in \eqref{five:eq:stationary} is
\[
 L\|Z(t)\|_F^2-\sum_{ij}|(Z(t)Z(t)^*)_{ij}|.
\]
At $t=0$ every inner product is nonzero. Since
$d|z|=\Rea(\overline{\ph(z)}\,dz)$ there, the differential of
the sum is that of $\tr(Z(t)^*S_*Z(t))$ with the corresponding fixed phase matrix. The eigenvector equation gives \eqref{five:eq:stationary}.

The following details bound the error of the polynomial calculation. A subscript $k$ on a polynomial denotes its homogeneous part of degree $k$. For a homogeneous scalar polynomial $P_k(t)=\sum_{|\alpha|=k}p_\alpha t^\alpha$ define
\[
 |P_k|_k^2=\sum_{|\alpha|=k}\frac{|p_\alpha|^2}{\binom{k}{\alpha}}.
\]
Cauchy--Schwarz gives $|P_k(t)|\le |P_k|_k\|t\|^k$. For vectors and matrices sum the squared norms entrywise. Products are truncated after degree six. For square roots match coefficients of the square degree by degree starting with the positive constant.

Write $m_{ij,k}=|(D_{ij})_k|_k$, let $0<R\le .1$, and set
\[
 z_{ij}=\sum_{k=1}^6m_{ij,k}R^k,\qquad
 e_{ij}=\frac{\sum_{1\le k,l\le6,\ k+l>6}m_{ij,k}m_{ij,l}R^{k+l}}{m_{ij,0}-z_{ij}}
 \quad(i\ne j),\qquad e_{ii}=0.
\]
The denominators are positive. The truncated positive square root is at least $m_{ij,0}-z_{ij}$. Its square differs from the exact radicand only in degrees above six. Dividing this error by the sum of the exact and truncated roots proves the bound $e_{ij}$ for the entrywise error. The checks give
\[
 \|D(t)-D(0)\|_{\mathrm{op}}\le\|z\|_F+\|e\|_F<1,\qquad
 D(0)+10hh^\top\succ 3I.
\]
Thus the quadratic form exceeds $2\|v\|^2$ on nonzero $v\perp h$. At least six eigenvalues of $D(t)$ exceed two.

Take a polynomial vector $X$ of degree three with $X_0=h$. Its other coefficients are arbitrary test numbers. The program chooses them in increasing order by multiplying the degree-$k$ residual from the earlier terms by a fixed negative approximate inverse on $h^\perp$. The test uses just the actual binary coefficients chosen. It suffices to prove
\[
 F=X^\top D(t)X-\tfrac12\|D(t)X\|^2>0
 \qquad (0<\|t\|\le .1).
\]
In an orthonormal eigenbasis, $F$ is a weighted sum of
$\lambda_j(1-\lambda_j/2)$ for the eigenvalues $\lambda_j$ of $D(t)$,
with nonnegative weights. Thus $F>0$ forces an eigenvalue in $(0,2)$,
which accounts for the only eigenvalue left. The exact constant and linear terms vanish by $D(0)h=0$ and \eqref{five:eq:stationary}.

Let $Y$ be $D(t)X$ truncated after degree six. Write $x_i,y_i,d_i''$ for the degree-$i$ norms of $X,Y,D$ and $x(R)=\sum_{i=0}^6x_iR^i$, with the analogous definition for $y(R)$. The norm of the discarded part of $D(t)X$ and the absolute error after truncating $F$ are bounded respectively by
\begin{align*}
 E_Y&=\|e\|_F x(R)+\sum_{i+j>6}x_i d_j'' R^{i+j},\\
 E_F&=(x(R)+y(R)+E_Y/2) E_Y+\sum_{i+j>6}(x_i+y_i/2)y_j R^{i+j},
\end{align*}
where both indices run from zero to six. These are the triangle inequalities for the discarded products.

Deduct half the absolute value of each mixed coefficient of $F_2$ from both corresponding square coefficients, obtaining $q_i>0$. Then $F_2(t)\ge Q(t)=\sum_i q_i t_i^2$. For $3\le k\le6$ define
\[
 R_k^2=\sum_{|\alpha|=k}
 \frac{([t^\alpha]F_k)^2}{[y^\alpha](\sum_i q_i y_i)^2(\sum_i y_i)^{k-2}}.
\]
The coefficient in the denominator equals
\[
 \frac{\binom{k}{\alpha}}{k(k-1)}
       \sum_{i,j}q_i q_j\alpha_i(\alpha_j-\mathbf1_{i=j}),
\]
by the multinomial theorem. In particular it is positive. Applying
Cauchy--Schwarz with these coefficients and evaluating their generating
polynomial at $y_i=t_i^2$ gives $|F_k(t)|\le R_k Q(t)\|t\|^{k-2}$. At $R=.1$ both center checks give
\[
 \sum_{k=3}^6 R_k R^{k-2}+\frac{E_F}{R^2\min_i q_i}<.725.
\]
The comparison at the binary radius in the program suffices for
$R=.1$, since that binary64 number is slightly greater than $1/10$.
The bound is nondecreasing in $R$, since every tail numerator starts
in degree at least seven and each positive tail denominator is
nonincreasing. Taking $R=\|t\|$ proves $F>0$ off the center. This establishes the full neighborhood test.

\subsection{Arithmetic and the completed cover}
Use IEEE binary64 with round-to-nearest, gradual underflow, correctly rounded basic arithmetic and square root. Compile without fast math or contraction, as in the scripts. All heuristic floating point choices are either free test coefficients or checked in the subsequent inequalities. The scalar program \texttt{pentagon.py} uses integers with denominator $10^{64}$ and rounds outwards using floor, ceiling and integer square root. It checks the $L$ and center entries in \texttt{data} to absolute error less than $1.95\cdot10^{-13}$. They are read with an enlargement greater than $2\cdot10^{-13}$. The matrices in \texttt{e0}, \texttt{e1} and the last 24 entries of each center record are freely chosen binary numbers.

The same decimal-to-binary rounding convention is used for the
input values in the two languages. The interval routines in \texttt{head.h} expand by $2^{-46}(1+|x|)$ after a rounded elementary result $x$, covering the rounding error and the rounding of that padding. Multiplication uses all endpoint products. Divisions require positive denominators. For a known nonnegative radicand one can intersect with the nonnegative half-line. The power series calculation uses these same interval operations. Its ordinary floating point choice of the coefficients of $X$ fixes point intervals. The geometric distances use the center and the maximum unit-corner radius, with $10^{-10}$ extra room before halving. Indeed a center is the normalization of a three-vector of norm between one and $\sqrt3$. The interval formulas for three squares, two additions, square root, reciprocal and scaling give coordinate error below $2\cdot10^{-12}$ for the midpoint. The Euclidean norm of a difference incurs less than $10^{-11}$ error by the triangle inequality and the three-square sum, including near coincidence. In the score tests the unpadded final products have factors bounded by 32, with at most one factor above four, so their roundoff is below $10^{-12}$. They have a slack of at least $10^{-11}$, or in the double replacement test in \texttt{low.h} a slack $10^{-8}P$ with $P\ge.08$.

In the double replacement tests the lower endpoint of an
anchor distance can be slightly negative after rounding a
square root outwards. Its negative part is at most $2^{-46}$.
The signed lower bound for the absolute two-by-two minor in that
test also can be negative. Their product can then overestimate
the correct nonnegative lower bound by at most $33\cdot 2^{-46}$,
since $|H_{Xi}|\le4$ in the unit coordinate box and the two
products in the minor are enclosed with absolute endpoints below
$33$ in total. All other distance lower bounds in that product
are clipped to $[0,1]$. The same slacks cover this error.

Here is more detail on the optimized matrix test in \texttt{quick.h} and \texttt{fine.h}.
\begin{enumerate}
\item The test checks that the vertex intervals have width below $1.9\cdot10^{-12}$ and their midpoints have magnitude below $1.99$. Their coordinate errors are below $2\cdot10^{-12}$. The boost components are exact binary numbers of norm less than one. Dot products with the boost have errors below $7\cdot10^{-12}$, and between two vertices below $2.5\cdot10^{-11}$. The computed half of $1-\|w\|^2$ has error below $2\cdot10^{-15}$. Since $|d_i|\le7$, these bounds give error below $1.3\cdot10^{-10}$ in $Q_{ij}$. For $.04\le\rho\le4$, adding $10^{-8}$ to the tangent expression suffices. The variant in \texttt{fine.h} permits $\rho$ down to $.0001$ and adds $10^{-10}/\rho+10^{-9}$. The affine norm formula for anchor pairs is Lipschitz in its two arguments. The code adds $10^{-9}$ there and subtracts $10^{-9}$ from each diagonal. A successful test has positive vertex diagonals, so using the lower endpoint of $L$ is valid.
\item The four pivot steps use one-sided padding as in \texttt{head.h}. Their reciprocal pivots must be below $10^6$. For the other three columns each off-diagonal update uses a sum of nonnegative products, with at most three terms added. The factor $1+10^{-12}$ and absolute addition $10^{-13}$ cover rounding. Diagonal corrections increase the nonnegative product by the same factor and $10^{-12}$, covering the subtraction as well since the initial positive diagonals are below 30. The three residual diagonals must exceed $10^{-10}$. For the normalized off-diagonal magnitudes the numerator adds four nonnegative triple products. An addition $10^{-13}$ before scaling and a relative factor $1+10^{-12}$ cover the sum, the reciprocal square roots and multiplication. Even 40 successive relative errors of $2^{-53}$ compound by less than $5\cdot10^{-15}$, with ample absolute padding for subnormals. The final cubic expression on entries below one is tested against
$1-10^{-12}$. It is a sum of nonnegative terms bounded by five in
total, so its rounding error is smaller than this margin.
\end{enumerate}

The table records the completed computations. A node counts one visited product of four closed squares, including internal nodes. Chart numbers refer to the face triples above.
\begin{center}
\begin{tabular}{llrr}
\toprule
Pass & Charts or parts & Nodes & Max. depth\\
\midrule
\texttt{low} & All except 0 & 58,213,532 &16\\
\texttt{low0} & All of 0 &41,931,428&21\\
\midrule
\texttt{first} & All except 0, 23, 95, 167 &181,144,444&18\\
\texttt{cycle} & All of 0 &41,272,244&26\\
\texttt{last} & 23, 95, 167 except part 63 of 23 &83,714,239&23\\
\texttt{split} & Part 63 of 23 &142,800,381&32\\
\midrule
& Total &549,076,268&32\\
\bottomrule
\end{tabular}
\end{center}
The first two rows prove Lemma~\ref{five:cl:low}. The last four prove Lemma~\ref{five:cl:main}. In the final row the program first subdivides to depth 11, then processes all 433,064 queued subregions. Precisely 2,325,295 terminal boxes there use the neighborhood test. All other terminal boxes in both passes use the symmetry, geometry or strict matrix tests. The program \texttt{divide.cpp} processes the queue in parallel.
There is no neighborhood acceptance before forming this queue.
Indeed the first possible depths are 9 and 10, where all three free
squares still have half-width $h=1/8$. For opposite raw corners
the cross product has norm at least $2\sqrt{2}h$, from the two
components involving the fixed coordinate. After normalization
the chord is at least the sine of the angle and hence at least
$2\sqrt{2}h/3$. Thus for any centers the sum of the three maximum
squared chords is at least $3\cdot 2h^2/9>.00996$. In particular
the separate counts sum to the full count. The auxiliary test in
\texttt{pilot.cpp} requires depth $>32$, well above the audited maximum of 18 in that run.

In \texttt{seven\_lines}, \texttt{bash run.sh} replays the proof
using Linux, Python 3 with assertions, GCC and OpenMP. The flags
include \texttt{-O3 -std=c++17 -march=native -ffp-contract=off}.
For just the algebraic checks run \texttt{python3 pentagon.py}.
For the task lists and totals in \texttt{records} run
\texttt{python3 audit.py}. This proves both comparisons and
Theorem~\ref{five:main}.

\clearpage\part{Nine lines in seven dimensions}\label{seven:part}
\section{Nine vectors in seven dimensions}\label{seven}
There are six Gale directions at the optimum. We will recover the three
doubletons and three singletons from a comparison that lets all nine
directions vary independently. Indices in this section start at zero.
The verification uses the two adjacent directories
\texttt{three\_parameters} and \texttt{nine\_lines}.
Except for the calculation identifying the two descriptions of the
optimizer, file names refer to the latter directory.

Begin with two equilateral triangles on the Bloch sphere. Write
\[
 R(t)=\sqrt{1-t+t^2},\qquad
 f(t)=1+\frac{2-t}{R(t)},\qquad
 g(t)=1+\frac{2t-1}{R(t)} .
\]
Choose $(a,b,s)$ in the closed cube of radius $.0002$ in maximum norm
about $(.6354,2.8163,.3853)$ so that the following four quantities coincide.
Denote their common value by $L$.
\begin{equation}\label{seven:eq:three}
\begin{aligned}
 L&=2f(a^2)+s f(ab)         &&=2f(ab)/s+f(b^2)\\
  &=2g(a^2)+(sb/a)g(ab)     &&=(2a/(sb))g(ab)+g(b^2).
\end{aligned}
\end{equation}
Existence and uniqueness in this cube are proved in Section~\ref{seven:sec:seed}.
Let $\omega=e^{2\pi\mathrm i/3}$ and let $Z$ have the following nine rows.
For each $j=0,1,2$ take
\[
      (1,a\omega^j)\quad\text{twice},\qquad
      s(1,b\omega^j)\quad\text{once}.
\]
Put $S=\ph(ZZ^*)$, where $\ph(v)=v/|v|$ is applied entrywise.

\begin{theorem}[Nine lines, computer-assisted]\label{seven:thm}
The minimum coherence of nine unit vectors in $\C^7$ is
\[
 \boxed{\displaystyle\theta(7)=\frac1{L-1}},\qquad
 .19601845525504<\theta(7)<.19601845525505 .
\]
Up to equivalence every minimizing family has Gram matrix
$G_*=(LI_9-S)/(L-1)$. It is equiangular and its Gale directions
have multiplicities $2,2,2,1,1,1$.
\end{theorem}

A basis of a competing Gram kernel has nine rows in
$\C^2$. We may choose the basis and rephase each row. Given the directions
of these rows we obtain a real symmetric matrix that cannot be positive
definite. Choosing test vectors independently of the actual rows lets us
prove positive definiteness on whole boxes by checking vertices. We select
four directions as anchors. A limiting argument keeps this selection valid
when some rows agree projectively. Two comparisons in planar coordinates
discard clusters that are expensive to resolve on the sphere. Finally,
near the optimum we replace the vertex test by a quadratic estimate, with
a rigorous remainder bound. The proof uses only the entrywise coherence bound and the kernel equations for competitors.

\subsection{The algebraic configuration}\label{seven:sec:seed}

\subsubsection*{Why the two triangles work}
Only two Fourier modes are present in the columns of $Z$. For real $t>0$,
the three terms $1+t\omega^{-j}$ have moduli $1+t,R(t),R(t)$, so
\[
 \sum_{j=0}^2 \ph(1+t\omega^{-j})=f(t),\qquad
 \sum_{j=0}^2 \omega^j\ph(1+t\omega^{-j})=g(t).
\]
On the first column of $Z$, the ratios of the entries of $SZ$ to those
of $Z$ are the two expressions on the first line of \eqref{seven:eq:three}.
On the second column they are the expressions on the second line.
Thus $SZ=LZ$. Since $\rank Z=2$ and $\tr S^2=81<3L^2$, the matrix
$G_*$ is positive semidefinite with rank seven and diagonal one.

Here are details of the two small interval calculations in
\texttt{three\_parameters/match.py}. The script uses integer multiples
of $10^{-65}$ as endpoints, rounding products, reciprocals and square
roots outwards. Write $P_3$ for the three differences obtained by
subtracting the second, third and fourth expressions, in reading order,
from the first. Use
\[
 B_3=\frac1{1000}\begin{pmatrix}
 83&69&-68\\ -790&-1314&-111\\136&157&47
 \end{pmatrix},\qquad
 f'(t)=\frac{-3t}{2R(t)^3},\quad g'(t)=\frac3{2R(t)^3}.
\]
For a cube $K$ with center $c$ and radius $r$, check the two inequalities
\[
 \norm{B_3P_3(c)}_\infty<r/2,\qquad
 \sup_{x\in K}\norm{I-B_3P_3'(x)}_\infty<1/2.
\]
The matrix norm uses absolute row sums. On the stated cube the two
bounds, with the first divided by $r$, are $.228$ and $.133$.
Consequently $x\mapsto x-B_3P_3(x)$ is a contraction of the cube into
itself. The derivative test implies $B_3$ is invertible.
A second cube of radius $10^{-42}$ lies inside the first. For its center,
divide the following integers by $10^{45}$.
\[
\begin{array}{r}
 635354865592935975771332155731357398208014470\\
 2816254504518153554000195156199586166567842049\\
 385333402587493898958247972449876115645138983
\end{array}
\]
Here the two bounds are $.001$ and $.014$. This locates the same
unique root to higher precision. In particular $6.10156<L<6.10157$.

\subsubsection*{Coordinates for the global comparison}
For the proof we use a second description with all phases represented
in real and imaginary parts. The extra coordinates keep the algebraic
system polynomial and avoid choosing arguments.

Put $m=(2,1,1,1,2,2)$ and $D_m=\diag(m)$. Let $T=T^*\in\C^{6\times6}$ have diagonal and first row all ones.
Every other upper entry has modulus one. Let $V\in\C^{6\times2}$ have
last two rows equal to the rows of $I_2$ and let $H$ be Hermitian of order two and trace one.
Set $A=VHV^*$. The equations are
\begin{equation}\label{seven:eq:seed}
 LV=D_m TV,\qquad
 \operatorname{Im}(\overline{T_{ij}}A_{ij})=0\quad(1\le i<j\le5).
\end{equation}
Numerically $L=6.1015604561257827\ldots$ and the free entries of $T$ are
approximately as follows.
\begin{center}\small
\begin{tabular}{crr@{\hskip32pt}crr}
\toprule
$ij$&$\operatorname{Re}T_{ij}$&$\operatorname{Im}T_{ij}$&
$ij$&$\operatorname{Re}T_{ij}$&$\operatorname{Im}T_{ij}$\\
\midrule
12& .2685005&$-.9632796$&24& .4624023&$-.8866702$\\
13& .8890829&$-.4577462$&25&$-.9618583$& .2735483\\
14&$-.9618583$&$-.2735483$&34& .4624023&$-.8866702$\\
15& .4624023& .8866702&35& .4624023& .8866702\\
23& .8890829& .4577462&45& .3262284&$-.9452910$\\
\bottomrule
\end{tabular}
\end{center}
The following rational specification selects the root. Use the 40 real
coordinates $L$, the ten complex free entries of $T$ in lexicographic order,
the eight complex free entries of $V$ in row order, and $H_{00},H_{01}$.
A complex entry always lists real part first. The file \texttt{seed7} gives
$m$, then an integer vector representing the center $a$ in units of
$10^{-50}$, then a real matrix $B$ in units of $10^{-16}$. The root is
the unique solution in the closed maximum-norm ball of radius $r=10^{-26}$ about $a$.

For completeness we justify isolation. Form a square real system $P$
from the ten squared modulus equations, the first equation of
\eqref{seven:eq:seed} in row order, and the ten imaginary parts. Omit the complex
residual in position $(5,0)$ and the imaginary residuals in $(4,0),(5,1)$.
If $E=LV-D_m TV$, then $V^*D_m^{-1}E$ is Hermitian, so the omitted
entries vanish by the last two rows of $V$. Moreover, $TA=L D_m^{-1} A$
has real diagonal, giving the missing phase conditions involving row zero.

Integer evaluation in \texttt{algebra.py} gives, using maximum row sums,
\[
 \norm{BP(a)}_\infty<r/4,\qquad
 \norm{I-BP'(a)}_\infty<1/4,\qquad \norm B_\infty<5000 .
\]
Each equation has degree at most four and coefficient absolute sum below
100. All variables have absolute value below 10. Differentiating the
monomials twice gives $\norm{P'(x)-P'(a)}_\infty<10^7r$ on the cube.
Thus $x\mapsto x-BP(x)$ is a contraction of the cube into itself.
The matrix $B$ is invertible by the middle bound. The zero is unique and
nonsingular. Its coordinates are algebraic, since a nonsingular
zero of a square rational polynomial system lies on a
zero-dimensional component. The same integer evaluation verifies
$\det H>0$, nonvanishing of every two-row minor of $V$, and
$\operatorname{Re}(\overline{T_{ij}}A_{ij})>0$ for every pair. For these tests
the auxiliary polynomials have degree at most four, coefficient absolute
sum below 1000 and values at $a$ above $10^7r$, larger than their possible changes.

Let $S_*$ be obtained by replacing each $T_{ij}$ by a constant $m_i\times m_j$ block. Repeat row $i$ of $D_m^{-1}VH^{1/2}$ exactly $m_i$ times to get $Z_*$.
Then $S_*Z_*=LZ_*$ and $S_*$ is the entrywise phase of $Z_*Z_*^*$.
As $Z_*$ has rank two and $\norm{S_*}_F^2=81<3L^2$, the other seven
eigenvalues are strictly below $L$. This proves that $(LI_9-S_*)/(L-1)$ is a feasible
Gram matrix with the asserted coherence.

\subsubsection*{Identifying the two descriptions}
Write $A_j=(1,a\omega^j)$ and $B_j=s(1,b\omega^j)$ for the rows
of the triangles. Take the list of six rows
\[
 Y=(A_0,B_2,B_1,B_0,A_1,A_2)^{\mathsf{rows}} .
\]
Multiply row $Y_i$ by $m_i\ph(Y_0Y_i^*)$ to form the rows of $Q$.
Let $J$ be the last two rows of $Q$ and set
\[
 V=QJ^{-1},\quad H=JJ^*/\tr(JJ^*),\quad T=\ph(QQ^*).
\]
The two rows in $J$ are independent. Since $VHV^*$ is a positive
multiple of $QQ^*$, the phase equations and the dephasing of the first
row hold. Moreover $SZ=LZ$ on the nine repeated rows gives
$LQ=D_mTQ$ on the six rows, hence \eqref{seven:eq:seed}. Using the smaller
cube in these formulas, \texttt{match.py} verifies directly that each
of the 40 real coordinates is within $10^{-36}$ of the integer center
specified by \texttt{seed7}. Thus both descriptions give precisely the
same isolated root and equivalent Gram matrices. Below, $G_*$ denotes
this dephased representative with the six groups in the indicated order.

\subsection{A comparison for any competing packing}\label{seven:compare}

Let $G$ have coherence $\mu\le 1/(L-1)$, put $\lambda=1+1/\mu$, and define
$S=\lambda I-(\lambda-1)G$. Its diagonal is one and all entries have modulus
at most one. Since $G$ has nullity at least two and $81<3L^2$,
$\lambda\ge L$ is a double eigenvalue and every other eigenvalue has
absolute value less than $\lambda$. For any matrix $Z$ whose columns form
a basis of $\ker G$ we have $SZ=\lambda Z$. We represent Gale directions by the columns $Z^*e_i$. We first check that all nine exist.

\subsubsection{A volume bound}
Take an orthonormal basis $U$ of the kernel and write
$U^*e_i=\sqrt{2/9}\,r_i x_i$, with $r_i\ge0$ and $x_i$ unit, arbitrary
at a zero row. Write
\[
 x_i x_i^*=\tfrac12(I+u_i\cdot\sigma),\qquad
 u\cdot\sigma=\begin{pmatrix}u_3&u_1-\mathrm i u_2\\
 u_1+\mathrm i u_2&-u_3\end{pmatrix}.
\]
Then $u_i\in S^2$, $\nu_i=r_i^2/9$ sum to one, $\sum_i\nu_i u_i=0$, and
$t_{ij}=|x_i^*x_j|=\sqrt{(1+u_i\cdot u_j)/2}$.
Put $M=\sum\nu_i u_i u_i^\top$, $R=\norm{M-I/3}_F$ and $\tau=\lambda/9$.
Here $\E$ denotes the uniform average over the nine rows.

Since $\lambda\norm{U^*e_i}\le\norm{Se_i}\le3$, we have $r_i^2\le1/(2\tau^2)<2$.
With $D_r=\diag(r_i)$, $S\succeq\lambda(2UU^*-I)$ gives
\begin{align*}
 \sum_{ij}\nu_i\nu_j t_{ij}
 &\ge\frac1{18}\tr(U^*D_r S D_r U)
 \ge \tau\{2(\E r_i^3)^2-\E r_i^4\}\\
 &\ge \tau\{1+\E[(1-r_i)^2(2-(1-r_i)^2)]\}.
\end{align*}
The second inequality uses $2\tr(C^2)\ge(\tr C)^2$ for $C=U^*D_r U$.
The last uses $2s^2\ge4s-2$ and $\E r_i^2=1$.
On $[0,1]$, with $\gamma=(6\sqrt3-9)/4$,
\[
 \tfrac14-t+\tfrac34t^2+\gamma t^2(1-t^2)
 =\gamma(1-t)(t-1/\sqrt3)^2(t+1+2/\sqrt3)\ge0 .
\]
The $\nu\otimes\nu$ averages of $t^2,t^4$ are $1/2,(1+\tr M^2)/4$.
Thus the left side of the trace estimate is at most
$(1+\sqrt3)/4-\gamma R^2/4$. The difference $(1+\sqrt3)/4-L/9$ is
below $.0051$. Since $r_i<\sqrt2$, all the correction terms are nonnegative. A zero row alone would cost $\tau/9>.07$. Furthermore,
$R^2<.0051/.087$, whence
\[
 \det M\ge 1/27-R^2/6-R^3/(3\sqrt6)>.025.
\]
Indeed for the three traceless eigenvalue deviations at fixed norm the
extreme products have two equal deviations, by Lagrange multipliers.

For four indices $A$ denote by $V_A$ the absolute determinant of the
rows $(1,u_i)$ on $A$. Cauchy--Binet for $\diag(1,M)$ gives
\[
 .025<\det M=\sum_{|A|=4}V_A^2\prod_{i\in A}\nu_i .
\]
The sum of the weight products is at most $126/9^4$ by averaging pairs
of weights. Indeed fixing all but two leaves a symmetric expression
in those two with nonnegative coefficient of their product, and averaging
them preserves their sum. Consequently some $V_A>16(.055)$. We shall also use that
no direction occurs three times. If $m$ rows are proportional, choose a
nonzero eigenvector in the kernel vanishing there. The eigenvector equation on its largest entry in modulus gives
$\lambda\le9-m$, so $m\le2$.

\subsubsection{Independent test vectors}
Take arbitrary nonzero lifts $g_i$ of the directions in any chosen basis.
After rephasing, $Z^*e_i=a_i g_i$ for some $a_i>0$. Let $y_i\in\C^2$ be
arbitrary. Define the real symmetric matrix
\begin{equation}\label{seven:eq:comparison}
 C_{ii}=(L-1)\operatorname{Re}(g_i^*y_i),\qquad
 C_{ij}=-\tfrac12|g_i^*y_j+y_i^*g_j|\quad(i\ne j).
\end{equation}
\begin{lemma}\label{seven:lem:vertex}
A competing diagram cannot have $C\succ0$.
For fixed $y_i$, it suffices to verify positive definiteness on the
vertices of any polytope containing the tuple of lifts.
\end{lemma}
\begin{proof}
If $C\succ0$, each $b_i=\operatorname{Re}(g_i^*y_i)$ is positive.
Take the real scalar product of $SZ=\lambda Z$ with the matrix of rows
$a_i y_i^*$. Combine the two orientations of each edge before bounding
$|S_{ij}|$ by one. This gives
\[
 (L-1)\sum_i a_i^2 b_i\le
 (\lambda-1)\sum_i a_i^2 b_i\le
 \sum_{i<j}a_i a_j|g_i^*y_j+y_i^*g_j|,
\]
contradicting $a^\top Ca>0$. For every fixed nonnegative $a$ this
quadratic form is jointly concave in all lifts as real variables.
Positivity on all nonzero nonnegative vectors implies positive
definiteness since replacing a vector by its entrywise absolute value
can only decrease the form.
\end{proof}

\subsection{Choosing four anchors}\label{seven:sec:anchors}

Write $\Delta_{ij}=\norm{u_i-u_j}/2$, the absolute determinant of a pair of
unit lifts. A kernel basis change acts on the lifts by an invertible
complex matrix. Allowing conjugation as well realizes all orthogonal
changes of the sphere coordinates. For example, diagonal unitaries give
rotations about the third axis, real rotations of the lifts give rotations
about the second axis, and conjugation reflects one coordinate.

Up to scale let the basis change have determinant of modulus one. Write
$D_i$ for the squared norm of the transformed unit lift. Then
\begin{equation}\label{seven:eq:transform}
 \Delta'_{ij}=\frac{\Delta_{ij}}{\sqrt{D_iD_j}},\qquad
 V'_A=\frac{V_A}{\prod_{i\in A}D_i}.
\end{equation}
The second identity follows by applying $X\mapsto BXB^*$ to Hermitian
matrices. Its real determinant has modulus one by singular value
decomposition, and normalizing each image to trace one divides by $D_i$.

For any four indices of positive volume one can choose the basis so their
sphere points sum to zero. Minimize the sum of the logarithms of the four
squared norms over positive definite squares of determinant one. If the
eigenvalues are $e^{\pm t}$ with $t\to\infty$, pass to a subsequence on which
the expanding line converges. At least three terms are $t+O(1)$ and the
fourth is at least $-t$. A minimum exists. Applying a further
$e^{sA/2}$ for traceless Hermitian $A$ and differentiating at $s=0$ proves
the assertion.

Label the four normalized points $v_0,\ldots,v_3$. Their three half sums
$(v_0+v_j)/2$ for $j>0$ are pairwise orthogonal by the zero sum. Thus
\[
 v_i=\epsilon_i\odot a,\qquad
 (\epsilon_i)_{i=0}^3=(+++,+--,-+-,--+),\qquad a\in S^2,\quad a_j>0 ,
\]
where $\odot$ is coordinatewise multiplication. Write $P=a_1a_2a_3$ and
$q_j=\sqrt{1-a_j^2}$. The normalized volume is $16P$. It is maximal among
basis choices for these four indices. Indeed in a change out of this chart
$D_i=c(1+w\cdot v_i)$ with $c=(1-|w|^2)^{-1/2}$ and $|w|<1$.
Bound $\log(1+x)$ below by the chord between $x=\pm|w|$ and use the
zero sum to get $\prod_{i=0}^3D_i\ge1$.

In the three pairings of the four anchors the two distances are equal,
with values $q_1,q_2,q_3$. For any coordinates let $s_A$ be the sum of the
three products of the paired distances. In the normalized chart $s_A=2$.
The transformation law gives the invariant formula
\begin{equation}\label{seven:eq:P}
 P_A=V_A/(4s_A^2)
\end{equation}
for the normalized product. Call $A$ eligible when $P_A\ge.055$.
There is a strictly eligible choice by the volume bound.

First suppose the nine directions are distinct. Among eligible choices
maximize
\begin{equation}\label{seven:eq:W}
 W(A)=V_A\left(\prod_{i<j,\ i,j\notin A}\Delta_{ij}\right)^{1/2}.
\end{equation}
Each free index belongs to four factors in the product. Thus by
\eqref{seven:eq:transform} the scores acquire the same factor under any basis
change. For a free point $v_i$ set
\[
 H_{il}=P+\sum_{j=1}^3\epsilon_{lj}(v_i)_j\prod_{k\ne j}a_k .
\]
The barycentric coordinates of $v_i$ are $H_{il}/(4P)$. Replacing $l$
by $i$ multiplies volume by $|H_{il}|/(4P)$. Replacing $l,b$ by $i,j$
multiplies it by $|H_{il}H_{jb}-H_{ib}H_{jl}|/(4P)^2$. An eligible
replacement cannot increase \eqref{seven:eq:W}. In comparing the squares,
cancel distances that occur on both sides. Thus for a single replacement
one must have
\begin{equation}\label{seven:eq:veto}
 H_{il}^2\prod_{j\notin A,\ j\ne i}\Delta_{jl}
 \le (4P)^2\prod_{j\notin A,\ j\ne i}\Delta_{ji}.
\end{equation}
For a double replacement the analogous two products contain the seven
edges on each side incident to at least one exchanged index, and the
volume factors are the squared minor and $(4P)^4$.
By \eqref{seven:eq:P}, strict eligibility of the replacement with matching
sum $s$ holds if $|H_{il}|>.055s^2$ or, respectively, if the absolute
minor exceeds $.22Ps^2$.

\begin{lemma}\label{seven:lem:closure}
Every competing diagram, including one with repeated directions, has
a normalized chart with $P\ge.055$ satisfying all the canceled comparisons
for strictly eligible replacements.
\end{lemma}
\begin{proof}
In the original coordinates approximate the points on the sphere by
nine distinct points. These approximants are used only to select a chart.
A strictly eligible quadruple remains available. Pass to a subsequence
with the same maximizing quadruple and labeling. No triple of the limiting
points coincides. Thus for every quadruple at least one matching has
positive product at the limit, so $s_A$ stays away from zero. By
\eqref{seven:eq:P} the chosen four have positive volume in the limit.

The normalizing transformations stay bounded after their determinants
are normalized to modulus one. Otherwise the same expanding-line argument
used above applies to the four converging distinct lifts, contradicting
minimality compared with the identity. Take a convergent subsequence
of the transformations and rotations. Its limit is an allowed basis
change. Any replacement strictly eligible at the limit was eventually
eligible. The canceled comparisons hold along the sequence, and after
cancellation they are continuous inequalities. They persist even when a
canceled distance tends to zero.
\end{proof}

\subsection{Two ways to cover sets of directions}

\subsubsection{Small sets in a planar coordinate}
Use a projective coordinate on the sphere, writing $z=x/y$ for a
lift $(x,y)$. For a pole row $p$ and an origin row $l$ in different
directions one may choose the scale so that for finite points
\begin{equation}\label{seven:eq:plane}
 |z_i|=\frac{\Delta_{il}}{\Delta_{ip}},\qquad
 |z_i-z_j|=\frac{\Delta_{ij}\Delta_{pl}}{\Delta_{ip}\Delta_{jp}} .
\end{equation}
These follow by using determinants with the two specified lifts for
numerator and denominator.

\begin{lemma}\label{seven:lem:plane}
Let $B$ be three or four finite rows including $l$, counted with
multiplicity. If $d=\min_{i\notin B}|z_i|$ is positive and finite, then
\[
 \max_{i,j\in B}|z_i-z_j|>R d,\qquad
 R=\begin{cases}3/8& |B|=3,\\1/2&|B|=4.\end{cases}
\]
\end{lemma}
\begin{proof}
Divide the coordinate by the value of a row realizing $d$. The fixed
lifts for the pole, this row, and the origin are $(1,0),(1,1),(0,1)$.
If the bound fails, the other $|B|-1$ rows in $B$ have lifts $(w,1)$
with $|w|\le R$ and mutual distances at most $R$ in the plane.
The remaining $7-|B|$ rows have lifts $(1,z)$ with $|z|\le1$.
This includes additional poles.

The programs \texttt{pp9.cpp} and \texttt{pp4.cpp} check these two products of
planar squares using Lemma~\ref{seven:lem:vertex}. Order the real coordinates
in each list increasingly and use conjugation to make the first variable
of type $(1,z)$ have nonnegative imaginary part. Each such variable
starts in one of the four quadrants of $[-1,1]^2$. The variables of
type $(w,1)$ start in $[-R,R]^2$. The checks reject a square or pair
of squares when the minimum squared distance to zero or between them
exceeds the relevant squared radius. The six remaining complex variables
are affine in their two real coordinates. One can therefore use the four
corners for each. Section~\ref{seven:sec:run} details the test, the arithmetic
and the complete counts for these finite checks.
\end{proof}

For the anchor pole $p$ and the other three anchors as $B$, let $j$ be the
index of the matching containing $p,l$, and let $a,b$ be the other two
matching indices. The diameter in \eqref{seven:eq:plane} is
$\max_i q_i^2/(q_aq_b)$. This gives the first test in \texttt{cut9.h}.
More generally \texttt{allcuts.h} chooses two or three extra indices
by small upper bounds for $|z_i|$ and verifies the diameter condition
for the resulting set. Every rejection requires finite coordinates
for the selected set and a strictly positive lower bound for the radii
outside it. At most two rows can be poles, so a finite radius remains outside.

\subsubsection{Patches on the sphere}

Use a square of a cube face projected radially to the sphere. Let $p$
be the unit direction at its center, $q_j$ the four unit corners and $r<1$
an upper bound for the corner distances to $p$. Take a unit lift $c$ at
$p$. For a point $v$ in the patch put
\[
 z(v)=\frac{v-(p\cdot v)p}{1+p\cdot v},\qquad
 g(v)=(I+z(v)\cdot\sigma)c .
\]
As $(p\cdot\sigma)c=c$, the lift equals
$(I+v\cdot\sigma)c/(1+p\cdot v)$. It is affine in $z(v)$.
Write $v=q/\norm q$ where $q=\sum t_jq_j$ is a convex combination of the
unit corners, possible by rescaling the original corner coefficients.
Then
\[
 z(v)=\sum_j\frac{t_j(1+p\cdot q_j)}{\norm q+p\cdot q}z(q_j).
\]
We need the following bound on the convex hull. The fact that the faces
are squares enters here.
\begin{lemma}\label{seven:lem:edge}
For every patch in the computation, $z(v)$ is in the convex hull of the
four points $s z(q_j)$ for $s\ge(1-r^2/4)^{-1}$. For the four anchors the
same convex coefficients work simultaneously.
\end{lemma}
\begin{proof}
Zero lies in the unscaled convex hull by taking $v=p$. It suffices to
consider the boundary. Indeed, central projection of a line from the
square center to its boundary gives an arc of a great circle from $p$.
On this arc $z$ has constant direction and increasing norm
$\tan(\angle(p,v)/2)$.

Take $r$ first to be the actual maximum corner distance. On an edge,
$q$ is a convex combination of the two adjacent corners. Put $u$ equal to
one quarter of the largest squared edge chord. Then
$\norm q\ge\sqrt{1-u}$ and $p\cdot q\ge1-r^2/2$. We claim
\begin{equation}\label{seven:eq:edgebound}
                1-\sqrt{1-u}\le(r^2/2)(1-r^2/4).
\end{equation}
Consequently $1-\norm q\le (r^2/4)(1+p\cdot q)$, bounding the sum of
the coefficients in the preceding display by $(1-r^2/4)^{-1}$.

Write the cube center of the patch as $b=(1,x,y)$ in a signed permutation
of coordinates and its half-width as $h$. Put $N=\norm b$. For an edge
with midpoint $m$ on the cube and endpoints $m\pm e$, $\norm e=h$,
the cosine of their angle is at least
$(\norm m^2-h^2)/(\norm m^2+h^2)$, by the product formula for their lengths.
Thus $u\le h^2/(N-h)^2$. Choose a corner displacement
$f=(0,\pm h,\pm h)$ with $b\cdot f=-h\big||x|-|y|\big|$.
Since $(|x|-|y|)^2/N^2\le1/2$, the squared sine of its angle from the
center gives $r^2\ge (3/2)h^2/(N^2+2h^2)$, using the angle between
$b$ and $b+f$. Also $r^2\le2h^2$ by the derivative of radial projection.
For $h\le1/8$ this gives
\[
 u/r^2\le\frac{1+2/64}{(3/2)(7/8)^2}<.90,\qquad u\le1/49 .
\]
Dividing $u$ by $1+\sqrt{1-u}$ proves \eqref{seven:eq:edgebound}.
For the other two widths the four possibilities up to symmetry give
the following bounds from the normalized corner dot products.
\[
\begin{array}{c|cccc}
 (h,|x|,|y|)&(.5,.5,.5)&(.25,.25,.25)&(.25,.25,.75)&(.25,.75,.75)\\
 \hline
 r^2\text{ exceeds}&.367&.114&.078&.056\\
 u\text{ is below}&.147&.053&.044&.024
\end{array}
\]
Each column implies \eqref{seven:eq:edgebound}. Increasing $s$ to account for
an upper bound for $r$ preserves containment. Finally the sign rotations
of the anchors take $p,q_j,z$ to their respective rotations without
changing any coefficient.
\end{proof}

For the coordinate intervals used by the geometric tests, take
the coordinatewise hull of the eight vectors $q_j,q_j/(p\cdot q_j)$
and intersect with $[-1,1]^3$. Indeed $p\cdot q\le\norm q\le1$,
so $q/\norm q$ is on the segment from $q$ to $q/(p\cdot q)$.
The latter is a convex average of the projected corners with weights
$t_j(p\cdot q_j)/(p\cdot q)$. All denominators are positive because
the entire patch is within distance one of $p$, by the positive corner
dot products and radial projection.

The product of six patches therefore has only $4^6$ vertex tuples to
test, one common corner for the four anchors and one for each other row.
For each box we use binary test vectors obtained by applying a proposed
Hermitian matrix to the center lifts. Their construction is heuristic.
Only \eqref{seven:eq:comparison} and the vertex containment are required.

\subsection{All twelve variables near equality}\label{seven:sec:local}

The vertex test must lose strictness at the optimizer. We prove a
separate estimate that allows every row to move independently, subject
only to the four-anchor normalization. The seed indices for the nine rows
in order are
\[
                       (0,4,5,1,0,4,5,2,3).
\]
We describe the center data precisely. Start with the directions of
$Z_*^*e_i$. Write $d_{ij}$ for their half-chordal distances,
computed by $d_{ij}^2=1-|A_{kl}|^2/(A_{kk}A_{ll})$ for seed labels $k,l$.
The four anchors have positive volume. To see this directly,
stereographically project the directions of the two triangles to the
complex plane. The unique circle through the first triangle has radius
$a$ and the fourth point has modulus $b\ne a$. Plane sections of the
sphere project to circles or lines, as follows by substituting the inverse
stereographic formulas in the plane equation. Thus the four original
points are affinely independent, and this property persists by
\eqref{seven:eq:transform}. The three matching products multiplied by $2/s_A$ give $1-a_j^2$.
Let $D_i$ be the scaling factors in \eqref{seven:eq:transform} from the
normalized chart to these starting directions. For anchors their
pair products are $D_iD_j=\Delta_{ij}^2/d_{ij}^2$, with $\Delta$ in the
normalized chart, so three such products determine each positive $D_i$.
Then
\[
 c=\tfrac14\sum_{i<4}D_i,\qquad
 (w_*)_j=\frac{\sum_{i<4}\epsilon_{ij}D_i}{4ca_j}.
\]
For each free row $t$, use
\[
 D_t=\frac2{\sum_{i<4}D_i d_{it}^2},\qquad
 (v_t)_j=\frac{\sum_{i<4}\epsilon_{ij}(1-2D_iD_t d_{it}^2)}{4a_j}.
\]
These follow from the zero sum of the four anchors and the sign matrix.
The central null vector is $h_i=\sqrt{A_{kk}c/D_i}/m_k$ for seed label
$k$. The script \texttt{check.py} checks these enclosures against the first
30 real entries on the second line of \texttt{actual}. The last 36 entries
are a freely chosen real $3\times12$ matrix $J$.

At the central anchor parameter and each of the five free central
points $v$, choose an orthonormal tangent pair $e,f$ and use
\begin{equation}\label{seven:eq:parameter}
             \frac{(1-b)v+xe+yf}{1+b},\qquad b=(x^2+y^2)/4.
\end{equation}
The verifier takes $e$ to be the normalized vector
$(v_2,-v_1,0)$, switching to $(v_3,0,-v_1)$ when the lower endpoint
for $v_3$ has absolute value at least $.99$. It uses $f=v\times e$.
Apply the anchor signs after the substitution. Write the twelve
coordinates collectively as $s=Bt$, now with $B$ the matrix from
\texttt{e0}. Use $w=w_*+Js$. The checks give
$\norm{B^\top B-I}_\infty<10^{-7}$, each row norm of $J$ less than 1,
and $\norm{w_*}<.4$. Thus $|w|<1$ for $\norm t\le R_0=.15$.

Write $v_i$ for the varying unit directions, $d_i=1+w\cdot v_i$,
and form
\begin{equation}\label{seven:eq:D}
 D_{ii}=(L-1)d_i,\qquad
 D_{ij}=-\sqrt{d_i d_j-(1-|w|^2)(1-v_i\cdot v_j)/2}\quad(i\ne j).
\end{equation}
This is \eqref{seven:eq:comparison} with unit lifts and
$y_i=(I+w\cdot\sigma)g_i$, by the determinant of the two transformed
spinors. Equivalently one applies the same positive square root to each
lift and uses the resulting lift as its own test vector. Replace $D$ by
its congruence with diagonal entries $\sqrt{1+b_i}$, retaining its name.
Its diagonals have degree at most three and the squares of its off-diagonal
entries have degree at most six. We have
\begin{equation}\label{seven:eq:deriv}
 D(0)h=0,\qquad \mathrm d(h^\top Dh)(0)=0 .
\end{equation}
Indeed the central transformed lifts with magnitudes $h_i$ realize $Z_*$
up to the allowed equivalences. The first identity follows from
$S_*Z_*=LZ_*$ by taking the inner product in each row. All central
pairings are nonzero. The derivative of
$L\norm Z_F^2-\sum_{ij}|(ZZ^*)_{ij}|$ there is
$2\operatorname{Re}\tr((LZ_*-S_*Z_*)^*\dot Z)=0$.
This derivative also includes variation of $w$ and of the diagonal
congruence. More explicitly, use rows of lengths
$h_i\sqrt{1+b_i}$ times $g_i^*(I+w\cdot\sigma)^{1/2}$, choosing smooth
unit lifts locally. Their functional is exactly $h^\top D h$.

\begin{proposition}\label{seven:prop:local}
For $0<\norm t\le .15$ we have $D(t)\succ0$. At zero the only possible
packing is the one in Theorem~\ref{seven:thm}, up to equivalence.
\end{proposition}
\begin{proof}
The finite estimates below, implemented in \texttt{series.cpp}, give
\[
 D(0)+12hh^\top\succ4I,\qquad \norm{D(t)-D(0)}<2 .
\]
In particular $D(t)$ dominates $2I$ on $h^\perp$.
Choose a vector polynomial $X$ of degree three with $X(0)=h$. It suffices
to establish
\[
             F=X^\top D X-\tfrac12\norm{DX}^2>0 .
\]
Indeed $X$ would then be outside $h^\perp$, by Cauchy--Schwarz. For
$z\perp h$, completion of the square gives
$(aX+z)^\top D(aX+z)\ge a^2 F$ and the form is strictly positive on
nonzero $z$ when $a=0$. By \eqref{seven:eq:deriv} the constant and linear
terms of $F$ vanish exactly.

Here are the finite estimates. Work to total degree six, computing
each square root by successively matching its square in increasing degree.
Starting with $X_0=h$, at degrees one to three choose each new coefficient
of $X$ by applying the negative approximate inverse from \texttt{e0}
to the coefficient of $DX$ formed with the previous degrees. At this
step one can use arbitrary binary values, since the resulting polynomial
is checked separately. For a scalar homogeneous polynomial of degree $k$
put
\[
 \norm p_*^2=\sum_{|\alpha|=k}
          \frac{|p_\alpha|^2}{\binom k\alpha}.
\]
Cauchy--Schwarz and the multinomial theorem give
$|p(t)|\le\norm p_*\norm t^k$. For vectors and matrices sum the squared
norms over the entries.

For one off-diagonal magnitude, let $p_k$ be these norms for the
homogeneous parts, $v=\sum_{k=1}^6p_k R_0^k$. Check that $p_0>v$.
The discarded part is bounded in absolute value by
\[
             \frac{\sum_{i+j>6}p_i p_j R_0^{i+j}}{p_0-v}.
\]
Indeed the squared truncation agrees through degree six with the exact
polynomial radicand. Divide the difference by the sum of the positive
truncation and the actual square root. Indices of homogeneous terms
range from zero to six. Let $d$ denote the Euclidean sum of all entry
tail bounds. Adding the Euclidean sum of the bounds $v$, now also for
the diagonal polynomials, gives an upper bound below $1.437$ for the
matrix perturbation. The central inequality is verified by positive
interval pivots.

Let $X_i,Y_i,A_i$ now denote norm bounds for the homogeneous terms of
$X,Y=DX,D$ through degree six. Write
$x=\sum X_i R_0^i$, $y=\sum Y_i R_0^i$. The discarded part of $Y$ is
bounded by $e=dx+\sum_{i+j>6}X_i A_j R_0^{i+j}$. Thus the tail of $F$
is bounded by
\[
 E=\sum_{i+j>6}(X_i+Y_i/2)Y_jR_0^{i+j}+(x+y+e/2)e .
\]
At a smaller radius $r$ this bound decreases by at least the factor
$(r/R_0)^7$.

For the quadratic part subtract half the absolute mixed coefficients
from each incident square coefficient to obtain
$F_2\ge Q=\sum q_i t_i^2$ with $q_i>0$. Let $C_\alpha$ be the coefficient
of $t^{2\alpha}$ in $Q^2(\sum_i t_i^2)^{k-2}$. Expansion gives
\[
 C_\alpha=\frac{\binom{k}{\alpha}}{k(k-1)}
 \sum_{ij}q_iq_j\alpha_i(\alpha_j-\mathbf1_{i=j}) .
\]
Cauchy--Schwarz now yields
$|F_k|\le r_k Q\norm t^{k-2}$ where
$r_k^2=\sum_{|\alpha|=k}|(F_k)_\alpha|^2/C_\alpha$.
The final enclosure gives
\[
 \sum_{k=3}^6r_k R_0^{k-2}+\frac{E}{R_0^2\min q_i}<.946 .
\]
This proves the strict estimate. The code checks the weaker cutoffs
$2$ and $1$ for the two strict estimates, which suffice.

At zero the comparison matrix is positive semidefinite with kernel
exactly $\R h$ by \eqref{seven:eq:deriv} and the central inequality. Therefore
the inequality in Lemma~\ref{seven:lem:vertex}, valid also for this
matrix since its diagonals are positive, forces the row magnitudes to
be proportional to $h$ and
$\lambda=L$. Equality in the real-part bound forces the phase of
every entry of $S$ since every central pairing is nonzero. This gives
$S_*$ up to equivalence.
\end{proof}

\subsection{The finite comparison}\label{seven:sec:run}

\subsubsection{Charts and recursion}
Permute the anchors to have $a_1\ge a_2\ge a_3>0$. Thus the anchor
parameter starts in the positive quadrant of the first cube face. Sort
the five free face numbers, using $0,1,2,3,4,5$ for the positive and negative
faces on successive axes. Every even sign change preserves the anchor
set. If $c_i$ are face counts we can arrange
\[
 c_0\ge c_1,\quad c_2\ge c_3,\quad
 c_4\ge c_5\ \text{if either of the first two comparisons is tied}.
\]
Indeed the first two sign choices can be arbitrary and a tied choice can
absorb a parity change. The list now starts with an even number. Of the
78 retained lists, 77 have nonzero code. Each uses $4^5$ starting quadrant
choices. For the zero code, all five points are on the first positive face.
Order the quadrants as $0,2,1,3$, with bits indicating positive first and
second free coordinates. The half-turn about the first axis reverses this
order. The 56 sorted quadrant lists pair without fixed points, as the middle
position cannot be $3/2$ when numbered from zero. This leaves 28 cases.

Within a common face the first program orders by decreasing first free
coordinate. The other programs order by successive quadrant digits
$2\mathbf1_{x\ge x_0}+\mathbf1_{y\ge y_0}$ about the successive centers,
starting within a quadrant in the zero code. For unequal depths only the
common prefix is tested. Boundary points can use a consistent side of
every dyadic subdivision. Cube faces are closed, so any initial face
assignment followed by the symmetries suffices.

The following recursion specifies the verification. Tests can be skipped
freely if the box is instead subdivided.
\begin{enumerate}
\item Discard a box violating the orders, $P\ge.055$, the strictly eligible
replacement comparisons of Lemma~\ref{seven:lem:closure}, or the exclusions of
Lemma~\ref{seven:lem:plane}. For the barycentric tests one may intersect the
two enclosures obtained by using $v_i$ in $H_{il}$ and by using $v_i-v_k$
in its linear part alone for $k\ne l$, since $H_{kl}=0$.
\item Accept a box in Proposition~\ref{seven:prop:local}, allowing even sign
changes of the anchor set and a bijection of the five free rows.
For each of the six patches take the maximum squared chord distance
to its assigned center over the four corners. If their sum is below
$.022$, these bounds hold on the whole patches by radial projection and
positivity of each corner dot product with its center.
From \eqref{seven:eq:parameter} a squared chord distance $\delta$ gives
$x^2+y^2=\delta/(1-\delta/4)$. Hence
$\norm t^2<.022001/[(1-.022001/4)(1-10^{-7})]<.15^2$.
The slight enlargement absorbs rounding in the sum of six nonnegative
bounds, each at most four up to interval padding.
\item Attempt the vertex test of Lemmas~\ref{seven:lem:vertex}
and \ref{seven:lem:edge}. If successful, discard the box.
\item Otherwise quarter one square and recurse on all four children.
Reaching the depth limit without a certificate reports a failure and
omits the chart's completion record.
\end{enumerate}
The planar computations use only the planar square tests, the vertex
test and subdivision. There the first variable square shares the corner
index with three fixed points. The choice of multipliers and which square
to quarter do not enter any implication.

\subsubsection{Checking the matrices}

For each common corner eliminate the four anchors by positive pivots,
storing lower bounds on diagonals and upper bounds on the magnitudes of
nonpositive off-diagonal entries. This is valid because every Schur
complement subtracts a nonnegative product divided by a positive pivot.
For each of the five remaining indices the updated diagonal depends only
on its own corner, and each off-diagonal entry on the two corresponding
corners. Require positive diagonals and scale these to one.

Fix a corner for the last index and denote its four off-diagonal
magnitudes by $b_i$. Write $B_{ij}$ for the other magnitudes.
The checker requires $b_i\le.995$. After eliminating this last index
and rescaling to unit diagonal the magnitudes are bounded above by
\[
 (B_{ij}+b_i b_j)(1-b_i^2)^{-1/2}(1-b_j^2)^{-1/2}.
\]
The expression is increasing in its nonnegative arguments. For the
remaining four rows let $a,b,c,d,e,f$ be upper bounds on the six
magnitudes in lexicographic order. Require each below one. Set
\begin{align*}
 x&=1-a^2,&p&=x-b^2-d^2-2abd,\\
 q&=x-c^2-e^2-2ace,&z&=xf+bc+de+a(be+cd).
\end{align*}
The last Schur complement is $x^{-1}\left(\begin{smallmatrix}p&-z\\-z&q\end{smallmatrix}\right)$.
Thus it suffices that $p,q,pq-z^2>0$. We may first try independent maxima
of the magnitudes, since all off-diagonal entries are nonpositive. If
that fails, the checker uses consistent tuples of corner indices.

\subsubsection{Arithmetic bounds}\label{seven:sec:arith}

The programs use IEEE binary64, rounding to nearest, gradual underflow
and no contraction or fast math. Integer calculations in Python isolate
the seed. The interval endpoints in \texttt{calc.py} are integer multiples
of $10^{-24}$ with products, reciprocals and square roots rounded out.
The check compares these enclosures with the exact rationals represented
by the binary input numbers to within $1.95\cdot10^{-13}$. In C++ the
algebraic input variables of magnitude below ten are enclosed with
$2\cdot10^{-13}$ on each side. All other auxiliary numbers can be taken
as the exact binary values loaded.

Basic interval operations in \texttt{head.h} expand a rounded endpoint
$x$ by $2^{-46}(1+|x|)$, exceeding the error of a basic operation or
square root. This also covers the reciprocals and positive pivots.
The following margins cover the faster routines.
\begin{itemize}\renewcommand{\labelitemi}{$\bullet$}
\item The dyadic planar comparisons have depth at most 22.
Coordinate denominators divide $2^{25}$, and the squared-distance
tests at the thresholds are exact. The spherical depth is at most
49, so the centers and half-widths stay exact dyadics with denominators
at most $2^{50}$. The quadrant word comparison uses only the shared
prefix of \emph{two} rows. Its length is at most
$1+\lfloor49/2\rfloor=25$, so the integer conversions fit in signed
32 bits. On the sphere the intervals
for normalized cube coordinates have width less than $10^{-12}$
by direct substitution in the elementary interval operations.
The radii use interval arithmetic. A chord across two patches uses
the distance of binary centers with the two radii and $10^{-10}$
added or subtracted before division by two. This covers the coordinate
errors and the length calculation, whose error for the binary centers
is below $10^{-14}$ by nonnegative summation of squares.
\item Products of these distance bounds are compared with a padding of
$10^{-11}$ or $10^{-10}$ in the exchange tests. The side containing the
old volume is bounded by $(4P)^2$ or $(4P)^4$ times distances bounded by
one, with $P$ bounded above by one after coordinate clipping.
There are at most twenty scalar operations in these products.
In the double exchange the only fourth power can be computed by
squaring twice. In the recorded run the system power function is
used with an error allowance of two units in the last place for
this power. The provided replay variant \texttt{basic.sh} uses the
two multiplications, so needs only the elementary rounding conventions.
Even $50\cdot 2^{-53}$ relative error on the smaller side fits the
padding. Eligibility uses $.055001$ or $.22001$ in place of $.055$
or $.22$. The planar ratio tests use $10^{-10}$ or $10^{-9}$ allowances.
In \texttt{allcuts.h}, a positive upper ratio requires a lower denominator
exceeding $10^{-9}$ or the fallback value 10. This fallback cannot pass
the test, since the lower bound for the outside minimum is capped at 10.
The products after clearing denominators are bounded by 10 and fewer
than twenty rounded operations are needed.
\item The binary multipliers are treated as exact input vectors.
Their real components are below 3 in absolute value on the sphere and
below 5 in the plane. The four spherical vertices use a scale computed
with numerator $1+10^{-10}$ and denominator $1-r^2/4$.
This binary scale exceeds the one in Lemma~\ref{seven:lem:edge}. For the
center lift take the coordinate of larger modulus real and positive,
using a square root of $(1\pm p_3)/2$ and one complex division by twice
that root. Either formula works at a tie. The chosen radicand exceeds
$.49$ up to input error. The error per complex lift component is below
$4\cdot10^{-12}$ from the checked coordinate widths.
\item For a corner $q$ the error in $p\cdot q$ is below $8\cdot10^{-12}$,
with true dot product above $1/2$. Substitution in the formula for $s z(q)$,
with $s<1.34$, gives error below $2.6\cdot10^{-11}$ per coordinate.
As $\norm{v\cdot\sigma}=\norm v$ and $\norm{s z(q)}<1$, the lift
error in Euclidean norm is below $6\cdot10^{-11}$. Inner products
with a multiplier then have error less than $4\cdot10^{-10}$,
including arithmetic. Planar lifts are exact dyadics. The routines
subtract $10^{-8}$ from each diagonal and add $10^{-9}$ to each
off-diagonal magnitude. A successful diagonal is positive, so using
$6.1015604561255$ rounded down in place of $L$ is valid.
\item In the free column updates all sums of off-diagonal magnitudes
have nonnegative terms. Each contains at most five terms. Factors
$1+10^{-12}$ and additions of $10^{-13}$ or $10^{-12}$ cover relative
error, underflow and the subtraction from a diagonal below 100.
For the fifth pivot the radicand is at least $.009975$, so absolute
error below $3\cdot10^{-16}$ in forming it costs less than
$4\cdot10^{-14}$ relatively in the reciprocal square root.
Each reciprocal square root is inflated by $1+10^{-12}$, with a further
$10^{-13}$ on the final magnitude. In the four-row determinant tests
the inputs are in $[0,1]$. Direct propagation in the displayed expressions
gives error below $10^{-12}$, using fewer than 50 operations with
intermediates below 32 and final derivatives in $p,q,z$ bounded by 12.
The comparisons use $10^{-10}$.
\end{itemize}

\subsubsection{Reproduction and conclusion}

From the directory \texttt{three\_parameters} run \texttt{python3 match.py}. In the directory \texttt{nine\_lines} run
\texttt{bash recheck.sh} or \texttt{bash basic.sh} on Linux with GCC, OpenMP and Python 3, with
assertions enabled. The scripts rebuild and rerun the comparisons. They regenerate logs,
so use a copy to retain the original records.
The command \texttt{python3 audit.py} alone checks the terminal records
for coverage. It enumerates the face and quadrant orbits independently
and requires one successful record per retained index. It ignores
progress lines and does not rerun the individual inequalities.
The full replay checks those inequalities. The recorded computation gave the following totals.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Program & Initial cases & Boxes visited & Maximum depth\\
\midrule
\texttt{pp9.cpp} &128&12,805,156&22\\
\texttt{pp4.cpp} &32&6,186,692&22\\
\midrule
\texttt{direct.cpp} &75&698,211,024&34\\
\texttt{more.cpp} &2&144,086,136&23\\
\texttt{front.cpp} &13&112,593,617&34\\
\texttt{polarface.cpp} &15&385,650,815&49\\
\bottomrule
\end{tabular}
\end{center}
The first two computations give Lemma~\ref{seven:lem:plane}. For the other
four, the $1,340,541,592$ nodes include $253,745$ leaves handled by
Proposition~\ref{seven:prop:local}. All other leaves are excluded. Here
\texttt{more.cpp} handles indices 2 and 4 among the nonzero codes,
numbered by the sorted lists with even first entry, including zero
at index zero. The single-face programs split the retained quadrant
indices at 41. The audit checks that each pair of reversed and
complemented quadrant lists appears exactly once. The check does not depend on counts being identical
with different choices of the heuristic multipliers.

\begin{proof}[Proof of Theorem~\ref{seven:thm}]
The algebraic configuration gives the upper bound. Any packing at or
below that coherence has the nonzero rows and volume bound of Section~\ref{seven:compare}.
Lemma~\ref{seven:lem:closure} supplies a chart covered by the finite comparison.
Its only possible location is an equality center, where
Proposition~\ref{seven:prop:local} forces the stated Gram matrix up to
equivalence. Two spanning families with the same Gram matrix are unitarily
equivalent since the correspondence of their columns extends to an
isometry. This proves both global optimality and uniqueness.
\end{proof}

\clearpage\section{Minimal polynomials through dimension seven}
\label{polys}
Here are the two longer coefficient lists, in ascending order of
the exponent. The last two columns continue the list for $P_7$.
\begingroup
\small
\[
\begin{array}{rrr@{\qquad}rr}
\toprule
j&a_j&b_j&j&b_j\\
\midrule
0 & 1 & -36 & 18 & -313828191495669 \\
1 & -9 & 936 & 19 & -576683750279582 \\
2 & -1 & -7929 & 20 & 2411205318574672 \\
3 & 209 & 810 & 21 & 1194787893270496 \\
4 & -210 & 421144 & 22 & -11781844339538497 \\
5 & -2722 & -2741712 & 23 & 2750183724636842 \\
6 & 1358 & 1741835 & 24 & 37734579133503870 \\
7 & 37242 & 81648306 & 25 & -27934995045754364 \\
8 & -20543 & -524491826 & 26 & -76497159618330844 \\
9 & -344785 & 91717220 & 27 & 91752469395543096 \\
10 & 333691 & 14260479466 & 28 & 85424340350774068 \\
11 & 1543101 & -49915774084 & 29 & -158319372545826296 \\
12 & -1715816 & -158361854892 & 30 & -26844637716885880 \\
13 & -3015516 & 1233848562568 & 31 & 137042488926462592 \\
14 & 2267120 & 31288548238 & 32 & -30778168150592992 \\
15 & 2916880 & -15883658328092 & 33 & -46064668885292928 \\
16 &  & 21956973072200 & 34 & 20671133608844928 \\
17 &  & 123916878000848 &  &  \\
\bottomrule
\end{array}
\]
\endgroup

We use Sections~\ref{five} and~\ref{six} and the divisible case of Theorem~\ref{main}.
For $d=1,2,3,4,6$ the respective values
\[
 1,\quad 1/\sqrt3,\quad (\sqrt{13}-1)/6,\quad
 \sqrt{3/28},\quad 1/(1+2\sqrt3)
\]
give the displayed linear and quadratic polynomials by substitution.
In the two remaining cases $x=1/(L-1)$, where $L$ is the double
top eigenvalue of the construction.

\paragraph{The pentagon.}
Put $c_1=(\sqrt5-1)/4$, $c_2=(-\sqrt5-1)/4$ and $y=1-2p$,
where $p$ is the parameter in \eqref{five:eq:p}. Write $A=L-10/(L-2)$.
The two Fourier sums give
\[
 L+A-2=2\sum_{j=1}^2(1+c_j)/t_j,\qquad
 L-A=2y\sum_{j=1}^2(1-c_j)/t_j,\qquad
 2t_j^2=1+c_j+(1-c_j)y^2 .
\]
Thus for $(c,e)=(c_1,c_2)$ or $(c_2,c_1)$ set
\begin{align*}
 T&=\frac{(L+A-2)(1-e)-(L-A)(1+e)/y}{4(c-e)},\\
 F(c,e)&=160(L-2)^2y^2\left(\frac{T^2(1+c+(1-c)y^2)}2-1\right).
\end{align*}
The $2\times2$ linear system gives $T=1/t_j$ for $c=c_j$, so both
polynomials vanish. The denominators are nonzero at the specified
pentagon. Write $F(c_1,c_2)=B+\sqrt5 C$ and
$F(c_2,c_1)=B-\sqrt5 C$ with $B,C\in\mathbb Q[L,y]$.
Expanding the resultant gives
\[
 x^{24}\operatorname{Res}_y(B,C)\big|_{L=1+1/x}
 =128000000000(x+1)(5x^2+x-1)^4 P_5(x).
\]
The enclosure $4.75436239005243762837<L<4.75436239005243762838$
puts $x$ in the stated interval, where the other factors are nonzero.

\clearpage
\begingroup
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
\setlength{\parskip}{0pt}
\noindent\textbf{The two triangles.}
We certify the degree-$34$ equation by recovering the triangle
parameters from a root. For $-1<h<1$ put
\[
 t(h)=\frac{(1+h)(3-h)}{(1-h)(3+h)},\quad
 F(h)=\frac{6(1-h)}{3+h^2},\quad G(h)=F(-h).
\]
For the Fourier sums
$f(t)=1+(2-t)/\sqrt{1-t+t^2}$ and
$g(t)=1+(2t-1)/\sqrt{1-t+t^2}$ we get
$f(t(h))=F(h)$ and $g(t(h))=G(h)$ since
$\sqrt{1-t(h)+t(h)^2}=(3+h^2)/((1-h)(3+h))$.

Let $x$ be the unique root of $P_7$ in the tabulated interval and
$L=1+1/x$. Appendix~\ref{app:data} gives three
rational functions $\rho,u,v$ of $x$, each by the coefficients of
its numerator and denominator in ascending order through degrees
$17$ and $16$, respectively. Set
\[
 q=\sqrt{\rho},\qquad (h_1,h_2,h_3)=(uq,vq,q),\qquad
 (t_i,F_i,G_i)=(t(h_i),F(h_i),G(h_i)).
\]
The certificate checks $\rho>0$, $|h_i|<1$ and the identities
\begin{align*}
  (L-2F_1)(L-F_2)&=2F_3^2,\\
  t_1t_2&=t_3^2,\\
  (L-2G_1)F_3t_1&=(L-2F_1)G_3t_3 .
\end{align*}
The first identity holds also with all $F_i$ replaced by $G_i$.
Here is the full divisibility test. Write $\rho=R/S$, $w=S q$,
and $h_i=(A_i/B_i)q$ using the three multipliers $u,v,1$.
Then $w^2=RS$, and with a bar denoting replacement of $w$ by $-w$,
\[
 F_i=\frac{6SB_i^2-6A_iB_i w}{3SB_i^2+RA_i^2},
 \quad G_i=\overline{F_i},\quad
 t_i=K_i/\overline{K_i},\quad
 K_i=3SB_i^2-RA_i^2+2A_iB_i w .
\]
Clear denominators in each of the three identities and replace
$w^2$ by $RS$ throughout. Both coefficients of $1,w$ in every
difference have zero remainder on division by $P_7$. This also
proves the identity obtained by replacing $w$ by $-w$.

Set $a=\sqrt{t_1}$, $b=\sqrt{t_2}$, $s=(L-2F_1)/F_3$.
The positive signs give $t_3=ab$. Dividing the third identity by
$F_3t_1$ now gives $L-2G_1=(sb/a)G_3$.
The two determinant identities therefore give
\[
 L=2F_1+sF_3=F_2+2F_3/s
   =2G_1+(sb/a)G_3=G_2+2aG_3/(sb).
\]
The certificate puts $(a,b,s)$ within $.0002$ in maximum norm of
$(.6354,2.8163,.3853)$. Hence these are the parameters of the
unique solution of \eqref{seven:eq:three} in the indicated cube.

\smallskip
\noindent\textbf{Root selection and irreducibility.}
For each decimal of Theorem~\ref{smallmain} let $[l,r]$ run from the truncation to
the next multiple of $10^{-10}$. The endpoint signs of $P_d$
are opposite, and the interval
$P_d'(l)+[0,r-l]P_d''([l,r])$ excludes zero using Horner evaluation.
For the triangle parameters, bisect the root interval 64 times
using signs, then evaluate the rational functions by interval
arithmetic. Every denominator interval excludes zero. For each
square root round the lower endpoint down to a multiple of
$10^{-24}$ and do the same for the upper endpoint, adding $10^{-24}$.

All seven polynomials have content one. The quadratic discriminants
are nonsquares. For $(d,p)=(5,79),(7,149)$ reduction modulo $p$
preserves $m=\deg P_d$ and gives a polynomial $H$ satisfying
\[
 X^{p^m}\equiv X\pmod H,\qquad
 \gcd(H,X^{p^{m/\ell}}-X)=1
 \quad\text{for every prime }\ell\mid m .
\]
Compute successive $p$th powers by squaring and multiplication. Over $\mathbb F_p$, $X^{p^j}-X$ has simple roots precisely
in $\mathbb F_{p^j}$, so its irreducible factors have degrees
dividing $j$ and include all irreducibles of those degrees.
Consequently every irreducible factor of $H$ has degree $m$, giving
irreducibility over $\mathbb Q$ by Gauss's lemma.
All these checks are reproduced by \texttt{smallpoly.py}.

\par\endgroup

\clearpage\part{The four outstanding dimensions}\label{slack}
\section{A spectral estimate in six orders}\label{seeds}

We now prove the enclosures in Table~\ref{smalltable}. For use in
Proposition~\ref{supportprop}, we include the orders seven and nine
in the following independent estimates. We begin with lower bounds
on the maximum second eigenvalue. These require only the inertia of real integer matrices
of order at most fourteen. In the following table $L_0$ denotes a
strict lower bound on $M_n$.
\[
\begin{array}{rllr}
\toprule
n & m_1,\ldots,m_k &10^{12}L_0 &\text{positive pivots}\\
\midrule
7 & 1,1,1,1,2,1 & 4754362390052 &4\\
9 & 2,1,1,1,2,2 & 6101560456125 &4\\
10& 2,2,1,3,2 & 6787416261024 &4\\
11& 2,2,1,3,3 & 7487866372586 &4\\
13& 3,1,1,1,1,3,3 & 8834641491308 &4\\
14& 3,3,1,4,3 & 9525470069457 &4\\
\bottomrule
\end{array}
\]
The integer data in \texttt{small/bounds.dat} give $n,10^{12}L_0,k$,
the counts $m$ and the upper entries of a Hermitian $k\times k$
matrix $T$ in lexicographic order, omitting the diagonal and first
row, which are one. Each entry is given by its real and imaginary
parts in units of $10^{-16}$. The verifier \texttt{small/inertia.py}
checks the disk inequalities by squaring integers. Expand $T$ to
a constant-block matrix in $\K_n$ with these counts. Its nontrivial
compression is $D^{1/2}TD^{1/2}$ with $D=\diag(m)$. Subtract $L_0 I$,
apply congruence by $D^{1/2}$ and multiply by $10^{16}$. Replacing
$a+\ii b$ by the real block with rows $(a,-b),(b,a)$ now gives
an integer matrix with each eigenvalue repeated twice compared
with the scaled Hermitian matrix. The four positive pivots therefore
prove $M_n>L_0$ without requiring these matrices to have a repeated
top eigenvalue.

For clarity, in fraction-free elimination at pivot $p$ the trailing
entry is replaced by $(p a_{ij}-a_{ir}a_{rj})/p_{\rm old}$, where
$r$ is the pivot index and $p_{\rm old}$ starts at one. The true
Schur pivot has sign $\operatorname{sgn}(p p_{\rm old})$, by induction
since the trailing array is the actual Schur complement scaled by $p$.
Every division is checked exact and every pivot nonzero.
\section{A row bound that detects the order}\label{rowbounds}

An individual row of the centered absolute Gram matrix has one
diagonal entry and an integral number of other entries. We use this
discreteness to improve the lower bound on coherence. In this section
put $H=.48$ and use the following constants.
\[
\begin{array}{r|rrr}
n&10^6 U&10^5 B&\text{terminal intervals}\\\hline
7&681948&305555&1193\\
9&681667&407353&2416\\
10&681806&342410&2571\\
11&682350&301900&1601\\
13&682166&411549&1602\\
14&682176&343127&1913
\end{array}
\]
We claim $M_n<nU$, giving the lower endpoints of Table~\ref{smalltable}
by rounding $1/(nU-1)$ downwards. Suppose otherwise and use the
notation of Lemma~\ref{rowmean}, whose condition on $H$ holds in
all six rows. Write
\[
 Q=\frac1n\sum_i u_i u_i^\top-I/3,\quad r=\norm Q_F,\quad
 s_{ij}=T_{ij}^2,\qquad V_i=\frac1n\sum_j s_{ij}^2-\frac13
       =\tfrac14 u_i^\top Q u_i .
\]
Using the equal weights throughout this section gives
\[
 \E V_i=r^2/4,\qquad
 \E V_i^2\le \frac{r^2/3+\tr Q^3}{16}
       \le \frac{1/3+r/\sqrt6}{4}\E V_i.
\]
The first inequality uses $(u_i^\top Q u_i)^2\le u_i^\top Q^2u_i$.
For a traceless real symmetric matrix of order three,
$\tr Q^3\le r^3/\sqrt6$. Indeed at an extremum of the sum of cubes
under fixed sum zero and sum of squares, the three eigenvalues solve
one quadratic, so two are equal. Initially $r\le\sqrt{2/3}$, giving
$\E V_i^2\le\E V_i/6$.

The polynomial in Lemma~\ref{uniformbound} applied to one row gives
$1/2\le Y_i\le\alpha-\gamma V_i$. Our $f$ is increasing on $[1/2,\infty)$.
Since $U<\alpha$, the spectral test gives
\[
 0\le\E f(Y_i)\le f(\alpha)-
                 \left(\gamma-\frac{\gamma^2}{6H}\right)r^2/4.
\]
For $U\ge.681667$ the right side is negative at $r=.14$.
Consequently $r<.14$ and the sharper estimate above gives
$\E V_i^2\le .1\,\E V_i$.

We finish by showing the strict inequality
\begin{equation}\label{rowineq}
           f(Y)-B V(V-.1)<0,\qquad
 Y=\frac1n\sum\sqrt{s_j},\quad V=\frac1n\sum s_j^2-\frac13
\end{equation}
whenever $0\le s_j\le1$, $s_1=1$, $\sum s_j=n/2$.
Averaging will contradict Lemma~\ref{rowmean}. At a maximum no $s_j$
can be zero, since moving a small amount there from another positive
entry other than $s_1$ gains a positive term of square-root order.
On the free entries the multiplier equation, after scaling, is
$A/\sqrt s+C s=\mathrm{constant}$ with $A=f'(Y)/2>0$ and
$C=-2B(2V-.1)$. This strictly convex function takes a given value
at most twice. If it takes it twice, its derivative at the larger
solution is positive. That solution cannot occur twice in the interior,
since varying two equal entries oppositely kills the first variations
of $Y,V$ and gives a positive second derivative of the objective.

Thus we need only $m$ ones, one entry $x$ and $p=n-m-1$ entries
$y=(n/2-m-x)/p$, with
\[
 1\le m<n/2,\qquad
 (n/2-m)/(n-m)\le x\le\min(1,n/2-m).
\]
This includes the all-equal free case. On each interval $Y$ decreases
and $V$ increases. The program \texttt{small/rows.py} uses the left
endpoint for an upper bound on $f(Y)$ and both endpoints for $V$,
evaluates the remaining quadratic by intervals and bisects if necessary.
An outward enclosure of the left endpoint evaluation is used directly
for $f$, which bounds the maximum by monotonicity. It uses the integer
arithmetic of the preceding section. The terminal counts in the table
certify \eqref{rowineq}.

\section{Two inner products on the space of relations}
The two-dimensional kernel of a Gram matrix carries two natural inner products.
One comes from the coordinate space. At an optimum, a second inner product
determines the phases of the contacts. We give positive lower bounds on
the absolute cosines in both inner products. The second bound allows us
to use the smooth critical point equations even when all the Gale
directions differ.

\begin{center}
\begin{tabular}{rrrrrrrrr}
\toprule
$d$&$n$&$L$&$r_0$&$c_0$&$t_0$&$r_1$&Test I&Test II\\
\midrule
8&10&6.78741&.055&.147&.115&.035&17&67\\
9&11&7.48786&.061&.229&.184&.030&17&17\\
11&13&8.83464&.031&.087&.072&.015&15&89\\
12&14&9.52547&.032&.121&.102&.015&19&57\\
\bottomrule
\end{tabular}
\end{center}
For a positive semidefinite matrix $A$ with positive diagonal put
$t_{ij}(A)=|A_{ij}|/\sqrt{A_{ii}A_{jj}}$. Write $\ph z=z/|z|$ for
$z\ne0$.

\begin{theorem}\label{angle:main}
Let $G$ be the Gram matrix of $n$ unit vectors in $\C^{n-2}$.
Put $\lambda=1+1/\max_{i\ne j}|G_{ij}|$ and
$S=\lambda I-(\lambda-1)G$. Suppose $\lambda\ge L$ in the table.
The orthogonal projection $P$ onto $\ker G$ has rank two, positive
diagonal and $t_{ij}(P)>t_0$ for every pair.

Suppose $U$ is an isometry onto $\ker G$ and $W$ is positive
semidefinite of trace two such that $Y=UWU^*$ satisfies
$S_{ij}=\ph Y_{ij}$ whenever $Y_{ij}\ne0$. Then $W$ is positive
definite, is unique for this $U$, and
\[
                t_{ij}(Y)>.001\qquad(i\ne j).
\]
Such a supporting matrix exists whenever $G$ minimizes coherence.
\end{theorem}

We use $\lambda\ge L$ throughout this argument. For minimizers
this follows from the strict bounds of Section~\ref{seeds}.
In particular every minimizing packing in these four dimensions
is equiangular. Indeed the supporting matrix has no zero entries,
so all entries of $S$ have modulus one.
The last two columns give subdivision counts for the exact arithmetic
in the proof.

\section{A trace with weights}

Since $\tr S^2\le n^2<3L^2$, the top eigenvalue $\lambda$ has multiplicity
two and $S\succeq\lambda(2P-I)$. Also $\ell_i=P_{ii}\le n/L^2<.218$
by taking the $i$th diagonal entry in $S^2\succeq\lambda^2P$.
For a minimizer, Proposition~\ref{supportprop} supplies the supporting
form. For any $G$ as in the theorem, the rank-one exclusion in the
proof of that proposition applies verbatim whenever such a form
exists, since $\lambda>2n/3$.

Let $X$ be any basis matrix of the column space of $U$, with rows
$s_i x_i^*$ for unit $x_i\in\C^2$ and $s_i\ge0$. Choose the direction
arbitrarily on a zero row. Identify $x_i$ with $u_i\in S^2$ via
\[
 x_i x_i^*=\tfrac12(I+u_i\cdot\sigma),\quad
 u\cdot\sigma=\begin{pmatrix}u_3&u_1-\mathrm i u_2\\u_1+\mathrm i u_2&-u_3\end{pmatrix}.
\]
Write $t_{ij}=|x_i^*x_j|=\sqrt{(1+u_i^\top u_j)/2}$ and
$T_{ij}=\operatorname{Re}(\overline{S_{ij}} x_i^*x_j)\le t_{ij}$.

For a set of $k$ rows of total squared norm $D>0$, let
$r_i=s_i\sqrt{k/D}$ on that set and use $r_i=1$ elsewhere.
Put $E=\diag(r_i)$. Since $(I-P)EX=(I-P)(E-I)X$,
\begin{align}
 \sum_{i,j}r_i s_i r_j s_j T_{ij}
 &=\tr(X^*ESE X)\notag\\
 &\ge\lambda\big(\norm{EX}_F^2-2\norm{(E-I)X}_F^2\big)\notag\\
 &=\lambda\tr(X^*X)+\lambda\frac Dk
     \sum_{i\text{ in set}}(r_i-1)^2(2-(r_i-1)^2).
 \label{angle:trace}
\end{align}
The last equality uses $\sum r_i^2=k$ on the set.

For independent draws on this set with probabilities $s_i^2/D$ write
$\alpha=\E u$ and $M=\E uu^\top$. Use $h=1/\sqrt3$,
$\gamma=1/(2h(1+h)^2)$, $A=(1+\sqrt3)/4$. The polynomial identity
\[
 g(t)=\gamma(1-t)(t-h)^2(t+1+2h)
 =\tfrac14-t+\tfrac{t^2}{h(1+h)}-\gamma t^4
\]
and $\E t^2=(1+\norm\alpha^2)/2$, $\E t^4=(1+2\norm\alpha^2+\tr M^2)/4$
give
\begin{equation}\label{angle:moment}
 \E T=A+\tfrac38\norm\alpha^2-\tfrac\gamma4\norm{M-I/3}_F^2-
 \E\big(g(t)+t-T\big).
\end{equation}
Take $X=U$ and the full set. Then $\alpha=0$ and $r_i^2\le n^2/(2L^2)<1.1$.
The last summand in \eqref{angle:trace} is nonnegative and a zero row
would imply $A-\lambda/n\ge\lambda/n^2$, whereas
$A-L/n<.004272$. This proves positivity of the diagonal. Moreover
$\norm{M-I/3}_F^2<.004272/.087<1/6$, so $M$ is positive definite
since a singular matrix of trace one would have $\tr M^2\ge1/2$.
Together with $\alpha=0$ this shows the sphere points affinely span
$\R^3$. Equivalently the projectors span the real space of Hermitian
matrices. This property survives changes of basis and row rescaling.

\section{Controlling the supporting form}
Suppose $S$ has the prescribed phases in the form $I+w\cdot\sigma$
in the current coordinates. This means its entries take the phases of
$x_i^*(I+w\cdot\sigma)x_j$ wherever defined. We allow positive scalar
normalizations of the form. If there is a second such form, first
change basis so the first form is the identity. In these coordinates
the other form after scaling has vector $w'$. The identity
\[
 \left|\operatorname{Im}\big(x_i^*(w'\cdot\sigma)x_j\,
                 \overline{x_i^*x_j}\big)\right|
 =\tfrac12|w'\cdot(u_i\times u_j)|
\]
follows by multiplying the displayed two-by-two matrices. The left
side vanishes for every pair, including pairs with either entry zero.
The sphere points span $\R^3$ and their cross products span $\R^3$.
Thus $w'=0$, proving uniqueness.

For $0\le b\le\min(.4,\norm w)$ define
$J(b)=1.28 b^2/(1+2.35b)^2$. If $p\le q\le 1-p-q$ are the eigenvalues of $M$,
we claim
\begin{equation}\label{angle:adj}
                 \E(g(t)+t-T)\ge J(b)pq.
\end{equation}
Indeed, for $w\ne0$ put $e=w/\norm w$ and $K=e\cdot(u_i\times u_j)$.
We have $K^2\le4t^2(1-t^2)$. With $z=x_i^*(I+w\cdot\sigma)x_j$,
use $|z|\le t+\norm w$ and $1-\cos\theta\ge\sin^2\theta/2$
on the phase difference. For $0<t<1$ this gives
\[
 t-T\ge\frac{K^2\norm w^2}{8t(t+\norm w)^2}
       \ge\frac{K^2 b^2}{8t(t+b)^2}.
\]
If $z=0$ the numerators vanish. It suffices to use
\begin{equation}\label{angle:phase}
 \frac{b^2}{4t(t+b)^2}+\frac{g(t)}{2t^2(1-t^2)}\ge J(b).
\end{equation}
Indeed the pointwise cost is then at least $K^2J(b)/2$, including
$t=0,1$, and $\E K^2=2e^\top\adj(M)e\ge2pq$ by expansion in an
eigenbasis. When $w=0$ the claim is immediate.

For $t\le.5774$ the first term of \eqref{angle:phase} suffices since
$5.12(.5774)^3<1$ and $2.35(.5774)>1$. Above this cutoff replace
$g(t)/(1-t^2)$ by its lower bound
$.348(t-.5774)^2(t+1+2(.5773))/(1+t)$. Clearing denominators gives
the polynomial checked in \texttt{phase} of \texttt{angle/check.py}.

In the original isometric basis, if $\norm w\ge.315$, take $b=.315$.
By \eqref{angle:trace}--\eqref{angle:adj},
\[
 .004272 > .087\big(p^2+q^2+(1-p-q)^2-1/3\big)+J(b)pq
 \ge \frac{.058 J(b)}{.522+J(b)}>.004272 .
\]
For the middle step average $p,q$ using $J(b)<.174$, then minimize
$.522(p-1/3)^2+J(b)p^2$. Hence $\norm w<.315$.

\section{Putting the remaining rows in isotropic position}
Distinguish a pair $+,-$ of rows. Let $B$ denote the remaining $k=n-2$.
Normalize $U$ by right multiplication by $(U_B^*U_B)^{-1/2}$, which exists
because $\ell_++\ell_-<.436$. Call the resulting absolute cosine of the
pair $c$. By the two-by-two inverse formula,
\begin{equation}\label{angle:change}
 c=\frac{t_{+-}(P)}{\sqrt{(1-\ell_+)(1-\ell_-)}} .
\end{equation}
Indeed if $D$ is the two-row principal block of $P$, its new block is
$D(I-D)^{-1}$. We only consider $c<1$ below. Parallel rows have normalized overlap one in every positive definite form, and $t_{+-}(P)=1$ in that case.

Rotate the sphere so the two points are $(c,\pm\sqrt{1-c^2},0)$.
For $0\le r\le c$ multiply the new basis on the right by the positive
square root of $I-r\sigma_1$, where $\sigma_1=(1,0,0)\cdot\sigma$.
Write $X$ for the result. Direct multiplication gives sphere coordinates
$(d,\pm\sqrt{1-d^2},0)$ for the pair, with
\[
 d=\frac{c-r}{1-cr},\qquad H=1-dr,\qquad
 X_B^*X_B=I-r\sigma_1 .
\]
Thus $D=2$ in \eqref{angle:trace} for the set $B$ and $\alpha=(-r,0,0)$.
For every tilt used below $r\le.07$ and
$r_i^2\le(k/2)(1+r)n/(L^2-2n)<2$ on $B$, so we can drop the last term in
\eqref{angle:trace}. Write $a,b$ for the two distinguished row norms,
$m_\pm=\E_B T_{\pm j}$, and let $R$ bound
$(m_+)_+^2+(m_-)_+^2$ above, where $x_+=\max(x,0)$.
For $F\ge\E_{B,B}T$ the trace gives
\[
 \lambda(a^2+b^2+2)\le(1+d)(a^2+b^2)
        +2\sqrt{2k}\sqrt{a^2+b^2}\sqrt R+2kF.
\]
Consequently, completing the square, every competitor satisfies
\begin{equation}\label{angle:key}
                    (L-1-d)(L-kF)\le kR .
\end{equation}

For a draw $(X_1,X_2,X_3)$ from the sphere distribution on $B$ put
$v=\E X_2^2$, $z=\E X_3^2$ and $Z=1+dX_1$. Write $t_\pm=t_{\pm j}$.
Then $t_\pm^2=(Z\pm\sqrt{1-d^2}X_2)/2$. In particular
$m_\pm\le\sqrt{H/2}$, and
\begin{align*}
 (\E(t_++t_-))^2
 &\le H+\E\sqrt{Z^2-(1-d^2)X_2^2}\\
 &\le H+H\sqrt{1-(1-d)v/H}.
\end{align*}
For the second step use concavity of the square root with probability
density $Z/H$ and $Z\le1+d$. On $0\le u\le1$ we have
$\sqrt{(1+\sqrt{1-u})/2}\le1-u/8-5u^2/128$ by applying
$\sqrt{1-y}\le1-y/2-y^2/8$ twice. Thus, with $f(u)=u/8+5u^2/128$,
\begin{equation}\label{angle:sum}
 \E(t_++t_-)\le\sqrt{2H}\left(1-f((1-d)v/H)\right).
\end{equation}
Whenever $m_++m_-\le\sqrt{2H}(1-\xi)$ for $\xi\le1/2$, we may take
\begin{equation}\label{angle:R}
                      R=H(1-2\xi+2\xi^2).
\end{equation}
For $0\le\xi\le1/2$ the sum bound also holds for the positive parts,
and the largest sum of squares occurs with one entry at $\sqrt{H/2}$.
For $\xi<0$ the individual bounds suffice.

\subsection*{Test I}
Suppose $c\le c_0$ in the table. Use $r=\min(c,r_0)$ so
$0\le d\le(c_0-r_0)/(1-c_0r_0)$ and $H=1-dr_0$. Use $p\le1/3$ for
the least eigenvalue of $M$ on $B$. Since $v\ge p$, we may take
\[
 \xi=f((1-d)p/H),\quad
 F=.683013+.375r_0^2-.1305(p-1/3)^2.
\]
For the second bound use \eqref{angle:moment} and average the two other
eigenvalues. Test I in the verifier proves strict failure of \eqref{angle:key}
throughout the stated rectangle after multiplication of the difference
by $(128H^2)^2$. Thus $c>c_0$ and \eqref{angle:change} gives the stated $t_0$.

\section{When the supporting form almost separates the pair}

Suppose now $t_{+-}(Y)\le.001$. In any basis rephase the two unit
lifts so their inner product is $d\ge0$ and take the same axes as above.
If the form in this basis is a multiple of $I+w\cdot\sigma$, the
real part of the normalized cross entry before dividing by the two
lengths is $d+w_1$. The geometric mean of the squared lengths is at most
$1+dw_1$. Indeed for $d>0$, $\operatorname{Re}(x_+^*\sigma x_-)$
is the first coordinate vector, as follows from the projector product.
At $d=0$ choose the first axis along this real part.
In particular $d\le.001+\norm w$.
In the original isometric basis this gives $t_{+-}(P)<.316$, whence
$c<.316/.782$. By Test I, $c>c_0>r_1$. In the rest of the proof
take $r=r_1$. This gives $0\le d<.4$.

In this last basis let $W'$ denote the transformed supporting form.
Its condition number satisfies
\[
 \kappa(W')\le\frac{1+.315}{1-.315}\,
       \frac{1+r}{(1-r)(1-2(.218))}<4.
\]
Indeed the condition number of the congruence is bounded by the
square of the condition number of the change of basis. Write
$x_j=l x_++h' x_-$ for a draw from $B$. For $i=+$, the phase of
$S_{ij}$, whenever determined, is the phase of $l+\eta h'$ with
\[
 |\eta|=\frac{|x_+^*W'x_-|}{x_+^*W'x_+}
           \le .001\sqrt{\kappa(W')}<.002=:\epsilon.
\]
The analogous statement holds with the two labels interchanged.
We have
\[
 |l|=\frac{\sqrt{1-t_-^2}}{\sqrt{1-d^2}},\quad
 |h'|=\frac{\sqrt{1-t_+^2}}{\sqrt{1-d^2}},\quad
 |\operatorname{Im}(\bar l h')|=\frac{|X_3|}{2\sqrt{1-d^2}}.
\]
The first two identities follow by projection. For the last, choose
real lifts in the plane of the pair, in which the transverse coordinate
is twice the imaginary part of the product of the two spinor coordinates
with one conjugated. Expansion gives the real determinant of the pair
as the factor of $\operatorname{Im}(\bar l h')$.

The imaginary part of $(\bar l+d\overline{h'})(l+\eta h')$ in absolute
value is at least $(d|X_3|-2\epsilon)_+/(2\sqrt{1-d^2})$.
Using the same phase loss inequality as in \eqref{angle:phase} gives
\[
 t_+-T_{+j}\ge
 \frac{(d|X_3|-2\epsilon)_+^2}
 {8t_+(\sqrt{1-t_-^2}+\epsilon)^2}.
\]
If a phase is undefined or a denominator vanishes the numerator is zero
and we use zero on the right. The geometric mean of
$t_+(\sqrt{1-t_-^2}+\epsilon)^2$ and its counterpart is at most
$(\sqrt{2/(3\sqrt3)}+\epsilon)^2<1/(4\cdot.64)$, since
$\max_{0\le t\le1}t(1-t^2)=2/(3\sqrt3)$. Consequently
\[
 \E(t_++t_-)-m_+-m_-\ge .64\left(.97d^2 z-\frac{4\epsilon^2}{.03}\right).
\]
Here $(a-b)_+^2\ge .97a^2-b^2/.03$ for $a,b\ge0$.

\subsection*{Test II}
Combining the last estimate with \eqref{angle:sum} and using $.986\le H\le1$,
we can take $\xi=f((1-d)v)+.43d^2z-.00026$ in \eqref{angle:R}.
Let $p\le q\le1-p-q$ be the eigenvalues of $M$ on $B$.
We have $v\ge p$ and $v+z\ge p+q$ by the variational principle.
As $(1-d)/8\ge .43d^2$, we may use the smaller value
\[
 \xi=f((1-d)p)+.43d^2q-.00026 .
\]
In \eqref{angle:moment} apply \eqref{angle:adj} with $b=(d-.001)_+$. We can take
\begin{align*}
 F={}&.683013+.375 r_1^2-
 .087\big(p^2+q^2+(1-p-q)^2-1/3\big)\\
 &\qquad-1.28\frac{d^2-.002d}{(1+2.35d)^2}pq .
\end{align*}
Test II checks strict failure of \eqref{angle:key} on
$0\le d\le.4$, $0\le p\le1/3$, $0\le q\le1/2$ by clearing
$(1+2.35d)^2$. This proves Theorem~\ref{angle:main}.

\section{A smooth system for all the directions}

Let $G$ be a minimizer as in the theorem. Write the rows of $UW^{1/2}$
as $a_i x_i^*$ for unit $x_i$, and take their sphere points $u_i$.
Use $t_{ij}=|x_i^*x_j|$ in these coordinates. Then
\begin{equation}\label{angle:eq:system}
 \lambda a_i=\sum_j a_j t_{ij},\qquad
 \sum_j\frac{a_j}{t_{ij}}(I-u_i u_i^\top)u_j=0.
\end{equation}
Indeed, the row equation for $S$ is
$\lambda a_i x_i=\sum_j a_j x_j x_j^*x_i/t_{ij}$. Projection
along $x_i$ gives the scalar equation. Orthogonal projection gives
the second since a Hermitian two-by-two matrix has $x_i$ as eigenvector
exactly when its traceless part is parallel to $u_i\cdot\sigma$.
Conversely, solutions with $a_i>0$, $t_{ij}>0$, more than one direction
and $\lambda\ge L$ give a packing by taking $S_{ij}=\ph(x_i^*x_j)$.
The two eigenvectors and $\tr S^2=n^2<3\lambda^2$ prove positive
semidefiniteness of the resulting Gram matrix.

For a distinct pair $i,j$, rephase so $x_i^*x_j=c>0$.
Put $\tau_k=1-\operatorname{Re}(S_{ik}\overline{S_{jk}})$.
Projecting the row equations onto each other's lifts and subtracting
from the scalar equations gives
\[
 \sum_k a_k t_{ik}\tau_k=\lambda(a_i-ca_j),\qquad
 \sum_k a_k t_{jk}\tau_k=\lambda(a_j-ca_i).
\]
In particular
\[
 \frac{|a_i-a_j|}{a_i+a_j}\le
 \frac{1-c}{1+c}\max_k\frac{|t_{ik}-t_{jk}|}{t_{ik}+t_{jk}}
 \le\frac{(1-c)\sqrt{2(1-c)}}{.002(1+c)} .
\]
This controls the amplitudes to third order as a pair coalesces.
It does not force the directions to agree.

\section{Exact arithmetic}
Run \texttt{python3 angle/check.py} with assertions enabled. All inputs
are rational. In each test substitute affine coordinates on the unit
cube and expand in the tensor product Bernstein basis. In degree $D$
the monomial $x^j$ has coefficients $\binom{k}{j}/\binom{D}{j}$
for $k\ge j$ and zero for the earlier indices, by the binomial theorem.
A common positive denominator clears the coefficients. Their minimum
bounds the polynomial below because the Bernstein polynomials are
nonnegative and sum to one. Otherwise bisect the next active coordinate
in cyclic order. The coefficients of the two halves are obtained by
repeated averaging of adjacent entries, with a common factor $2^D$
to keep integers. This follows by substituting $x/2$ and $(1+x)/2$
in the Bernstein basis. The phase inequality is weak and visits 21 nodes.
The two strict comparisons give the node counts in the table preceding Theorem~\ref{angle:main}.
No floating point arithmetic is used for these signs.

\section{Why four directions fail below the threshold}\label{threshold}

We have proved equiangularity for all six orders of Section~\ref{seeds}
by Theorems~\ref{five:main}, \ref{seven:thm} and~\ref{angle:main}. Suppose a
maximizing $S$ in one of the six orders had at most four Gale directions.
If there are fewer, subdivide the classes to give four nonempty groups.
On each group the two eigenvectors are multiples of one unit vector
$b_i$ supported there. Compress $S$ to these four vectors. Entry $ij$
has modulus at most $\norm{b_i}_1\norm{b_j}_1\le\sqrt{m_i m_j}$.
Raise the diagonal entries to $m_i$ and expand each compressed entry
into a constant block after dividing by $\sqrt{m_i m_j}$. By the
variational principle this is still a maximizer. Proposition~\ref{supportprop}
and equiangularity give a double top eigenvalue and unimodular entries.

For the balanced counts let $L_0$ be the lower endpoint supplied by the
third column of the spectral estimate table divided by $10^{12}$.
It exceeds $2n/3$ and twice the largest balanced count in all six cases.
At $L_0$ the left side of \eqref{detform} minus its right side is
greater than $.4,14,.85,.043,.70,.21$, respectively, by direct rational
substitution. It stays positive for $L\ge L_0$. Indeed after clearing
positive denominators the relevant factor is the cubic difference in
\eqref{cubic} for odd $n$, or $L^2-(n/2)L-2pq$ for even $n$ with
counts $p,p,q,q$. Its derivative is positive there, as is seen by
substituting $L_0$ in the first and second derivatives. Convexity as in
Corollary~\ref{balance} rules out all other counts at the same $L$.
This contradicts Proposition~\ref{det}. This rules out four or fewer Gale directions in each of the six orders.

\clearpage\part{Rigidity for large orders}\label{large}
\begin{theorem}[Computer-assisted]\label{Wmain}
Put $\alpha=(1+\sqrt3)/4$. For $n=d+2$, define $L_n$ as follows.
\[
\begin{array}{c|l|l}
 n\bmod4 & L_n & \text{Range proved here}\\ \hline
 0 & \alpha n & n\ge4\\[2pt]
 1 & \text{largest real root of \eqref{cubic}} & n\ge69\\[2pt]
 2 & (n+\sqrt{3n^2-8})/4 & n\ge78\\[2pt]
 3 & \text{largest real root of \eqref{cubic}} & n\ge63
\end{array}
\]
For odd $n$, take $q$ to be the integer nearest $n/4$, put $p=n-3q$, and use
\[
 (L-p)^2(L-2q)=3pq(L-p-q).
\]
In the indicated ranges we have $\boxed{\theta(d)=1/(L_n-1)}$.
Every optimizer is equiangular with a Gale dual consisting of four lines
whose multiplicities differ by at most one. The packing is unique up to unitary
equivalence, rephasing, permutation and complex conjugation.
\end{theorem}

\section{The deficit and the cost of two rows}

Fix any maximizer $S$ and let $U\in\C^{n\times2}$ have orthonormal columns
spanning its top two eigenspaces, counted with multiplicity. Use the notation
\[
 U^*e_i=\sqrt{2/n}\,r_i x_i,\qquad r_i\ge0,\quad \norm{x_i}=1,\qquad
 \nu_i=r_i^2/n.
\]
At a zero row choose $x_i$ arbitrarily. Write $\E$ for uniform averaging,
$\av$ for averaging with the probabilities $\nu_i$, and $\E_{\nu\nu}$ for
two independent samples. With $u_i$ the Bloch vector of $x_i$ we have
$\E r_i^2=1$ and $\av u=0$, since $\sum\nu_i x_ix_i^*=I/2$.
Put
\[
 M=\av uu^\top,\quad R=\norm{M-I/3}_F,\quad
 \eta^2=\E(1-r_i)^2,\quad t_{ij}=|x_i^*x_j|,\quad
 e_{ij}=t_{ij}-\Rea(\overline{S_{ij}}\,x_i^*x_j).
\]
The Delsarte majorant for the Bukh--Cox bound \cite{MMP} has error
\begin{align*}
 h&=1/\sqrt3,\qquad \gamma=\frac1{2h(1+h)^2},\\
 g(t)&=\gamma(1-t)(t-h)^2(t+1+2h)
      =\tfrac14-t+\frac{t^2}{h(1+h)}-\gamma t^4.
\end{align*}
Denote its average by $G_0=\E_{\nu\nu}g(t_{ij})$ and the average phase loss by
$E=\E_{\nu\nu} e_{ij}$. All terminating decimals used as bounds are exact.

\begin{lemma}\label{Wmoment}
In the ranges of Theorem~\ref{Wmain}, with $\delta=\alpha-\lambda/n$,
\begin{equation}\label{Wbudget}
 G_0+E+.087 R^2+1.34\eta^2\le\delta\le D/n^2.
\end{equation}
Use $(N,D)=(69,.480),(78,.578),(63,.434)$ for $n\equiv1,2,3\pmod4$,
respectively, where $N$ denotes the lower endpoint for $n$. Use $D=0$
for $4\mid n$.
\end{lemma}
\begin{proof}
Corollary~\ref{balance} gives $\lambda\ge L_n$. For $n\equiv2\pmod4$ use
$n(\alpha n-L_n)=2/(\sqrt3+\sqrt{3-8/n^2})$. For odd $n$ put $t=1/n$
and $\epsilon=n-4q=\pm1$. Substitute $L/n=\alpha-Dt^2$,
$p/n=(1+3\epsilon t)/4$, $q/n=(1-\epsilon t)/4$ into the homogeneous
cubic difference in \eqref{cubic}, divided by $n^3$. The result divided
by $t^2$ is
\[
 \frac{(\sqrt3-3)D}8+\frac{3(\sqrt3-1)}{32}
 +\frac{\sqrt3}2 D\epsilon t
 +\left(\frac{3\sqrt3-1}4D^2-\frac38D\right)t^2
 -D^2\epsilon t^3-D^3t^4.
\]
This is negative for $0<t\le1/N$ in each case, even bounding positive
terms at $1/N$ and discarding negative terms of positive degree. This
proves the upper bound on $\delta$. In particular $\lambda/n>.682$.

For the lower bound, put $P=UU^*$ and $D_r=\diag(r_i)$. Since
$\norm S_F^2\le n^2<3\lambda^2$, we have $S\succeq\lambda(2P-I)$.
The use of $D_rU$ in place of $U$ is important here. It gives precisely
the probabilities for which $\av u=0$. As in the weighted bound above,
\begin{align*}
 \E_{\nu\nu}(t_{ij}-e_{ij})
 &=\frac1{2n}\tr(U^*D_r S D_r U)\\
 &\ge\frac{\lambda}{n}\big[2(\E r_i^3)^2-\E r_i^4\big]\\
 &\ge\frac{\lambda}{n}\left[1+\E(1-r_i)^2\big(2-(1-r_i)^2\big)\right].
\end{align*}
The first inequality uses $\tr[(U^*D_r U)^2]\ge(\tr[U^*D_r U])^2/2
=(2\E r_i^3)^2/2$. The last uses
$2z^2\ge4z-2$. On the other hand
$\E_{\nu\nu}t_{ij}^2=1/2$ and $\E_{\nu\nu}t_{ij}^4=(1+\tr(M^2))/4$.
Thus $\E_{\nu\nu}(t_{ij}+g(t_{ij}))=\alpha-\gamma R^2/4$.

Since $\lambda\norm{Pe_i}\le\norm{Se_i}\le\sqrt n$, we have
$r_i^2\le 1/(2\cdot .682^2)<1.08$. The factor $2-(1-r_i)^2$ is at
least one. Comparison first gives
$(1-r_i)^2\le n\delta/.682\le .00742/.682$, so this factor times
$\lambda/n$ exceeds $1.34$. Also $\gamma/4>.087$.
\end{proof}

When $4\mid n$, every term in \eqref{Wbudget} vanishes. Distinct directions
then have overlap $h$ and Bloch inner product $-1/3$. Their Gram matrix
shows there are at most four. The zero mean requires exactly four with equal
counts. The phase loss vanishes, so $S$ is constant on the corresponding
blocks after rephasing, and $\lambda_1(S)=\lambda_2(S)$ by equality in the
trace bound with $r_i=1$. This proves the theorem in this case by
Proposition~\ref{det} and \eqref{gram}.

Henceforth $4\nmid n$. We record the bounds
\begin{equation}\label{Wsizes}
 n\ge63,\quad \delta\le .00011,\quad n\delta\le .00742,\quad
 R<.036,\quad .925<r_*\eqd1-\sqrt n\,\eta\le r_i,\quad r_i^2<1.08 .
\end{equation}
The eigenvalues of $M$ are within $\sqrt{2/3}\,R$ of $1/3$, by the
trace-zero condition.

\paragraph{Two rows.}
Write $G_i=\sum_a\nu_a g(t_{ia})$. Since all costs are nonnegative,
counting the two orientations of the pairs incident to $i,j$ gives
\begin{equation}\label{Wtwo}
 G_i+G_j\le\frac{nG_0}{2r_*^2}+\frac{1.08}n g(t_{ij}) \qquad(i\ne j).
\end{equation}
Indeed $G_0\ge2\min(\nu_i,\nu_j)(G_i+G_j)-2\nu_i\nu_jg(t_{ij})$.
If we omit $a=i,j$ in both row sums, only the first term on the right is
needed. This factor of two matters for an exceptional row.

\begin{lemma}\label{Wantipodal}
All $t_{ij}>.18$.
\end{lemma}
\begin{proof}
For $a,b\in[0,1]$ and $z=a^2+b^2-1$ the following inequality is rechecked in Section~\ref{Wcheck}.
\[
             g(a)+g(b)\ge .0095+.029 z-.23 z^2 .
\]
For $a=t_{i\ell}$, $b=t_{j\ell}$, we have $z=(u_i+u_j)\cdot u_\ell/2$,
so $\av z=0$ and $\av z^2\le(1/3+.817R)t_{ij}^2$.
Omitting $\ell=i,j$ removes probability at most $2.16/n$ with
$z=t_{ij}^2$. If $t_{ij}\le.18$, the remaining row sum is at least
\[
 .0095(1-2.16/n)-.029(2.16/n)t_{ij}^2-.23(1/3+.817R)t_{ij}^2>.0064.
\]
Its upper bound from \eqref{Wtwo} is at most $.00742/(2\cdot.925^2)<.00434$.
\end{proof}

\section{A pair of directions on the sphere}\label{Wpairs}

A small average of $g$ does not exclude two distinct directions arbitrarily
close to one another, since $g(1)=0$. To prepare for this case, suppose for
a moment that $U_+,U_-$ are critical points of a common function
$F(V)=\sum_j\omega_j t(V,V_j)$ on $\sph^2$. Suppose also that all the
overlaps with the $V_j$ are positive. Use coordinates
\[
 U_\pm=(c,\pm s,0),\qquad c=t(U_+,U_-)\in(0,1),\qquad s=\sqrt{1-c^2}.
\]
For a test point $V=(x,y,z)$ put $t=t(U_+,V)$, $u=t(U_-,V)$. The
two tangent directions $(-s,c,0)$ and $(s,c,0)$ give vanishing weighted
sums of $(-sx+cy)/t$ and $(sx+cy)/u$. Subtract and divide by $-2s$.
Since $t^2-u^2=sy$, we obtain
\begin{equation}\label{Wdivdiff}
 \sum_j\omega_j J(V_j)=0,\qquad
 J(V)=\frac{x}{2}\left(\frac1t+\frac1u\right)
       +\frac{c y^2}{2tu(t+u)} .
\end{equation}
This gives a test function whose average is known even when $c$ is very
close to one. We can now minorize the cost of the two rows by a quadratic
plus a multiple of this test function.

\begin{lemma}\label{Wpair}
Use the coefficients in the following table for $c$ in the given interval.
In the last four rows assume $t,u\ge.14$. Then
\begin{equation}\label{Wineq}
 g(t)+g(u)\ge b+a x+B(x^2-1/3)+C(y^2-1/3)-kJ(V).
\end{equation}
When $k=0$ omit the last term even at zero overlaps. The column $m$ is
used later.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{c r r r r r r}
\toprule
$c$ & $b$ & $a$ & $B$ & $C$ & $k$ & $m$\\
\midrule
$[.810,.855]$ & .00512 & $-.00577$ & .02665 & .01572 & 0 & .012\\
$[.855,.900]$ & .00640 & $-.00875$ & .02709 & .02118 & 0 & .012\\
$[.900,.935]$ & .00559 & $-.00508$ & .01559 & .01515 & 0 & .012\\
\midrule
$[.925,.955]$ & .00639 & .02402 & .01142 & .03484 & .02202 & .010\\
$[.955,.975]$ & .00633 & .03862 & .00452 & .04120 & .03170 & .008\\
$[.975,.990]$ & .00623 & .04861 & 0 & .04607 & .03847 & .0055\\
$[.990,1)$   & .00613 & .05223 & 0 & .04965 & .04185 & .0025\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
To find the coefficients, one can maximize $b$ with a small penalty
for large coefficients, imposing \eqref{Wineq} on a grid. This is a linear
program. The proof only uses the resulting rational coefficients.
For verification over the entire sphere, set
\[
 P=\frac{t+u}2,\quad f=\frac{1-c}2,\quad v=\frac{(t-u)^2}{4f}.
\]
Then
\[
 x=\frac{2P^2+(1-c)v-1}c,\quad y^2=\frac{8P^2v}{1+c},\qquad
 0\le v\le 1-\frac{2P^2}{1+c},\quad 4P^2\ge1-c^2.
\]
For the bounds, take unit lifts $a_+,a_-,z$ of $U_+,U_-,V$,
choosing $a_+^*a_-=c$. The Gram determinant of the three lifts gives
$t^2+u^2-2ctu\le1-c^2$. Dividing by $1-c^2$ gives
$2P^2/(1+c)+v\le1$. Also, in an orthonormal basis starting at $z$,
$\sqrt{1-c^2}=|\det[a_+,a_-]|\le t+u$.

For $k>0$ we have $P\ge.14$ and
\[
 J=\frac{P}{P^2-fv}\left(\frac{2P^2-1}c+
                        \frac{1+c^2}{c(1+c)}v\right).
\]
Its derivative in $v$ has the sign of $4P^2-(1-c^2)$, and its second
derivative is nonnegative as long as $P^2-fv>0$. In $g(t)+g(u)+kJ$
we may therefore replace $J$ by its tangent at zero,
\begin{equation}\label{Wtangent}
 J_0=\frac{2P^2-1}{cP}+
 \left(\frac{1+c^2}{c(1+c)}+\frac{f(2P^2-1)}{cP^2}\right)\frac{v}{P}.
\end{equation}
The sum of the two errors is
\[
 \tfrac12-2P+\frac{2(P^2+fv)}{h(1+h)}
 -2\gamma(P^4+6fP^2v+f^2v^2).
\]
After the tangent substitution and subtraction of the quadratic in
\eqref{Wineq}, we have a polynomial concave in $v$, since $B\ge0$.
It suffices to test both endpoints of the enlarged interval for $v$.
Section~\ref{Wcheck} verifies both polynomial inequalities in $c,P$ for
each row.
\end{proof}

\begin{lemma}\label{Wmiddle}
No $t_{ij}$ belongs to $[.81,.935]$. For $t_{ij}\ge.81$ and $i\ne j$,
$G_i+G_j<.00455$.
\end{lemma}
\begin{proof}
The bound $g(t)\le .012$ on $[.81,1]$ and \eqref{Wtwo} give
\[
 G_i+G_j\le\frac{.00742}{2\cdot.925^2}+\frac{1.08\cdot.012}{63}
                  -\frac{.087n}{2}R^2<.00455-\frac{.087n}{2}R^2.
\]
If $t_{ij}\in[.81,.935]$, apply the first three rows of Lemma~\ref{Wpair}
to $U_\pm=u_i,u_j$ and average over $\nu$. The linear term vanishes.
For $Q=\diag(B,C,0)-(B+C)I/3$ in these coordinates,
$\norm Q_F^2=B^2+C^2-(B+C)^2/3$. Thus
\[
 .00512\le b\le G_i+G_j+\norm Q_F R
 <.00455+\frac{.023^2}{2\cdot .087 n}<.00512,
\]
where $\norm Q_F<.023$ in the first three rows.
\end{proof}

\section{Locating the critical points}

The current basis gives $\av u=0$. To get critical points of one function
we need a different basis. We retained the phase loss $E$ precisely because
it controls the size of this change.

\begin{lemma}\label{Wchange}
There is a positive definite $W=I+w\,l\cdot\sigma$ with $l\in\sph^2$
and $0\le w<.04$ such that $SU=\lambda U$ and
\[
 S_{ij}=\ph(x_i^*W x_j),\qquad \ph(z)=z/|z|.
\]
All the indicated inner products are nonzero. Moreover,
\begin{equation}\label{Wboundw}
 w\le\frac{\sqrt{2E}}{.224}
 \sqrt{.578(.578+w)^2+2.76\,\sqrt{G_0}/.224}.
\end{equation}
\end{lemma}
\begin{proof}
By min--max the convex set of $U^*T U-\lambda I$ for $T\in\K_n$
misses the open positive definite cone. Separation gives $W\succeq0$ of
trace two with $\tr(WU^*T U)\le2\lambda$ throughout. Equality holds at
$S$, since $U^*SU\succeq\lambda I$. Maximizing entry by entry gives the
phase formula wherever $x_i^*W x_j\ne0$.

Write $W$ as above with $w\in[0,1]$. To estimate $w$, set
$z=x_i^*x_j$, $b'=x_i^*W x_j$, and $Z=l\cdot(u_i\times u_j)/2$.
Multiplication of the Bloch matrices gives
$|\Ima(\bar z b')|=w|Z|$. Thus, even at $b'=0$,
\[
 w|Z|\le(t_{ij}+w)\sqrt{2t_{ij} e_{ij}},\qquad
 |Z|\le t_{ij}\sqrt{1-t_{ij}^2}.
\]
Put $A^2=\E_{\nu\nu}Z^2$. Taking $l$ as the last coordinate vector
shows $A^2$ is half the determinant of $M$ compressed to $l^\perp$. Hence
\[
 A^2\ge \tfrac12(1/9-.273 R-R^2/2)>.224^2 .
\]
Here the trace of the compression of $M-I/3$ is at least $-.817R$ and its
determinant is at least $-R^2/2$. Multiply the bound on $w|Z|$ by $|Z|$,
average, and use Cauchy--Schwarz to get
\[
 w A^2\le\sqrt{2E}\sqrt{\E_{\nu\nu}Z^2 t_{ij}(t_{ij}+w)^2}.
\]
With $t=t_{ij}$,
\[
 |Z|\,\big|t(t+w)^2-h(h+w)^2\big|
 \le 1.352(1.913+3.156w+w^2)\sqrt{g(t)}.
\]
Indeed, cancel $|t-h|$ and use
$t\sqrt{(1+t)/(\gamma(t+1+2h))}<1.352$. A second Cauchy--Schwarz
bounds the expectation by
$A^2 h(h+w)^2+1.352(1.913+3.156w+w^2)A\sqrt{G_0}$.
Using $A>.224$, $E,G_0\le.00011$ and $h<.578$, the resulting upper
bound on $w$ is less than $.04$ at $w=.04$ on the right. The square of this upper bound is a quadratic with positive
coefficients, so the bound divided by $w$ decreases for $w>0$. This proves $w<.04$, whence \eqref{Wboundw}.

Now $W\succ0$ forces $U^*SU=\lambda I$ by equality in the separation
argument. Also $|b'|\ge t_{ij}-w>.14$ by Lemma~\ref{Wantipodal}.
\end{proof}

\subsection{Changing coordinates on the Bloch sphere}
Let $T=\operatorname{arctanh} w<.04003$ and for $0\le\tau\le T$ set
\[
  d_\tau(u)=\cosh\tau+\sinh\tau\,l\cdot u,\qquad
  u(\tau)=\frac{u+[(\cosh\tau-1)l\cdot u+\sinh\tau]l}{d_\tau(u)}.
\]
This is the action on Bloch vectors of the linear map
$\exp(\tau\,l\cdot\sigma/2)$ on lifts, followed by normalization. This
follows by diagonalizing $l\cdot\sigma$. At time $T$ the linear map is
proportional to $W^{1/2}$. Write
\[
 v_i=u_i(T),\qquad b_i=\sqrt{1+w\,l\cdot u_i},\qquad
 \omega_i=\nu_i b_i/r_i.
\]
If $t(\tau)=t(u_i(\tau),u_j(\tau))$, differentiation gives
\begin{equation}\label{Wspeed}
 \dot u=l-(l\cdot u)u,\qquad
 \dot t=(1-t^2)\frac{l\cdot(u_i(\tau)+u_j(\tau))}{2t},\qquad
 |\dot t|\le1-t^2.
\end{equation}
In the first equation $u$ is evaluated at time $\tau$. Integration yields
\begin{equation}\label{Wshift}
 \frac{t_{ij}-w}{1-wt_{ij}}\le t(T)\le\frac{t_{ij}+w}{1+wt_{ij}}.
\end{equation}
Thus all moving overlaps stay above $.14$, and $t_{ij}>.935$ implies
$t(T)>.925$.

\begin{lemma}\label{Wcrit}
Each $v_i$ is a critical point of $F(V)=\sum_j\omega_j t(V,v_j)$.
\end{lemma}
\begin{proof}
Let $z_i=W^{1/2}x_i/b_i$. By Lemma~\ref{Wchange} and the adjoint of
$SU=\lambda U$,
\[
 \sum_j r_j b_j z_j\overline{\ph(z_i^*z_j)}
                         =\lambda r_i b_i z_i .
\]
The real gradient of $\sum_j r_j b_j|z^*z_j|$ at $z=z_i$ is therefore
radial. Restriction to the unit sphere and passage to the Bloch sphere
give the claim, since $r_j b_j=n\omega_j$.
\end{proof}

\section{Ruling out a split}\label{Wsplit}

Suppose $.935<t_{ij}<1$. The transformed pair $v_i,v_j$ has overlap
$c\in(.925,1)$, since the change of basis is invertible. Use the last
four rows of Lemma~\ref{Wpair} in the coordinate system for this pair. Write
\[
 H(V)=b+a x+V^\top QV,\qquad Q=\diag(B,C,0)-(B+C)I/3.
\]
By Lemma~\ref{Wcrit} and \eqref{Wdivdiff}, the weighted sum of $J$ vanishes.
Averaging \eqref{Wineq} gives
\begin{equation}\label{Wsand}
 \sum_\ell\omega_\ell H(v_\ell)\ \le\
 \sum_\ell\omega_\ell\big[g(t(v_i,v_\ell))+g(t(v_j,v_\ell))\big].
\end{equation}
The left side is controlled by moments and the right side by the two
original rows. We estimate both costs of changing coordinates.

\begin{lemma}\label{Wquad}
The left side of \eqref{Wsand} is at least
\[
 b-\norm Q_F R-A_w w-A_\eta\eta,\qquad
 A_w=.89a+.56C+.0002,\quad A_\eta=.66a+.68C+.007 .
\]
\end{lemma}
\begin{proof}
For $U=u(\tau)$ and $d=d_\tau(u)$ put
\[
 m_0=\av\sqrt d,\qquad m_1=\av\sqrt d\,U,\qquad
 M_\tau=\av\sqrt d\,UU^\top .
\]
Here $\sqrt d<1.021$ and $m_0\le\sqrt{\cosh\tau}<1.001$. From
$(\sqrt d)'=\sqrt d\,l\cdot U/2$, $\norm{\dot U}\le1$ and
$\norm{(UU^\top)'}_{\op}=\norm{\dot U}$, it follows that
$\norm{\dot M_\tau}_{\op}\le1.54$. In view of \eqref{Wsizes}, the
eigenvalues of $M_\tau$ throughout the interval lie in $[.24,.425]$. Moreover
\[
 \dot m_1=(m_0 I-M_\tau/2)l,\qquad
 \norm{\dot m_1}\le.881,\qquad \norm{m_1}<.036
\]
because $m_1(0)=0$. The quadratic term has derivative
\[
 \frac{d}{d\tau}\av\sqrt d\,U^\top Q U
 =2m_1^\top Ql-\tfrac32\av\sqrt d\,(l\cdot U)(U^\top Q U).
\]
Since $0\le B\le C$, $\norm Q_{\op}\le2C/3$. The range of $U^\top Q U$
has length $C$ and midpoint of magnitude at most $C/6$. Subtracting that
midpoint and using Cauchy--Schwarz bounds the absolute derivative by
\[
 C\left(\tfrac43\cdot.036+\tfrac32
       \left(\tfrac12\sqrt{1.001\cdot.425}+.036/6\right)\right)<.55 C.
\]
Also $|\dot m_0|\le .018$. Initially $\av H(u)\ge b-\norm Q_F R$.
Integrate these bounds and multiply by $\sqrt{\operatorname{sech}T}$
to change $\sqrt d$ to $b_\ell$ at time $T$. Since $T\le1.001w$,
$1-\sqrt{\operatorname{sech}T}\le .26w^2$, and $b\le.0064$, the cost
is at most $A_w w$.

Finally $\av(1/r_\ell-1)^2=\eta^2$. By Cauchy--Schwarz, changing
$b_\ell$ to $b_\ell/r_\ell$ costs at most $\eta$ times the $L^2(\nu)$
norm of $b_\ell H(v_\ell)$. For the linear term use
$\av b_\ell^2 x^2\le1.021\cdot.425<.66^2$ and for the other terms use
$b_\ell\le\sqrt{1.04}$. This gives $A_\eta\eta$.
\end{proof}

\begin{lemma}\label{Wmove}
The right side of \eqref{Wsand} is at most
\[
           \frac{\sqrt{1+w}}{r_*}\left(\sqrt{G_i+G_j}+.75w\right)^2.
\]
\end{lemma}
\begin{proof}
Use a signed square root $f(t)=(t-h)\sqrt{\gamma(1-t)(t+1+2h)}$ of
$g$. Section~\ref{Wcheck} verifies
\begin{equation}\label{Wderivative}
       (1-t^2)^2 f'(t)^2\le .27(1-t^2)+1.9 |f(t)|\qquad(0\le t<1).
\end{equation}
Form the two functions of $\ell$ given by $f$ of the moving overlaps
of $u_\ell(\tau)$ with $u_i(\tau)$ and $u_j(\tau)$. Denote the pair by
$Z(\tau)\in L^2(\nu)\oplus L^2(\nu)$. At overlap one the term is
identically zero. Initially $\norm{Z(0)}=\sqrt{G_i+G_j}<.0675$ by
Lemma~\ref{Wmiddle}. The sum of the two initial averages of $1-t^2$
is one, and \eqref{Wspeed} allows this sum to grow by a factor at most
$e^{2T}<1.084$. Hence by \eqref{Wderivative} and Cauchy--Schwarz,
\[
       \norm{\dot Z}^2\le .27\cdot1.084+1.9\sqrt2\,\norm Z .
\]
The speed cannot reach $.749$, since at a first such time
$\norm Z\le .0675+.749\cdot.04003$ makes the right side less than
$.749^2$. Therefore $\norm{Z(T)}\le\norm{Z(0)}+.75w$. Since
$\omega_\ell/\nu_\ell\le\sqrt{1+w}/r_*$, the result follows.
\end{proof}

\subsection{Combining the estimates}
The last column of the table satisfies $g(t_{ij})\le m$. Indeed, if the
lower endpoint of the interval for $c$ is $c_0$, then by \eqref{Wshift}
\[
 t_{ij}\ge\max\left(.935,\frac{c_0-.04}{1-.04 c_0}\right).
\]
The polynomial bound on this interval is included in the verification.
Set
\[
 d_0=D/n^2,\quad Z_0=d_0-E-1.34\eta^2,\quad
 z_0=\frac{n Z_0}{2r_*^2}+\frac{1.08m}{n}.
\]
Equations \eqref{Wbudget} and \eqref{Wtwo} give
$G_i+G_j\le z_0-.087nR^2/(2r_*^2)$. Combining the last two lemmas with
\eqref{Wsand} therefore requires
\begin{equation}\label{Wtest}
 b\le
 \frac{\sqrt{1+w}}{r_*}(\sqrt{z_0}+.75w)^2+
 \frac{\norm Q_F^2}{2\cdot .087 n}+A_w w+A_\eta\eta.
\end{equation}
Indeed, keep the negative $R^2$ term outside the square root after
expanding, and use
$\norm Q_F R-.087nR^2/2\le\norm Q_F^2/(2\cdot.087n)$.

To check \eqref{Wtest}, parameterize $E=X^2d_0$ and $\eta=Y\sqrt{d_0/1.34}$ with $X,Y\ge0$
and $X^2+Y^2\le1$. Starting with $w_0=.04$ use \eqref{Wboundw} twice,
\[
 w_{j+1}=\min\left\{w_j,\ 
 \frac{\sqrt{2E}}{.224}\sqrt{.578(.578+w_j)^2+
                   2.76\sqrt{Z_0}/.224}\right\}.
\]
The result $w_2$ still bounds $w$ since $G_0\le Z_0$.
For fixed $X,Y,D$ the resulting upper bound in \eqref{Wtest} decreases
with $n$, as $nZ_0$ decreases and $r_*$ increases. Testing $n=N$ suffices.
For each of the three $(N,D)$ and each of the four coefficient rows,
the rational check in Section~\ref{Wcheck} gives strict inequality in the
opposite direction throughout the quarter disk. This excludes the assumed
split and proves
\begin{equation}\label{Wgap}
                \boxed{\quad t_{ij}=1\quad\text{or}\quad t_{ij}<.81.\quad}
\end{equation}

\section{Counting the directions}

\begin{proof}[Conclusion of the proof of Theorem~\ref{Wmain}]
For $t\le.81$ we have $g(t)\ge .1(t^2-1/3)^2$, by evaluating the
decreasing ratio $\gamma(1-t)(t+1+2h)/(t+h)^2$ at $.81$.
For any index $i$, let $p_i$ be the $\nu$-mass of its projective direction.
By \eqref{Wgap},
\[
 \frac19-\frac{.817}4 R
 \le\frac1{36}+\frac14u_i^\top M u_i
 =\sum_j\nu_j(t_{ij}^2-1/3)^2
 \le \frac49 p_i+10G_i .
\]
If there were five distinct directions, choose one index from each.
Their masses sum to at most one, and the sum of the five $G_i$ is at
most $nG_0/.925^2$. Consequently
\[
 \frac19\le1.022R+\frac{10nG_0}{.925^2}
 \le 1.022R+\frac{10}{.925^2}(.00742-.087\cdot63 R^2)<.092,
\]
a contradiction by maximizing the quadratic. Also $M$ is positive
definite and $\av u=0$, so the support contains at least four points.

After rephasing, all the $x_i$ in each of the four groups agree.
Lemma~\ref{Wchange} now gives a unimodular constant on every block of
$S$ and a double largest eigenvalue. Corollary~\ref{balance} forces
$\lambda=L_n$ and balanced multiplicities. The spectral reduction
\eqref{gram} gives the desired coherence. Every optimal packing produces
a maximizing $S$ since $1+1/\theta(d)=\lambda$. Its Gram matrix has
nullity exactly two because $3\lambda^2>n^2$. Proposition~\ref{det}
gives the asserted uniqueness.
\end{proof}

\section{Reproducing the finite checks}\label{Wcheck}

Run \texttt{python3 check\_gale.py} with Python 3.10 or later. It uses
only the standard library. The following describes all the domains and
the rounding conventions.

\paragraph{Polynomial inequalities.}
The script uses rational arithmetic. On a rectangle it evaluates each
polynomial on an equally spaced tensor grid and inverts the two Bernstein
evaluation matrices over $\mathbb Q$. The degrees specified below ensure
exact interpolation. The Bernstein basis is nonnegative and sums to one.
Thus nonnegative coefficients certify the box. Otherwise the code
subdivides at a midpoint using the de Casteljau algorithm. A depth limit
causes a failed check if the box is still unresolved.

Use
\[
 g_-(t)=.25-t+1.098076t^2-.348077t^4,\qquad
 g_+(t)=.25-t+1.098077t^2-.348076t^4,
\]
which enclose $g$ by direct comparison of coefficients. In
Lemma~\ref{Wantipodal} use $g_-$ on the unit square with degrees $(4,4)$.
For the upper bounds $.012$ and $m$ use $g_+$ on the intervals specified
in the text, with degree four.

For Lemma~\ref{Wpair} replace both errors by $g_-$ and use the tangent
\eqref{Wtangent} when $k>0$. At each of $v=0,1-2P^2/(1+c)$ multiply
the difference between the two sides by $c^2(1+c)^2$, and also by $P^3$
if $k>0$. The resulting polynomial has degree at most six in $c$ and
seven in $P$. Take $c$ in the stated closed interval, including $1$ for
the last test, and $P\in[0,1]$ for $k=0$, $P\in[.14,1]$ otherwise.
A box is omitted only if $2P_{\min}^2>1+c_{\max}$.

For \eqref{Wderivative}, set $h_0=.57735$ and define
\[
 U(t)=.348077(1+t)^2\big((1+h_0)^2-2h_0 t-2t^2\big)^2
              -.27(1+t)(t+1+2h_0)+.00001.
\]
After subtracting $.27(1-t^2)$ and multiplying by $(t+1+2h)/(1-t)$,
the left side of \eqref{Wderivative} is bounded above by $U(t)$.
Indeed $0<h-h_0<3\cdot10^{-7}$, the absolute value of the expression
being squared is at most $2.49$, and its derivative in $h$ has magnitude
at most $3.16$. These bounds justify the added $.00001$.
The code verifies $U\le0$ on $[.5761,1]$ and
\[
 3.61\cdot .348076\big((t-h_0)^2-.000001\big)(t+1+2h_0)^3
                  -(1-t)U(t)^2\ge0
\]
on $[0,.5761]$, with degrees six and thirteen. The latter suffices by
squaring when $U(t)>0$.

\paragraph{Final bounds.}
On a box in $[0,1]^2$ with coordinates $X,Y$, boxes wholly outside the
quarter disk are dropped. Use the two lower endpoints in $Z_0$, the upper
endpoints in $\sqrt E$ and $\eta$, and the upper endpoint of $Y$ to
lower bound $r_*$. These choices increase the bound in \eqref{Wtest}.
The two substitutions for $w$ preserve upper bounds, as does each square
root, rounded upward using integer square root with denominator $10^{15}$.
The script bisects alternating coordinates until each box is certified or
the depth limit is reached. The printed counts refer to terminal boxes,
including discarded boxes. The proof uses no accuracy assumptions about
floating-point arithmetic.

\clearpage\part{Counting directions in twenty-nine finite cases}\label{count}
\begin{theorem}[Computer-assisted]\label{Emain}
Let $\theta(d)$ be the smallest coherence of $n=d+2$ unit vectors in $\C^d$.
Together with Part~\ref{large}, the calculation below gives
\[
 \boxed{\ \theta(d)=1/(L_n-1)\quad
   \text{for }d\ge29\text{ and for }d=25.\ }
\]
Here $L_n=(1+\sqrt3)n/4$ when $4\mid n$, and
$L_n=(n+\sqrt{3n^2-8})/4$ when $n\equiv 2\pmod4$.
For odd $n$, let $q$ be the nearest integer to $n/4$ and put $p=n-3q$.
Then $L_n$ is the largest real root of
\[
              (L-p)^2(L-2q)=3pq(L-p-q).
\]
In these cases every optimal packing is equiangular, and its Gale dual has
four directions with balanced multiplicities. Uniqueness is up to unitary
equivalence, column phases, permutation and complex conjugation.
\end{theorem}

The proof adds the following 29 cases to Part~\ref{large}.
\begin{center}
\begin{tabular}{cllr}
\toprule
$n\bmod 4$ & new values of $n$ & new values of $d$ & count\\
\midrule
3 & $27,31,\ldots,59$ & $25,29,\ldots,57$ &9\\
1 & $33,37,\ldots,65$ & $31,35,\ldots,63$ &9\\
2 & $34,38,\ldots,74$ & $32,36,\ldots,72$ &11\\
\bottomrule
\end{tabular}
\end{center}
This is a computer-assisted argument with reproducible source code. The
optimality in these 29 cases has not been independently reviewed, and it
is not among the statements formally verified in Section~\ref{lean}. Sections~\ref{Estar} and~\ref{Esingles} give the
counting argument. Sections~\ref{Ephase} and~\ref{Elower} supply the
geometric estimates it uses. Section~\ref{Erefinements} sharpens these
estimates, in particular for dimension $32$.

\section{The row parameters}
Fix a new value of $n$ from the table. We use the reduction and the
four-block calculation in Section~\ref{four}. Thus $S$ maximizes
the second largest eigenvalue $\lambda$ over Hermitian matrices with
diagonal one and entries of modulus at most one. We have $\lambda\ge L_n$.
It suffices to prove that the top eigenvalue is double and that $S$ is,
up to diagonal unitary conjugation, a unimodular phase matrix constant on
four groups of rows and columns. Indeed, Proposition~\ref{det} and Corollary~\ref{balance} then give the value, balanced counts and uniqueness, and
$(L_nI-S)/(L_n-1)$ is the packing Gram matrix.

Let $U$ have two orthonormal columns for the two largest eigenvalues.
Write
\[
 U^*e_i=\sqrt{2/n}\,r_i x_i,\qquad \norm{x_i}=1,\quad
 \nu_i=r_i^2/n,\qquad x_ix_i^*=(I+u_i\cdot\sigma)/2 ,
\]
where $\sigma$ are the Pauli matrices and $u_i\in\sph^2$. For the moment
$x_i$ can be arbitrary if $r_i=0$. Then $\sum\nu_i=1$, $\av u=0$ and
\[
 M=\av uu^\top,\qquad R=\norm{M-I/3}_F,\qquad
 \eta^2=n^{-1}\sum_i(1-r_i)^2,\qquad
 t_{ij}=|x_i^*x_j|=\sqrt{(1+u_i\cdot u_j)/2}.
\]
The eigenvalues of $M$ differ from $1/3$ by at most $.817R$ by the
trace condition. Put
\begin{align*}
 h&=1/\sqrt3,\qquad \gamma=1/(2h(1+h)^2),\qquad \alpha=(1+\sqrt3)/4,\\
 g(t)&=\gamma(1-t)(t-h)^2(t+1+2h)
      =\tfrac14-t+\tfrac34t^2+\gamma t^2(1-t^2),\\
 e_{ij}&=t_{ij}-\Rea(\overline{S_{ij}}\, x_i^*x_j),\qquad
 E=\E_{\nu\nu} e_{ij},\quad G_i=\sum_j\nu_jg(t_{ij}),\quad
 G_0=\sum_i\nu_iG_i .
\end{align*}
In each case the checker gives a rational $\dd$ with
$\alpha-L_n/n<\dd$, $n\dd<.018$ and $\alpha-\dd>.682$. For odd $n$ it
checks negativity of the cubic difference at $n(\alpha-\dd)$.
The proof of Lemma~\ref{Wmoment} gives
\begin{equation}\label{Ebudget}
       G_0\le G\coloneqq\dd-E-.087R^2-1.34\eta^2,\qquad r_i^2<1.08 .
\end{equation}
To see that the constants still apply, the projection estimate there gives
$r_i^2\le1/(2\cdot.682^2)$, and the initial coefficient on $(1-r_i)^2$
is $(\lambda/n)(2-(1-r_i)^2)\ge .682$. Hence $(1-r_i)^2\le .018/.682$.
Substituting this back gives a coefficient greater than $1.34$.
In particular all rows are nonzero and $M$ is positive definite.

We also use the separation argument of Lemma~\ref{Wchange}
(the lemma giving the phase formula). It yields
$W=I+w\,l\cdot\sigma$, $\norm l=1$, $0\le w\le1$, such that
$S_{ij}=\ph(x_i^*Wx_j)$ whenever the argument is nonzero.
Indeed $U^*T U-\lambda I$ for feasible $T$ misses the open positive
definite cone by min--max. A separating positive semidefinite matrix of
trace two gives $W$, and equality at $S$ gives the phase formula by
entrywise maximization. Once $w<1$, equality also forces $SU=\lambda U$.

\section{Counting the error incident to a direction}\label{Estar}
Group identical $u_i$ and denote the mass of a group by $p_i=\sum_{j:u_j=u_i}\nu_j$.
The subscript on $G_i$ can refer to a group, since it is constant on the
group. Sums in this section and the next run over groups. Write $g_{ij}=g(t_{ij})$,
and set
\[
 Z(t)=(t^2-1/3)^2,\quad
 \rho(t)=\frac{\gamma(1-t)(t+1+2h)}{(t+h)^2},\quad
 P(s)=\tfrac19-.205R-\tfrac49s.
\]
The function $\rho$ is decreasing and $g=\rho Z$. The first and second
moments give
\begin{equation}\label{Emoment}
 \sum_j p_j Z(t_{ij})=\tfrac1{36}+\tfrac14u_i^\top M u_i,\qquad
 \sum_{j\ne i}p_j Z(t_{ij})\ge P(p_i).
\end{equation}
For a group of size $m$, the reverse triangle inequality on the vector of
its $r_i$ gives
\begin{equation}\label{Emass}
  \big|\sqrt{p_i}-\sqrt{m/n}\big|\le\eta.
\end{equation}
The sum of the squares of the left sides over disjoint groups is at most
$\eta^2$.

Suppose there are at least five groups and choose a smallest one by mass.
Write $p=p_i\le1/5$, $H=G/(2p)$. Counting both orientations of every
pair involving $i$ gives the identity
\begin{equation}\label{Estarid}
 G_0=2pG_i+\sum_{j\ne i}p_j(G_j-pg_{ij}).
\end{equation}
In particular $G_i\le H$. For any two distinct groups of masses at least
$m$, double counting also gives
\begin{equation}\label{Eboth}
                 G_i+G_j\le G/(2m)+m g_{ij}.
\end{equation}
Indeed $G_0/2\ge m(G_i+G_j)-m^2g_{ij}$ since
$(p_i-m)(p_j-m)\ge0$.

\begin{lemma}[Choosing a neighbor]\label{Eneighbor}
Fix an overlap cutoff $c_0>h$ and put $\rho=\rho(c_0)$.
Suppose $B=\rho P(p)-H>0$. There is a $j\ne i$ with $c=t_{ij}>c_0$
such that for every $K\ge1$,
\begin{equation}\label{Estarub}
 G_i+K G_j\le H+Kp g(c)+
 \left(\sqrt{2Kp(\rho Z(c)-g(c))}-\sqrt B\right)_+^2 .
\end{equation}
For $K=1$ we can drop the last term.
\end{lemma}
\begin{proof}
Put $x=H-G_i\ge0$. The sum over $j\ne i$ of $p_j(\rho Z(t_{ij})-g_{ij})$
is at least $B+x$. By \eqref{Estarid}, the corresponding weighted sum
of $G_j-pg_{ij}$ is at most $2px$. Restrict to the positive denominators.
Some $j$ in this set satisfies
\[
 G_j-pg_{ij}\le 2px\,\frac{\rho Z(c)-g(c)}{B+x}.
\]
Such a $j$ has $c>c_0$ by monotonicity. For $A\ge0$ the maximum of
$-x+Ax/(B+x)$ over $x\ge0$ is $(\sqrt A-\sqrt B)_+^2$.
This proves \eqref{Estarub}. Use \eqref{Eboth} for $K=1$.
\end{proof}

The right side of \eqref{Estarub} is convex in $p$ on any admissible
interval. In fact $(\sqrt A-\sqrt B)_+^2$ is jointly convex and decreasing
in $B$, as is seen from
$\sup_{0\le t<1}(tA-tB/(1-t))$. Here $A$ is linear and $B$ concave.
Thus it suffices to check $B>0$ and the upper bound at the two endpoints.
This is the test called \texttt{cover}. It uses the two possible ranges
\[
 \left[(1/\sqrt n-\eta)^2,\ \min\{1.08/n,(1/\sqrt n+\eta)^2\}\right],
 \qquad \left[(\sqrt{2/n}-\eta)^2,\ 1/5\right]
\]
for the smallest mass. We will compare the upper bounds with certified
lower bounds for $G_i+K G_j$ in Section~\ref{Elower}.

\section{When a direction occurs once}\label{Esingles}
A group of one row will be called a singleton. Denote the endpoints of
the first interval above by $p,q$, and put $m=(\sqrt{2/n}-\eta)^2$.
We have $q<m$. If the first interval cannot be excluded directly, we
use the following alternatives.

\subsection{At least two singletons}
Choose two singletons $i,j$ and order them so that
\[
 x=G_i-p_j v\le G_j-p_i v,\qquad v=g_{ij},\quad z=Z(t_{ij}).
\]
These are their row costs after removing the mutual edge.
Counting that edge and the edges from both singletons to the rest gives
$G\ge 2p^2v+4px$. More importantly, removing $j$ from the sum in
\eqref{Estarid} gives
\[
 \sum_{k\ne i,j}p_k(G_k-p_i g_{ik})\le G-2p^2v-3px.
\]
The third copy of $px$ comes from the other singleton's remaining row cost.

For $\rho=\rho(c_0)$ put $A=\rho(1/9-.205R-q(4/9+z))$ and $S_0=G-2p^2v$.
When $A>x$, the weighted sum over $k\ne i,j$ of $\rho Z(t_{ik})-g_{ik}$
is at least $A-x$. Applying the same selection argument gives some
$k\ne i,j$ with $c=t_{ik}>c_0$ and
\begin{equation}\label{Emulti}
 G_i+K G_k\le q(v+K g(c))+x+K(\rho Z(c)-g(c))\,\frac{S_0-3px}{A-x}.
\end{equation}
This test is \texttt{multi}. For $D=K(\rho Z(c)-g(c))$, the $x$-dependent
part can be written
\[
 x+3pD-\frac{D(3pA-S_0)}{A-x}.
\]
Its derivative is $1-D(3pA-S_0)/(A-x)^2$. We use the endpoint in the
monotone cases, or the upper bound $A+3pD-2\sqrt{D(3pA-S_0)}$ when
$3pA-S_0\ge0$. Direct interval evaluation also suffices.

\subsection{One singleton and at least five repeated groups}
Suppose the singleton has mass $s\in[p,q]$. First use the lower bounds
for $K=1$ and \eqref{Eboth} with $m$ to exclude overlaps above a cutoff
$c_0$ between distinct repeated groups. Put $\rho=\rho(c_0)$.
For each repeated group of mass $a$, ignoring the singleton in
\eqref{Emoment} now gives
\[
             G/(2a)\ge G_i\ge \rho(P(a)-4q/9).
\]
The checker contradicts this on $m\le a\le r=.14$ by checking the endpoints
after multiplication by $a$. For five groups of mass above $r$, the sum of
their $G_i$ is at most $G/r$. For the cost of ignoring the singleton,
\eqref{Emoment} applied at the singleton gives
$\sum_{i=1}^5 Z(t_{i,\mathrm{sing}})\le(1/9+.205R)/r$. Consequently
\[
 G/r\ge \rho\left[5(1/9-.205R)-4(1-p)/9
                         -q(1/9+.205R)/r\right].
\]
The check called \texttt{repeated} requires the opposite strict inequality.

\subsection{One singleton and four repeated groups}
Set $V=1/3+.817R$. A group of mass $a$ in direction $u$ has
$u^\top Mu\ge a+a^2/(1-a)$ by zero mean and Cauchy--Schwarz on the
remaining groups. Therefore
\[
 a\le a_*=\frac V{1+V},\qquad
 N_*=\left\lfloor n(\sqrt{a_*}+\eta)^2\right\rfloor
\]
bounds the number of rows in any group. If $4N_*<n-1$ we are done.
Otherwise each repeated group has mass at least
$M_*=(\sqrt{\max(2,n-1-3N_*)/n}-\eta)^2$.
At least one has $\lceil(n-1)/4\rceil$ or more rows, so its contribution
to $\eta^2$ is at least
\[
 \ell^2=\left(\sqrt{\lceil(n-1)/4\rceil/n}-\sqrt{a_*}\right)_+^2.
\]
If $\ell>\eta$ we are done. Otherwise replace $p$ by the stronger lower
bound $(1/\sqrt n-\sqrt{\eta^2-\ell^2})^2$.

Let $i$ be the singleton and choose the repeated group $j$ of largest
overlap $c$ with $i$. Write $u=2c^2-1$. Counting the edges incident to
these two groups gives
\begin{equation}\label{Esingle}
 G_i+K G_j\le \max\{G/(2p),KG/(2M_*)\}+Kqg(c),\qquad
 2pM_*g(c)\le G.
\end{equation}
Indeed $p_iG_i+p_j(G_j-p_i g(c))\le G/2$. When $u>0$ we also have
\begin{align*}
 M_*+p u^2+\frac{(M_*+pu)^2}{1-M_*-p}&\le V,\\
 (1-p(1+1/V))(1-M_*(1+1/V))&\ge pM_*(1+u/V)^2.
\end{align*}
The first follows by testing in direction $u_j$ and applying
Cauchy--Schwarz to the remaining points. For the second, the second moment
matrix of $(1,u_k/\sqrt V)$ is bounded above by $I_4$. Keep just
the two terms of weights $p,M_*$ and take the determinant of $I_2$
minus the Gram matrix of the two weighted vectors.

Two ways to stop testing successively smaller overlaps are useful.
If $c\le c_0$, then $G/(2p)\ge\rho(c_0)P(q)$. If $c\le.87$, we also have
\begin{equation}\label{Eaffine}
 G/(2p)\ge .30P(q)-.0078(1-p)-.08124(1/6-2p/3).
\end{equation}
For the second inequality use
$g(t)\ge .30 Z(t)-.0078-.08124(t^2-1/3)$ on $[.24,.87]$, sum
off the singleton and use $\sum_k p_k t_{ik}^2=1/2$.
The lower cutoff $.24$ is justified below.

In this case we can sometimes use stronger two-row inequalities.
For repeated groups $j,k$ we have $g(t_{jk})\le G/(2M_*^2)$.
If this is less than $.010$, then $t_{jk}>.42$.
Their combined mass is at least
$\beta=(\sqrt{\max(4,n-1-2N_*)/n}-\eta)^2$. Projection onto their
bisector and zero mean give $t_{jk}^2\le V(1-\beta)/\beta$.
Thus when this upper bound is less than $.64$, all observations other
than the two chosen groups have overlap in $[.42,.80]$ with $j$.
Only when both restrictions are available does the test \texttt{single}
allow the restricted inequalities of Section~\ref{Elower}.

\section{Phase control in the original coordinates}\label{Ephase}
In this section we again sum over individual rows. We record explicitly
how to obtain the bounds needed for the numerical test.

\subsection{Small overlaps}
For $a,b\in[0,1]$ put $z=a^2+b^2-1$ and $y=a^2-b^2$. The auxiliary
rational checks establish, for each row of the table,
\[
 g(a)+g(b)\ge H(a,b)=A+Lz-Bz^2+Cy^2,\qquad
 H(1,t)\le g(t)/2+D\quad(0\le t\le c_0).
\]
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$A$&$L$&$B$&$C$&$D$&$c_0$\\
\midrule
.00264&$-.05972$&.35290&.04629&.004&.24\\
.00283&$-.04013$&.22937&.03536&.005&.31\\
\bottomrule
\end{tabular}
\end{center}
If $t_{ij}\le c_0$, apply these bounds to the overlaps of a random
observation with rows $i,j$. Then $z,y$ are projections onto the half
sum and half difference of the two Bloch vectors. Write
$p=(1/\sqrt n-\eta)^2$. Counting the pairs incident to $i,j$ gives
\[
 \frac G{2p}\ \ge\
 \sum_{k\ne i,j}\nu_k(g_{ik}+g_{jk})+\frac{\nu_i+\nu_j}{2}g_{ij}
 \ \ge\ A-Bc_0^2 V+C(1-c_0^2)(1/3-.817R)-2.16D/n .
\]
Here $\nu_i\nu_j/p\ge(\nu_i+\nu_j)/2$.
The first row forces $t_{ij}>.24$ throughout. Indeed its right side
is greater than $.0100-.056R$ for $n\ge27$. The left side is bounded
by
\[
 \frac{n\dd}{2(1-n\dd/1.34)}-\frac{.087n}2 R^2
 < .00913-1.174R^2 .
\]
For the first term maximize $(n\dd-1.34s^2)/(2(1-s)^2)$ over
$s=\sqrt n\,\eta$ in its feasible range. The two displayed bounds
are incompatible by completing the square. The second row is used on
individual boxes with cutoffs from $.25$ to $.31$.

\subsection{Controlling the separating matrix}
Let $Z_{ij}'=l\cdot(u_i\times u_j)/2$, $A^2=\E_{\nu\nu}(Z_{ij}')^2$.
The Pauli matrix calculation of Lemma~\ref{Wchange} gives, for
$t=t_{ij}$ and $Z'=Z'_{ij}$,
\[
 w|Z'|\le(t+w)\sqrt{2t e_{ij}},\quad |Z'|\le t\sqrt{1-t^2},\quad
 A^2\ge A_0^2=\tfrac12(1/9-.273R-R^2/2).
\]
For the last inequality, $A^2$ is half the determinant of $M$ compressed
to $l^\perp$. Put
\[
 D_w(t)=\frac{h(h+w)^2}{t(t+w)^2},\qquad
 b_E=\sqrt{2hE},\qquad A_w^2=\E_{\nu\nu}(Z')^2D_w(t).
\]
We obtain $wA_w\le b_E(h+w)$.
For $t\le h$ we have $D_w(t)\ge1$. For $t>h$,
\[
 |Z'|(1-\sqrt{D_w(t)})\le t\sqrt{1-t^2}\,(1-(h/t)^{3/2})
                     \le 1.94\sqrt{g(t)} .
\]
For the last inequality the ratio after division by $\sqrt{g(t)}$
is $\sqrt{(1+t)/(\gamma(t+1+2h))}(s^2+s+1)/(s(s+1))$,
where $s=\sqrt{t/h}$. Its value at $s=1$ is below $1.94$.
It decreases on $[1,1.32]$ since the logarithmic derivative of the
first factor is at most $.205$ and that of the second is at most $-.24$.
Consequently $A_w\ge A_0-1.94\sqrt G$ by the triangle inequality.
The checker first verifies
\begin{equation}\label{Ew}
           w\le \frac{b_Eh}{A_0-1.94\sqrt G-b_E}<.070
\end{equation}
with a positive denominator. This already proves $SU=\lambda U$
and $|x_i^*Wx_j|>0$.

We use three refinements. For each row in the following table, with
$0\le X\le t^2(1-t^2)$, $.24\le t\le1$ and $0\le w\le.07$,
\begin{equation}\label{Ewpoly}
 X(1-D_w(t))\le aX+b(1-t^2)+K g(t)+L(t^2-h^2)(1-t^2).
\end{equation}
\begin{center}
\begin{tabular}{rrrr}
\toprule
$a$&$b$&$K$&$L$\\
\midrule
.086&.00555&16&.408\\
.058&.00425&24&.430\\
.040&.00318&35&.445\\
\bottomrule
\end{tabular}
\end{center}
It suffices to check both endpoints in $X$ and in $w$, since $D_w(t)$ is
monotone in $w$ for fixed $t$. With $X=(Z')^2$, averaging gives
$A_w^2\ge (1-a)A_0^2-b/2-KG$, since
$\E_{\nu\nu}(t^2-h^2)(1-t^2)=-R^2/4$.
Whenever the square root of this new lower bound exceeds $b_E$,
it may replace $A_0-1.94\sqrt G$ in \eqref{Ew}.

\subsection{Keeping the axis in the phase bound}
There is a further gain from keeping track of the component of $l$ in
the bisector direction. Put $y=l\cdot(u_i+u_j)/(2t)$. Then $|y|\le1$,
and by orthogonality to the bisector
\[
 X=(Z')^2\le t^2(1-t^2)(1-y^2).
\]
The Pauli identity gives
$|x_i^*W x_j|^2\le t^2+2wty+w^2$. The cross term is
$w l\cdot(u_i+u_j)$ and $\norm{l\cdot\sigma}_{\op}=1$.
Here and below this upper bound is strictly positive since $t>w$.
The sine of the phase error times $t|x_i^*Wx_j|$ has absolute value
$w|Z'|$, so $w^2 X\le 2t e_{ij}|x_i^*W x_j|^2$. This proves the
same bound on $w$ with $D_w$ replaced by
\[
 D_w(t,y)=\frac{h(h+w)^2}{t(t^2+2wty+w^2)} .
\]
The array \texttt{opt} gives $10^3 w_0$ and $10^6(a,b,K,L)$ for
\eqref{Ewpoly} with this replacement on $w_0\le w\le.07$.
Its counterpart in the rational checker is \texttt{coeffs}.
It suffices to check the two endpoints in $X$ and in $w$ again.
Indeed the derivative in $w$ has the sign of
$t^2-hty+w(ty-h)$. If $ty>h$ the derivative is positive, and otherwise
this expression is nonincreasing. Hence the minimum occurs at an endpoint.
For each such test take the larger of $w_0$ and the resulting upper bound
on $w$, since $w$ may already be below $w_0$.

\section{Lower bounds from the two tangent equations}\label{Elower}
Take two distinct groups at overlap $c$. In oriented coordinates write
their two Bloch vectors as $a_\pm=(c,\pm s,0)$ with $s=\sqrt{1-c^2}$.
For a single observation $V=(x,y,z)$ let
\[
 t^2=(1+cx+sy)/2,\qquad u^2=(1+cx-sy)/2 .
\]
The letters $t,u$ here are nonnegative overlaps. Use unit lifts
$\xi_\pm,\xi$ of $a_\pm,V$ and put
\[
 R_\pm=\frac{\xi_\pm^*W\xi}{\xi_\pm^*\xi},\qquad
 \ph(R_\pm)=C_\pm+\mathrm i S_\pm.
\]
Define the divided difference
\begin{equation}\label{Etilde}
 \widetilde J=
 \frac{1}{2s}\left\{
 \frac{(sx+cy)C_-+z S_-}{u}-
 \frac{(-sx+cy)C_++z S_+}{t}\right\}.
\end{equation}
The sign on both sine terms may be reversed with a change of orientation.

\begin{lemma}\label{Etangent}
In the original coordinates we have $\sum_\ell \nu_\ell
\widetilde J(u_\ell)/r_\ell=0$.
\end{lemma}
\begin{proof}
By $SU=\lambda U$, for either chosen lift $a$ the sum of
$r_\ell x_\ell\overline{\ph(a^*Wx_\ell)}$ is parallel to $a$.
Test against $(d\cdot\sigma)a$ for the tangent $d=(\mp s,c,0)$
at $a_\pm$ and take real parts. Up to the factor $1/2$, the term before
the phase correction is
\[
 \frac{d\cdot V+\mathrm i(a_\pm\times d)\cdot V}
      {|\xi_\pm^*\xi|}.
\]
This follows from $(d\cdot\sigma)(V\cdot\sigma)
=(d\cdot V)I+\mathrm i(d\times V)\cdot\sigma$.
The correction multiplies this by $C_\pm-\mathrm i S_\pm$.
Since $a_\pm\times d=(0,0,1)$ and $r_\ell/n=\nu_\ell/r_\ell$,
subtracting the two equations proves the lemma.
\end{proof}

\subsection{An error bound that survives coalescence}
The unperturbed expression in \eqref{Etilde} is
\[
 J=\frac{x(t+u)+cy^2/(t+u)}{2tu}.
\]
An error bound obtained by estimating the two terms of \eqref{Etilde}
separately would blow up as $s\to0$. The determinant of the two lifts
has modulus $s$, so the difference of the phases supplies the missing
factor. We spell out the bounds, including a second estimate for the
sine terms used on some boxes.

Fix $w\le W_0\le.07$. In the rest of this subsection put
\[
 m=\min(t,u),\quad v=\frac{1.20-.66m}{m-W_0},\quad
 P=\frac1{2tu},\quad D=2\sqrt{tu(t-W_0)(u-W_0)}.
\]
Writing $R_\pm=1+w b_\pm$, we have
\[
 |b_+|\le1/t,\quad |\Ima b_+|\le\sqrt{1-t^2}/t,\quad
 |b_+-b_-|\le s/(tu)
\]
and the analogous bounds with $u$ at the other pole. The imaginary
part formula follows from the Pauli identity, since
$\Ima b_+=l\cdot(V\times a_+)/(2t^2)$.
For the difference, clear the denominators. The resulting determinant
is a product of the determinant of the two lifts and that of
$\xi,(l\cdot\sigma)\xi$, of modulus at most one for the latter.
The elementary bound $\sqrt{1-m^2}\le1.20-.66m$ gives $|S_\pm|\le W_0v<.43$,
hence $0\le1-C_\pm\le.55W_0^2v^2$. Moreover
\[
 |\ph(R_+)-\ph(R_-)|\le
 \frac{|R_+-R_-|}{\sqrt{|R_+R_-|}}\le \frac{2sW_0}{D}.
\]
The first inequality follows by expanding squares. The cosine difference
is at most $W_0v$ times the phase difference, by the half-angle formula
and positivity of the real parts.

Separate means and differences of the cosines and of the sines in
\eqref{Etilde}. Put
\begin{align*}
 B&=|y|P\left|c(t+u)+(1-c^2)x/(t+u)\right|,\qquad
 L=|yz|P/(t+u),\\
 \Phi_C&=.55 J_+ W_0 v^2+B W_0v/D,\qquad
 \Phi_S=L v+ |z|(t+u)P/D .
\end{align*}
Here $J_+=\max(J,0)$. The cosine mean multiplies $J$, and the cosine
difference divided by $2s$ has coefficient of absolute value $B$.
The corresponding absolute coefficients for the sines are $L$ and
$|z|(t+u)P$. It follows that
\begin{equation}\label{ElowerI}
        \widetilde J\ge I\coloneqq J-W_0(\Phi_C+\Phi_S).
\end{equation}

For a second bound on $\Phi_S$, set
\[
 r=\frac{t^{-3}+u^{-3}}4,\qquad
 f=\frac{c(t^2+tu+u^2)}{4t^3u^3(t+u)},\qquad
 b(t)=\frac{1.20-.66t}{t^2}.
\]
We may replace $\Phi_S$ by the smaller of itself and
\begin{equation}\label{Esharp}
 \frac{m}{m-W_0}
 \sqrt{(z^2 r)^2+(yz^2 f)^2+\big(z(fy^2+rx)\big)^2+.00001}
 +\frac{W_0 |z|(b(t)+b(u))}{4(t-W_0)(u-W_0)} .
\end{equation}
Indeed $S_\pm=w\,\Ima b_\pm/|R_\pm|$. Split the two reciprocal
moduli into their mean and half difference. The mean is at most
$m/(m-W_0)$. In the term it multiplies, the absolute value of
$z(\Ima b_+/t-\Ima b_-/u)/(2s)$ is bounded by the norm of
$z(-fy,r,0)\times V$ using $t^2-u^2=sy$.
The squared norm gives the three squares in \eqref{Esharp}. The small
positive constant ensures a smooth square root in the checker.
The difference of the reciprocal moduli is at most
$W_0s/((t-W_0)(u-W_0))$. This gives the second term of \eqref{Esharp}.

\subsection{From pointwise inequalities to row bounds}
The coefficient file embedded in the checker supplies inequalities
of the following form on entire bands of $c$.
\begin{equation}\label{ELP}
 g(t)+K g(u)+k I-\frac{(k I)^2}{24}\ \ge\
 H(x,y)=b+a x+e y+B(x^2-1/3)+C(y^2-1/3)+2Dxy .
\end{equation}
Here $k\ge0$, and $B,C,D$ now denote coefficients. These were found by
linear programming on grids, followed by interval verification. Only
the verified inequalities enter the argument.
For a row of length parameter $r_\ell>0$,
\[
 \frac{k\widetilde J}{r_\ell}
 \ge kI-\frac{(kI)^2}{24}-6(1/r_\ell-1)^2.
\]
This follows from \eqref{ElowerI} and completing the square.
Average \eqref{ELP} with the probabilities $\nu_\ell$ and use
Lemma~\ref{Etangent} and $\av(1/r_\ell-1)^2=\eta^2$.
The resulting lower bound, including the corrections below, is
\begin{equation}\label{Emaster}
 G_i+K G_j\ \ge\
 b-R\sqrt{B^2+C^2+2D^2-(B+C)^2/3}-6\eta^2
                  +p_i\Delta_++p_j\Delta_- .
\end{equation}
The radical is the Frobenius norm of the traceless quadratic form in $H$.

To compute the corrections, observe that at the poles themselves,
$\widetilde J$ is the cosine of their relative phase error. It is at
least $C_0=1-.55(W_0/(c-W_0))^2$. Thus we may take
\[
 \Delta_+=Kg(c)-H(c,s)+k C_0-k^2/24,\qquad
 \Delta_-=g(c)-H(c,-s)+k C_0-k^2/24 .
\]
Here the square penalty uses the actual $\widetilde J$ of modulus at most
one. If \eqref{ELP} holds also at the poles, replace each correction by
its positive part. For the restricted test applicable only to
\texttt{single}, \eqref{ELP} is required just for $.42\le u\le .80$.
We then keep both signed corrections, since the two pole contributions
are being supplied separately.

\section{Using the direction of a variance constraint}\label{Erefinements}
We give three refinements for all the new dimensions and one specific to
$n=34$. There two difficulties occur together. A singleton can carry a large
fraction of the error. But if there is only one singleton and four other
groups, then one of the latter contains at least nine rows. We use the
variance in its direction twice, once to constrain the possible counts
and once to improve the lower bound in \eqref{Emaster}.

\subsection{Reading masses from the eigenvector equation}
Write $\tau=\lambda/n$ and $Q_{ij}=t_{ij}-e_{ij}$. Taking the real
component parallel to $x_i$ in the eigenvector equation gives
\[
 \tau r_i=\sum_j\nu_j Q_{ij}/r_j,\qquad
 \sum_j\nu_jQ_{ij}=\alpha-\tfrac\gamma4(u_i^\top M u_i-1/3)
                                  -G_i-\sum_j\nu_j e_{ij}.
\]
Here the identity for the mean uses $\sum_j\nu_jt_{ij}^2=1/2$.
After rephasing, identical directions have identical $Q$ rows and zero
mutual error. Thus if the group of $i$ has mass at least $a$, counting
both orientations gives $G_i+\sum_j\nu_j e_{ij}\le (G+E)/(2a)$.
Put
\[
 D=.072R+(G+E)/(2a),\qquad
 J=\eta\sqrt{1/2-\alpha^2+2\alpha D}.
\]
Since $|Q_{ij}|\le t_{ij}$, the square root bounds the root mean square
of $Q_{ij}-\alpha$. Moreover $\av(1/r-1)=-\eta^2/2$.
Cauchy--Schwarz applied to the product of the two differences,
and $.682<\alpha-\dd\le\tau\le\alpha$, give
\[
 1-(D+J)/\alpha-\eta^2/2\le r_i
                 \le 1+(.072R+J+\dd)/.682 .
\]
The lower bound starts with $a=(\sqrt{m/n}-\eta)^2$ for a group with
at least $m$ rows. Update $a$ with $m/n$ times the square of the positive
part of the lower bound for $r_i$, keeping the better estimate. The
checker uses three iterations and writes the result as $a_m$ here.
For a singleton we also use the upper bound from the first iteration.
In particular $a_m>a_*$ excludes groups of size at least $m$.
These estimates refine the singleton interval in all tests, and the
minimum mass of the repeated groups in \texttt{single}.

In \texttt{single}, let $s\in[p,q]$ be the actual singleton mass.
The first bound in \eqref{Esingle} holds with $p,q$ both replaced by $s$.
If $d$ is a lower bound on the positive part of the first pole correction
in an unrestricted test, transfer $sd$ to the upper bound. This gives
\[
 \max\{G/(2s),KG/(2M_*)\}+s(Kg(c)-d).
\]
By convexity the larger endpoint value suffices. In a restricted test
use $d=0$ and keep the signed pole corrections on the lower-bound side.

\subsection{Two singletons with small overlap}
Let $c=t_{ij}$ for the two singletons. For the variables $z,y$ of
Section~\ref{Ephase}, the exact support condition is
$z^2/c^2+y^2/(1-c^2)\le1$. This follows from orthogonality of the half
sum and half difference. For $l\le c\le b$, use the larger ellipse
\[
             z^2/b^2+y^2/(1-l^2)\le1 .
\]
The array \texttt{arr} in each program lists $10^3 b$ and
$10^7(A,L,B,C)$ for $l=b-.005$, starting at $l=.27$.
The rational checker certifies the two polynomial inequalities in
Section~\ref{Ephase} on this ellipse for overlaps at least $.24$, and
on $[l,b]$ for the pole inequality with $D=0$. A box can be discarded
when the sum of the separate lower bounds on the two squared terms of
the ellipse inequality exceeds one.

Put $T=Bb^2$ and $U=C(1-b^2)$. Averaging as before and taking the
traceless part of the quadratic form gives
\[
 \frac{G}{2p}\ge A+\frac{U-T}{3}
             -R\sqrt{T^2+U^2-(T-U)^2/3}.
\]
Indeed one can first replace $c^2$ by $b^2$ in the negative term
and $1-c^2$ by $1-b^2$ in the positive term, using $M\succeq0$.
When the previous cutoff is at least $.27$, apply these tests in order
until the first inconclusive comparison.

\subsection{Using the same variance in both bounds}
In \texttt{multi}, write $Q=M-I/3$ and let $R_0$ be the upper bound
on $\norm Q_F$ for the box under consideration. Put $v=u_i$ for the
singleton of smaller residual cost, so $v=(c,s,0)$ in the coordinates of
Section~\ref{Elower}. If $v^\top Qv\ge -R_0/5$, we may replace
$.205R$ by $R_0/20$ in the definition of $A$ in Section~\ref{Esingles}.
If $v^\top Qv\le -R_0/5$, let $T$ denote the traceless part of the
quadratic coefficient matrix of $H$ in \eqref{ELP} and let
$A_v=vv^\top-I/3$. For every $k\ge0$,
\[
 \langle T,Q\rangle
 \ge kR_0/5-R_0\sqrt{\norm T_F^2+2k v^\top T v+2k^2/3}.
\]
This is Cauchy--Schwarz for $T+kA_v$. Use the better of this estimate
and the original one in \eqref{Emaster}, taking $k=j\norm T_F/4$ for
$j=1,\ldots,4$. The verifier first tries the original test, then these
two alternatives. The split is made before choosing a neighbor.

\subsection{How nine rows constrain the second moment at \texorpdfstring{$n=34$}{n=34}}
Suppose $N_*=9$ after the mass tests and write $A_v=vv^\top-I/3$ for a
unit vector $v$. A nine-row direction $v$ satisfies
\[
 \langle A_v,M-I/3\rangle\ge d_9\coloneqq a_9/(1-a_9)-1/3.
\]
For any unit $v,w$ and $k\ge0$,
\[
 \norm{A_v+kA_w}_F^2=2(1+k^2)/3+2k((v^\top w)^2-1/3).
\]
If two directions have nine rows each, their mutual overlap $t$
satisfies $g(t)\le G/(2a_9^2)$ and $t^2\le V(1-2a_9)/(2a_9)$ by the
bisector estimate. When these upper bounds are below $.0095$ and $.73$,
respectively, we obtain $t>.44$ and $|2t^2-1|\le.613$.
Thus $2d_9\le R\sqrt{2/3+2(.613)^2}$ by Cauchy--Schwarz. If this fails,
the only possible repeated counts are $9,8,8,8$.

In those counts, take the closest repeated group to the singleton and
put $u=2c^2-1>0$ as in Section~\ref{Esingles}, considering only bands
with positive lower bound for $u$. Set
\[
 F(a)=a+p u^2+(a+pu)^2/(1-a-p).
\]
If $F(a_9)>V$, this closest group has eight rows. Write $w$ for its
direction. The two-column Gram estimate of Section~\ref{Esingles} gives
\[
 |v^\top w|\le D=V+\sqrt{(V/a_9-1-V)_+(V/a_8-1-V)_+}.
\]
Apply the preceding norm identity with $k=1/5,2/5,\ldots,6/5$ to require
\[
 d_9+k(F(a_8)-1/3)\le R\sqrt{2(1+k^2)/3+2k(D^2-1/3)} .
\]

Finally let $T$ denote the traceless part of the quadratic coefficient
matrix in \eqref{ELP}. We know there is a nine-row direction $v$, even
when its position is unknown. For every $k\ge0$,
\begin{align*}
 \langle T,M-I/3\rangle
 &\ge k d_9-R\norm{T-kA_v}_F\\
 &\ge k d_9-R\sqrt{\norm T_F^2+2k^2/3-2k\lambda_{\min}(T)}.
\end{align*}
In \eqref{Emaster} we can therefore improve the term $-R\norm T_F$
by trying $k=j\norm T_F/4$ for $j=1,\ldots,8$.
This last estimate uses the existence of a nine-row direction alone.

\section{The finite verification}\label{Echecks}
The two programs in this part check the bounds used above.
Run the following on a system with Python 3.10 or later, a C++17 compiler,
and IEEE binary64 arithmetic. The OpenMP flag is optional.
\begin{verbatim}
python3 check_bounds.py
g++ -O3 -std=c++17 -ffp-contract=off -fopenmp \
    check_directions.cpp -o check_directions
./check_directions
\end{verbatim}
Do not use fast math. The verifier does not run an optimizer or read
any external data.

\paragraph{Rational checks.}
The Python code uses the tensor Bernstein method of Part~\ref{large} with
exact rational arithmetic. It interpolates the polynomials from their
values on an equally spaced grid of sufficient degree. Nonnegative
Bernstein coefficients suffice, and unresolved boxes are bisected using
de Casteljau subdivision. It encloses $g$ by taking $\gamma=.348076$
or $.348077$ in its expression with $t^2(1-t^2)$.
The small-overlap and cutoff inequalities have degree at most four
in either variable. For \eqref{Ewpoly} the code takes
$h_-=.577350269189<h$ in the numerator of $D_w$, clears $t(t+w)^2$,
and checks degree at most seven. With the bisector coordinate the cleared
polynomial has degree at most seven in $t$ and three in $y$. It also checks $g\le .073$ for
$t\ge .24$, $g\le.012$ for $t\ge.43$, $g\ge.011$ on $[.24,.43]$, and $g\ge.0095$ on $[.24,.44]$.

\paragraph{Pair inequalities.}
The rows in the C++ source give
\[
 10^4 a_0,\quad 10^4 a_1,\quad K,\quad 10^3 W_0,\quad
 \text{tag},\qquad 10^7(b,a,e,B,C,D,-k).
\]
Here $a_0\le\sqrt{(1-c)/2}\le a_1$. Tag 24 uses \eqref{ElowerI},
tag 25 also uses \eqref{Esharp}, and tag 42 uses \eqref{ElowerI} on the
restricted domain. In every case $t,u\ge.24$. Write $b_0=\sqrt{(1-c)/2}$
and $s=2b_0\sqrt{1-b_0^2}$. For $m,q\in[0,1]$ take
\[
 X=\frac{1-m^2}{1+m^2},\quad Y=\frac{2m}{1+m^2},\qquad
 (x,y,z)=\left(2X^2-1,\ \pm\frac{4XYq}{1+q^2},\
                 \frac{2XY(1-q^2)}{1+q^2}\right).
\]
This covers $z\ge0$, sufficient by reflection. The code checks
\eqref{ELP} in $(b_0,m,q)$, replacing $g(t)$ by
$.25-t+1.09807621t^2-.34807622t^4\le g(t)$.
This verification includes $b_0=0$, the limit for two distinct
directions approaching each other.

The class \texttt{I} encloses each elementary operation by expanding
each rounded endpoint $x$ by $2^{-46}(1+|x|)$ in the outward direction.
With round-to-nearest binary64 and correctly rounded basic operations
and square roots this dominates the error even after rounding the
expansion. Exact operations such as negation and taking a minimum need
no expansion. The class \texttt{D} also encloses three first derivatives
by the chain rule, taking interval hulls of possible derivatives across
a branch. For the continuous piecewise smooth functions here one can
integrate these bounds along a segment, or apply the mean value theorem
on each smooth piece. The verifier accepts a box if either direct
evaluation or evaluation at a base point plus the derivative enclosure
times the coordinate displacements gives a nonnegative lower bound.
Otherwise it bisects. Only boxes proved outside the prescribed overlap
domain may be skipped. The base point can lie outside the overlap
domain since the derivative enclosure is on the entire box.

\paragraph{Global verification.}
For each line in the array \texttt{cases}, the second entry is $10^9\dd$.
The checker covers $X,Y,Z\ge0$, $X^2+Y^2+Z^2\le1$, with
\[
 E=\dd X^2,\qquad R=Y\sqrt{\dd/.087},\qquad
 \eta=Z\sqrt{\dd/1.34}.
\]
On each box use the maximum of each of these quantities and the upper
bound $\dd(1-X_{\min}^2-Y_{\min}^2-Z_{\min}^2)$ for $G$. All scalar
bounds are then in the safe direction. In particular $A_0$ can only decrease. The group mass estimates use
the upper bound on $G$ plus the upper bound on $E$ in place of $G+E$. An upper bound on $w$
is computed before selecting any inequalities. For each candidate
cutoff we use all the bands from overlap one down to that cutoff,
requiring a strict contradiction on each band. The coefficient row,
including $K$, may depend on the band and on the box. Each correction
in \eqref{Emaster} is bounded from below using 64 subintervals of
$[a_0,a_1]$. The extrema of $g$ on the overlap bands are bounded by
endpoint evaluation and the upper bound $.012$ when necessary.
Indeed $g'$ has just one zero in $(h,1)$, in $(.86,.865)$.

For \texttt{multi}, split the singleton overlap into $[.90,1]$,
$[.43,.90]$ and $[.24,.43]$. The upper bounds on $z$ are respectively
$4/9,.23,.08$. Use $0\le v\le.012$ in the first two and
$.011\le v\le.073$ in the third. A stronger small-overlap cutoff $c_0$
from Sections~\ref{Ephase} and~\ref{Erefinements}, when available, reduces the last upper bound
to $g(c_0)$. In the first interval use the sharper $z\le4/9-13v$,
verified in the rational checks. The code bisects the $v$ intervals as needed and covers
$0\le x\le S_0/(4p)$ by at most eight subintervals per $v$ interval.
The comparisons in \eqref{Emulti} use an upper bound on $S_0$, a lower
bound on $A$, and an upper bound on the positive part of
$\rho Z(c)-g(c)$. These are valid on the feasible subset, where
$S_0-3px\ge0$. If any required test is inconclusive the outer box
is subdivided. A depth or node limit results in failure.

\begin{proof}[Conclusion of the proof of Theorem~\ref{Emain}]
The verifier checks 2,306 inequalities in 146,962,834 boxes, including
internal nodes, and visits 40,639 boxes in the global check. Of these, 35,099
are for $n=34$. All 29 values of $n$ pass. In each case \texttt{cover} excludes a smallest
repeated group under the hypothesis of at least five groups. For a
smallest singleton, either \texttt{cover} succeeds or all three tests
of Section~\ref{Esingles} succeed. Thus there are at most four directions.
Positive definiteness of $M$ and zero mean require at least four.
After rephasing the lifts to agree in each group, the formula for
$S_{ij}$ is constant on every block. The reduction in Section~\ref{four} now
applies. The remaining claimed dimensions follow from Part~\ref{large}.
\end{proof}

\clearpage\part{Relative phase and multiplicities}\label{rel}
\section{Results and scope}
Put $n=d+2$. Write $\lambda$ for the maximum second largest eigenvalue
over Hermitian $n\times n$ matrices with diagonal one and entries of
modulus at most one. Choose a maximizer $S$ and let the two columns of
$U$ be orthonormal eigenvectors for its two largest eigenvalues. Set
\[
 U^*e_i=\sqrt{2/n}\,r_i x_i,\qquad r_i\ge0,\quad \norm{x_i}=1,
 \qquad t_{ij}=|x_i^*x_j|.
\]
A direction is a line $\C x_i$. Take any separating matrix of trace two
as in Section~\ref{Rsetup}. In terms of the Pauli matrices it has the form
$W=I+w\,l\cdot\sigma$, with $\norm l=1$ and $0\le w\le1$.

\begin{theorem}[Relative phase bound, computer-assisted]\label{Rmain}
For the eleven cases below, all rows of $U$ are nonzero. For every $i,j$,
\[
 w<W_*,\qquad t_{ij}>c_*,\qquad w<k_*t_{ij},\qquad
 S_{ij}=\ph(x_i^*Wx_j),\quad
 \left|\arg\frac{S_{ij}}{x_i^*x_j}\right|<\arcsin(.45).
\]
Here $\ph(z)=z/|z|$ and we take the principal argument. In particular
$2w<t_{ij}$, every entry of $S$ has modulus one, and $SU=\lambda U$.
\end{theorem}
\begin{center}
\begin{tabular}{rr r rrr}
\toprule
$d$&$n$&$10^9\delta_0$&$10^3 W_*$&$10^3 c_*$&$10^3 k_*$\\
\midrule
13&15&1410020&110&230&300\\
15&17&2226690&156&110&500\\
16&18&1785628&130&150&400\\
17&19&931515&84&255&230\\
19&21&1332712&110&175&320\\
20&22&1194522&100&190&295\\
21&23&661463&68&270&185\\
23&25&888724&85&220&235\\
24&26&854914&80&220&230\\
27&29&635394&69&245&185\\
28&30&641978&68&240&185\\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[Multiplicities, computer-assisted]\label{Rlarge}
Call a direction large if it occurs at least twice for $d=21$, or at
least three times for $d=27,28$. In each of these three cases there are
either three or four large directions. Together they account for at
least $11,14,14$ rows, respectively. Distinct large directions have
overlap less than $.82$.
\end{theorem}

By Corollary~\ref{balance} we have $\lambda\ge L_n$. Once the phase
formula holds, rephasing parallel rows identically gives constant
unimodular blocks. Thus a bound of four on the number of directions
will suffice. The next part obtains it for the three orders in the
multiplicity theorem. For the other eight orders we will instead
localize individual rows.
\section{The deficit and the separating matrix}\label{Rsetup}
Set $\nu_i=r_i^2/n$ and write $x_ix_i^*=(I+u_i\cdot\sigma)/2$ with
$u_i\in\sph^2$. Initially a zero row may use an arbitrary unit lift.
Then $\sum\nu_i=1$, $\av u=0$ and
\[
 M=\av uu^\top,\quad R=\norm{M-I/3}_F,\quad
 \eta^2=n^{-1}\sum_i(1-r_i)^2,\qquad
 t_{ij}^2=(1+u_i\cdot u_j)/2.
\]
The eigenvalues of $M$ differ from $1/3$ by at most $\sqrt{2/3}R<.817R$
when $R>0$, by the trace condition. Define
\begin{align*}
 h&=1/\sqrt3,\quad \gamma=1/(2h(1+h)^2),\quad \alpha=(1+\sqrt3)/4,\quad
 \tau=\lambda/n,\\
 g(t)&=\gamma(1-t)(t-h)^2(t+1+2h)
      =\tfrac14-t+\tfrac34t^2+\gamma t^2(1-t^2),\\
 e_{ij}&=t_{ij}-\Rea(\overline{S_{ij}}\, x_i^*x_j),\quad
 E=\E_{\nu\nu} e_{ij},\quad G_i=\sum_j\nu_jg(t_{ij}),\quad
 G_0=\sum_i\nu_iG_i .
\end{align*}
The table gives $\alpha-\tau\le\alpha-L_n/n<\dd$, $n\dd<.038$ and
$\tau>.6807$. For odd $n$ the verifier evaluates the cubic difference
at an upper bound for $n(\alpha-\dd)$ and finds a negative value.

We recall the projection argument from Part~\ref{large}, with constants
adjusted to include these dimensions. Write $P=UU^*$ and $D_r=\diag(r_i)$.
Since $\norm S_F^2\le n^2<3\lambda^2$, we have
$S\succeq\lambda(2P-I)$ and $\lambda\norm{Pe_i}\le\sqrt n$,
so that $r_i^2\le1/(2\tau^2)<1.08$. With unmarked averages uniform,
\begin{align*}
 \E_{\nu\nu}(t_{ij}-e_{ij})
 &=\frac1{2n}\tr(U^*D_r S D_r U)\\
 &\ge\tau\big[2(\E r_i^3)^2-\E r_i^4\big]\\
 &\ge\tau\left[1+\E\big((1-r_i)^2(2-(1-r_i)^2)\big)\right].
\end{align*}
These steps use the trace inequality for the square of $U^*D_rU$ and
$2z^2\ge4z-2$. Also $\E_{\nu\nu}t_{ij}^2=1/2$ and
$\E_{\nu\nu}t_{ij}^4=(1+\tr(M^2))/4$, so
$\E_{\nu\nu}(t_{ij}+g(t_{ij}))=\alpha-\gamma R^2/4$.
The coefficient $\tau(2-(1-r_i)^2)$ is initially at least $.6807$.
Consequently $(1-r_i)^2<.038/.6807$. Substitution raises the coefficient
above $1.32$, and repeating with $.038/1.32$ raises it above $1.34$.
In particular all rows are nonzero and
\begin{equation}\label{Rdeficit}
        G_0+E+.087R^2+1.34\eta^2<\dd .
\end{equation}

For feasible $T$, the convex set of $U^*TU-\lambda I$ misses the open
positive definite cone by min--max. Separation gives $W\succeq0$ of trace
two with $\tr(W(U^*TU-\lambda I))\le0$. At $S$ equality holds since
$U^*SU\succeq\lambda I$. Maximizing entrywise forces
$S_{ij}=\ph(x_i^*Wx_j)$ whenever the argument is nonzero. Once $w<1$,
$W$ is positive definite and equality forces $SU=\lambda U$.

\section{The cost of a phase change}\label{Rphases}
For a pair put $v=t_{ij}$ and
\[
 y=\frac{|l\cdot(u_i+u_j)|}{2v},\qquad
 X=\left(\frac{l\cdot(u_i\times u_j)}2\right)^2
 \le v^2(1-v^2)(1-y^2),
\]
using $y=0$ at $v=0$. This bound follows from orthogonality.
The Pauli identity gives
$|\Ima(\overline{x_i^*x_j}\,x_i^*Wx_j)|=w\sqrt X$. Also
$|x_i^*Wx_j|^2\le v^2+2wvy+w^2$. Thus
\[
 w^2 X\le 2v e_{ij}|x_i^*Wx_j|^2
       \le 2v e_{ij}(v^2+2wvy+w^2).
\]
This uses $\sin^2\theta\le 2(1-\cos\theta)$ when the phase is defined
and holds trivially at a zero. The function
$s^2/(v^2+2svy+s^2)$ is nondecreasing for $s\ge0$ when $v>0$.

For each tuple $(W_0,A,b,K,L)$ in \texttt{phcopy} we claim that, whenever
$0\le s\le\min(w,W_0)$,
\begin{equation}\label{Rph}
 e_{ij}\ \ge\ s^2\big[A X-b(1-v^2)-K g(v)-L(v^2-1/3)(1-v^2)\big].
\end{equation}
Write $g_-(v)=1/4-v+1.098076v^2-.348076v^4\le g(v)$ and
$F(v)=b(1-v^2)+K g_-(v)+L(v^2-1/3)(1-v^2)$. The exact checks are
\[
 F(v)\ge0,\quad
 2v(v^2+2W_0vy+W_0^2)(F(v)-A X)+X\ge0
\]
on $[0,1]^2$ at $X=v^2(1-v^2)(1-y^2)$. Linearity in $X$ and the first
inequality give the entire interval. This proves \eqref{Rph}, including
$v=0$. Only the test parameter $s$ must be bounded by $W_0$.

For independent rows with distribution $\nu$, $\E X$ is half the
determinant of the compression of $M$ to $l^\perp$. The trace of the
compressed deviation from $I/3$ is at least $-.817R$, and its determinant
is at least $-R^2/2$. Hence $\E X\ge(1/9-.273R-R^2/2)/2$.
Also $\E(v^2-1/3)(1-v^2)=-R^2/4$. Set
\[
 H=1-Ks^2,\qquad Q=.087+s^2(L-A)/4,\qquad
 a_0=s^2(A/18-b/2),\qquad a_1=.1365As^2 .
\]
We use only choices with $H,Q>0$. Averaging \eqref{Rph} in
\eqref{Rdeficit} gives
\begin{equation}\label{Rcombined}
       \dd>H G_0+a_0-a_1R+QR^2+1.34\eta^2.
\end{equation}

\section{An integer obstruction to a large phase parameter}
For a perfect tetrahedron, the matrix
\[
 F_{ij}=\left(\frac{3t_{ij}^2-1}{2}\right)^2
       =\left(\frac{1+3u_i\cdot u_j}{4}\right)^2
\]
is the indicator of belonging to the same group. Its row sums count the
multiplicities. For a general configuration, the distance of each row
sum from an integer has a cost. In fact, for $F=F_{ij}\in[0,1]$,
\[
 g(t_{ij})\ge .03265 F(1-F).
\]
The checker cancels $(1-t)(t-h)^2$ and verifies the remaining polynomial
bound on $[0,1]$. Write $\phi(x)=\{x\}(1-\{x\})$ where braces denote
fractional part. For $a,b\in[0,1]$, $\phi(a)+\phi(b)-\phi(a+b)$ is
$2ab$ if $a+b\le1$ and $2(1-a)(1-b)$ otherwise. Thus
$\sum_j F_{ij}(1-F_{ij})\ge\phi(\sum_j F_{ij})$.

We need the ordinary row sums even though the good moment identities
are weighted. Use the operator $(Fz)_i=\sum_j\nu_jF_{ij}z_j$ on
$L^2(\nu)$, and put
\[
 d_i=u_i^\top(M-I/3)u_i,\qquad V=1/3+.817R,\quad S_0=\sqrt V R .
\]
Then $\av d=R^2$, $\norm d_2\le S_0$ by
$d_i^2\le u_i^\top(M-I/3)^2u_i$, and
$F\one=\one/4+(9/16)d$. In particular $\norm F_{\op}\le 1/4+.46R$
by the row sum bound. With $m=1-\sqrt n\eta>0$ and
$\beta_i=r_i^{-2}-1$ we have $r_i\ge m$, $\av\beta=0$ and
$\norm\beta_2\le B=(1+1/m)\eta$. Therefore
\begin{align*}
 D_i&=\sum_jF_{ij}-n/4=n\big[(9/16)d_i+(F\beta)_i\big],\\
 \norm D_2&\le T=n\big[(9/16)S_0+(1/4+.46R)B\big],\\
 \big|\av D-(9n/16)R^2\big|&\le (9n/16)BS_0 .
\end{align*}
The last line uses self-adjointness and the formula for $F\one$.
Write $f=\{n/4\}$. Since $\phi(n/4+D_i)\ge(f+D_i)(1-f-D_i)$
even when $f+D_i$ lies outside the unit interval, averaging gives
\begin{equation}\label{Rinteger}
 G_0\ge \frac{.03265m^2}{n}
 \left[f(1-f)+\frac{9n}{16}\big((1-2f)R^2-|1-2f|BS_0\big)-T^2\right]_+ .
\end{equation}
Here $[x]_+=\max(x,0)$ and we used $\nu_j\ge m^2/n$ in each row.

If $w\ge W_*$ we may set $s=W_*$ in \eqref{Rcombined}.
Substitution of \eqref{Rinteger} contradicts \eqref{Rcombined} throughout
$.087R^2+1.34\eta^2\le\dd$ in each case. The function \texttt{integral}
checks this by rectangle subdivision. The fourth field of \texttt{cases}
is the zero-based index of the tuple used in \eqref{Rph}. This proves
$w<W_*$ and hence $SU=\lambda U$.

\section{Charging for an individual pair}\label{Rpair}
Consider two different indices $i,j$ with overlap $c\le .57$.
For each tuple $(a,\ell,B,C)$ in \texttt{mcopy}, the verifier proves
\[
 g(t)+g(u)\ge P(t,u)
   =a+\ell(t^2+u^2-1)-B(t^2+u^2-1)^2+C(t^2-u^2)^2
\]
on $[0,1]^2$. Use $t=t_{ik}$, $u=t_{jk}$ for a random $k$.
In coordinates with poles $(c,\pm\sqrt{1-c^2},0)$, the two expressions
$t^2+u^2-1$ and $t^2-u^2$ are $cx$ and $\sqrt{1-c^2}\,y$ for the
observation $(x,y,z)$. Define
\[
 T=Bc^2,\qquad U'=C(1-c^2),\qquad
 M_0=a+(U'-T)/3,\qquad
 F_0=\sqrt{T^2+(U')^2-(U'-T)^2/3}.
\]
Taking the traceless part of the quadratic form gives
$\av P(t,u)\ge M_0-F_0 R$. The two poles have mass at least
$p=(1-\sqrt n\eta)^2/n$ each. Retaining the slack at both gives
\[
 G_i+G_j\ge M_0-F_0R+2p(g(c)-P(1,c)).
\]
Also $G_0\ge2p(G_i+G_j)-2p^2g(c)$ by counting both orientations
and removing the double count of the pair. Thus
\begin{equation}\label{Rpole}
 G_0\ge 2p(M_0-F_0R)+2p^2(g(c)-2P(1,c)).
\end{equation}

Suppose $e_{ij}\ge e_c$ where $e_c=0$ is always allowed. Retaining the
slack in \eqref{Rph} on the same pair adds $2p^2J$ to the right side of
\eqref{Rcombined}, where
\[
 J=\left[e_c+s^2\big(Kg(c)+(1-c^2)(b+L(c^2-1/3)-Ac^2)\big)\right]_+ .
\]
Indeed $X\le c^2(1-c^2)$. Put $D=H(g(c)-2P(1,c))+J$.
In \eqref{Rpole} and this expression we can use a common lower bound for
$g(c)$, an upper bound for $P(1,c)$, a lower bound for $M_0$ and an
upper bound for $F_0$. Take $M_0\ge0$. For $x=\sqrt n\eta\in[0,1]$
use $(1-x)^2\ge1-2x$, $(1-x)^2\le1$ and
$(1-x)^4D\ge D-4x[D]_+$. Completing the squares in $x$ and $R$ gives
\begin{equation}\label{Rtest}
 n\dd>na_0+2HM_0+\frac{2D}{n}
 -\frac{(4HM_0+8[D]_+/n)^2}{5.36}
 -\frac{(na_1+2HF_0)^2}{4nQ}.
\end{equation}
The bounds for $M_0,D$ are inserted \emph{before} completing squares.

The checker \texttt{pair\_test} contradicts \eqref{Rtest} in each of the
following tests, subdividing the indicated interval for $c$. On a
subinterval with left endpoint $c_l$ we use $s$ and $e_c$ at $c_l$.
The function $g$ decreases up to $h$ and $F_0^2$ is convex in $c^2$.
These facts give endpoint bounds, and the other terms use interval
estimates. One pair of tuples suffices on each subinterval.
\begin{enumerate}
\item To exclude $c\le c_*$ take $s=e_c=0$.
\item To exclude $w\ge k_* c$ take $0\le c\le W_*/k_*$,
$s=k_*c_l$ and $e_c=0$.
\end{enumerate}
We now have $w<t_{ij}$, so $x_i^*Wx_j$ never vanishes. For
$v=t_{ij}\in(0,1)$ write
\[
 \frac{x_i^*Wx_j}{x_i^*x_j}=1+w b_{ij},\qquad
 (v\Rea b_{ij})^2+\frac{(v\Ima b_{ij})^2}{1-v^2}\le1.
\]
This is the ellipse from the orthogonal sum and cross product used in
Section~\ref{Rphases}. The real part of the ratio is positive. Writing
$\Delta$ for its argument, maximizing the slope from the origin to this
ellipse gives
\begin{equation}\label{Rellipse}
 |\sin\Delta|\le \frac{w\sqrt{1-v^2}}{v\sqrt{1-w^2}}\le w/v .
\end{equation}
Indeed the square of the tangent is at most
$w^2(1-v^2)/(v^2-w^2)$, by maximizing $(1-a^2)/(v+wa)^2$ at $a=-w/v$.
For $v=1$ the phase correction vanishes.

Only $n=17$ still needs the sine bound. If $|\sin\Delta|\ge z=.45$
then $c=v\le W_*/z$. The third test uses
\[
 s^2=\frac{z^2c_l^2}{1-(1-z^2)c_l^2},
 \qquad e_c=c_l(1-\sqrt{1-z^2}).
\]
These choices are valid by \eqref{Rellipse} and $e_{ij}=c(1-\cos\Delta)$.
Again \eqref{Rtest} fails throughout the interval. This completes the
proof of Theorem~\ref{Rmain}.

\section{The multiplicity problem in dimensions 21, 27 and 28}\label{Rmultiplicity}
In the rest of the proof, $n=23,29,30$. In particular $\dd<.000662$,
$R<.088$, $\eta<.0223$, $t_{ij}>.24$ and $w<.185t_{ij}$.
Group equal directions and let $p_i$ denote the total $\nu$-mass
of a group. The notation $G_i$ now also refers to the common row cost
of that group. We first check that every group has mass at least $.95/n$
and every large group has mass at least
\[
 m=\begin{cases}
 .0848 & n=23,\\
 .0955 & n=29,30.
 \end{cases}
\]

Write $Q_{ij}=t_{ij}-e_{ij}$. The radial part of $SU=\lambda U$ and
the two moments in Section~\ref{Rsetup} give
\[
 \tau r_i=\sum_j\nu_j Q_{ij}/r_j,\qquad
 \sum_j\nu_j Q_{ij}=\alpha-\gamma d_i/4-G_i-\sum_j\nu_j e_{ij},
\]
with $j$ here running over original rows. Identical directions have
identical $Q$ rows and zero mutual loss. Given a lower bound $a$ on the
mass of the group of $i$, counting both orientations shows that this last
mean is at least $\alpha-D$ where
\[
 D=.072R+(\dd-.087R^2-1.34\eta^2)/(2a).
\]
As $|Q_{ij}|\le t_{ij}$, the root mean square of $Q_{ij}-\alpha$ is
at most $b=\sqrt{1/2-\alpha^2+2\alpha D}$. By Cauchy--Schwarz, using
$\av(1/r-1)=-\eta^2/2$ and $\av(1/r-1)^2=\eta^2$,
\[
 r_i\ge 1-(D+b\eta)/\alpha-\eta^2/2 .
\]
For a group of $k$ rows start with $(\sqrt{k/n}-\eta)^2$ by the reverse
triangle inequality. This permits $a=.0256$ for every group and $.073$
for large groups. The respective bounds on $D$ are $.01927,.01088$,
so $b$ is bounded by $.246,.222$, respectively. For either upper bound
$b_0$ complete squares to get
\[
 D+b\eta+\alpha\eta^2/2\le
 \frac{.000662}{2a}+\frac{.072^2}{4(.087/(2a))}
 +\frac{b_0^2}{4(1.34/(2a)-\alpha/2)}.
\]
This gives $r_i>.979,.988$, respectively, proving the mass bounds.

\subsection{A pair of nearby directions}
Our two goals for any distinct directions $i,j$ with $c=t_{ij}\ge.82$ are
\begin{equation}\label{Rgoals}
 \text{at least one of $i,j$ is small},\qquad
       G_i+G_j>G_0/.222.
\end{equation}
Here a small direction means one below the multiplicity in
Theorem~\ref{Rlarge}. We restate the tangent calculation of Part~\ref{count}
to specify exactly where the new bound enters.
Take two distinct groups at overlap $c$. In oriented coordinates write
their two Bloch vectors as $a_\pm=(c,\pm s,0)$ with $s=\sqrt{1-c^2}$.
For a single observation $V=(x,y,z)$ let
\[
 t^2=(1+cx+sy)/2,\qquad u^2=(1+cx-sy)/2 .
\]
The letters $t,u$ here are nonnegative overlaps. Use unit lifts
$\xi_\pm,\xi$ of $a_\pm,V$ and put
\[
 R_\pm=\frac{\xi_\pm^*W\xi}{\xi_\pm^*\xi},\qquad
 \ph(R_\pm)=C_\pm+\mathrm i S_\pm.
\]
Define the divided difference
\begin{equation}\label{Rtilde}
 \widetilde J=
 \frac{1}{2s}\left\{
 \frac{(sx+cy)C_-+z S_-}{u}-
 \frac{(-sx+cy)C_++z S_+}{t}\right\}.
\end{equation}

\begin{lemma}\label{Rtangent}
In the original coordinates we have $\sum_\ell \nu_\ell
\widetilde J(u_\ell)/r_\ell=0$.
\end{lemma}
\begin{proof}
By $SU=\lambda U$, for either chosen lift $a$ the sum of
$r_\ell x_\ell\overline{\ph(a^*Wx_\ell)}$ is parallel to $a$.
Test against $(d\cdot\sigma)a$ for the tangent $d=(\mp s,c,0)$
at $a_\pm$ and take real parts. Up to the factor $1/2$, the term before
the phase correction is
\[
 \frac{d\cdot V+\mathrm i(a_\pm\times d)\cdot V}
      {|\xi_\pm^*\xi|}.
\]
This follows from $(d\cdot\sigma)(V\cdot\sigma)
=(d\cdot V)I+\mathrm i(d\times V)\cdot\sigma$.
The correction multiplies this by $C_\pm-\mathrm i S_\pm$.
Since $a_\pm\times d=(0,0,1)$ and $r_\ell/n=\nu_\ell/r_\ell$,
subtracting the two equations proves the lemma.
\end{proof}

\subsection{A uniform bound on the divided difference}
The unperturbed expression in \eqref{Rtilde} is
\[
 J=\frac{x(t+u)+cy^2/(t+u)}{2tu}.
\]
An error bound obtained by estimating the two terms of \eqref{Rtilde}
separately would blow up as $s\to0$. The determinant of the two lifts
has modulus $s$, so the difference of the phases supplies the missing
factor. We spell out the bounds, including a second estimate for the
sine terms used on some boxes.

Fix $w\le W_0\le.07$. In the rest of this subsection put
\[
 m=\min(t,u),\quad v=\frac{1.20-.66m}{m-W_0},\quad
 P=\frac1{2tu},\quad D=2\sqrt{tu(t-W_0)(u-W_0)}.
\]
Writing $R_\pm=1+w b_\pm$, we have
\[
 |b_+|\le1/t,\quad |\Ima b_+|\le\sqrt{1-t^2}/t,\quad
 |b_+-b_-|\le s/(tu)
\]
and the analogous bounds with $u$ at the other pole. The imaginary
part formula follows from the Pauli identity, since
$\Ima b_+=l\cdot(V\times a_+)/(2t^2)$.
For the difference, clear the denominators. The resulting determinant
is a product of the determinant of the two lifts and that of
$\xi,(l\cdot\sigma)\xi$, of modulus at most one for the latter.
The elementary bound $\sqrt{1-m^2}\le1.20-.66m$ gives $|S_\pm|\le W_0v<.43$,
hence $0\le1-C_\pm\le.55W_0^2v^2$. Moreover
\[
 |\ph(R_+)-\ph(R_-)|\le
 \frac{|R_+-R_-|}{\sqrt{|R_+R_-|}}\le \frac{2sW_0}{D}.
\]
The first inequality follows by expanding squares. The cosine difference
is at most $W_0v$ times the phase difference, by the half-angle formula
and positivity of the real parts.

Separate means and differences of the cosines and of the sines in
\eqref{Rtilde}. Put $\kappa=.55$ and
\begin{align*}
 B&=|y|P\left|c(t+u)+(1-c^2)x/(t+u)\right|,\qquad
 L=|yz|P/(t+u),\\
 \Phi_C&=\kappa J_+ W_0 v^2+B W_0v/D,\qquad
 \Phi_S=L v+ |z|(t+u)P/D .
\end{align*}
Here $J_+=\max(J,0)$. The cosine mean multiplies $J$, and the cosine
difference divided by $2s$ has coefficient of absolute value $B$.
The corresponding absolute coefficients for the sines are $L$ and
$|z|(t+u)P$. It follows that
\begin{equation}\label{RlowerI}
        \widetilde J\ge I\coloneqq J-W_0(\Phi_C+\Phi_S).
\end{equation}

For a second bound on $\Phi_S$, set
\[
 r=\frac{t^{-3}+u^{-3}}4,\qquad
 f=\frac{c(t^2+tu+u^2)}{4t^3u^3(t+u)},\qquad
 b(t)=\frac{1.20-.66t}{t^2}.
\]
We may replace $\Phi_S$ by the smaller of itself and
\begin{equation}\label{Rsharp}
 \frac{m}{m-W_0}
 \sqrt{(z^2 r)^2+(yz^2 f)^2+\big(z(fy^2+rx)\big)^2+.00001}
 +\frac{W_0 |z|(b(t)+b(u))}{4(t-W_0)(u-W_0)} .
\end{equation}
Indeed $S_\pm=w\,\Ima b_\pm/|R_\pm|$. Split the two reciprocal
moduli into their mean and half difference. The mean is at most
$m/(m-W_0)$. In the term it multiplies, the absolute value of
$z(\Ima b_+/t-\Ima b_-/u)/(2s)$ is bounded by the norm of
$z(-fy,r,0)\times V$ using $t^2-u^2=sy$.
The squared norm gives the three squares in \eqref{Rsharp}. The small
positive constant ensures a smooth square root in the checker.
The difference of the reciprocal moduli is at most
$W_0s/((t-W_0)(u-W_0))$. This gives the second term of \eqref{Rsharp}.

Theorem~\ref{Rmain} now allows the stronger choices
\begin{equation}\label{Rrefined}
   v=\frac{1.20-.66m}{m\sqrt{1-W_0^2}},\qquad \kappa=.505 .
\end{equation}
Indeed \eqref{Rellipse} gives $|S_\pm|\le W_0v$ and $|S_\pm|<.185$.
Use $1-C_\pm=S_\pm^2/(1+C_\pm)$ and
$1/(1+\sqrt{1-.185^2})<.505$. The mean and difference estimates
otherwise apply verbatim. We return to writing $m$ for the large group
mass bound.

\subsection{Using a third direction}
The pointwise estimate will be more effective if we constrain the
observations with large $|y|$. Order the two poles so that $Y=\max_k|y_k|$
is attained with positive sign at an observation $A$. For $Y\ge .85$
let $z_0$ be the left endpoint of the relevant interval in the table.
For that interval put $P(y)=b(-y-q)_+^2$.
\begin{center}
\begin{tabular}{cccc}
\toprule
type & range of $Y$ & $q$ & $b$\\
\midrule
61 & $[0,.85]$ & \multicolumn{2}{c}{$P=0$}\\
62 & $[.85,.90]$ & $.781$ & $.168$\\
63 & $[.90,.95]$ & $.712$ & $.134$\\
64 & $[.95,1]$ & $.612$ & $.105$\\
\bottomrule
\end{tabular}
\end{center}
For every observation $k$,
\begin{equation}\label{Rthird}
                 g(t_{Ak})\ge P(y_k).
\end{equation}
Indeed if $a=-y_k>q$, comparison of the components perpendicular to
the $y$ axis gives $t_{Ak}\le\cos((\arcsin z_0+\arcsin a)/2)$.
At $a=q$ this upper bound is at most $h$ since
$q\ge(2\sqrt2\sqrt{1-z_0^2}+z_0)/3$. Its downward slope has magnitude
at least $\sqrt{2/3}/(2\sqrt{1-q^2})$ thereafter. For $0\le t\le h$,
$g(t)\ge .4(h-t)^2$ by the factored formula, and
$b\le .4/(6(1-q^2))$ in all three rows. This proves \eqref{Rthird}.

For the two large poles select mass $m$ from each. When $P$ is nonzero
also select $.325m$ at $A$, available since $.95/n>.325m$.
The two poles have $|y|\le\sqrt{1-.82^2}<.573$, so $A$ is distinct
from both in this case and the penalty vanishes at both poles.
Count edges touching the poles, then edges from $A$ to observations
with positive penalty. This gives
\begin{equation}\label{Raccount}
 G_0\ge 2m\big(G_i+G_j+.325\av P(y)\big)-2m^2g(c).
\end{equation}
Only the edge between the poles requires a correction. In particular,
the penalty is paid out of actual errors on other edges.

\subsection{Certificate for the two goals}
For each band in the coefficient table, the pointwise inequality is
\begin{multline}\label{Rlocal}
 g(t)+g(u)+.325P(y)+kI-\frac{(kI)^2}{4a}\\
 \ge \beta+a_x x+a_y y+B(x^2-1/3)+C(y^2-1/3)+2Dxy ,
\end{multline}
where $k\ge0$ and $I$ is from \eqref{RlowerI}. Types 24 and 25 use
the first choices of $v,\kappa$, with type 25 also taking the smaller
sine bound using \eqref{Rsharp}. Types 61--65 use \eqref{Rrefined}
and the smaller sine bound. Types 61--64 have $a=7$ and restrict
$|y|$ to the upper endpoint in the table. The other types have $a=6$,
$P=0$ and no such restriction. The respective tuples of constants
were found using linear programs on sampled points. The proof uses
the subsequent verifications over continuous domains.

Since $k\widetilde J/r\ge kI-(kI)^2/(4a)-a(1/r-1)^2$, taking
expectations and using Lemma~\ref{Rtangent} gives
\[
 G_i+G_j+.325\av P(y)\ge\beta-fR-a\eta^2,\qquad
 f=\sqrt{B^2+C^2+2D^2-(B+C)^2/3}.
\]
For the first goal assume both poles are large and apply \eqref{Raccount}.
For the second assume $G_0\ge.222(G_i+G_j)$, use unrestricted types
only, and set $m=.111$ with zero edge correction. In both instances
write $g_{\rm up}$ for an upper bound on $g(c)$ in the first test and
zero in the second. With $s$ the left endpoint of the current $w$ interval
in \eqref{Rcombined}, we check $2maH\le1.34$ and obtain
\begin{equation}\label{Rscalar}
 \dd> 2mH(\beta-mg_{\rm up})+a_0
     -\frac{(a_1+2mHf)^2}{4Q}.
\end{equation}
The right side exceeds $\dd$ throughout the covering in
\texttt{check\_strips}, giving both contradictions in \eqref{Rgoals}.

\section{Counting the large directions}
\begin{lemma}[Five points]\label{Rfive}
For five points of the Bloch sphere with all ten overlaps at most $.82$,
\[
                       \sum_{i<j}g(t_{ij})>.046001 .
\]
\end{lemma}
\begin{proof}
Here is the domain reduction for the interval computation. In a
counterexample every squared overlap exceeds $.07$ since
$g(.265)>.046001$ and $g$ decreases on $[0,.265]$. The largest squared
overlap $p$ is at least $3/8$ by nonnegativity of the squared norm of
the sum of the five points. Put the two points attaining $p$ at
$(\sqrt p,\pm\sqrt{1-p},0)$. If the remaining points have squared overlaps
$q_i,r_i$ with the two poles, their coordinates are
\[
 x_i=(q_i+r_i-1)/\sqrt p,\quad y_i=(q_i-r_i)/\sqrt{1-p},\quad
 z_i=\pm\sqrt{1-x_i^2-y_i^2}.
\]
By relabeling and reflection take $q_1$ largest of the six, $q_2\ge q_3$
and $z_1\ge0$. Enumerate the four sign choices for $z_2,z_3$. This leaves
seven real variables. The routine \texttt{five\_points} covers
$3/8\le p\le.6724$, $.07\le q_i,r_i\le p$. It discards impossible orderings,
negative radicands, a further squared overlap larger than $p$, or a lower
bound on the sum exceeding $.046001$. All boxes are discarded.
\end{proof}
By \eqref{Rgoals}, five large groups would contribute more than
$2(.0848)^2(.046001)>.000661463$ to $G_0$, contrary to \eqref{Rdeficit}.

\subsection{Keeping the direction of the moment error}
The second assertion of \eqref{Rgoals} constrains every close pair. Simply
summing it loses information. In particular, a large group forces a
positive deviation $d_i$ when its mass exceeds $1/4$. We keep track
of that deviation in the tangent bounds before summing.

Write $\xi=5.4$, $V=1/3+.817R$ and $T=1+.817\xi R$. For this argument
use the following constants.
\begin{center}
\begin{tabular}{cccccc}
\toprule
$n$ & $q$ & $L$ & $D$ & minimum rows in large groups & boxes\\
\midrule
23 & $1/23$ & $.0552$ & $.228$ & 11 & $19474$\\
29 & $2/29$ & $.0461$ & $.193$ & 14 & $24045$\\
30 & $2/30$ & $.0463$ & $.196$ & 14 & $31458$\\
\bottomrule
\end{tabular}
\end{center}
The target is the strict inequality
\begin{equation}\label{RtotalL}
 \sum_{i\ {\rm large}} p_i(p_i-q)(1-\xi d_i)>2L .
\end{equation}
Indeed $d_i\ge p_i/(1-p_i)-1/3$ by applying Cauchy--Schwarz to the
remaining mass in the direction $u_i$ and using zero mean. For a
large group $p_i>q$. On $q\le p<1$ the polynomial checks after clearing
$1-p$ give
\[
 (p-q)\left(1-\xi\left(\frac p{1-p}-\frac13\right)\right)\le D,\qquad
 p(p-q)\left(1-\xi\left(\frac p{1-p}-\frac13\right)\right)\le L .
\]
Thus \eqref{RtotalL} forces at least three large groups and their combined
mass exceeds $2L/D$. If $p_i^0$ denotes the group multiplicity divided
by $n$, then
\begin{equation}\label{Rtv}
 \tfrac12\sum_i |p_i-p_i^0|\le
 \frac1{2n}\sum_j |r_j^2-1|\le\eta
\end{equation}
by Cauchy--Schwarz. Hence the large groups together contain more than
$n(2L/D-.0223)$ rows, giving the stated counts.

To prove \eqref{RtotalL} we use the same matrix $F$ as in the integer
argument, now indexed by groups. Let
\[
 \mathcal A=\sum_{i\ne j}p_i p_j F_{ij}
                      \big(1-\xi(d_i+d_j)/2\big).
\]
Using the exact row sums $\sum_j p_jF_{ij}=1/4+9d_i/16$ gives
\begin{align*}
 \mathcal A
 &=\tfrac14-q+\tfrac9{16}R^2
   -\xi\big((\tfrac14-q)R^2+\tfrac9{16}\av d^2\big)
   -\sum_i p_i(p_i-q)(1-\xi d_i).
\end{align*}
For small groups $p_i^0\le q$, $p_i\le1.08q$ and $0<1-\xi d_i\le T$.
Their total contribution to the last sum is at most $1.08qT\eta$
by \eqref{Rtv}. As $\av d^2\le VR^2$, failure of \eqref{RtotalL} gives
\begin{equation}\label{RAtest}
 \mathcal A\ge A=\tfrac14-q+\tfrac9{16}R^2-2L
 -\xi(\tfrac14-q+\tfrac9{16}V)R^2-1.08qT\eta .
\end{equation}

The remaining calculation finds constants $B>0$ and $\kappa\ge12.1T$
depending only on the box of $(R,\eta,w)$, such that
\begin{align}
 F_{ij}(G_i+G_j)&\ge B\big[F_{ij}(1-\xi(d_i+d_j)/2)-\kappa g(t_{ij})\big]
                  \quad(i\ne j),\label{Rorient}\\
 \left(\frac{2P}{B}+\kappa\right)G_0&<A,\qquad
                  P=\tfrac14+.46R-.95/n .\label{Rendgap}
\end{align}
Multiplying \eqref{Rorient} by $p_i p_j$ and summing gives
$B(\mathcal A-\kappa G_0)\le2P G_0$ because the off-diagonal weighted
row sums of $F$ are bounded by $P$. This contradicts \eqref{RAtest}.

Here are details for checking \eqref{Rorient}. For $c=t_{ij}\le.6958$
one has $F_{ij}\le12.1 g(c)$ by monotonicity of
$g(c)/(c^2-1/3)^2=\gamma(1-c)(c+1+2h)/(c+h)^2$ with continuous
extension at $h$. Thus the right side of \eqref{Rorient} is nonpositive.
For $c\ge.6958$ we can use the unrestricted tangent rows of
\eqref{Rlocal}. In the coordinates of the poles, the mean of the two
deviations $d_i,d_j$ equals
\[
 c^2(M_{11}-1/3)+(1-c^2)(M_{22}-1/3).
\]
Adding $\xi B$ times this expression to the averaged inequality
replaces the two quadratic coefficients $B_x,B_y$ (formerly $B,C$)
by $B_x+\xi Bc^2,B_y+\xi B(1-c^2)$ in the formula for $f$.
Call the result $f'$. It suffices that
\[
      \beta-f'R-6\eta^2 \ge B(1-\kappa g(c)/F_{ij}).
\]
For $.6958\le c\le.82$ the nine additional rows have $k=0$,
so we omit the $6\eta^2$ term and use the decreasing ratio $g/F$
at the upper endpoint of the overlap band. For larger $c$ we simply
drop the term involving $g$. This is the point at which the orientation
of the deviation affects the count.

The routine \texttt{at\_least\_three} uses width $.001$ in $w$ and
subdivides $0\le R\le.088$, $0\le\eta\le.0223$. It obtains a strict
upper bound $G$ for $G_0$ from \eqref{Rcombined} using the better of
the tuples with $W_0=.06,.07$ and $s$ equal to the lesser of $W_0$
and the left endpoint in $w$. On each retained box take $\kappa$
to be an upper bound for $\max(14.3,12.1T)$ and take $B$ to be an
upper bound for $2PG/(A-\kappa G)$ after checking positivity of the
denominator. This ensures \eqref{Rendgap}. All bands pass the test
for \eqref{Rorient}, proving \eqref{RtotalL} and Theorem~\ref{Rlarge}.

\section{Verification details}
Place the two source files in one directory. The Python program reads
the coefficient array from the C++ file. The following commands run
both parts.
\begin{verbatim}
python3 relative_check.py
g++ -O3 -std=c++17 -ffp-contract=off -fopenmp \
    check_tangents.cpp -o check_tangents
./check_tangents
\end{verbatim}
The Python checks use rational arithmetic and upper bounds for square
roots by integer square root. Polynomial checks use interpolation in
the tensor Bernstein basis and bisection by de Casteljau's algorithm.
In particular the degrees in the two variables for the main phase
inequality after substitution are at most $(7,3)$, and for the pair
minorant they are at most $(4,4)$. The strip assignments specify the
goal, $n$, a band in $\sqrt{(1-c)/2}$ in units of $10^{-4}$, an
interval of $w$ in units of $10^{-3}$, and indices in the two coefficient
arrays. The first goal uses flag 1 and the second flag 0. Coverage requires
either an unrestricted row or all four ranges for $Y$. The smallest
verified margin in \eqref{Rscalar} was greater than $2.56\cdot10^{-8}$.

The C++ program uses IEEE binary64 arithmetic rounded to nearest,
including correctly rounded square root, with contraction disabled.
Every interval arithmetic operation that can incur rounding error pads
outward by $2^{-46}(1+|z|)$ at a computed endpoint $z$. This dominates
the rounding of the operation and the padding itself. Exact signs,
minima, maxima and intersections need no padding. The tangent rows store
the band, a fixed multiplier one, the upper bound $W_0$ in thousandths,
the type, and $(\beta,a_x,a_y,B,C,D,-k)$ in units of $10^{-7}$.

The tangent checker writes $c=1-2b^2$ and sets
$X=(1-m^2)/(1+m^2)$, $Y=2m/(1+m^2)$. Its sphere coordinates are
\[
 x=2X^2-1,\qquad y=\pm4XYq/(1+q^2),\qquad z=2XY(1-q^2)/(1+q^2),
 \qquad 0\le m,q\le1 .
\]
Both signs are tested. Reflection in $z$ preserves the bounds. Boxes
outside the allowed overlap or $|y|$ range are discarded. The remaining
boxes are checked directly or by a mean value enclosure with interval
first derivatives. On a tie the derivative enclosure for a minimum
contains both branches, and absolute and positive parts are handled
similarly. Restricting to line segments gives the enclosure also across
the branch changes. The quartic in this test uses $1.09807621$ and
$-.34807622$ as lower coefficients.

\enlargethispage{3\baselineskip}For Lemma~\ref{Rfive}, the table for $g(\sqrt x)$ uses
$\max(0,g_-(\sqrt x))$ rounded down on a mesh of width $10^{-5}$.
The true function decreases up to $1/3$ and then increases through $.6724$
(and through $.6726$). Grid indices are moved outward, with a zero
bound in a neighborhood of the minimum. The sum of ten lower bounds
uses an extra $10^{-11}$ comparison margin. The run checked
$2{,}271{,}480$ boxes for the five points and $37{,}423{,}898$ boxes for
the $314$ tangent inequalities. 

\clearpage\part{A direction occurring once}\label{single}
\begin{theorem}[Computer-assisted]\label{Sresult}
For the three values of $d$ below, the minimum coherence of $n=d+2$
unit vectors in $\C^d$ is $1/(L_n-1)$. In the first two rows take
the largest real root.
\[
\begin{array}{cclc}
d & n &\text{Defining equation for } L=L_n &\text{Gale multiplicities}\\ \hline
21&23&(L-5)^2(L-12)=90(L-11)&5,6,6,6\\
27&29&(L-8)^2(L-14)=168(L-15)&7,7,7,8\\
28&30&L=(30+\sqrt{2692})/4 &7,7,8,8
\end{array}
\]
Every optimizer is equiangular with the indicated multiplicities
and is unique up to a unitary, individual phases, permutation and
complex conjugation.
\end{theorem}

\section{From phases to neighbors}
We start with $n=23$, $L=L_{23}$. As in Part~\ref{rel}, maximize the second eigenvalue
$\lambda$ of a Hermitian $n\times n$ matrix $S$ with diagonal one and
entries of modulus at most one. Take orthonormal top eigenvectors
as the columns of $U\in\C^{n\times 2}$. Write
\[
 U^*e_i=\sqrt{2/n}\,r_i x_i,\quad \norm{x_i}=1,\quad
 x_ix_i^*=(I+u_i\cdot\sigma)/2,\quad
 t_{ij}=|x_i^*x_j|=\sqrt{(1+u_i\cdot u_j)/2},
\]
where $\sigma$ denotes the Pauli matrices. A direction is a line $\C x_i$.
We use Theorems~\ref{Rmain} and~\ref{Rlarge} and the estimates in Sections~\ref{Rsetup}, \ref{Rphases} and~\ref{Rmultiplicity}. In particular $SU=\lambda U$. Writing $\ph(z)=z/|z|$, we have
\[
 W=I+w\,l\cdot\sigma,\quad l\in\sph^2,\qquad
 S_{ij}=\ph(x_i^*Wx_j),\quad
 0\le w<.068,\quad t_{ij}>.27,\quad w<.185t_{ij}.
\]
At most four directions occur at least twice. We show that none occurs
exactly once.

\subsection{Moments and error bounds}
Let $\nu_i=r_i^2/n$, with each original row counted separately. Then
$\sum_i\nu_i=1$, $\av u=0$, and we put
\[
 Q_M=M-I/3,\; M=\av uu^\top,\;
 R=\norm{Q_M}_F,\; d_i=u_i^\top Q_Mu_i,\;
 \eta^2=\frac1n\sum_i(1-r_i)^2=\av (1/r-1)^2 .
\]
We have $R<.088$ and $\eta<.0223$. Define
\[
 \gamma=(6\sqrt3-9)/4,\qquad
 g(t)=\tfrac14-t+\tfrac34t^2+\gamma t^2(1-t^2),\qquad
 G_i=\sum_j\nu_j g(t_{ij}),\quad G_0=\sum_i\nu_i G_i.
\]
The function $g$ is nonnegative on $[0,1]$ and vanishes at $1/\sqrt3$
and $1$. Put $\delta=.000661463$. For each row $(W_0,A',b',K',L')$
of \texttt{phase} in the code, scaled by $10^{-6}$, take $v=\min(w,W_0)$
and put
\begin{align*}
 H&=1-K'v^2,\qquad Q=.087+v^2(L'-A')/4,\\
 a_0&=v^2(A'/18-b'/2),\qquad a_1=.1365A'v^2.
\end{align*}
The estimate from Section~\ref{Rphases} is
\begin{equation}\label{Sbudget}
          H G_0+a_0-a_1R+QR^2+1.34\eta^2<\delta .
\end{equation}
The rational checker verifies the two polynomial conditions of that
section for all ten rows used here, including eight additional choices.

We will use
\begin{equation}\label{Smass}
                     p_0=.0422\le \nu_i\le .047=p_1.
\end{equation}
Indeed $r_i>.979$ and $r_i^2<1.08$ by Part~\ref{rel}, so take $a=.95/23$
as an initial lower bound on every mass. Write $\alpha=(1+\sqrt3)/4$ and
$D=.072R+(\delta-.087R^2-1.34\eta^2)/(2a)$.
The radial inequality in Section~\ref{Rmultiplicity} gives
\[
 \alpha(1-r_i)\le D+\sqrt{1/2-\alpha^2+2\alpha D}\,\eta+\alpha\eta^2/2.
\]
The square root is at most $.232$ since $D\le .072(.088)+\delta/(2a)$.
Completing the squares in $R,\eta$ bounds the right side by
\[
 \delta/(2a)+\frac{.072^2}{4(.087/(2a))}
           +\frac{.232^2}{4(1.34/(2a)-.342)}<.010086.
\]
This gives \eqref{Smass}.

\section{Choosing one neighbor}\label{Sstar}
Suppose row $i$ is a singleton, and put
\[
 p=\nu_i,\qquad X=G_i,\qquad h=G_0/(2p),\qquad c_j=t_{ij}.
\]
We reserve all edges at $i$ for $X$. Consider the set
$\mathcal N=\{j\ne i:c_j\ge .8\}$. For $j\in\mathcal N$ let
\[
 Y_j=\sum_{\ell\ne i}\nu_\ell\,\omega(c_j,c_\ell)g(t_{j\ell}),
 \quad
 \omega(c,t)=
 \begin{cases}
  1 & t<.8,\\
  \tfrac12+\max(-.18,\min(.18,10(c-t))) & t\ge .8 .
 \end{cases}
\]
Since $\omega(c,t)+\omega(t,c)=1$ when $c,t\ge .8$, counting
unordered pairs gives
\begin{equation}\label{Scharge}
            pX+\sum_{j\in\mathcal N}\nu_jY_j\le G_0/2=ph .
\end{equation}

We need a lower bound on the mass available for choosing $j$. Set
\[
 F(t)=\big((3t^2-1)/2\big)^2,\qquad
 T(t)=F(t)-A(t^2-1/3)-B-Cg(t).
\]
Choose the row corresponding to $w$ below. Either choice at a shared
endpoint works. The exact polynomial check gives $T(t)\le0$ on
$[0,c_0]$ and $T(1)>0$.
\begin{center}
\begin{tabular}{ccrrr}
\toprule
$10^3 w$ & $c_0$ & $10^6 A$ & $10^6 B$ & $10^6 C$\\
\midrule
$[0,20]$ & .838 &436918&22499&10688488\\
$[20,26]$& .824 &361606&14695&11632252\\
$[26,30]$& .815 &324455&12066&11753058\\
$[30,34]$& .805 &299571&11207&11271760\\
$[34,68]$& .800 &287682&10797&11041810\\
\bottomrule
\end{tabular}
\end{center}
The moment identities $\av c_j^2=1/2$ and
$\av F(c_j)=1/4+9d_i/16$ give
\begin{equation}\label{SD}
 \sum_{j\ne i}\nu_j T(c_j)=D-CX,\quad D=D_0+9d_i/16,\quad
 D_0=\tfrac14-p-A(\tfrac16-2p/3)-B(1-p).
\end{equation}
The index in these averages is $j$ and includes $i$.

\begin{lemma}\label{Sselect}
If $D>Ch$, there exists $j\ne i$ with $T(c_j)>0$ such that
for every $K>0$, with $c=c_j$,
\begin{equation}\label{Supper}
 (1-z)(X+KY_j)\le h-zD/C+z(1-z)KpT(c)/C,\qquad
 z=\frac{C(h-X)}{D-CX}\in[0,1).
\end{equation}
\end{lemma}
\begin{proof}
The positive terms on the left of \eqref{SD} sum to at least $D-CX>0$.
They come from indices in $\mathcal N$. Choose an index minimizing
$Y_j/T(c_j)$ among them. By \eqref{Scharge},
$Y_j\le p(h-X)T(c_j)/(D-CX)$. Now
$(1-z)X=h-zD/C$, which gives the claim.
\end{proof}
The same scalar test will prove $D>Ch$ at $z=1$ and contradict
\eqref{Supper} for $z<1$.

\section{The common phase parameter}
Take distinct directions $i,j$ with overlap $c\ge .8$. In oriented
coordinates their Bloch vectors are $a_\pm=(c,\pm s,0)$, respectively,
where $s=\sqrt{1-c^2}$. An observation $V=(x,y,z')$ has overlaps $t,u$
with the two poles, with $t^2=(1+cx+sy)/2$ and $u^2=(1+cx-sy)/2$.
For this section only write $z$ for $z'$. With unit lifts
$\xi_\pm,\xi$ of $a_\pm,V$, let
\[
 R_\pm=\frac{\xi_\pm^*W\xi}{\xi_\pm^*\xi},
 \quad C_\pm+\mathrm i S_\pm=\ph(R_\pm),\qquad
 \widetilde J=
 \frac{1}{2s}\left(
 \frac{(sx+cy)C_-+z S_-}{u}-
 \frac{(-sx+cy)C_++z S_+}{t}\right).
\]
By the tangent lemma of Part~\ref{rel},
\begin{equation}\label{Sstation}
                    \av(\widetilde J/r)=0 .
\end{equation}
For a pair of scalars $f_\pm$ write
$\bar f=(f_-+f_+)/2$, $\partial f=(f_--f_+)/(2s)$.
Set $S_0=t+u$, $N=1/(2tu)$, and
\[
 J=N(xS_0+cy^2/S_0),\quad B_1=yN(cS_0+s^2x/S_0),\quad
 L_1=yN/S_0,\quad D_1=S_0 N .
\]
Using $t-u=sy/S_0$ gives
\begin{equation}\label{Sexpand}
 \widetilde J=J\bar C+B_1\partial C+zL_1\bar S+zD_1\partial S .
\end{equation}

\begin{lemma}\label{Sdisk}
Put $P=N(y-\mathrm i c z)$ and $Q_\pm=P\mp sN$. There is a
single $\zeta\in\C$, depending on the observation, with
\[
      |\zeta|\le W_1=\frac w{\sqrt{1-w^2}},\qquad
      \ph(R_\pm)=\ph(1+\zeta Q_\pm).
\]
\end{lemma}
\begin{proof}
For $t_+=t$, $t_-=u$, put
$q_\pm=(a_\pm-(a_\pm\cdot V)V)/(2t_\pm^2)$ in $V^\perp$.
The Pauli identity gives
\[
 R_\pm=1+w\, l\cdot V+
 w\big(l\cdot q_\pm+\mathrm i\,l\cdot(V\times q_\pm)\big).
\]
Identify $V^\perp$ isometrically with $\C$ by
$q\mapsto e\cdot q+\mathrm i e\cdot(V\times q)$, choosing the
unit vector $e$ along $q_--q_+$. The two images are $Q_\pm$. Indeed,
\[
 \norm{q_--q_+}=2sN,\qquad
 \norm{q_-}^2-\norm{q_+}^2=4syN^2,\qquad
 -V\cdot(q_-\times q_+)=-2cszN^2 .
\]
The last expression is the imaginary part of the conjugate of the
minus image times the plus image. These identities fix both images.
Replacing $e$ by $l$ multiplies both images by one complex number
of modulus $\sqrt{1-(l\cdot V)^2}$. Divide by the positive real
$1+w\,l\cdot V$ and use
$(1-w^2)(1-a^2)\le (1+wa)^2$ for $a=l\cdot V$.
\end{proof}

\subsection{Two lower bounds for the tangent expression}
Put $m=\min(t,u)$, $v=(1.20-.66m)/(m\sqrt{1-w^2})$ and
$d=wv$. Since $\sqrt{1-m^2}\le1.20-.66m$ and $m\ge.27$,
$|\zeta Q_\pm|\le d<.26$. For $a\in\C$ use the padded modulus
$[a]=\sqrt{|a|^2+10^{-8}}$. Its only purpose is to keep derivatives
bounded during interval evaluation.

For the new bound (mode 1), form
\begin{align*}
 A_2&=z(D_1 N+L_1 P),\\
 C_2&=(J/4+\mathrm i z L_1/2)(P^2+s^2N^2)
                +2PN(B_1/4+\mathrm i z D_1/2),\\
 R_2&=\big(J(|P|^2+s^2N^2)+2B_1 N\Rea P\big)/4,\\
 E_3&=\tfrac58\left([J+\mathrm i zL_1]\frac{d^3}{1-d}
             +[B_1+\mathrm i zD_1]W_1N\frac{d^2(3-2d)}{(1-d)^2}\right).
\end{align*}
Then
\begin{equation}\label{Smode1}
 \widetilde J\ge I_1(w)
   =J-W_1[A_2]-W_1^2\max(0,[C_2]+R_2)-E_3 .
\end{equation}
To see this, expand for $|a|<1$,
\begin{align*}
 \ph(1+a)&=(1+a)^{1/2}(1+\overline a)^{-1/2}\\
 &=1+\mathrm i\,\Ima a+(\Rea(a^2)-|a|^2)/4
                           -\mathrm i\,\Ima(a^2)/2+\cdots .
\end{align*}
Substitution in \eqref{Sexpand} with $a=\zeta Q_\pm$ gives through
second order
\[
 J+\Ima(\zeta A_2)+\Rea(\zeta^2 C_2)-|\zeta|^2R_2 .
\]
The generating function for the sums of absolute coefficients by
degree is $(2-\sqrt{1-x})/\sqrt{1-x}$. These sums are at most $5/8$
in degrees $j\ge3$. A monomial of degree $j$ has mean of modulus
at most $d^j$. By telescoping its $j$ factors, its divided difference
has modulus at most $j d^{j-1}W_1 N$. Summing these tails gives $E_3$,
which stays bounded as $s$ tends to zero.

For more widely separated pairs the code uses mode 0. The refined
sine estimate in Section~\ref{Rmultiplicity} gives
\begin{equation}\label{Smode0}
 \widetilde J\ge I_0(w)=
 J-.505J_+d^2-|z L_1|d
      -\frac{w(|B_1|d+|z|D_1)}{2\sqrt{tu(t-w)(u-w)}} .
\end{equation}
Here $J_+=\max(J,0)$. This uses $|\sin\arg R_\pm|\le d$
and $|\sin\arg R_\pm|<.185$ at the actual value of $w$.

For each fixed observation, both $I_0$ and $I_1$ are nonincreasing
and concave on $[0,.068]$. Indeed all the terms subtracted from $J$
have power series in $w$ with nonnegative coefficients, converging
throughout the interval. For the last factor in $E_3$, use
$\sum_{j\ge3} j d^{j-1}$. Both bounds are unchanged by reflection in $z$.

\section{A lower bound at a selected neighbor}\label{Slocal}
For $b=\sqrt{(1-c)/2}$ a row of \texttt{table} specifies a band in $b$,
a multiplier $K>0$, a phase parameter $w_*$, a mode $m_*\in\{0,1\}$
and seven coefficients $(\beta,a,e,B_x,B_y,B_{xy},-k)$, with $k\ge0$.
Each coefficient is affine in $b$ on the band. Write
\[
 \mathcal P(V)=\beta+a x+e y+B_x(x^2-1/3)+B_y(y^2-1/3)+2B_{xy}xy .
\]
The local check proves, with $I=I_{m_*}(w_*)$,
\begin{equation}\label{Spoint}
   g(t)+K\,\omega(c,t) g(u)+kI-(kI)^2/56\ \ge\ \mathcal P(V)
\end{equation}
throughout $t,u\ge.27$. We use the following interpolation to avoid
rounding $w$ to a coarse upper bound.

\begin{lemma}\label{Sinterp}
Use a row with $w\le w_*$ or a convex combination of two rows on the
same band, with the same $K$ and mode. Write $\lambda_r$ for the convex
weights, and use the corresponding averages for $k$ and $\mathcal P$.
Assume
\[
                  kw\le\sum_r\lambda_r k_r w_r .
\]
For $i,j$ as in Section~\ref{Sstar}, the bound is
\begin{equation}\label{Slower}
 X+K Y_j\ \ge\ L_0+\langle N_0,Q_M\rangle-14\eta^2 ,
\end{equation}
where $N_0$ is the traceless part of the matrix of the quadratic terms
in $\mathcal P$, the pairing is Frobenius, and
\begin{align*}
 C_*&=1-\frac{.505(.068)^2 s^2}{c^2(1-(.068)^2)},\qquad
 U_*=k C_*-k^2/56,\\
 \ell_i&=U_*-\mathcal P(a_+),\qquad
 \ell_j=\big[g(c)+U_*-\mathcal P(a_-)\big]_+,\qquad
 L_0=\beta+p\ell_i+p_0\ell_j .
\end{align*}
\end{lemma}
\begin{proof}
Write $Z=\sum_r\lambda_r k_r I_{m_*}(w_r)$.
By monotonicity and concavity, $k\widetilde J\ge Z$, using weights
$\lambda_r k_r/k$ if $k>0$. For $k=0$ the assertion is immediate.
At each observation,
\[
 \frac{k\widetilde J}{r}\ \ge\ Z-Z^2/56-14(1/r-1)^2.
\]
By concavity of $Z-Z^2/56$ as a function of $Z$, we can therefore
average the inequalities \eqref{Spoint}, then replace their phase
terms by $k\widetilde J/r+14(1/r-1)^2$.

At either pole we have $\widetilde J=\cos\arg R_{\mp}\in[C_*,1]$
using the ellipse estimate of Part~\ref{rel}. Thus
$k\widetilde J/r+14(1/r-1)^2\ge U_*$. At observation $i$, the term involving
$g(u)$ is absent from $Y_j$ and $g(t)=0$. We use just $U_*$, giving
the \emph{signed} correction $\ell_i$. At $j$ we may take the better
of the two bounds, giving the nonnegative correction $\ell_j$.
Averaging with $\nu$ and using \eqref{Sstation}, $\av u=0$ and
$\nu_j\ge p_0$ proves \eqref{Slower}.
\end{proof}

\section{The final scalar test}\label{Sscalar}
Return to $z$ in \eqref{Supper}. For $0\le z\le1$ put
\[
 N_z=(1-z)N_0+z\frac{9}{16C}(a_+a_+^\top-I/3).
\]
For every $w\in[0,.068]$ and $c\in[.8,1]$ with $T(c)>0$, the
checker finds coefficients allowed by Lemma~\ref{Sinterp} and a
phase bound \eqref{Sbudget} for which
\begin{multline}\label{Stest}
 (1-z)L_0+zD_0/C-z(1-z)KpT(c)/C\\
 \quad-\frac{\delta-a_0}{2pH}
 -\frac{(a_1+2pH\norm{N_z}_F)^2}{8pHQ}>0
 \qquad (p_0\le p\le p_1,\quad 0\le z\le1).
\end{multline}
Here $H,Q,\delta-a_0$ are positive and $28pH\le 1.34$.

\begin{proof}[Proof of Theorem~\ref{Sresult} for $n=23$]
For any putative singleton, \eqref{Sbudget} bounds $h$ above by
$(\delta-a_0+a_1R-QR^2-1.34\eta^2)/(2pH)$.
By Cauchy--Schwarz, $\langle N_z,Q_M\rangle\ge -R\norm{N_z}_F$.
Completing the square in $R$ and dropping
$(1.34/(2pH)-14(1-z))\eta^2\ge0$ shows that \eqref{Stest} implies
\begin{equation}\label{Ssep}
 (1-z)(L_0+\langle N_0,Q_M\rangle-14\eta^2)+zD/C
              -z(1-z)KpT(c)/C>h .
\end{equation}
First take $z=1$ and $c=1$. The test at this endpoint uses no
tangent equation, and $T(1)>0$. It gives $D>Ch$ independently of
the neighbor. Lemma~\ref{Sselect} now provides a distinct direction $j$.
Apply \eqref{Ssep} at its $c,z$. In view of \eqref{Slower}, this
contradicts \eqref{Supper}. There are no singletons.

There are therefore at most four directions. After rephasing, $S$
has constant blocks by its phase formula. Also $\lambda\ge L>2n/3$
by the balanced construction of Section~\ref{four}. We can split blocks
to get exactly four if necessary, keeping phases unchanged.
Proposition~\ref{det} and Corollary~\ref{balance} force $\lambda=L$,
balanced multiplicities and a unique block matrix up to the stated
equivalences. Fewer than four directions are impossible since the
four-block compression has rank four for $L>2n/3$ (its two remaining
eigenvalues are negative by the trace and squared trace).

Finally $(LI-S)/(L-1)$ is a Gram matrix of rank $21$.
Conversely any packing of coherence $\mu$ with Gram matrix $G$ gives
a feasible $I+(I-G)/\mu$ with second eigenvalue $1+1/\mu$.
Thus $\mu\ge1/(L-1)$ and equality gives a maximizing matrix, so the
classification applies to every optimizer.
\end{proof}

\section{Two further restrictions on multiplicities}
\begin{proposition}[Computer-assisted]\label{Sdouble}
For $n=29,30$, no direction of the maximizing matrix occurs exactly
twice. Consequently a maximizer in either order with more than four directions must have a singleton.
\end{proposition}
\begin{proof}
We give the changes needed to apply the same argument. Suppose
$\mathcal I$ consists of the two rows in one direction, and let $i$
be a representative. Put $p=\sum_{\ell\in\mathcal I}\nu_\ell$.
Use $X=G_i$, $h=G_0/(2p)$ and keep both rows in the distribution
$\nu$. Exclude all of $\mathcal I$ from $\mathcal N$, the sum defining
$Y_j$ and the sum on the left of \eqref{SD}. Because $g(1)=0$ and
the two rows have identical overlaps, \eqref{Scharge} and \eqref{SD}
remain valid with the total mass $p$. This gives Lemma~\ref{Sselect}
without further changes.

Use the following common bounds from Part~\ref{rel} in both sizes,
with the larger deficit bound of the two.
\[
 \delta=.000641978,\quad w<.069,\quad t_{ij}>.24,\quad
 w<.185t_{ij},\qquad .95/n\le\nu_j\le1.08/n .
\]
Thus $.0633\le p\le .075$ and $\nu_j\ge.0316$ at the selected neighbor.
Use the cutoff row $c_0=.805$ for the full interval of $w$.
The proofs of \eqref{Smode1} and \eqref{Smode0} still apply, since now
$d\le .069(1.20-.66\cdot .24)/(.24\sqrt{1-.069^2})<.301$.

In \eqref{Spoint} and Lemma~\ref{Sinterp}, replace $14$ by $8.5$,
$56$ by $34$, and $.068$ in $C_*$ by $.069$. Both observations
at the first pole have the signed correction $\ell_i$, giving the
same $p\ell_i$ as before. Use $.0316\ell_j$ at the second pole.
The final test \eqref{Stest} is unchanged with this $L_0$, the new
$p$ interval and the condition $17pH\le1.34$.
The second table in the verifier certifies these tests, giving the
same contradiction. Theorem~\ref{Rlarge} limits the number of
directions of multiplicity at least three to four, so if there is
no singleton the four-block argument applies.
\end{proof}

\begin{proposition}[Computer-assisted]\label{Stwo}
For $n=29,30$ there is at most one singleton.
\end{proposition}
\begin{proof}
Suppose there are two singleton rows $i,h'$. Order them so that
$X=G_i\le G_{h'}$. Put $p=\nu_i$, $q=\nu_{h'}$ and $a=t_{ih'}$.
A convenient common mass interval is
\[
                 .03218\le p,q\le .0373 .
\]
For the lower endpoint use the radial argument for \eqref{Smass}
with initial mass $.95/30$, deficit $.000641978$ and square root
bound $.237$. For the upper endpoint use $1.08/29$.

Exclude both $i,h'$ from $\mathcal N$. Define $Y_j$ as before,
except that the weight on the observation $h'$ is now $1/2$
regardless of overlap. We reserve half the cost of the second
singleton. Counting edges now gives
\[
 pX+\tfrac12 qG_{h'}+\sum_{j\in\mathcal N}\nu_jY_j
       \le G_0/2+pqg(a)/2.
\]
Indeed only the edge $ih'$ can be overcounted, by half its cost.
Consequently, with
\[
 P=p+q/2,\qquad \hat h=\frac{G_0}{2P}+\frac{pq}{2P}g(a),
 \qquad D'=D-qT(a),
\]
we have $\sum_{j\in\mathcal N}\nu_jY_j\le P(\hat h-X)$.
The analogue of \eqref{SD} off the two rows has right side $D'-CX$,
where $D$ still uses $p$. Thus whenever $D'>C\hat h$,
Lemma~\ref{Sselect} applies with $(P,\hat h,D')$ in place of $(p,h,D)$.

To account for the special observation $h'$, the third table gives
an eighth coefficient $e_*$ at each endpoint. In addition to
\eqref{Spoint}, the local check proves
\begin{equation}\label{Sextra}
 .65g(t)+\tfrac12 K g(u)+kI-(kI)^2/46+e_*\ \ge\ \mathcal P(V),
\end{equation}
using $46$ in place of $56$ also in \eqref{Spoint}.
Here and below use $.069$ and $.24$ for the phase and overlap bounds,
as in Proposition~\ref{Sdouble}. Interpolate $e_*$ like the other
coefficients. The contribution of $h'$ in the actual sum uses
$g(a)$ in full. The proof of Lemma~\ref{Sinterp} therefore gives
\[
 X+KY_j\ge L'_0+.35qg(a)+\langle N_0,Q_M\rangle-11.5\eta^2,\qquad
 L'_0=\beta+p\ell_i+.03218\ell_j-q e_*,
\]
with $U_*=kC_*-k^2/46$ in the pole corrections.

Use the cutoff rows $.838,.824,.800$ for $10^3w$ in $[0,23]$,
$[23,33]$ and $[33,69]$, respectively. For these rows we have
\[
 \frac{p}{2P}\le .35,\qquad
 T(a)+.35C g(a)\le T(1).
\]
For the latter inequality drop the nonpositive term $-.65C g(a)$
and maximize the remaining convex quadratic in $a^2$ at an endpoint.
The larger value is at $1$. In particular, for $0\le z\le1$,
\begin{equation}\label{Sabsorbed}
 (1-z).35qg(a)+zq\frac{T(1)-T(a)}C\ge \frac{pq}{2P}g(a).
\end{equation}

The global check verifies \eqref{Stest} with $L'_0$ in place of $L_0$,
$D_0-qT(1)$ in place of $D_0$, and $P$ replacing the explicit $p$
in the remaining three terms. All four corners of the $(p,q)$ rectangle
are tested. The expression is jointly concave since the nonlinear
dependence on the masses reduces to a nonpositive multiple of $1/P$.
Also $23PH\le1.34$. Completing the square as before and adding
\eqref{Sabsorbed} gives $D'>C\hat h$ at $z=1$.
For the selected neighbor it gives a strict contradiction to the
modified \eqref{Supper}, proving the proposition.
\end{proof}

\subsection{The possible multiplicities}
By Theorem~\ref{Rlarge} and Propositions~\ref{Sdouble} and \ref{Stwo},
there are at most four repeated directions and at most one singleton.
Only the case of exactly five directions needs attention. A direction
of mass $a$ satisfies $a/(1-a)\le 1/3+.817R$ by zero mean and
Cauchy--Schwarz in that direction. Consequently $a<.289$.
The radial estimate for a large group in Section~\ref{Rmultiplicity}
gives $r_i>.988$ for its rows. Nine such rows have mass at least
$9(.988)^2/30>.289$. Thus the four repeated counts, in decreasing
order, are among the following lists.
\begin{center}
\begin{tabular}{cl}
\toprule
$n$& Repeated counts\\
\midrule
29 & $(7,7,7,7)$, $(8,7,7,6)$, $(8,8,6,6)$, $(8,8,7,5)$, $(8,8,8,4)$\\
30 & $(8,7,7,7)$, $(8,8,7,6)$, $(8,8,8,5)$\\
\bottomrule
\end{tabular}
\end{center}

\section{Five directions and a change of coordinates}\label{Smob}
The two columns of $U$ were chosen orthonormal, but the equation
$SU=\lambda U$ survives right multiplication by any invertible
$2\times2$ matrix. On the Bloch sphere such a matrix acts as a
M\"obius map, which can carry any three distinct directions to any other
three. Hence every invertible change of basis in the kernel
is available when bounding the objective from above, and we may
choose the one that gives the best bound.

\begin{lemma}\label{Schange}
Suppose the Gale directions have multiplicities $m_i$. Make any
projective linear change of the directions, possibly followed by
complex conjugation. Write $t'_{ij}$ for the new overlaps. Then
\[
                \lambda\le\lambda_{\max}
                \big[\sqrt{m_i m_j}\,t'_{ij}\big]_{ij}.
\]
\end{lemma}
\begin{proof}
Right multiply $U$ by an invertible matrix realizing the desired
change on its row lifts, and call the result $Y$. Conjugation
does not affect absolute inner products. Since $SY=\lambda Y$,
\[
 \lambda\norm Y_F^2=\tr(Y^*SY)\le
           \sum_{k,\ell}|(YY^*)_{k\ell}|.
\]
This last expression is the quadratic form of the full matrix of
overlaps evaluated at the vector of row lengths. Compressing that
matrix to the normalized group indicators gives the stated bound.
\end{proof}

We first place the four repeated directions at the Bloch vectors
\begin{equation}\label{Sdisphenoid}
 u_i=\epsilon_i\odot b,\quad b\in\sph^2,\quad b_j\ge0,\qquad
 (\epsilon_i)_{i=1}^4=
 \begin{pmatrix}1&1&1\\1&-1&-1\\-1&1&-1\\-1&-1&1\end{pmatrix}.
\end{equation}
Here $\odot$ is componentwise multiplication. Indeed the three double
transpositions of four distinct points of $\mathbb{CP}^1$ preserve
their cross ratio and are realized by projective linear maps.
Together with the identity they form a Klein four-group. Its inverse
image in $\mathrm{SL}_2(\C)$ is finite, so averaging an inner product
and changing basis makes the group unitary. Its three nonidentity
rotations on the Bloch sphere are half-turns about mutually orthogonal
axes, since they are distinct commuting half-turns. Order the axes
according to the images of the first point and choose their signs to
make its coordinates nonnegative. Orthogonal changes of coordinates
on the sphere come from unitaries and conjugation. This proves
\eqref{Sdisphenoid} in the prescribed order. Write $u_5=v\in\sph^2$ for
the singleton. We now have only the four parameters of $(b,v)$.

For a further transformation choose $w\in\R^3$, $\norm w<1$.
Here $w$ is a free vector, distinct from the earlier scalar parameter.
Apply $(I+w\cdot\sigma)^{1/2}$ to the lifts, then renormalize. With
$d_i=1+w\cdot u_i$ the new overlaps satisfy
\begin{equation}\label{Stransform}
 d_i d_j(t'_{ij})^2=Q_{ij}
       =d_i d_j-\tfrac12(1-\norm w^2)(1-u_i\cdot u_j).
\end{equation}
Indeed squared determinants of two lifts are multiplied by
$1-\norm w^2$ before normalization.

Set $m_5=1$ and $L=L_n$. We seek a $w$ such that the matrix
\begin{equation}\label{Smatrix}
 D_{ii}=(L/m_i-1)d_i,\qquad D_{ij}=-\sqrt{Q_{ij}}\quad (i\ne j)
\end{equation}
is positive definite. This is the congruence of $LI$ minus the matrix
in Lemma~\ref{Schange} by $\diag(\sqrt{d_i/m_i})$. It suffices to prove
strict positivity on nonzero nonnegative vectors, since
$D$ has nonpositive off-diagonal entries.
This would imply $\lambda<L$, contradicting the balanced construction.

\subsection{Checking a product of spherical patches}
A patch is obtained by fixing a largest coordinate to $1$ or $-1$,
varying the other coordinates in a square, then normalizing.
Let $p$ be the normalized center of the square and $x_j$ the four
normalized corners. Every point of the patch belongs to
\[
            \operatorname{conv}\{x_j,\ x_j/(p\cdot x_j):1\le j\le4\}.
\]
Indeed its ray contains a convex combination of the $x_j$ of norm at
most one. It also meets the tangent plane $p\cdot x=1$ in a convex
combination of the four rescaled corners, of norm at least one.
All the scalar products in the denominators are positive on the
patches used. Moreover if the four unit corners lie in a spherical
cap of angular radius less than $\pi/2$, the whole patch does.

There is a useful convexity in \eqref{Smatrix}. For $i,j\le4$,
let $r$ be the coordinate on which the two signs agree, and let
$s,t$ be the others. On the sphere,
\begin{equation}\label{Snorm}
 \sqrt{Q_{ij}}=\sqrt{(u_{ir}+w_r)^2+(w_su_{it}-w_tu_{is})^2}.
\end{equation}
This follows by expanding \eqref{Stransform}. The right side extends
to a convex function of $b$. For $i\le4$, fix $\rho_i>0$ throughout the
product of patches and use
\[
 \sqrt{Q_{i5}}\le\max\left(0,\frac{Q_{i5}+\rho_i^2}{2\rho_i}\right).
\]
The right side is separately convex in $b$ and $v$, since $Q_{i5}$
is separately affine. Consequently the resulting lower bound on
$X^\top D X$ for $X\ge0$ is separately concave. It suffices to test
positive definiteness at the $8\cdot8$ pairs of vertices. This
argument uses the displayed extensions off the sphere, where
\eqref{Snorm} need not agree with \eqref{Stransform}.

A cheaper preliminary test takes $w=0$. Since $\sum_{i=1}^4u_i=0$,
we have $\sum_{i=1}^4Q_{i5}=2$. Thus if the first four rows and
columns of $D$ form a matrix strictly above $2I/(L-1)$, the Schur
complement proves the desired result for every $v$. The convexity
argument again allows the eight-vertex test in $b$.

\section{The boundary where the singleton merges}\label{Sboundary}
The preceding strict test cannot cover the entire closed domain.
If the fifth direction coincides with one of the four, the merged
counts can be balanced. We show strict positivity throughout a
neighborhood punctured at each of these equality cases.

Suppose merging into group $j$ gives counts $M_i=m_i+\mathbf1_{i=j}$
in $\{7,8\}$. Write $p=8,q=7$. We describe a center $b_*,v_*=u_j(b_*)$
and a fixed transformation $w_*$ for each such merge. At this center
the matrix of Lemma~\ref{Schange} has largest eigenvalue $L$, stationary
under arbitrary motions of its directions. A longitudinal transformation
$w=\omega e$ along a unit axis $e$ sends a Bloch height $z$ to
$(z+\omega)/(1+\omega z)$, preserving azimuth. This follows by using
diagonal matrices in a basis with third axis $e$.

\paragraph{The case $n=29$.}
Put $b_*=(1,1,1)/\sqrt3$ and take $e$ to be the unique heavy vertex
of mass count $p$. Set
\[
 c=-p/\sqrt{4(L-p)^2-3p^2},\qquad w_*=\frac{3c+1}{3+c}e.
\]
The transformed light vertices form a triangle at height $c$.
Their overlaps with the heavy vertex and with each other are
$t=\sqrt{(1+c)/2}$ and $r=\sqrt{1+3c^2}/2$, respectively.
On vectors constant on each type, the eigenvalue equation is
\[
        f(L,c)=(L-p)(L-q-2qr)-3pqt^2=0 .
\]
It holds since the cubic for $L$ gives
$2(L-p)(L-q)-3pq=q\sqrt{4(L-p)^2-3p^2}$ by squaring with both sides
positive. Also $f_c=0$ by the formula for $c$. A positive eigenvector
on the individual rows has values $3qt/(L-p)$ on heavy rows and
$1$ on light rows.

\paragraph{The case $n=30$.}
Let $e$ be the positive coordinate axis on which the signs of the two
heavy vertices agree. The first vertex is heavy. Set
\[
 h=(L/p-1)/3,\qquad k=(L/q-1)/3,\qquad
 x=\frac{h+k}{1+hk+\sqrt{(1-h^2)(1-k^2)}} .
\]
Take $b_*$ with coordinate $x$ on this axis and both other coordinates
$\sqrt{(1-x^2)/2}$. Put $w_*=(h-x)e/(1-hx)$.
The two heavy vertices have transformed height $h$, the two light
vertices height $-k$. Their two horizontal diameters are perpendicular.
The cross overlap is $t=\sqrt{(1-hk)/2}$. Now
\[
 f(L,h,k)=(L-p(1+h))(L-q(1+k))-4pqt^2=0 ,
\]
by $L^2-15L-112=0$. We have $f_h=f_k=0$. The individual row values
of a positive eigenvector are $2qt/(L-p(1+h))$ and $1$, respectively.

\paragraph{Why these are stationary points.}
In both cases the positive eigenvector gives the simple Perron root.
The derivative of the largest eigenvalue on the full array of
directions is invariant under the symmetries of the configuration,
including permutations of coincident rows. At $n=29$, the heavy
vertex has zero tangent gradient by the threefold rotation.
Reflection in the meridional plane of each light vertex forces its
gradient to be meridional. These three gradients have equal components
in the direction of increasing height by rotation. The common
height derivative vanishes by $f_c=0$ and simplicity. At $n=30$,
reflections in the two planes of the diameters likewise leave only
the two common height derivatives, which vanish by $f_h=f_k=0$.
Thus all first derivatives vanish, including for motions that split
a repeated direction.

\subsection{A local quadratic form}
Let $r_i$ now denote the individual Perron values just given, with
$r_5=r_j$. At the center the matrix in \eqref{Smatrix} annihilates
the positive vector
\[
                 H_i=m_i r_i/\sqrt{d_i}.
\]
Freeze this vector at its central value. Stationarity gives
$H^\top D' H=0$ for every first derivative there. Indeed one can
differentiate the congruence in \eqref{Smatrix}. Derivatives of the
diagonal factors give zero by the kernel relation, and the remaining
term is a multiple of the first derivative of the simple eigenvalue.

Around either center $a=b_*,v_*$ use tangent coordinates
\[
     a\sqrt{1-x^2-y^2}+x e_1+y e_2,\quad
     e_1=(a_2,-a_1,0)/\sqrt{a_1^2+a_2^2},\quad e_2=a\times e_1.
\]
For $b$ use $|x|,|y|\le2^{-10}$ and for $v$ use $|x|,|y|\le2^{-9}$.
Write $s\in\R^4$ for the four coordinates together. Let $Z$ have columns
$e_i-e_1$ in $\R^5$ for $i=2,3,4,5$, using the standard basis.
By positive rescaling any nonzero nonnegative test vector can be
written as $H+Zz$. Expanding $(H+Zz)^\top D(s)(H+Zz)$ gives a quadratic
form in $(s,z)$ whose matrix is enclosed by
\[
 \begin{pmatrix}
  \big[\tfrac12 H^\top D_{ab}H\big]_{a,b=1}^4
       &\big[H^\top D_a Z\big]_{a=1}^4\\
  \big[H^\top D_a Z\big]_{a=1}^4{}^\top & Z^\top D Z
 \end{pmatrix}.
\]
Here $D_a,D_{ab}$ are first and second partial derivatives enclosed
throughout the box. This uses Taylor's theorem on $H^\top D(s)H$,
the first-order integral formula on $H^\top D(s)Z$, and the value at
$s$ on the last block. The code verifies positive definiteness by
interval elimination for all nine possible balanced merges.
Consequently the strict bound holds for $s\ne0$. The point $s=0$
itself has only four directions.

\begin{proof}[Completion of the proof of Theorem~\ref{Sresult}]
For $n=29,30$ and five distinct directions, the preceding checks cover
every pair $(b,v)$ in \eqref{Sdisphenoid} and give a transformation
contradicting $\lambda\ge L_n$. Hence there are at most four directions.
The four-block argument at the end of Section~\ref{Sscalar} applies verbatim,
giving the coherence, multiplicities and uniqueness.
\end{proof}

\section{Reproducing the checks}
Place the four source files side by side. The commands are
\begin{verbatim}
python3 singleton.py
g++ -std=c++17 -O3 -ffp-contract=off -fopenmp singleton.cpp -o singleton
./singleton
g++ -std=c++17 -O3 -ffp-contract=off -fopenmp five.cpp -o five
./five
g++ -std=c++17 -O3 -ffp-contract=off -fopenmp remaining.cpp -o remaining
./remaining
\end{verbatim}
OpenMP is optional. No optimization solver is required. The Python
program reads the phase and cutoff tables from the C++ source. Using
rational arithmetic, it checks the scalar constants, the mass bounds,
the cutoff polynomials and the phase inequalities. It uses the
Bernstein subdivision procedure of Part~\ref{rel} with degrees $4$ for
the univariate checks and $(7,3)$ for the phase inequality on the square.

The C++ programs assume IEEE binary64 operations and square roots
rounded to nearest, with contraction disabled. Interval endpoints
that require rounding receive outward padding $2^{-46}(1+|x|)$ at
the computed value $x$. This exceeds the rounding errors in computing
the endpoint and its padding. Do not use fast math.

\paragraph{Local check.}
Each row gives the two endpoints in $b$ scaled by $10^4$, $100K$,
$10^3 w_*$, the mode, then eight coefficients scaled by $10^7$
at each endpoint. The last coefficient $e_*$ is zero in the first two tables. The coefficients were found by linear programming
on samples. The verification ranges over continuous variables.
Put $c=1-2b^2$, $s=2b\sqrt{1-b^2}$. With $m,q\in[0,1]$ take
\[
 X'=\frac{1-m^2}{1+m^2},\qquad Y'=\frac{2m}{1+m^2},\qquad
 V=\left(2(X')^2-1,\ \pm\frac{4X'Y'q}{1+q^2},\
                     \frac{2X'Y'(1-q^2)}{1+q^2}\right).
\]
This covers the upper hemisphere. The program checks \eqref{Spoint}
by interval subdivision in $b,m,q$, testing both signs. It uses
$1.09807621$ and $-.34807622$ as lower coefficients of $g$ in
degrees two and four. If a box may cross $t=.8$, the smaller weight
formula is used throughout, valid since the true $g$ is nonnegative.
A direct interval bound or a mean value enclosure with interval
derivatives suffices on each retained box. At branch changes the
derivative intervals include both branches. Applying the enclosure
along segments justifies the test also in these boxes.

\paragraph{Global check.}
The rows cover $0\le b\le .3163$ and $0\le w\le .068$ for $n=23$,
with the upper limit on $w$ raised to $.069$ for $n=29,30$. Between knots
$w_l,w_h$ the weight of the upper row is
\[
 \frac{(w-w_l)k_l}{(w-w_l)k_l+(w_h-w)k_h}
\]
when the denominator is positive. The upper row alone is always
allowed, including below the first knot. The code subdivides $b,w$
and tries the phase tuples. It checks \eqref{Stest} at the two
endpoints of $p$, sufficient by concavity in $p$ after expansion.
In $z$ the negative squared norm expression is concave, so it lies
above each chord. After this replacement the lower bound is quadratic.
For an interval $[l,r]$, if the endpoint values of the left side of
\eqref{Stest} are $x,y$, the middle Bernstein coefficient of this
quadratic is $(x+y-(r-l)^2KpT(c)/C)/2$. The code tests all three
coefficients and bisects as needed. The norm computation uses
\begin{align*}
 \norm{N_0}_F^2&=B_x^2+B_y^2+2B_{xy}^2-(B_x+B_y)^2/3,\\
 a_+^\top N_0a_+&=B_x(c^2-1/3)+B_y(s^2-1/3)+2B_{xy}cs .
\end{align*}
The run checked $250$ local inequalities on $14{,}103{,}638$
boxes and the global comparisons on $118{,}591$ boxes in $b,w$ for $n=23$.
For Proposition~\ref{Sdouble}, the corresponding figures are $91$
inequalities, $7{,}408{,}038$ local boxes and $19{,}427$ global boxes.
Proposition~\ref{Stwo} uses $175$ rows, $15{,}343{,}510$ local boxes
and $2{,}909$ global boxes. Its local test includes \eqref{Sextra}.

\paragraph{Five directions.}
The program \texttt{five.cpp} starts with the eight count lists and
the $3\cdot6$ choices of coordinate charts. It checks the local
matrices once for each of the nine balanced merges. A product of
patches passes the local test if all unit corners are within
Euclidean distances $2^{-10},2^{-9}$ of the respective centers.
The cap argument places the whole patch there, so every tangent
coordinate is bounded as required.

For the other patches, the preliminary test subdivides the first
square down to half-width $1/16$ if necessary. The product test uses
$\rho_i$ near $\sqrt{Q_{i5}}$ at the center, bounded below by $.012$.
The free vector is chosen opposite to the sum of the Bloch vectors
counted with multiplicity at the center, with two scales tried and
a norm cap of $.25$. The exact central transformations are also tried
near a possible merge. Only the condition $\norm w<1$ and the
verified inequalities matter for these choices. If a test fails,
one square is divided into four. All square endpoints are dyadic.
Positive definiteness at the vertices is tested by Schur complements,
bounding the diagonal entries below and the magnitudes of the
nonpositive off-diagonal entries above. Each elimination preserves
the sign pattern. The run checked $4{,}560$ preliminary nodes and
$152{,}296$ product nodes, including $732$ leaves handled locally.

\clearpage\part{Nineteen lines in seventeen dimensions}\label{north}
\begin{theorem}\label{Nmain}
Let $L$ be the largest real root of
\[
                (L-4)^2(L-10)=60(L-9).
\]
The minimum coherence of nineteen unit vectors in $\C^{17}$ is
$1/(L-1)=.08361523808\ldots$. Every minimizer is equiangular,
has Gale multiplicities $5,5,5,4$, and is unique up to a unitary
map, individual phases, reordering and complex conjugation.
\end{theorem}

To prove this case of the main theorem, we revisit the argument of Part~\ref{single}. A difficulty is that
a single row may have several neighbors which themselves occur only
once. We will keep all nineteen rows separate. The issue becomes how
to recognize the four rows of the small group before we know they
are parallel. We fit a regular tetrahedron by its cubic moment,
then allow a change of group if an outside row is too close.
After a further estimate on the group mean, a change of coordinates
makes the balanced optimizer a pole and an equilateral triangle
on a circle of latitude. A sharp two-point inequality then forces
just this configuration. In particular, the same argument excludes
$(5,4,3,2,2,2,1)$ and every pattern with multiple singletons.

We give the details independently of the previous computer checks.
All finite decimals used as bounds are exact. The accompanying
archive contains the coefficient tables and verification programs.

\section{The Gale dual and a small deficit}\label{Nstart}
Let $n=19$. Suppose $G$ is the Gram matrix of a packing with
coherence $\mu\le 1/(L-1)$. Then
\[
 S=I+(I-G)/\mu,\qquad
 \lambda=1+1/\mu\ge L,\qquad S_{ii}=1,\qquad |S_{ij}|\le 1.
\]
Its largest eigenvalue is $\lambda$ with multiplicity at least two.
Since $\|S\|_F^2\le n^2<3L^2$, the multiplicity is exactly two.
Take orthonormal columns $U$ spanning $\ker G$, so $SU=\lambda U$.
Write
\[
 U^*e_i=\sqrt{2/n}\,r_i x_i,\quad r_i\ge0,\quad
 \|x_i\|=1,\qquad x_ix_i^*=(I+u_i\cdot\sigma)/2,\quad u_i\in\sph^2,
\]
where
\[
 u\cdot\sigma=\begin{pmatrix}u_3&u_1-iu_2\\u_1+iu_2&-u_3\end{pmatrix}.
\]
At a zero row take any unit lift. By taking traces and using
$U^*U=I$ we obtain
\[
 t_{ij}=|x_i^*x_j|=\sqrt{(1+u_i\cdot u_j)/2},\qquad
 \nu_i=r_i^2/n,\qquad \sum_i\nu_i=1,\qquad \av u=0 .
\]
The Gale directions are the lines spanned by the $x_i$.
The partition into parallel rows is unchanged under invertible
changes of basis in $\ker G$.

Use $\E$ for uniform averaging and put
\[
 M=\av uu^\top,\quad Q_M=M-I/3,\quad R=\|Q_M\|_F,\qquad
 \eta^2=\E(1-r_i)^2,\quad \tau=\lambda/n,\quad \alpha=(1+\sqrt3)/4.
\]
The number $L$ lies between $12.959542578$ and $12.959542579$
by substitution and monotonicity above $12$.
Thus $\tau>.682$ and $\alpha-\tau<\delta=.000931515$.
For $h_0=1/\sqrt3$ and $\gamma=(6\sqrt3-9)/4$ put
\begin{align*}
 g(t)&=\gamma(1-t)(t-h_0)^2(t+1+2h_0)
       =1/4-t+3t^2/4+\gamma t^2(1-t^2),\\
 Q_{ij}&=\Rea(\overline{S_{ij}}x_i^*x_j),\qquad
 e_{ij}=t_{ij}-Q_{ij},\qquad G_0=\E_{\nu\nu}g(t_{ij}).
\end{align*}
Here the double expectation uses independent samples. Both $g$ and $e$
are nonnegative. We first prove
\begin{equation}\label{Nbudget}
        G_0+\E_{\nu\nu}e_{ij}+.087R^2+1.34\eta^2<\delta .
\end{equation}

Indeed for $P=UU^*$ we have $S\succeq\lambda(2P-I)$
by the Frobenius bound, and $\lambda\|Pe_i\|\le\sqrt n$, giving
$r_i^2\le1/(2\tau^2)<1.08$. Write $D_r=\diag(r_i)$.
The trace bound for the square of $U^*D_rU$ gives
\begin{align*}
 \E_{\nu\nu}Q_{ij}
 &=\frac1{2n}\tr(U^*D_r S D_r U)
 \ge\tau\big[2(\E r_i^3)^2-\E r_i^4\big]\\
 &\ge\tau\left[1+\E\big((1-r_i)^2(2-(1-r_i)^2)\big)\right],
\end{align*}
using $2z^2\ge4z-2$ and $\E r_i^2=1$.
On the other hand $\E_{\nu\nu}t_{ij}^2=1/2$ and
$\E_{\nu\nu}t_{ij}^4=(1+\tr M^2)/4$, so
$\E_{\nu\nu}(t_{ij}+g(t_{ij}))=\alpha-\gamma R^2/4$.
First $\tau(2-(1-r_i)^2)>.682$, giving
$(1-r_i)^2<19\delta/.682$. Substitution gives the coefficient
$1.34$ in \eqref{Nbudget}, since $\gamma/4>.087$.
In particular all $r_i>0$, $R<.104$ and $\eta<.0264$.
Also $\eta^2=\av(1/r-1)^2$, and for any subset $A$ we have
$|\nu(A)-|A|/19|\le\eta$ by bounding half the $\ell^1$ difference
of the two distributions using Cauchy--Schwarz on $(r-1)(r+1)$.

\paragraph{Individual weights.}
We record $.965<r_i^2<1.032$. Indeed, $SU=\lambda U$ gives
$\tau r_i=\sum_j\nu_jQ_{ij}/r_j$. From the moments in row $i$,
\[
 \sum_j\nu_j Q_{ij}
 =\alpha-\gamma u_i^\top Q_M u_i/4-\sum_j\nu_j(g(t_{ij})+e_{ij}).
\]
Since $\|Q_M\|_{\op}\le\sqrt{2/3}R$, for any $a\le\nu_i$
the mean on the left lies between $\alpha-D$ and $\alpha+.072R$, where
\[
 D=.072R+(\delta-.087R^2-1.34\eta^2)/(2a).
\]
Here both orientations of each edge are counted and the diagonal
cost vanishes. Thus the root mean square of $Q_{ij}-\alpha$ in the
row is at most $b=\sqrt{1/2-\alpha^2+2\alpha D}$.
Use $\av(1/r-1)=-\eta^2/2$ and apply Cauchy--Schwarz to the radial
equation. For $b\le b_0$ we get
\[
 \alpha(1-r_i)\le D+b_0\eta+\alpha\eta^2/2
 \le\frac{\delta}{2a}+\frac{.072^2}{4(.087/(2a))}
     +\frac{b_0^2}{4(1.34/(2a)-.342)} .
\]
The initial estimate $\nu_i\ge(1/\sqrt{19}-\eta)^2$
allows $a=.041$, $b_0=.244$, giving $r_i^2>.96$.
This allows $a=.05$, $b_0=.238$, giving $r_i^2>.965$.
In the opposite direction,
\[
 (\alpha-\delta)r_i\le\alpha+.072R+.244\eta
 \le\alpha+\sqrt{\delta(.072^2/.087+.244^2/1.34)}
 <(\alpha-\delta)\sqrt{1.032}.
\]

\paragraph{A pair estimate.}
We will need $t_{ij}>.255$. Suppose $c=t_{ij}\le.255$.
Put $p=\min(\nu_i,\nu_j,1/19)\ge .05078$. For all $t,u\in[0,1]$,
\[
 g(t)+g(u)\ge P(t,u)=a+bz-Bz^2+C(t^2-u^2)^2,\qquad z=t^2+u^2-1,
\]
where $(a,b,B,C)=(.00651,-.01365,.22838,.02147)$.
For $t=t_{ik},u=t_{jk}$ choose axes with
$u_i,u_j=(c,\pm\sqrt{1-c^2},0)$, respectively. Then
$z=c(u_k)_1$ and $t^2-u^2=\sqrt{1-c^2}(u_k)_2$.
Set $T=Bc^2$, $V=C(1-c^2)$, $M_0=a+(V-T)/3$ and
$F_0^2=T^2+V^2-(V-T)^2/3$. Taking the traceless part of the
quadratic form gives $\av P\ge M_0-F_0R$.
Retain the slack $g(c)-P(1,c)$ at both poles, and count both
orientations of the edges incident to mass $p$ at each pole.
Subtracting the double count of their mutual edge gives
\[
 G_0\ge 2p(M_0-F_0R)+2p^2(g(c)-2P(1,c)).
\]
Since $\eta^2\ge(1/\sqrt{19}-\sqrt p)^2\ge19(1/19-p)^2/4$,
completing the square in $R$ contradicts \eqref{Nbudget} by
\[
 2pM_0+2p^2(g(c)-2P(1,c))-(2pF_0)^2/.348
       +1.34(19/4)(1/19-p)^2\ge\delta .
\]
The two polynomial tests in \texttt{pair.py} replace $g$ by its
lower bound $1/4-t+1.098076t^2-.348076t^4$ and certify these
inequalities by rational Bernstein subdivision on the unit square
and $[0,.255]\times[.05078,1/19]$, respectively. They use 57 and 2
terminal rectangles.

\section{A tetrahedral partition for nineteen rows}

In this section all expectations use the weighted distribution unless indicated otherwise.
Here $u$ has the original Bloch distribution $\nu$, with
$\mathbb E u=0$, $M=\mathbb E uu^\top=I/3+Q_M$,
$R=\|Q_M\|_F$ and $\|Q_M\|_{\rm op}\le\sqrt{2/3}\,R$.
We use only
\[
 G_0+.087R^2+1.34\eta^2<\delta=.000931515,\qquad
 \nu_i>.965/19,\qquad
 \big|\nu(S)-|S|/19\big|\le\eta
\]
for any set $S$ of rows. Repeated rows are counted separately.

\begin{proposition}\label{Ntetra-partition}
There is a regular tetrahedron on the unit sphere for which the
partition by nearest vertex has cell sizes $5,5,5,4$, in some order.
Ties may be broken arbitrarily. Write $d_i$ for the largest dot
product of row $i$ with a vertex. Then
\[
 \sum_{i=1}^{19}(1-d_i)<.603,\qquad
 d_{(1)}>.459,\quad d_{(2)}>.827,\quad
 d_{(3)}>.900,\quad d_{(4)}>.929,
\]
where the parentheses denote increasing order.
\end{proposition}

\paragraph{Orientation and scalar parameters.}
Choose orthonormal coordinates maximizing $b=\mathbb E u_1u_2u_3$.
Let the vertices $v_j$ be the four vectors with coordinates
$\pm1/\sqrt3$ having positive product. Set
\[
 H(u)=3\sqrt3 u_1u_2u_3,\qquad C=1-\mathbb E H=1-3\sqrt3 b .
\]
In the following formulas $(i,j,k)$ is any cyclic permutation of
$(1,2,3)$. Stationarity under rotation of axes $j,k$ gives
$\mathbb E u_i u_j^2=\mathbb E u_i u_k^2=:a_i$.
Thus $\mathbb E u_i^3=-2a_i$. Write $A=\|a\|$ and
\[
 T=\|\mathbb E u^{\otimes3}\|_F^2=6b^2+10A^2.
\]

We record a consequence of maximizing over all orientations, namely
$A\le .976b$. Indeed, if $O$ is any orthogonal matrix, the mixed
moment after applying it is
\[
 b\,\operatorname{per}O-5\sum_i a_i O_{1i}O_{2i}O_{3i}.
\]
This follows by expanding the moment tensor, whose repeated-index
part is $a_i\delta_{jk}+a_j\delta_{ik}+a_k\delta_{ij}$ minus
$5a_i$ when all three indices coincide. Its absolute mixed moment
in every frame is at most $b$. Take $O$ to be the matrix with
diagonal $-1/3$ and other entries $2/3$, followed by arbitrary
column sign choices. Its permanent before sign changes is $1/9$,
and each column product is $-4/27$. Hence
$\sum_i|a_i|\le1.5b$. Now take $O$ to rotate infinitesimally
about a vector $h$ with rotation generator $h\times(\cdot)$.
The quadratic coefficient of the mixed moment is
$-2b\|h\|^2+5\sum_i a_i h_j h_k$. Thus the matrix with diagonal
$.8b$ and off-diagonal entries $-a_k$ in positions $(i,j)$
is positive semidefinite. Its determinant gives
\[
 .8b A^2\le .512 b^3-2a_1a_2a_3\le .762 b^3,
\]
proving the claim, including $b=0$ by the first bound.

Put $B=3b$, $D_i=u_i^2-1/3$, $Y_i=u_j u_k-Bu_i$ and
\[
 X=\mathbb E\sum_i D_i^2,\qquad
 Y=\mathbb E\sum_i Y_i^2=1/3-X/2-B^2,\qquad
 r=.817R,\quad m=R/\sqrt2 .
\]
Here $D_i,Y_i$ are random variables indexed by axes.
Replacing $B$ by $1/\sqrt3$ increases $Y$ by $(1/\sqrt3-B)^2$.
For that choice $\sum_i Y_i^2\ge\sum_i D_i^2/2$ pointwise. Indeed,
the difference equals
$2\sum_{i<j}u_i^2u_j^2-2\sqrt3\,u_1u_2u_3\ge0$, by applying
$(xy+yz+zx)^2\ge 3xyz(x+y+z)$ to the three squared coordinates.
We therefore have
\[
 Y+(1/\sqrt3-B)^2\ge X/2,\qquad (1/3+r)X\ge6 A^2,
\]
the latter by Cauchy--Schwarz since
$\sum_i\|\mathbb E D_i u\|^2=6 A^2$.

\paragraph{Two bounds linking the moments.}
Expanding $\mathbb E u_i^2u_j u_k$ first as
$\mathbb E (D_i+1/3)(Y_i+Bu_i)$ and then as
$\mathbb E (Y_j+Bu_j)(Y_k+Bu_k)$ gives
\[
  12b a_i=(1/3+B^2)(Q_M)_{jk}+\mathbb E(Y_iD_i-Y_jY_k).
\]
For any vectors $D,Y'$ with $\sum_i D_i=0$, the vector with
entries $Y'_iD_i$ has norm at most $\sqrt{2/3}\|D\|\|Y'\|$,
and that with entries $Y'_jY'_k$ has norm at most
$\|Y'\|^2/\sqrt3$. Consequently
\[
 12b A\le(1/3+B^2)m+\sqrt{2XY/3}+Y/\sqrt3 .
\]

For a refinement, write $w_i=a-3a_i e_i$ and
$z_i=a_k e_j+a_j e_k$, where $e_i$ are the coordinate vectors.
Then $\mathbb E D_i u=w_i$, $\mathbb E Y_i u=z_i-BQ_M e_i$.
Set $\widehat D_i=D_i-3w_i^\top u$,
$\widehat Y_i=Y_i-3z_i^\top u$. We have $\sum_i\widehat D_i=0$ and
\begin{align*}
 \mathbb E\sum_i\widehat D_i^2
   &\le X_1=X-6(3-9r)A^2,\\
 \mathbb E\sum_i\widehat Y_i^2
   &\le Y_1=Y-6A^2+9r A^2+12ABm.
\end{align*}
For the second inequality, use
$\sum_i z_i^\top Q_M e_i\le 2Am$ and
$\sum_i z_i^\top Q_M z_i\le r A^2$. Indeed
$\sum_i z_i z_i^\top-A^2 I$ has diagonal $-a_i^2$ and
off-diagonal entries $a_i a_j$, so its traceless part has
norm $\sqrt{2/3} A^2$.

For clarity, writing $Q=Q_M$, direct expansion gives
\begin{align*}
 \mathbb E(Y_i D_i-Y_jY_k)
   ={}&\mathbb E(\widehat Y_i\widehat D_i-\widehat Y_j\widehat Y_k)
         +3a_j a_k+3B a_i Q_{ii}+9L_i,\\
 L_i={}&(2a_i^2-A^2)Q_{jk}
        +3a_i a_j Q_{ik}+3a_i a_k Q_{ij}+2a_j a_k Q_{ii}.
\end{align*}
Regarding $L_i$ as a linear form in the symmetric matrix $Q$,
the sum of the three squared Frobenius norms of its coefficient
matrices is $6 A^4-(9/2)\sum_i a_i^4\le (9/2) A^4$.
We obtain the second bound
\[
 12b A\le(1/3+B^2)m+\sqrt{2X_1Y_1/3}+Y_1/\sqrt3
       +\sqrt3 A^2+(2.45 B+19.1 A)AR .
\]

\paragraph{Charging the third and fourth moments.}
Let $v$ be an independent copy of $u$, put $z=u\cdot v$,
$t=\sqrt{(1+z)/2}$ and $f=(1+3z)/4$. Direct expansion gives
\[
 U=\mathbb E f^2(1-f)=(6+9R^2-27T)/64 .
\]
We have $U\ge (27/64)(1/3-r)R^2$. In fact
$\mathbb E[f(u-v)\mid u]=-3Q_M u/4$. By antisymmetry and independence
the squared $L^2$ norm of $f(u-v)$ is at least twice the squared
norm of this conditional expectation. Indeed, the conditional expectations
in $u$ and $v$ are orthogonal projections onto orthogonal spaces
of centered functions. Now use
$\mathbb E\|f(u-v)\|^2=8U/3$ and
$\mathbb E\|Q_Mu\|^2\ge(1/3-r)R^2$.

For the fourth moment, regard
$\mathbb E u^{\otimes4}$ as an operator on symmetric matrices
with quadratic form $Z\mapsto \mathbb E(u^\top Z u)^2$.
Decompose this space into multiples of $I$, diagonal traceless
matrices and matrices with zero diagonal. The diagonal blocks
have traces $1/3,X,2/3-X$ and dimensions $1,2,3$. The off-diagonal
blocks meeting the first space together contribute $2R^2/3$
to the squared norm, since the operator sends $I/\sqrt3$ to
$M/\sqrt3$. Thus
\[
 \mathbb E z^4\ge K=1/9+X^2/2+(2/3-X)^2/3+2R^2/3,
\]
\[
 \mathbb E f^2(1-f)^2\ge Z_*=
 \max\{0,9(1/3-2R^2-12T+9K)/256\}.
\]
For each of
\[
 (a,d)=(6538,3150),(6212,4800),(5521,6300),
 (4794,7500),(3728,9000),(2943,10000)
\]
we use $10^5g(t)\ge f^2(1-f)(a+d(1-f))$. The polynomial
test cancels the common factors in
$g(t)=\gamma(1-t)(t-1/\sqrt3)^2(t+1+2/\sqrt3)$ and
$f^2(1-f)=(27/8)(1-t)(1+t)(t-1/\sqrt3)^2(t+1/\sqrt3)^2$.
Consequently the scalar estimate is
\[
 \max_{a,d}10^{-5}(aU+d Z_*)+.087R^2+1.34\eta^2<\delta .
\]
The interval verifier \texttt{align.cpp} combines the above
inequalities on $(b,A,R,X)$ to establish
\[
 C<.071,\qquad
 .4593R+\tfrac9{16}C<.060,\qquad \eta+.4593 R+\tfrac9{16} C<5/76 .
 \tag{A}
\]
The starting box is $[0,.193]\times[0,.19]\times[0,.104]\times
[0,.667]$ by the arithmetic-geometric mean inequality, $A\le.976b$,
the deficit bound and $X\le2/3$. It takes 51,877 boxes and depth 42.

\paragraph{From the alignment to integer counts.}
For a point $u$ set $f_j=(1+3v_j\cdot u)/4$, $s=\max_j f_j$,
$d=\max_j v_j\cdot u$ and
\[
 D(u)=1-\sum_j f_j^3=\tfrac38(1-H(u)).
\]
These identities and $\sum_j f_j=\sum_j f_j^2=1$ follow by expansion.
We have $s\ge1/2$ by the inradius $1/3$ of the tetrahedron.
Two useful bounds are
\[
 D(u)\ge\frac{3s(1-s)}{4s-1},\qquad
 D(u)\ge1-s^3-h^3/9-hv-v^{3/2}/\sqrt6,
 \quad h=1-s,\quad v=1-s^2-h^2/3.
\]
The first follows by summing
$(s-f_j)(f_j+(1-s)/(4s-1))^2\ge0$.
For the second, subtract $h/3$ from each of the three remaining
coordinates. Their sum is zero and squared sum $v$, so their
cubed sum is at most $v^{3/2}/\sqrt6$, by maximizing on that
circle (at an extremum two coordinates are equal).

These bounds imply $1-s^2\le1.5D(u)$ and $1-d\le1.15D(u)$.
Use the first bound on $[.5,.7]$ and the second on $[.7,1]$,
squaring only after checking the sign.
Assign points to nearest vertices. For each vertex $v_j$ the
mass assigned is at most
\[
 \mathbb E f_j^2+1.5\mathbb E D
 \le 1/4+.4593R+\tfrac32\cdot\tfrac38 C.
\]
Indeed $\mathbb E f_j^2=1/4+(9/16)v_j^\top Q_M v_j$.
By (A), each cell has strictly fewer than
$19(1/4+5/76)=6$ rows. The four counts sum to 19, proving
the assertion on cell sizes.

Finally $\sum_{i=1}^{19}D(u_i)<(3/8)(.071)19/.965<.524223$.
The bound on $\sum_i(1-d_i)$ follows. For
$(k,z)=(1,.459),(2,.827),(3,.900),(4,.929)$ the two bounds on
$D$ give $D\ge (3/8)(.071)19/(.965k)$ for $s\le(1+3z)/4$,
yielding the four order statistics. All univariate checks in
this section use exact Bernstein coefficients on subintervals,
verified by \texttt{align\_polys.py} in 52 terminal intervals.

\section{Choosing four rows}\label{Nchoose}
For any four indices $N$, denote their total mass by $p$, write
\[
       \frac1p\sum_{i\in N}\nu_i u_i=a n_*,\qquad
       \|n_*\|=1,\qquad h=\max_{i\notin N} n_*\cdot u_i ,
\]
and take $a>0$ whenever this notation is used.

\begin{lemma}\label{Nfirstcap}
There is a choice of $N$ with $a>.94$ and $-.278<h\le .65$.
\end{lemma}
\begin{proof}
First take the four-row cell in Proposition~\ref{Ntetra-partition}
and denote its vertex by $v$. Retain $f_v=(1+3v\cdot u)/4$
and write $J=\int_N(1-f_v^2)\,d\nu$. Outside the cell,
$f_v^2\le1-s^2$ since $\sum f_j^2=1$. Hence
\[
  1/4-.4593R\le\av f_v^2
   \le p-2J+\tfrac32\av D .
\]
By (A) and $p<4(1.032)/19$, $2J<p-1/4+.060<.02727$. On $N$, since $d>.459$,
$1-f_v^2=\frac34(1+s)(1-d)\ge1.19(1-d)$.
Consequently $a(n_*\cdot v)\ge 1-J/(1.19p)>.94$.

Suppose an outside row $w$ has $w\cdot n_* >.65$ and belongs to
the cell with vertex $v'$. Its largest dot product $d=w\cdot v'$
must be less than $.78$. Indeed, otherwise
\[
 w\cdot v\le -d/3+\tfrac{2\sqrt2}{3}\sqrt{1-d^2}<.331
\]
and $w\cdot n_*\le.331\cdot.94+\sqrt{1-.331^2}\sqrt{1-.94^2}<.65$.
The same argument works for any four rows in any one cell whose
weighted mean projects by more than $.94$ onto that vertex, and a
test row from another cell.

The univariate bounds on $D$ give
\[
 d\le.78\Longrightarrow D\ge.303,\qquad
 d\le.86\Longrightarrow D\ge.227,\qquad
 d\ge.86\Longrightarrow D\ge1.5(1-d).
\]
The last eight intervals in \texttt{align\_polys.py} verify these
bounds by the preceding method. Since $\sum D<.524223$, all
rows other than $w$ have $d>.86$ and
$\sum_{u_i\ne w}(1-d_i)<.148$ (there can be only one copy of $w$).
Let $N'$ be the four other rows in the cell of $v'$.
The mean in each of $N,N'$ projects onto its vertex by at least
\[
          1-\frac{.05432\cdot.148}{4\cdot.05078}>.960.
\]
Thus the only row outside $N'$ which could exceed $.65$ in
the direction of its mean is $w$.

If it does, put $x_i=w\cdot u_i$. The mean of $x_i$ on $N\cup N'$
is greater than $.65\cdot.960>.623$. Here is the contradiction.
Set $q=.05078$, $b=8q$, $m=1-q-b$, $x_0=.623$ and
$y_0=-(q+bx_0)/m$. Define
\[
    \psi(x)=g\left(\sqrt{(1+x)/2}\right)+.1x^2 .
\]
This function is strictly convex, since the quadratic coefficient
apart from the negative square root is $.1-\gamma/4>0$.
Separate mass $q$ of $w$, then mass $b$ taken proportionally from
the eight rows, leaving mass $m$. Apply Jensen's inequality to
the latter two parts, whose combined first moment is $-q$.
The resulting bound is increasing in the mean of the eight rows
for means at least $x_0$, since the remaining mean is smaller.
Thus $\av\psi(x)\ge .1q+b\psi(x_0)+m\psi(y_0)$.
Counting both orientations from the separated mass $q$, and using
$\av x^2\le1/3+\sqrt{2/3}R$, gives
\[
 G_0+.087R^2
 \ge 2q\big(.1q+b\psi(x_0)+m\psi(y_0)-.1/3\big)
       -\frac{(.2q)^2}{.522}>.00102 .
\]
This contradicts \eqref{Nbudget}. So $N'$ works if $N$ did not.
Finally, in either choice $h\ge-pa/(1-p)>-.278$ by centering.
\end{proof}

\section{Concentration about the chosen pole}\label{Nsec:hull}

Write $N$ for the selected four rows, $\mathcal S$ for their complement,
$p=\nu(N)$, and $a n_*$ for the conditional mean of the Bloch vectors
in $N$, with $\|n_*\|=1$. Let $F$ be a row in $\mathcal S$ maximizing
$h=n_*\cdot F$ and write $q=\nu_F$, counting only this one row.
This section starts from $a\ge.94$ and $h\le.65$.
We prove the alternatives
\[
 \boxed{\quad (a>.98,\ h<.270)\qquad\text{or}\qquad
              (a>.973,\ h<.002).\quad}                         \tag{B}
\]
We continue to use $\delta=.000931515$ and
$G_0+.087R^2+1.34\eta^2<\delta$.

\paragraph{Geometry inside the four rows.}
Put $q_0=.05078$, $p_1=.2173$, $l=p_1/(2q_0)$.
By the radial bounds $4q_0\le p\le p_1$ and
$q_0\le q\le .05432$. Let $U$ denote a random row in $N$
with the conditional probabilities, and set
\[
 C=\mathbb E_N (U-a n_*)(U-a n_*)^\top,\quad W=\operatorname{tr}C=1-a^2,\quad
 d(a)=(1-lW)/a,\quad X=W(1-a)(l-1)/a .
\]
For any such $U$ remove mass $q_0$ at that point. The remaining
weighted sum has norm at most $p-q_0$, hence $n_*\cdot U\ge d(a)$.
The function $d$ is increasing. The variance of $n_*\cdot U$ is at
most $(1-a)(a-d(a))=X$. Similarly, for any two distinct rows of $N$,
removing $q_0$ at both leaves a sum with projection at most $p-2q_0$
on $n_*$. The norm of the average of the two unit vectors is thus
at least $t_0=1-l(1-a)$. This is their overlap.

Use the dot-product variable $z$ and set
$\mathcal G(z)=g(\sqrt{(1+z)/2})$. The contribution of $N\times N$
to $G_0$ is at least $p^2 c_* W$, where
\[
 c_*=\frac{.34807621(t_0-1/\sqrt3)^2(t_0+1+2/\sqrt3)}{2(1+t_0)} .
\]
Indeed $\mathcal G(z)/(1-z)$ equals this expression with $\gamma$
instead of $.34807621$ and the actual overlap in place of $t_0$.
It is increasing above $1/\sqrt3$, as is seen by differentiation.

\paragraph{A lower bound on the cross terms.}
Fix a band $a_0\le a\le a_1$ from the certificate and a nonnegative
constant $K$ on it. For $V\in\mathcal S$ put $x=n_*\cdot V$.
Then $-.93\le x\le h$ since $ax=\mathbb E_N U\cdot V>-.87$
by the pairwise overlap bound. Define
\[
 x_+=\max(a_0 x,a_1 x),\quad x_-=\min(a_0 x,a_1 x),\quad
 t_\pm=\sqrt{(1+x_\pm)/2},
\]
\[
 z_+=d(a_0)x+\sqrt{1-d(a_0)^2}\sqrt{1-x^2}.
\]
The subscript signs on $x$ denote endpoints here. We have
$U\cdot V\le z_+$ since $d(a_0)>.65$.
Set
\begin{align*}
 u_+&=\sqrt{(1+.304x_++ .696z_+)/2},\\
 b(x)&=\frac{1}{8t_+(t_++u_+)^2}-.08701906,\\
 V_*(x)&=(1-a)\big(\sqrt{2}\sqrt{1-x^2}+
                            |x|\sqrt{a_1-d(a_0)}\big)^2 .
\end{align*}
Writing $C_V=V^\top C V$ gives $C_V\le V_*(x)$ by the triangle
inequality in $L^2$, using $n_*^\top Cn_*\le X$ and $W\le2(1-a)$.

We claim that
\[
 \mathbb E_N \mathcal G(U\cdot V)\ge
  \mathcal G(ax)+K C_V-(K-b(x))_+ V_*(x).                    \tag{C}
\]
Indeed, with $s=U\cdot V-ax$, the exact remainder after the
linear term at $ax$ is
\[
 s^2\left(\frac{1}{8t(t+u)^2}-\frac\gamma4\right),\qquad
 t=\sqrt{(1+ax)/2},\quad u=\sqrt{(1+ax+s)/2}.
\]
When $C_V>0$, put $r=\max s>0$ and give the four observations
new weights proportional to $s^2$ times their old weights. The
new mean of $s$ is at most $.696r$. To see this, average the
nonnegative quantity $(r-s)(s+C_V/r)^2$ with the old weights
to obtain $\mathbb E_N s^3/C_V\le r-C_V/r$.
The mass at $r$ is at least $q_0/p_1$, so
$C_V\ge q_0 r^2/(p_1-q_0)>.304r^2$ by zero mean.
The coefficient of $s^2$ in the remainder is decreasing and
convex in $s$. Jensen's inequality now bounds its new mean below
by $b(x)$. Thus the expected remainder is at least $b(x) C_V$,
including the case $C_V=0$. This proves (C).

\paragraph{The local certificate.}
Let $\mathcal G_-$ denote $\mathcal G$ with $g$ replaced by the
lower polynomial $.25-t+1.09807621t^2-.34807622t^4$.
Define
\[
 \phi(x,a)=\mathcal G_-(ax)-(K-b(x))_+V_*(x)
 -\frac{(a_1-a_0)^2x^2}{8}
           \left(\frac1{16t_-^3}-.174\right)_+.
\]
In the local test use this formula at both endpoints $a_i$.
The linear interpolation between these two values is bounded
above by $\mathcal G(ax)-(K-b(x))_+V_*(x)$. In fact the last
term in $\phi$ pays the maximum interpolation error using
$\mathcal G''(z)=1/(16((1+z)/2)^{3/2})-\gamma/2$.
We may also use $\phi$ directly at any $a$ as a lower bound.

In coordinates with $n_*=(1,0,0)$, $F=(h,\sqrt{1-h^2},0)$, let
$V=(x,y,z)$ and $\rho=q/p$. The verifier tests
\[
 P(V)=\beta+\ell\cdot V+V^\top B V-\operatorname{tr}(B)/3
       \le\phi(x,a_i)+\rho\mathcal G_-(F\cdot V),
\]
\[
 \ell=(\ell_1,\ell_2,0),\qquad
 B=\begin{pmatrix}b&j&0\\j&e&0\\0&0&0\end{pmatrix}.
\]
Here the coefficient $b$ is separate from the function $b(x)$.
The domain is $-.93\le x\le h$, $x^2+y^2\le1$, $F\cdot V\ge-.87$.
It is covered with $x=m(h+.93)-.93$, $y=s\sqrt{1-x^2}$ for
$0\le m\le1$, $-1\le s\le1$. Use the two $a$ endpoints and
$\rho=.233,.244,.268$. These cover the required range of $\rho$.
Interpolate coefficients linearly in $a$ and piecewise linearly in
$\rho$. By (C), for the resulting $P$ we have
\[
 \mathbb E_N\mathcal G(U\cdot V)+\rho\mathcal G(F\cdot V)
       \ge P(V)+K C_V .
\]
At the one selected row $F$ use $\phi(h,a)+K C_F$ instead.

\paragraph{The scalar test.}
Let $B_0=B-\operatorname{tr}(B)I/3$, $C_0=C-WI/3$, and put
\[
 E=W e_+ + X(b-e_+)_+ + 2|j|\sqrt{XW},\qquad
 \mu=1-p-q .
\]
Then $\langle B,C\rangle\le E$ since $C$ is positive semidefinite
and its first diagonal entry is at most $X$.
Count the pairs inside $N$, all pairs between $N$ and $\mathcal S$, and
the remaining pairs incident to $F$. We have
\[
 \frac{G_0}{2p}\ge
 \frac{p c_* W}{2}+ q\phi(h,a)
 +\int_{\mathcal S\setminus\{F\}} P(V)\,d\nu(V)+K\int_{\mathcal S} C_V\,d\nu(V).
\]
In the last integral the second moment is
$M-p(a^2n_*n_*^\top+C)$. Use
$\|C\|_F^2\le W^2$, $\|C_0\|_F^2\le 2 W^2/3$.
After integrating $P$ using the same second moment with
$qFF^\top$ also removed, the coefficient paired with $Q_M$
is $B_0+K C_0$. Completing the square gives
\begin{align*}
 \frac{G_0+.087R^2}{2p}\ \ge\ \mathcal L={}&
 \mu\beta-\ell\cdot(pa n_*+qF)-p(a^2 b-(b+e)/3)-q F^\top B_0 F\\
 &+ q\phi(h,a)+p c_* W/2-p E+K W/3-pK(W^2+a^2 X)\\
 &-\frac{p}{.174}\left(\|B_0\|_F^2+
          2K(E-W(b+e)/3)+2K^2 W^2/3\right).
\end{align*}
The scalar test, in $h,a,p,\rho$, verifies
\[
 2p\mathcal L+1.34\left[
 (\sqrt p-\sqrt{4/19})^2+(\sqrt q-\sqrt{1/19})^2+
 (\sqrt\mu-\sqrt{14/19})^2\right]\ge\delta .
\]
The quantity in brackets is a lower bound for $\eta^2$ by the
reverse triangle inequality on the three parts. This excludes the
tested bands.

\paragraph{Coverage.}
The centroid condition gives $h\ge-pa/(1-p)>-.278$.
The following table gives the $a$ bands and the tested $h$ ranges.
\[
\begin{array}{c|ccccc}
 a&[.94,.96]&[.96,.973]&[.973,.98]&[.98,.993]&[.993,1]\\\hline
 h&[-.278,.65]&[-.278,.65]&[.002,.65]&[.270,.65]&[.270,.65]
\end{array}
\]
This proves (B). Each row of \texttt{hull.rows} gives
$a_0,a_1,K,h_0,h_1$ in thousandths and 72 integers in units
of $10^{-8}$. These list the six coefficients
$(\beta,\ell_1,\ell_2,b,e,j)$, indexed first by $h$ endpoint, then
$a$ endpoint, then $\rho$ knot. The coefficients are interpolated
linearly in $h$ throughout the row. The C++17 verifier
\texttt{hull\_check.cpp} reads the table on standard input and checks
both the inequalities and the coverage.

\section{A sharp inequality at two latitudes}\label{Nsec:latitude}
Call the four rows of $N$ north (class $1$) and the other fifteen
south (class $0$). The change of coordinates below is chosen so that
at equality the north rows coincide at the pole and the south rows
lie on a circle where the overlap has a quadratic interpolant in the
cosine of the azimuthal difference.

\paragraph{Choice of coordinates.}
In this section use the constants
\begin{align*}
 \zeta&=-\frac{2}{\sqrt{(L-4)^2-12}},&
 d&=1-\zeta^2,& t&=\sqrt{(1+\zeta)/2},&
 s&=\tfrac12\sqrt{1+3\zeta^2},\\
 m&=(1+2s)/3,& r&=4t/(L-4),& p&=15r/4,&
 \kappa&=\frac{pr+\zeta}{1+pr}.
\end{align*}
Here $r,p$ are constants distinct from the row lengths and the
previous section's mass. We have
\[
 m+rt=L/15,\qquad t+r=Lp/15,\qquad r=-t\zeta/s.
\]
Indeed, putting $v=L-4$, the first identity is
$v^2-v-30=5\sqrt{v^2-12}$, with both sides positive. The difference
of their squares is $(v+4)(v^3-6v^2-60v+300)=0$.
Bisection in $12<L<13$ gives
$.03211<\kappa<.03212$ and $1.0306<p<1.0307$.

Apply $D_*=(I+\kappa n_*\cdot\sigma)^{1/2}$ to each column lift
$r_\ell x_\ell$. Write $q_\ell$ for the new length and
$(\mathbf p_\ell,z_\ell)$ for the new unit Bloch vector, in coordinates
along $n_*^\perp$ and $n_*$. In an eigenbasis of $n_*\cdot\sigma$,
the two lift coordinates are scaled by $\sqrt{1\pm\kappa}$. Thus,
with $v_\ell=n_*\cdot u_\ell$,
\[
 z_\ell=\frac{v_\ell+\kappa}{1+\kappa v_\ell},\qquad
 q_\ell^2=r_\ell^2(1+\kappa v_\ell)
     =r_\ell^2\frac{1-\kappa^2}{1-\kappa z_\ell},\qquad
 q_\ell^2\mathbf p_\ell=r_\ell^2\sqrt{1-\kappa^2}\,(u_\ell-v_\ell n_*).
\]
It follows that $\sum q_\ell^2=19$, $\sum q_\ell^2 z_\ell=19\kappa$,
and $\sum q_\ell^2\mathbf p_\ell=0$ separately in each class, by the
choice of pole. For the new overlaps $T_{\ell k}$, the trace of
$(UD_*)^*S(UD_*)=\lambda(UD_*)^*(UD_*)$ gives
\begin{equation}\label{Nlat:trace}
 \lambda\sum_\ell q_\ell^2\le\sum_{\ell,k}q_\ell q_k T_{\ell k}.
\end{equation}

The two alternatives in (B) give the following respective ranges,
using $v_\ell\ge d(a)$ in the north and $-.87/a<v_\ell\le h$ in
the south, with $d(a)$ as in the preceding section.
\[
 \begin{array}{c|cc}
 & z_{\rm south}&z_{\rm north}\\\hline
 {\rm A}&[-.89,.300]&[.935,1]\\
 {\rm B}&[-.90,.10]&[.90,1]
 \end{array}
\]
By $.965<r_\ell^2<1.032$ we have $.9679<q_\ell<1.0209$ in
the south and $.9963<q_\ell<1.0321$ in the north. Let $b$ be the
southern mean of $q_\ell$. Then
\[
 b^2=(19-\textstyle\sum_{\ell\in N}q_\ell^2)/15-
                  \operatorname{Var}_{\rm south}(q),\qquad
 \operatorname{Var}_{\rm south}(q)\le(.053/2)^2 .
\]
Consequently $.9908<b<1.0011$. In class $i$ write $q_\ell=b c_i(1+x)$,
where $(c_0,c_1)=(1,p)$. These bounds give $|x|\le.035$.

\paragraph{An integral with a sign.}
Give each row of class $i$ mass $c_i/15$ in a measure $\omega$.
The class masses are $1,r$. Use variables $(i,z,x,\mathbf p)$ for
the first row and $(j,u,y,\mathbf p')$ for the second. A prime on
a one-row function means evaluation at the second row. Put
\[
 Z=(\zeta,1),\quad E=(-r,1),\quad
 A=c_i\big[z-Z_i+(2+x)x(z-\kappa)\big],\qquad
 K=\begin{pmatrix}m&t\\t&1\end{pmatrix}.
\]
We will use
\[
 \int E_i\,d\omega=\int(1-i)x\,d\omega=\int A\,d\omega=0,\qquad
 \int_{\text{class }i}(1+x)^2\mathbf p\,d\omega=0 .
\]
For $A$ this follows by writing the bracket as
$(1+x)^2(z-\kappa)-(Z_i-\kappa)$ and using
$\zeta-\kappa+rp(1-\kappa)=0$. Also
$\int K_{ij}\,d\omega'=Lc_i/15$. Hence
\begin{align*}
 \frac{\sum_{\ell,k}q_\ell q_k T_{\ell k}-L\sum_\ell q_\ell^2}{(15b)^2}
 &=\iint F\,d\omega\,d\omega',\\
 F&=(1+x)(1+y)(T-K_{ij})+ijxy\\
 &\hspace{8mm}-\tfrac L{30}\big[c_i x^2(1-j)+c_j y^2(1-i)\big].
\end{align*}
Indeed, only the north--north term survives in the integral of
$K_{ij}xy$, and $\int(1-i)\,d\omega=1$.

Write $w=\mathbf p\cdot\mathbf p'=2T^2-1-zu$,
$\Pi=(1-z^2)(1-u^2)$ and $\mathcal G=\Pi-w^2\ge0$.
The certificate polynomial is
\begin{align}
 \mathcal R={}&(U+\theta_{90+i}x^2)E_j+(U'+\theta_{90+j}y^2)E_i
           +AV'+A'V+H(1-j)y+H'(1-i)x \notag\\
 &+w\big[B_{ij}(1+y)^2+B'_{ji}(1+x)^2-DD'\big]
                       -CC'(2w^2-\Pi)-F . \label{Nlat:poly}
\end{align}
Here $U,V,H,B_{ij},C,D$ are scalar polynomials of the first row,
with the indicated class dependence. All added terms integrate to
zero by the displayed moment equations except for two negative
squares. The first gives $-\|\int D\mathbf p\,d\omega\|^2$.
For the second use
$\Phi(\mathbf p)=(p_1^2-p_2^2,2p_1p_2)$, so that
$2w^2-\Pi=\Phi(\mathbf p)\cdot\Phi(\mathbf p')$.
It follows that $\mathcal R\ge0$ pointwise implies
$\iint F\,d\omega\,d\omega'\le0$. In view of \eqref{Nlat:trace} and
$\lambda\ge L$, this forces $\lambda=L$ and $\mathcal R=0$ on every
pair, including every diagonal pair.

\paragraph{Polynomial data.}
The following specifies the polynomials in \eqref{Nlat:poly} and
the exact cancellations used by \texttt{latitude.py}. Take the
115 decimals $\theta_0,\ldots,\theta_{114}$ from
\texttt{weights-A} or \texttt{weights-B} according to the region.
Write $[k;f]=\sum_{\ell=0}^{\dim f-1}\theta_{k+\ell}f_\ell$,
indexing vectors from zero. Set $a=z-\zeta$ in the south and $a=1-z$
in the north, and define
\begin{align*}
 f&=(a,a^2,a^3,a^4,x,ax,a^2x,x^2,ax^2),\\
 g&=(a^2,a^3,a^4,a^5,ax,a^2x,a^3x,x^2,ax^2),\qquad
 e=(1,a,a^2,x,ax,x^2).
\end{align*}
Let $\gamma_*=1/(4t)$, $J=d/(4s)$ and
$M=4(s+3J/2-1)/9$. A dot denotes one half of the derivative
with respect to $\zeta$, treating $d,s,J,M$ as functions of $\zeta$.
Define
\[
 P_0=\frac{J-M}{2d},\quad
 P_1=\frac{\dot J-\dot M+2\zeta P_0}{d},\quad
 C_*=\frac{\sqrt{M/2}}d,\quad
 C_{**}=\left(\frac{\dot M}{M}+\frac{2\zeta}d\right)C_* .
\]
With the class as subscript, use
\begin{align*}
 U_0&=\gamma_* a+[0;g],\qquad U_1=[9;f]-\theta_{13}x,\\
 V_i&=[18+9i;f],\qquad H_i=[36+9i;f],\\
 B_{00}&=P_0+P_1a+[54;g],\qquad B_{11}=1/8+[81;f],\\
 B_{01}&=\gamma_*/2+[63;f],\qquad B_{10}=\gamma_*/2+[72;f],\\
 C_0&=C_*(1+x)+C_{**}a+.014a^2-.026a^3+.11ax+[92;(a^2,a^3,ax,x^2)],\\
 C_1&=.26+.055a+.25x+[96;e],\\
 D_0&=.322a+.225a^2+[102;(a,a^2,a^3,x,ax,a^2x,x^2)],\qquad
 D_1=[109;e].
\end{align*}

\paragraph{The four contacts.}
By symmetry take $i\le j$. We verify strict positivity except at the
following contacts, where $x=y=0$. For each contact the table gives
a polynomial $W$ to subtract locally and a list of one-sided
variables. Here $\Delta$ denotes displacement from the contact.
\[
\begin{array}{c|cc|ccc|c|c}
 &i&j&z&u&T&W&\text{one-sided}\\\hline
 0&0&0&\zeta&\zeta&s&0&\varnothing\\
 1&0&0&\zeta&\zeta&1&
 \mathcal G\big[\beta+2\Delta T+.03(\Delta z+\Delta u+x+y)\big]&\varnothing\\
 2&0&1&\zeta&1&t&.01\mathcal G&u\\
 3&1&1&1&1&1&.003(2T-z-u)&z,u,T
\end{array}
\]
Here $\beta=\mathcal R_T/\mathcal G_T$ at contact 1, with
$\mathcal G_T=-8d$. The checker verifies $\beta>.003$.
Throughout the feasible part of the box of radius $.001$ in the
five variables, $W\ge0$, since $2T$ is the norm of the sum of the
two Bloch vectors. Each listed one-sided displacement is nonpositive.

We now show exactly that $\mathcal R-W$ has zero constant term
and no linear term other than those in the one-sided variables.
For two south rows use the azimuthal cosine
$\xi=w/\sqrt{\Pi}$ as coordinate in place of $T$ near each contact.
When $z=u=\zeta$ and $x=y=0$, $\mathcal R$ is the difference
\[
 I(\xi)-T,\qquad
 I(\xi)=m+(J-M)\xi-M(\xi^2-1/2),\qquad
 T=\sqrt{(1+\zeta^2+d\xi)/2}.
\]
Indeed $2dP_0=J-M$ and $2d^2C_*^2=M$.
The quadratic agrees with $T$ at $\xi=-1/2,1$ and has derivative
$J$ at $-1/2$. The $x$ and $y$ derivatives of $\mathcal R$ at this
specialization also equal $I(\xi)-T$, by the $1+x$ term in $C_0$
and the squared factors multiplying $B_{00}$.

For the latitude derivatives, hold $\xi$ fixed. On varying $z=u$
together, the constant term of the interpolant has half derivative
$-r\gamma_*=\zeta/(4s)=\dot m$ from $U E_j+U'E_i$. Its linear and
second harmonic coefficients have half derivatives
$\dot J-\dot M$ and $-\dot M$ by the definitions of $P_1,C_{**}$.
Indeed $\dot d=-\zeta$, so these derivatives are
$dP_1-2\zeta P_0$ and $-2d^2 C_* C_{**}+4\zeta d C_*^2$.
Thus each individual latitude derivative of the difference vanishes
at both contacts by symmetry and interpolation. At contact 0 the
full gradient vanishes. At contact 1, $\mathcal G=\Pi(1-\xi^2)$
has only a $\xi$ derivative in these coordinates, so the remaining
derivative cancels exactly with that of $\beta\mathcal G$.

At contact 2, holding $u=1$ gives $\Pi=0$, $w=2T^2-1-z$.
The linear terms of $\mathcal R$ are
$\gamma_*\Delta z+\gamma_*(4t\Delta T-\Delta z)-\Delta T=0$,
and $\mathcal G$ has order at least two in these variables.
At contact 3, fixing $z=u=T=1$ leaves no constant or linear terms
in $x,y$. In both cases this uses the removal of $\theta_{13}x$
from $U_1$.

\paragraph{Local positivity.}
For each of the eight tests (four contacts and two regions),
\texttt{checklocal} works in the displacement box of radius $.001$.
After the exact cancellations above, factor from each monomial
containing a one-sided displacement one such displacement, and
enclose the remaining factor by interval arithmetic. Added to the
corresponding linear coefficients these give strictly negative
intervals. From all other terms factor two displacements, retaining
the exact quadratic part and bounding any further factors by
$[-.001,.001]$. Split mixed coefficients equally across the two
symmetric matrix entries. Successive interval Schur complements
verify positive pivots throughout, proving positive definiteness
for all the resulting quadratic forms. Hence $\mathcal R-W>0$
off the center in each feasible local box. The checks for tiny
constant or linear residuals in the program are consistency tests
only. Their exact vanishing was proved above.

\section{Attainment and equality}\label{Nend}
We finish the proof of Theorem~\ref{Nmain}. By the polynomial checks
described above and in the next section, $\mathcal R$ is nonnegative
and vanishes only at the four contacts. Thus \eqref{Nlat:trace}
forces $\lambda=L$ and all pairs must be contacts.
For the construction use $t,s,p,\zeta$ of Section~\ref{Nsec:latitude}.
Recall that for $y=L-4$ we have $s=y/\sqrt{4y^2-48}$,
$\zeta=-4s/y$, $p=15t/y$ and $y^2-y-30=5\sqrt{y^2-12}$.

To exhibit the packing, let $\omega=\exp(2\pi i/3)$ and make a list
of nineteen unit vectors $\xi_i\in\C^2$ consisting of
\[
 \binom{1}{0}\quad\text{four times},\qquad
 \binom{t}{\omega^k\sqrt{1-t^2}}\quad\text{five times each},
 \qquad k=0,1,2 .
\]
Put $S_{ij}=\ph(\xi_i^*\xi_j)$, with $\ph(z)=z/|z|$.
The overlaps of different southern groups are $s$.
Let $Y$ have rows $\xi_i^*$ multiplied by $p$ in the northern
group and by one elsewhere. Then $SY=LY$. In fact the northern
coordinate and the two southern coordinates give respectively
\begin{align*}
 4p+15t&=Lp,\\
 4p+5t\big[1+(3t^2-1)/s\big]&=Lt,\\
 5\big[1+(2-3t^2)/s\big]&=L.
\end{align*}
All three follow from the identities for $y,s,p$ above.
As $\rank Y=2$ and $\|S\|_F^2=19^2<3L^2$, all remaining eigenvalues
have modulus less than $L$. Thus $(LI-S)/(L-1)$ is positive
semidefinite of rank $17$, has diagonal one and gives the claimed
coherence.

Returning to the packing of Section~\ref{Nstart}, the contacts force all four northern
points to be the pole. The southern points have latitude $\zeta$.
Two horizontal unit directions in the south have cosine $1$ or
$-1/2$ by the two allowed overlaps. Fixing the first one therefore
puts all fifteen points into a single equilateral triangle.
Their lengths in the transformed row matrix are equal. The vanishing
weighted horizontal sum forces all three counts to agree, hence each
is five. Finally the trace inequality is an equality term by term.
Every transformed overlap is positive in modulus, so all entries of
$S$ are unimodular and their phases are those of the transformed
inner products. In pole coordinates the lifts just displayed are
then forced up to a common change of orthonormal basis, phases,
permutations and possibly conjugation. The Gram matrix determines
the packing up to unitary equivalence. Invertibility of the change
of basis preserves the Gale multiplicities. \qed

\section{Checking the computation}
Run \texttt{bash run.sh} in \texttt{nineteen\_checks} with Python 3.10+
and a C++17 compiler (\texttt{g++}). No optimizer is used in
verification. The inputs are the two tables \texttt{weights-A},
\texttt{weights-B} and the file \texttt{hull.rows}. The Python
scripts use the standard library. The script \texttt{scalars.py} checks the numerical margins between the lemmas. The other scripts check the first two sets
of polynomial inequalities with rational coefficients. For the
latitude tests the arithmetic uses integer interval endpoints in
units of $10^{-45}$, including bisection of the cubic on $[12,13]$
and square roots by integer square root with outward rounding.
All zero identities at the contacts are algebraic as shown above.
The small-residual tests only check consistency of those identities.

\paragraph{Interval tests.}
We assume IEEE 754 binary64 round-to-nearest with correctly rounded
basic operations and square root, no contraction, and no fast math.
The C++ interval operations pad their endpoints by
$2^{-46}(1+|x|)$ or, in \texttt{pole.cpp}, $2^{-49}(1+|x|)$.
These allowances include rounding the padding itself.
All interval comparisons use the favorable direction for retaining
a possible counterexample. In \texttt{hull\_check.cpp} the local
and scalar inequalities are checked with interval values and
first derivatives. In a box $B$ a sufficient lower bound is the
lower endpoint of
\[
        f(c)+\sum_j (\partial_j f)(B)(B_j-c_j)
\]
for any $c\in B$. The center or a favorable endpoint is used in
each coordinate. For absolute values and positive parts we use the
full interval of one-sided slopes across a kink, which is valid
by restriction to line segments. The power $(1-a)^{3/2}$ is
extended by the positive part before taking this power.
The check requires that consecutive rows have exactly matching
endpoints. It takes $4{,}002{,}906$ boxes on $196$ bands.
The separate alignment check takes $51{,}877$ boxes.

\paragraph{Away from the latitude contacts.}
For clarity write $P=\mathcal R$ for the polynomial to be proved nonnegative
and $G_{\rm ang}=\mathcal G$ for the angular constraint
$(1-z^2)(1-u^2)-(2T^2-1-zu)^2\ge0$.
For each of the four tests use centered coordinates in the three
variables $z,u,T$. The two south--south boxes split the overlap
interval at $.86$, the mixed box uses the full interval, and
the north--north box uses the lower northern latitude as the
lower endpoint for $T$. The latter is valid since
$2T=\|v_i+v_j\|\ge z+u$ for the unit Bloch vectors.

The Python script produces tensor Bernstein coefficients of
degrees $(6,6,4)$ in these three variables, separately for each
monomial of bidegree at most $(2,2)$ in the two radial deviations
and for $G_{\rm ang}$. On any box, \texttt{pole.cpp} seeks a common
number $b\ge0$ such that every Bernstein coefficient of
$P-bG_{\rm ang}$ is strictly positive throughout the radial square.
This suffices since the basis functions are nonnegative and sum
to one. Given a lower bound $l$ on one radial coefficient polynomial
and an upper bound $g$ on the corresponding angular coefficient,
the code intersects the constraints $l>bg$, with $0\le b\le200$.
An unsuccessful test leads to subdivision. Inside the local box
in the first three variables only four strips covering the complement
of the central radial square need checking.

For the radial test use the dyadic half-width
$1174406/2^{25}>.035$ and inner half-width $1/1024<.001$.
Child widths and centers through twenty midpoint splits are exact.
Expand the biquadratic about the center of a rectangle of widths
$d,e$, with centered coordinates $X,Y$. Lower bound the cubic
terms by charging $|X^2Y|\le(e/2)X^2$ and
$|XY^2|\le(d/2)Y^2$, and the quartic term by
$X^2Y^2\le(de/4)(X^2+Y^2)$. For the resulting quadratic
$A X^2+BXY+C Y^2$ plus affine terms, split the mixed term by
$2|XY|\le s X^2+Y^2/s$ with $s=1$ and also $s=\sqrt{A/C}$
when applicable. Each univariate lower bound is found at an endpoint
or by completing a square. If the full quadratic part is positive
definite, the unrestricted two-variable minimum is another lower
bound. All these estimates use interval arithmetic.

The input coefficients have magnitude below eight and absolute
conversion error below $10^{-14}$, checked in Python using exact
binary rationals. Midpoint de Casteljau subdivision uses at most
$84\cdot6$ averages on any path, with error at most $10^{-15}$ per
average and no amplification of previous errors. We enlarge each
radial coefficient by $9\cdot10^{-13}$ on each side, increase the
angular coefficient by $10^{-12}$ and reduce the final radial
lower bound by a further $3\cdot10^{-12}$. The comparisons for
box boundaries use guards of at least $10^{-11}$, covering the
input error and the 84 midpoint operations. Here are the numbers
of outer boxes visited, including internal nodes.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Region & South, $T\le.86$ & South, $T\ge.86$ & Mixed & North\\
\midrule
A & 1817 & 2433 & 751 & 45\\
B & 891 & 339 & 187 & 43\\
\bottomrule
\end{tabular}
\end{center}

\clearpage\part{Seven sharp bounds by localization}\label{final}
\begin{theorem}\label{Tmain}
For $n=15,17,18,21,22,25,26$ the minimum coherence of $n$ unit vectors in
$\mathbb C^{n-2}$ equals $1/(L_n-1)$, with
\[
\begin{array}{cc@{\quad}l@{\qquad}c}
d&n&\text{value or defining equation of } L=L_n&\text{Gale multiplicities}\\\hline
13&15&(L-3)^2(L-8)=36(L-7)&3,4,4,4\\
15&17&(L-5)^2(L-8)=60(L-9)&5,4,4,4\\
16&18&L=(18+\sqrt{964})/4&5,5,4,4\\
19&21&(L-6)^2(L-10)=90(L-11)&6,5,5,5\\
20&22&L=15&6,6,5,5\\
23&25&(L-7)^2(L-12)=126(L-13)&7,6,6,6\\
24&26&L=(26+\sqrt{2020})/4&7,7,6,6
\end{array}
\]
Use the largest real root. Every optimizer is equiangular and unique
up to a unitary map, individual phases, permutation and conjugation.
\end{theorem}

The proof allows each of the
$n$ rows of the Gale dual to move separately. In particular we make
no initial assumption about repeated rows. We first fit a regular
tetrahedron by maximizing a cubic moment. The fit gives a small
error budget, which we spend in several different ways by changing
the positive matrix in a trace inequality. Projecting third moments
onto second and fourth moments gives useful bounds on the error
even when one row is far from its expected position.

The sharp step depends on the parity of $n$. With 15 rows, we separate three northern rows from the twelve
southern rows and allow one exceptional row in the south.
For 21 and 25 rows, the
inequality permits one exceptional row near the pole.
For 22 and 26 rows, the two groups have separate vanishing horizontal first
moments. This controls their third angular moments. A further test of
the eigenvector equation uses a different multiplier for each row.

For 17 rows the axial trace test encounters a specific obstruction.
We give the obstruction and resolve it by choosing a transverse
component in the test matrix. For 18 rows we also need an inequality
sensitive to the discreteness of a five-point distribution.
A bound on its fourth moment in a transverse coordinate rules out
splitting at equality. Section~\ref{Thor} introduces the common
localization argument for these two cases.

Throughout,
for odd $n$ take $Q$ to be the nearest integer to $n/4$, $P=n-3Q$,
and let $L=L_n$ denote the largest root of
$(L-P)^2(L-2Q)=3PQ(L-P-Q)$. For $n=4Q+2$ put
$P=Q+1$ and $L=L_n=(n+\sqrt{3n^2-8})/4$.
\section{The Gale dual and a small deficit}
Take $n$ from the table below. Suppose $G$ is the Gram matrix of a packing with
coherence $\mu\le 1/(L-1)$. Then
\[
 S=I+(I-G)/\mu,\qquad
 \lambda=1+1/\mu\ge L,\qquad S_{ii}=1,\qquad |S_{ij}|\le 1.
\]
Its largest eigenvalue is $\lambda$ with multiplicity at least two.
Since $\|S\|_F^2\le n^2<3L^2$, the multiplicity is exactly two.
Take orthonormal columns $U$ spanning $\ker G$, so $SU=\lambda U$.
Write
\[
 U^*e_i=\sqrt{2/n}\,r_i x_i,\quad r_i\ge0,\quad
 \|x_i\|=1,\quad x_ix_i^*=(I+u_i\cdot\sigma)/2,\quad u_i\in\sph^2,
\]\[
 u\cdot\sigma=\begin{pmatrix}u_3&u_1-iu_2\\u_1+iu_2&-u_3\end{pmatrix}.
\]
At a zero row take any unit lift. By taking traces and using
$U^*U=I$ we obtain
\[
 t_{ij}=|x_i^*x_j|=\sqrt{(1+u_i\cdot u_j)/2},\qquad
 \nu_i=r_i^2/n,\qquad \sum_i\nu_i=1,\qquad \av u=0 .
\]
The Gale directions are the lines spanned by the $x_i$.
The partition into parallel rows is unchanged under invertible
changes of basis in $\ker G$.

Use $\E$ for uniform averaging and put
\[
 M=\av uu^\top,\quad Q_M=M-I/3,\quad R=\|Q_M\|_F,\qquad
 \eta^2=\E(1-r_i)^2,\quad \tau=\lambda/n,\quad \alpha=(1+\sqrt3)/4.
\]

Here and below $L=L_n$. Put $\delta$ equal to the second
column times $10^{-9}$. The last two columns will bound $r_i^2$.
\[
\begin{array}{r|r|cc}
 n & 10^9\delta& l & u\\\hline
15&1410020&.958&1.040\\
17&2226690&.932&1.054\\
18&1785628&.942&1.046\\
21&1332712&.950&1.039\\
22&1194522&.953&1.037\\
25&888724&.960&1.031\\
26&854914&.961&1.030
\end{array}
\]
Thus $\tau\ge L/n>\alpha-\delta>.6807$. For $h_0=1/\sqrt3$ and $\gamma=(6\sqrt3-9)/4$ put
\begin{align*}
 g(t)&=\gamma(1-t)(t-h_0)^2(t+1+2h_0)
       =1/4-t+3t^2/4+\gamma t^2(1-t^2),\\
 Q_{ij}&=\Rea(\overline{S_{ij}}x_i^*x_j),\qquad
 e_{ij}=t_{ij}-Q_{ij},\qquad G_0=\E_{\nu\nu}g(t_{ij}).
\end{align*}
Here the double expectation uses independent samples. Both $g$ and $e$
are nonnegative. We first prove
\begin{equation}\label{Tbudget}
        G_0+\E_{\nu\nu}e_{ij}+.087R^2+1.34\eta^2<\delta .
\end{equation}

Indeed for $P=UU^*$ we have $S\succeq\lambda(2P-I)$
by the Frobenius bound, and $\lambda\|Pe_i\|\le\sqrt n$, giving
$r_i^2\le1/(2\tau^2)<1.08$. Write $D_r=\diag(r_i)$.
The trace bound for the square of $U^*D_rU$ gives
\begin{align*}
 \E_{\nu\nu}Q_{ij}
 &=\frac1{2n}\tr(U^*D_r S D_r U)
 \ge\tau\big[2(\E r_i^3)^2-\E r_i^4\big]\\
 &\ge\tau\left[1+\E\big((1-r_i)^2(2-(1-r_i)^2)\big)\right],
\end{align*}
using $2z^2\ge4z-2$ and $\E r_i^2=1$.
On the other hand $\E_{\nu\nu}t_{ij}^2=1/2$ and
$\E_{\nu\nu}t_{ij}^4=(1+\tr M^2)/4$, so
$\E_{\nu\nu}(t_{ij}+g(t_{ij}))=\alpha-\gamma R^2/4$.
First $\tau(2-(1-r_i)^2)>.6807$, giving
$(1-r_i)^2<n\delta/.6807$. Substitution gives successively the
coefficients $1.32$ and $1.34$ in \eqref{Tbudget}, since
$\gamma/4>.087$. In particular all $r_i>0$.
Also $\eta^2=\av(1/r-1)^2$, and for any subset $A$ we have
$|\nu(A)-|A|/n|\le\eta$ by bounding half the $\ell^1$ difference
of the two distributions using Cauchy--Schwarz on $(r-1)(r+1)$.
\paragraph{Individual weights.}
We prove $l<r_i^2<u$. Indeed, $SU=\lambda U$ gives
$\tau r_i=\sum_j\nu_jQ_{ij}/r_j$. From the moments in row $i$,
\[
 \sum_j\nu_j Q_{ij}
 =\alpha-\gamma u_i^\top Q_M u_i/4-\sum_j\nu_j(g(t_{ij})+e_{ij}).
\]
Since $\|Q_M\|_{\op}\le\sqrt{2/3}R$, for any $a\le\nu_i$
the mean on the left lies between $\alpha-D$ and $\alpha+.072R$, where
\[
 D=.072R+(\delta-.087R^2-1.34\eta^2)/(2a).
\]
Here both orientations of each edge are counted and the diagonal
cost vanishes. Thus the root mean square of $Q_{ij}-\alpha$ in the
row is at most $b=\sqrt{1/2-\alpha^2+2\alpha D}$.
Use $\av(1/r-1)=-\eta^2/2$ and apply Cauchy--Schwarz to the radial
equation. For $b\le b_0$ we get
\[
 \alpha(1-r_i)\le D+b_0\eta+\alpha\eta^2/2
 \le\frac{\delta}{2a}+\frac{.072^2}{4(.087/(2a))}
     +\frac{b_0^2}{4(1.34/(2a)-.342)} .
\]
In the opposite direction,
\[
 (\alpha-\delta)r_i\le\alpha+.072R+b_0\eta
 \le\alpha+\sqrt{\delta(.072^2/.087+b_0^2/1.34)} .
\]
Start with $a=(1/\sqrt n-\sqrt{\delta/1.34})^2$, using the
single term in $\eta^2=\av(1/r-1)^2$. For an upper bound $b_0$
use the preceding formula for $b$ with $D$ replaced by the first
two terms in the upper bound on $\alpha(1-r_i)$. Replacing $a$
by the resulting lower bound on $r_i^2/n$ twelve times gives the
table. The rational checks, including the root bracketing, are in
\texttt{basics.py}.
\section{Locating the four groups}
Except where indicated we use the probability measure $\nu$.
In this section $U$ will also denote a scalar moment.
\paragraph{Orientation and scalar parameters.}
Choose orthonormal coordinates maximizing $b=\mathbb E u_1u_2u_3$.
Let the vertices $v_j$ be the four vectors with coordinates
$\pm1/\sqrt3$ having positive product. Set
\[
 H(u)=3\sqrt3 u_1u_2u_3,\qquad C=1-\mathbb E H=1-3\sqrt3 b .
\]
In the following formulas $(i,j,k)$ is any cyclic permutation of
$(1,2,3)$. Stationarity under rotation of axes $j,k$ gives
$\mathbb E u_i u_j^2=\mathbb E u_i u_k^2=:a_i$.
Thus $\mathbb E u_i^3=-2a_i$. Write $A=\|a\|$ and
\[
 T=\|\mathbb E u^{\otimes3}\|_F^2=6b^2+10A^2.
\]

We record a consequence of maximizing over all orientations, namely
$A\le .976b$. Indeed, if $O$ is any orthogonal matrix, the mixed
moment after applying it is
\[
 b\,\operatorname{per}O-5\sum_i a_i O_{1i}O_{2i}O_{3i}.
\]
This follows by expanding the moment tensor, whose repeated-index
part is $a_i\delta_{jk}+a_j\delta_{ik}+a_k\delta_{ij}$ minus
$5a_i$ when all three indices coincide. Its absolute mixed moment
in every frame is at most $b$. Take $O$ to be the matrix with
diagonal $-1/3$ and other entries $2/3$, followed by arbitrary
column sign choices. Its permanent before sign changes is $1/9$,
and each column product is $-4/27$. Hence
$\sum_i|a_i|\le1.5b$. Now take $O$ to rotate infinitesimally
about a vector $h$ with rotation generator $h\times(\cdot)$.
The quadratic coefficient of the mixed moment is
$-2b\|h\|^2+5\sum_i a_i h_j h_k$. Thus the matrix with diagonal
$.8b$ and off-diagonal entries $-a_k$ in positions $(i,j)$
is positive semidefinite. Its determinant gives
\[
 .8b A^2\le .512 b^3-2a_1a_2a_3\le .762 b^3,
\]
proving the claim, including $b=0$ by the first bound.

Set $B=1/\sqrt3$, $D_i=u_i^2-1/3$, $Y_i=u_j u_k-Bu_i$ and
\[
 Z_i=Y_iD_i-Y_jY_k,\qquad
 X=\mathbb E\sum_i D_i^2,\qquad r=.817R .
\]
Direct expansion using $\sum_i u_i^2=1$ gives
\[
 \|Z\|^2=4(1-H)^2/27,\qquad
 4B a_i=(2/3)(Q_M)_{jk}+\mathbb E Z_i .
\]
Since $\sum_{j<k}(Q_M)_{jk}^2\le R^2/2$, we have
\[
             A\le R/\sqrt{24}+C/6.
\]
Pointwise $\sum_i Y_i^2\ge\sum_iD_i^2/2$ since the difference is
$2\sum_{i<j}u_i^2u_j^2-2\sqrt3\,u_1u_2u_3\ge 0$,
by $(xy+yz+zx)^2\ge3xyz(x+y+z)$ on squared coordinates.
As $\mathbb E\sum_iY_i^2=2C/3-X/2$, this gives $X\le2C/3$.

\paragraph{Charging the third and fourth moments.}
Let $v$ be an independent copy of $u$, put $z=u\cdot v$,
$t=\sqrt{(1+z)/2}$ and $f=(1+3z)/4$. Direct expansion gives
\[
 U=\mathbb E f^2(1-f)=(6+9R^2-27T)/64 .
\]
We have $U\ge (27/64)(1/3-r)R^2$. In fact
$\mathbb E[f(u-v)\mid u]=-3Q_M u/4$. By antisymmetry and independence
the squared $L^2$ norm of $f(u-v)$ is at least twice the squared
norm of this conditional expectation. Indeed, the conditional expectations
in $u$ and $v$ are orthogonal projections onto orthogonal spaces
of centered functions. Now use
$\mathbb E\|f(u-v)\|^2=8U/3$ and
$\mathbb E\|Q_Mu\|^2\ge(1/3-r)R^2$.

For the fourth moment, regard
$\mathbb E u^{\otimes4}$ as an operator on symmetric matrices
with quadratic form $Z\mapsto \mathbb E(u^\top Z u)^2$.
Decompose this space into multiples of $I$, diagonal traceless
matrices and matrices with zero diagonal. The diagonal blocks
have traces $1/3,X,2/3-X$ and dimensions $1,2,3$. The off-diagonal
blocks meeting the first space together contribute $2R^2/3$
to the squared norm, since the operator sends $I/\sqrt3$ to
$M/\sqrt3$. Thus
\[
 \mathbb E z^4\ge K=1/9+X^2/2+(2/3-X)^2/3+2R^2/3,
\]\[
 \mathbb E f^2(1-f)^2\ge Z_*=
 \max\{0,9(1/3-2R^2-12T+9K)/256\}.
\]
For each of
\[
 (a,d)=(6538,3150),(6212,4800),(5521,6300),
 (4794,7500),(3728,9000),(2943,10000)
\]
we use $10^5g(t)\ge f^2(1-f)(a+d(1-f))$. The polynomial
test cancels the common factors in
$g(t)=\gamma(1-t)(t-1/\sqrt3)^2(t+1+2/\sqrt3)$ and
$f^2(1-f)=(27/8)(1-t)(1+t)(t-1/\sqrt3)^2(t+1/\sqrt3)^2$.
Consequently the scalar estimate is
\[
 \max_{a,d}10^{-5}(aU+d Z_*)+.087R^2+1.34\eta^2<\delta .
\]
\paragraph{From the alignment to integer counts.}
For a point $u$ set $f_j=(1+3v_j\cdot u)/4$, $s=\max_j f_j$,
$d=\max_j v_j\cdot u$ and
\[
 D(u)=1-\sum_j f_j^3=\tfrac38(1-H(u)).
\]
These identities and $\sum_j f_j=\sum_j f_j^2=1$ follow by expansion.
We have $s\ge1/2$ by the inradius $1/3$ of the tetrahedron.
Two useful bounds are
\[
 D(u)\ge\frac{3s(1-s)}{4s-1},\qquad
 D(u)\ge1-s^3-h^3/9-hv-v^{3/2}/\sqrt6,
 \quad h=1-s,\quad v=1-s^2-h^2/3.
\]
The first follows by summing
$(s-f_j)(f_j+(1-s)/(4s-1))^2\ge0$.
For the second, subtract $h/3$ from each of the three remaining
coordinates. Their sum is zero and squared sum $v$, so their
cubed sum is at most $v^{3/2}/\sqrt6$, by maximizing on that
circle (at an extremum two coordinates are equal).

These bounds imply $1-s^2\le1.5D(u)$ and $1-d\le1.15D(u)$.
Use the first bound on $[.5,.7]$ and the second on $[.7,1]$,
squaring only after checking the sign.

Assign each row to a nearest vertex, breaking ties arbitrarily.
Since $\mathbb E f_j^2=1/4+(9/16)v_j^\top Q_Mv_j$ and
$\|Q_M\|_{\rm op}\le\sqrt{2/3}R$, the count $m_j$ at a vertex satisfies
\[
 \left|m_j/n-1/4\right|\le\eta+.4593R+9C/16.
\]
Indeed the difference between $f_j^2$ and the cell indicator is
bounded by $1-s^2$. For pairs of cells the same proof gives
$\eta+.531R+9C/16$ about $1/2$, using
$\mathbb E(f_j^2+f_k^2)=1/2\pm(3/4)(Q_M)_{\ell m}$
for different axes $\ell,m$.

The two-variable interval tests below use
$A\le\min(.976b,C/6+R/\sqrt{24})$ and substitute
$\min(4/15,2C/3)$ for $X$ to minimize the quadratic in $K$.
They combine the two lower bounds for $U$ by taking their maximum.
On each rectangle in $(C,R)$ they reject a negative budget and
otherwise bound $\eta$ by the square root of the remaining budget
divided by its coefficient, bisecting if necessary. In the even
cases the code uses the weaker coefficient $1.329$.

\paragraph{Even cases.}
For $n=18,22,26$ the starting box is $[0,1]\times[0,.15]$.
Write $J_1,J_2$ for the bounds above on single and paired counts.
Use \texttt{evenalign.cpp} and \texttt{evenpoly.py}.
The first four columns are strict upper bounds.
\[
\begin{array}{c|rrrr|cc|cc}
 n&C&R&J_1&J_2&a_N&a_S&E_Nz^2&E_Sz^2\\\hline
18&.134&.140&.102&.108&(.510,.770)&(.410,.612)&.800&.590\\
22&.084&.114&.072&.078&(.530,.731)&(.445,.607)&.700&.550\\
26&.058&.097&.057&.063&(.540,.706)&(.465,.604)&.640&.510
\end{array}
\]

Put $m=(n-2)/4$. Every count is in $[m-1,m+2]$, and at $n=26$
each count is in $[m,m+1]$. Some pair has exactly $2m$ rows.
Indeed, among sorted integer quadruples in the indicated range
summing to $4m+2$, the only one without such a pair is
$(m-1,m-1,m+2,m+2)$, excluded by $J_2<3/n$.

The last four columns give some additional information.
Here is their derivation.
Call the chosen pair of cells $N$, and the other pair $S$. Set
$\sigma=1$ on $N$, $-1$ on $S$, and let $e$ be the tetrahedral
coordinate axis pointing towards $N$. For $x=\sigma e\cdot u$,
\[
 (x-1/\sqrt3)^2\le\tfrac23(1-H(u)).
\]
For $x\ge0$ use $H\le(3\sqrt3/2)x(1-x^2)$ and factor.
For $x=-t<0$, write the other coordinates, in a frame sign-adjusted
to make this cell vertex $(1,1,1)/\sqrt3$, as $y,z$.
The nearest-cell inequalities give $y,z\ge t$, so
$1-H\ge1+3\sqrt3 t^2\sqrt{1-2t^2}\ge 1+3t^2$.
This proves the claim by completing the square.

Write $p=\nu(N)$, $a_N=\|E_N u\|$, $a_S=\|E_S u\|$, where
$E_N,E_S$ denote conditional expectations. By centering the two
means are opposite. Let $n_*$ be the direction of $E_Nu$, and
$z=n_*\cdot u$. With $r=.817R$, $Q=1/3+r$, put
$L_0=(\sqrt3/2)(2/3-r-2C/3)$. The preceding comparison gives
\[
 2p a_N=2(1-p)a_S=\|\mathbb E_\nu\sigma u\|
  \ge\mathbb E_\nu x\ge L_0>0.
\]
Also $p a_N^2+(1-p)a_S^2\le\mathbb E_\nu z^2\le Q$, so
$a_N^2\le Q(1-p)/p$, $a_S^2\le Qp/(1-p)$, and
\[
 E_N z^2\le\frac{Q-L_0^2/[4(1-p)]}{p},\qquad
 E_S z^2\le\frac{Q-L_0^2/(4p)}{1-p}.
\]
These give the final four columns (strict intervals and upper bounds).
Use $p\in p_0[\min r_i^2,\max r_i^2]\cap[p_0-\eta,p_0+\eta]$,
$p_0=2m/n$, with the stated uniform bounds on $r_i^2$.
The C++ checker \texttt{evenalign.cpp} uses 6991, 3783 and 2129 boxes.
\subsection{Cell counts for fifteen rows}
For $n=15$, the interval verifier \texttt{al15.cpp} starts with
$(C,R)\in [0,1]\times[0,.13]$. In 2765 boxes it proves, in particular,
\[
 C<.1,\qquad .4593R+1.5\overline D+\eta<1/12,
 \qquad \overline D=3C/8=\mathbb E D.
\]
Thus each cell contains fewer than $15(1/4+1/12)=5$ rows and
the counts are $4,4,4,3$.

We record two further consequences of the bounds on $D(u)$,
using the first bound for $s\le.7$ and the second afterwards,
as above. The one-variable comparisons are checked by rational
Bernstein coefficients in \texttt{poly15.py}.
\[
 d\le.756\ \Longrightarrow\ D(u)\ge .32,
 \qquad d\le.82\ \Longrightarrow\ D(u)\ge .269.
\]
Since $\sum_i D(u_i)<.0375(15/.958)<.588$, if one row has
$d\le.756$ every other row has $d>.82$. We also use
$f_j^2\le 1.25D$ off the cell of $v_j$. Indeed
$f_j\le(1+\sqrt3)/4<.6831$ by comparing to a different vertex.
For $f_j\le0$ use $D=\sum_j f_j^2(1-f_j)$. For $0\le f_j\le.6831$
use the second bound on $D$ with $s$ replaced by $f_j$, which
holds by the same proof.
\section{A projected moment inequality for 25 rows}
Use the same maximizing orientation, now numbering the vertices
$0,1,2,3$ and taking the standard order of coordinate signs
$+++,+--,-+-,--+$. The parameters for the first scalar check
are $\delta=.000888724$, $.960\le r_i^2\le1.031$.
The two-dimensional calculation in \texttt{bound25.cpp} checks
475 boxes, proving
\[
 C<.060,\qquad .4593R+1.5\overline D+\eta<.070.
\]
For a vertex $v$, on its cell $1-f_v^2\le1.5D$ and off it
$f_v^2\le1.25D$. Thus each cell count differs from $25/4$
by less than $25(.070)$ and is $5,6$ or $7$.
The possible counts are $(7,6,6,6)$ and $(7,7,6,5)$.
At most one row has $d\le.73$, since
$\sum_iD(u_i)<(3/8)(.060)25/.960<.586$ and $d\le.756$
implies $D\ge.32$.

\paragraph{Tilted trace.}
Here $\mathbb E$ is uniform and $\langle\cdot\rangle$ denotes integration
under $\nu$. Let $v=v_0$, $z=v\cdot u$, $\kappa\in[-.04,.04]$,
$W=I+\kappa v\cdot\sigma$, and $\tau_*=L_n/n$.
For a pair put $T_{ij}=|x_i^*W x_j|$, and write
\[
 D_*=1+\kappa z,\qquad
 U=\frac{\sqrt{1-\kappa^2}u+
     (\kappa+(1-\sqrt{1-\kappa^2})z)v}{D_*}.
\]
The unit lift after applying $W^{1/2}$ has Bloch vector $U$, hence
$T_{ij}=\sqrt{D_{*i}D_{*j}}\sqrt{(1+U_i\cdot U_j)/2}$.

In the trace argument of the initial deficit bound insert $W$ on the
two-dimensional factor. Writing $A=\langle r(I+u\cdot\sigma)\rangle$,
$B=\langle r^2(I+u\cdot\sigma)\rangle$, we obtain
\[
 \langle\langle T_{ij}\rangle\rangle
 \ge (\lambda/n)\operatorname{tr}((2A^2-B)W)/2.
\]
Replace $2A^2-B$ by its lower bound $4A-2I-B$, whose eigenvalues
are positive since it equals
$I+\langle(2(r-1)-(r-1)^2)(I+u\cdot\sigma)\rangle$.
Use $\lambda/n\ge\tau_*$ and
$\langle2(r-1)-(r-1)^2\rangle=\mathbb E(1-r)^2(2-(1-r)^2)$.
This gives
\[
 \langle\langle T_{ij}\rangle\rangle
 \ge\tau_*+d_0\eta^2+2\kappa\tau_*\langle z(r-1)\rangle,
 \qquad d_0=1.34-.74|\kappa|,
\]
where $.74>1.031\tau_*$.

\paragraph{Positive and negative moments.}
Take $a=.03728$, $b=.09$, and write
\[
 A_0-A_2 x^2+A_1 x+A_3 x^3-A_4 x^4
 =\tfrac58+\tfrac\gamma4+\tfrac38x-\tfrac\gamma4 x^2
   -f^2(1-f)\big(a+b(1-f)\big),\qquad f=(1+3x)/4.
\]
This is an upper bound for $\sqrt{(1+x)/2}$ by the verified
polynomial estimate. Let $U^{[m]}$ list the degree $m$ monomials
in $U$ weighted by square roots of the multinomial coefficients.
In degree one use the ordinary order. In higher degrees use increasing
first exponent, then increasing second exponent. Form row vectors
\begin{align*}
 P&=\sqrt{D_*}(\sqrt{A_2}U^{[2]},\sqrt{A_4}U^{[4]}),\\
 N&=\sqrt{D_*}(\sqrt{A_0},\sqrt{A_1}U,\sqrt{A_3}U^{[3]}),\\
 J&=(1,u,(u_i(u_j^2-u_k^2))_{i=1}^3),
\end{align*}
with cyclic indices in the last line.
Then $\langle J\rangle=(1,0,\ldots,0)$ by centering and
stationarity, and the tilted trace is at most
$\|\langle N\rangle\|^2-\|\langle P\rangle\|^2$.

We explain how to retain the negative moment term with a controlled
error. Take numerical matrices $L$ of size $21\times14$ and $H_0$
of size $7\times14$, and a column $y$ of length 21.
Write $M=I-LL^\top$, $T=(I-L^\top L)^{-1}$,
$h=\langle J\rangle H_0$, $e=N-PL-JH_0$, and $c=1-H(u)$.
We check $I-L^\top L$ positive definite, so also $M$ is positive
definite. For $\beta=.0001$, Cauchy--Schwarz gives
\[
 \langle e\rangle T\langle e\rangle^\top
 \le (.060+\beta)\left\langle\frac{eTe^\top}{c+\beta}\right\rangle .
\]
Indeed $\langle c\rangle=C$. Put
\[
 F_0=2(P-NL^\top)y-2(N-PL)Th^\top
          -(.060+\beta)\frac{eTe^\top}{c+\beta}.
\]
Then
\[
 \|\langle P\rangle\|^2-\|\langle N\rangle\|^2
 \ge\langle F_0\rangle-y^\top M y+hTh^\top.
\]
To see this, the left side equals the squared $M^{-1}$ norm of
$\langle P-NL^\top\rangle$ minus the squared $T$ norm of
$\langle N-PL\rangle$. Bound the first by its supporting affine
function using $y$, and expand the second about $h$.

\paragraph{Pointwise tests.}
Each certificate hypothesizes a partition of the rows into groups
restricted to given parts of the sphere. In two tests an extra
condition $\langle Z\rangle\le0$ is imposed, specified below.
Otherwise $Z=0$. Set
\[
 F=F_0+J\ell+\mu c+\rho Z,
 \qquad \mu,\rho\ge0 .
\]
Here $\ell$ is a column of length seven. On group $i$ of size $m_i$
the verifier proves, for its listed constant $l_i$,
\[
 F\ge l_i+\frac{(l_i+\kappa\tau_* z)^2}{d_1-l_i},
 \qquad d_1=d_0-2|\kappa|\tau_*\sqrt{1.031}>l_i.
\]
The verifier may lower $d_1$ by outward rounding.
With $w=1/r-1$ use $r-1=-w+rw^2$, then complete the square
to get $F+d_0 w^2+2\kappa\tau_*z(r-1)\ge l_i/r^2$.
After integration this contradicts the tilted trace provided
\[
 \tau_*-y^\top My+hTh^\top-\ell_1-.060\mu+
          \frac{1}{25}\sum_i m_i l_i>0 ,
\]
where $\ell_1$ denotes the first entry. All ten certificates verify
this strict inequality.

\paragraph{Which configurations are excluded.}
Use $d=v_j\cdot u$ on the cell of $v_j$ and measure azimuth $\phi$
toward $v_1$ in cell zero, toward $v_0$ in every other cell.
All permutations of the vertices are allowed by relabeling the
maximizing frame. In particular a designated row in cell zero can
use $0\le\phi\le\pi/3$ and one in cell one can use
$0\le\phi\le\pi$ when cells two and three are interchangeable.

\begin{enumerate}
\item Certificate 1 excludes $(7,7,6,5)$. Choose cell zero with
seven rows and no $d\le.73$, possible by the preceding count.
Henceforth cell zero has seven rows and each other cell has six.
\item Certificates 2--5 exclude a row with $d\le.85$ in cell zero.
Choose the row of least $d$ there, so its six companions have
$d>.73$. Certificate 2 uses $.5\le\cos\phi\le.93$. The next three
use $.93\le\cos\phi\le1$ and split $d$ at $.65,.75$.
\item Certificates 6--7 exclude a row with $d\le.89$ in cell one,
splitting its azimuthal cosine at $.45$. Relabeling covers the
other two cells as well.
\item Write $B=(3v_1+v_0)/\sqrt8$, $B'=v_0\times B$. In certificates
8--9 take $\theta=0,\pi/3$ respectively, and use
\[
 Z=\mathbf1_{\text{cell zero}}
       (.059v_0-B\cos\theta-B'\sin\theta)\cdot u.
\]
Thus $\langle Z\rangle>0$. Cyclic permutations of the three other
vertices give this inequality at all six multiples of $\pi/3$.
Consequently the normalized centroid $n_*$ of cell zero makes an
angle with $v_0$ having tangent less than $.059/\cos(\pi/6)<.069$.
\item Certificate 10 excludes two rows with $d\le.93$ in cell zero.
No azimuth restriction is used for this pair.
\end{enumerate}

Take the seven rows of cell zero as north. The spherical triangle
inequality gives $n_*\cdot u>.777$ there and $n_*\cdot u>.894$
on at least six, using the lower bound
$(d-.069\sqrt{1-d^2})/\sqrt{1+.069^2}$.
In the south $v_0\cdot u\le-.89/3+\sqrt{8(1-.89^2)/9}$,
so $n_*\cdot u<.21$.

\paragraph{Reproduction.}
The ten lines of \texttt{caps25.dat} contain integers in units
of $10^{-12}$. The first eight fields give $n,\kappa,a,b,\beta$,
the coefficient $.059$ or zero, $3\theta/\pi$ and the number
of groups. Next come $L,H_0$ in row order and $y,\ell,\mu,\rho$.
Each group gives its cell index, two $d$ bounds, two bounds on
$\cos\phi$, a flag restricting $\phi$ to $[0,\pi]$, its size
and $l_i$. The default lower $d$ endpoint $.333$ covers $1/3$.
\texttt{check25.py} checks this coverage and runs \texttt{proj.cpp}
for each line. The ten strict margins exceed $2\cdot10^{-6}$.

The C++ verifier uses IEEE round-to-nearest with at least 64
significand bits in \texttt{long double}, no fast math or contraction,
and outward endpoint padding $2^{-57}(|x|+10^{-80})$.
It encloses $\tau_*$ between $.682123979144$ and $.682123979145$
by the cubic. Positive pivots in interval elimination certify the
matrix test. For a cell with vertex $v_j$ use stereographic
coordinates
\[
 u=\frac{(1-X^2-Y^2)v_j+2X B_j+2Y(v_j\times B_j)}{d_*},
 \qquad d_*=1+X^2+Y^2 ,
\]
where $B_j$ is the azimuth reference unit tangent. As $d\ge1/3$,
$X^2+Y^2\le1/2$. The signed quadrants of half-width $23/32$
cover this disk. Put $s=d_*D_*$, so $P,N$ have common denominator
$W_*=\sqrt{d_*s^7}$. Multiply the pointwise inequality by
$[d_*^3(c+\beta)]d_*^3 W_*^2$. Its only nonpolynomial factor
is $d_*^3W_*=d_*^7(1+\kappa z)^{7/2}$, enclosed by using the
Taylor polynomial of degree seven in $\kappa z$ with remainder
bounded by $10^{-11}$ for $|\kappa z|\le .04$ by the eighth
derivative. The resulting interval polynomial has degree at most 28.
The verifier tests positivity of tensor Bernstein coefficients
on the signed quadrants, recursively subdividing at midpoints by
de Casteljau or discarding boxes disjoint from the specified cell
and angular ranges by interval bounds.
\section{A charged projection for 21 rows}

Use the same maximizing orientation and vertices as for $n=25$.
Here $\delta=.001332712$, $.950\le r_i^2\le1.039$.
The same two-dimensional check (\texttt{bound21.cpp}, 1243 boxes)
proves $C<.094$ and $.4593R+1.5\overline D+\eta<.080$.
The count in each cell differs from $21/4$ by less than $21(.080)$,
so the counts are $(6,6,5,4)$ or $(6,5,5,5)$.

Use the tilted trace and projection of the preceding section with
$\tau_*=L_{21}/21$, the new bound on $r_i^2$ and $C_{\max}=.094$.
We allow any unit tilt axis $p$ in place of $v$, thus $z=p\cdot u$
and $W=I+\kappa p\cdot\sigma$. The estimate of the coefficient
$d_0$ still holds because $.74>1.039\tau_*$ and
$\tau_*(2-\max_i(1-r_i)^2)>1.34$. The axis $p$ and $\kappa$
can change between tests. The polynomial coefficients and $\beta$
are unchanged.

\paragraph{Separating one row.}
Some tests distinguish a single row $F$ of mass $\nu_F$.
Write $q=.95/21$, $q'=.99/21$, and
$\|e\|_T^2=eTe^\top$. Fix a numerical row vector $e_*$.
In the projection inequality replace $h$ by
\[
 h'=h+q'e_* .
\]
The residual whose squared norm we must upper bound is now
$\langle e\rangle-q'e_*$.
Let $c_*$ be a lower bound for $c_F$ and let
$0<s<c_*+\beta$. Set
\[
 B=C_{\max}+\beta-q(c_*+\beta-s).
\]
Use Cauchy--Schwarz with weight $c_i+\beta$ at ordinary rows
and weight $s$ at $F$. The mean weight is at most $B$, and
$.95\le q'/\nu_F\le1.05$. Consequently in $F_0$ we can replace
the subtracted term $(C_{\max}+\beta)\|e\|_T^2/(c+\beta)$ by
\[
 \begin{cases}
 B\|e\|_T^2/(c+\beta), & i\ne F,\\
 (B/s)\max_{t\in\{.95,1.05\}}\|e_F-te_*\|_T^2, & i=F .
 \end{cases}
\]
This uses convexity in $t$. Use $h'$ in the constant term as well.

There is also a gain on every pair incident to $F$. Let
$\Psi(x)$ denote the quartic upper bound in the projected moment
inequality minus $\sqrt{(1+x)/2}$. For $i\ne F$ add
\[
 2q\sqrt{.925 D_{*i}}\,\Psi(U_i\cdot U_F)
\]
to the pointwise expression, since $D_{*F}\ge.925$ and
$\nu_F\ge q$. This is valid after averaging by counting both orders
of each pair. No term is added at $F$.
The following lower estimates suffice,
\begin{align*}
 \Psi(x)&\ge0,\\
 \Psi(x)&\ge.000328-.00595(x+.5),\\
 \Psi(x)&\ge(1-x)\big(.00351+.01865(x-.55)\big).
\end{align*}
The last two follow by polynomial checks in $t=\sqrt{(1+x)/2}$.
Each right side is concave in $x$, so on an interval we may use
the smaller endpoint value, then maximize over the three estimates.

\paragraph{Bounds on a spherical rectangle.}
The tag in cell zero has $d\in[l,h_1]$ and
$\cos\phi\in[m,M]$, $0\le\phi\le\pi$. Since
\[
 H(u)=\tfrac12(5d^3-3d)+2^{-1/2}(1-d^2)^{3/2}\cos 3\phi,
\]
we may use the smaller endpoint value of
$1-(5d^3-3d)/2-2^{-1/2}(1-d^2)^{3/2}$ as $c_*$,
or zero if larger. The displayed function of $d$ increases up
to $1/\sqrt3$ and then decreases on $[.333,1]$.
For a specified unit comparison direction $u_*$ with prescribed
$d_*$ and $\cos\phi_*$, let $U_*$ be its tilted image.
The minimum of $\cos(\phi-\phi_*)$ is reached at an endpoint,
and the verifier checks that this minimum is positive.
Substituting that value, the lower estimate for $u_*\cdot u_F$,
\[
 d_*d+\sqrt{(1-d_*^2)(1-d^2)}\cos(\phi-\phi_*),
\]
is concave in $d$, so its minimum is also bounded by endpoint
evaluation. With this lower bound $b_*$ we have
\[
 \|U_F-U_*\|^2
 =\frac{1-\kappa^2}{(1+\kappa p\cdot u_F)(1+\kappa p\cdot u_*)}
     \|u_F-u_*\|^2
 \le 2(1-b_*)\frac{1+|\kappa|}{1-|\kappa|}.
\]
Thus we enclose $U_i\cdot U_F$ using an interval enclosure
of $U_i\cdot U_*$ enlarged by this distance bound.

\paragraph{List of exclusions.}
The witnesses use the same azimuth conventions as for $n=25$.
Every uncharged test uses the original projection inequality, with
the parameters for $n=21$. The final group in each charged test
is the single row $F$.
\begin{enumerate}
\item The count test excludes $(6,6,5,4)$, with no restrictions
on any cell beyond assignment to a nearest vertex. Label the remaining
case $(6,5,5,5)$ in this order.
\item The N tests exclude $d\le.850$ in cell zero. Choose a row of
least $d$ there. By symmetry the azimuthal cosine of this row
belongs to $[.5,1]$ and the azimuth to $[0,\pi/3]$.
The verified rectangles cover $[.333,.850]\times[.5,1]$.
On a rectangle $[l,h_1]\times[m,M]$, all five companions have
$d\ge l$.
\item The S test excludes $d\le.895$ in cell one. Permutation
of the three last cells gives the same bound throughout the south.
\item The two tilt tests give $\langle Z\rangle>0$ for the same
directions as before, replacing $.059$ by $.050$. Hence the
unit vector $n_*$ along the $\nu$-centroid of cell zero makes
an angle with $v_0$ of tangent below $.050/\cos(\pi/6)<.058$.
\item The D tests exclude two rows with $d\le.916$ in cell zero.
In this case choose the least $d$ as before, covering
$[.850,.916]\times[.5,1]$. A second row has
$d\in[l,.916]$ with no azimuth restriction and the remaining
four rows of this cell have $d\ge l$.
\end{enumerate}
By the spherical triangle inequality,
$n_*\cdot u>.817$ in cell zero, $n_*\cdot u>.89$ on at least
five of these six rows, and $n_*\cdot u<.18$ on all fifteen
other rows. For example, the last bound uses
\[
 \cos\big(\arccos(-1/3)-\arccos(.895)-\arctan(.058)\big)<.18.
\]

\paragraph{Reproduction.}
The file \texttt{caps21.dat} has a test label and integers in
units of $10^{-12}$ on each line. The first eight numbers are
as for $n=25$. Next come the three coordinates of the tilt axis
(to be normalized) and a flag for the charged variant. If set,
the next 22 numbers are the tag cell, $l,h_1,m,M$, the values
$d_*$ and $\cos\phi_*$ for the comparison direction, $s$ and
the fourteen components of $e_*$. The remaining fields have the
same order as for $n=25$. The script \texttt{check21.py}
checks all group specifications, the stated rectangle coverage,
and the two polynomial inequalities for $\Psi$. It calls
\texttt{charge.cpp} to verify the numerical witnesses.

The C++ computation uses the same rounding and Bernstein procedures
as for $n=25$. The cubic brackets $\tau_*$ by
$.681679991706$ and $.681679991708$.
The Taylor remainder bound $10^{-11}$ remains valid for
$|\kappa|\le.075$ by the eighth derivative. At the tag we test
both endpoint shifts and replace the factor $c+\beta$ in the
clearing denominator by one. At ordinary rows in charged tests we
lower bound the pair gain separately on each subdivision box.
The clearing denominator there is $d_{\rm ch}^7 s_{\rm ch}^7(c+\beta)$
where $d_{\rm ch}=1+X^2+Y^2$ and $s_{\rm ch}=d_{\rm ch}D_*$.
Its interval lower estimate uses the same endpoint bound on $c$
as above. If the smallest Bernstein coefficient of the polynomial
before the gain plus the resulting lower bound for the cleared
gain is positive, the box passes.
\section{Separating three rows from twelve}
Here $n=15$. Keep the original three-row cell as cell zero and
use the other cell labels and azimuths as for 25 rows.
In particular the reference direction in each of the last three
cells points towards $v_0$. By reflection, the azimuth of a marked row in cell one can be taken in $[0,\pi]$
by interchanging the last two cells. Write $n_*$ for the unit
direction of the $\nu$-centroid of cell zero.

\paragraph{Changes to the projected bound.}
Use the 21-row projected bound with
$C_{\max}=.100$, $q=.958/15$, $q'=.99/15$,
$|\kappa|<.04$ and $\tau_*=L_{15}/15$ in
$[.681602682958,.681602682959]$.
Again $.95\le q'/\nu_F\le1.05$.
We use the following slightly stronger radial estimate. Put
$h=1-1/r$, where $r$ denotes the original length parameter, and
let $z$ be the original coordinate along the tilt axis. In the
tilted trace, use
\[
 \langle\langle T_{ij}\rangle\rangle\ge
 \tau_*+\langle 2\tau_*\kappa zh+d_1h^2\rangle,\qquad
 d_1=\tau_*(1.9993-|\kappa|).
\]
Indeed $2(r-1)-(r-1)^2=2h+(1-(r-1)^2)h^2$,
$2\langle h\rangle=\langle h^2\rangle$ and
$(r-1)^2<.0007$. Completing the square against
$l_i(1-h)^2$ gives the same pointwise test with this $d_1$.

For the marked pair correction we may use $.96$ in place of $.925$
and we bound $\Psi$ directly. Intersect the interval for the
tilted dot product with $[-1,1]$ and, if its width is below $.55$,
split it into six intervals. On the corresponding intervals for
$t=\sqrt{(1+x)/2}$ the function is the polynomial
\[
 g(t)-f^2(1-f)\big(.03728+.09(1-f)\big),\qquad f=(3t^2-1)/2.
\]
Use the interval value at the midpoint plus the interval for
the derivative times the displacement interval. We may always
take zero as a lower bound instead.

\paragraph{First localization.}
Write $d=v_j\cdot u$ within cell $j$ and $w=\cos\phi$.
The file \texttt{caps15.dat} contains 57 witnesses.
Their format is that for 21 rows. The group restrictions and
coverage are checked by \texttt{check15.py}, and
\texttt{fifteen.cpp} verifies the pointwise and integrated bounds.
In order to explain the logical dependencies we group the tests
by the statements they prove.

\begin{enumerate}
\item The first two north tests exclude $d\le .920$,
then $d\le.932$ in cell zero, using $w\in[.5,1]$ by symmetry.
Test \texttt{s20} excludes $d\le.840$, $w\le.860$ in cell one,
hence in every southern cell.
\item We next prove $d>.770$ in all three southern cells.
Choose a southern row minimizing $d$, label its cell one and use
the tests beginning with \texttt{b} up to $.770$.
We need only consider $w\ge.860$ and
$2d^2\ge(1-d^2)w^2$ by the nearest-vertex condition, so $d>.510$.
On a rectangle $[l,h_1]\times[m,M]$ all its southern companions
have $d\ge l$. If $h_1\le.756$ we use $d>.820$ for the companions,
by the earlier $D$ estimates, since $.320+.269>.588$.
The rectangles cover every required point. These tests do not
impose a tilt condition on the centroid.
\item The two tilt tests give the same bounds as for 25 rows with
$.060,.067$ replacing $.059$ at the two respective angles.
Thus $n_*$ is proportional to $v_0+p B+q_1 B'$ with
$B=(3v_1+v_0)/\sqrt8$, $B'=v_0\times B$, and
\[
            \sqrt{p^2+q_1^2}<.067/\cos(\pi/6)<.078.
\]
In particular all northern latitudes exceed
$(.932-.078\sqrt{1-.932^2})/\sqrt{1+.078^2}>.90$.
\end{enumerate}

\paragraph{The two largest southern latitudes.}
At most one southern row has $d\le.915$.
Indeed, \texttt{twice} excludes two such rows in a single cell.
Test \texttt{s11} excludes $w\le.650$ for any such row.
If two belong to different cells, take the one of least $d$
among all southern rows as the marked row in cell one.
After the reflection putting its azimuth in $[0,\pi]$, the second
can be in either cell two or cell three. Tests \texttt{E} and
\texttt{G} cover these two cases separately. Both lists cover
$[.770,.915]\times[.650,1]$. On a rectangle with lower $d$ endpoint
$l$, all southern rows have $d\ge l$ and the second row is restricted
to $[l,.915]$ with unrestricted azimuth. This proves the claim.

We now show $n_*\cdot u\le.35$ throughout the south.
For $d\ge.820$ use
$-d/3+\sqrt{8(1-d^2)/9}+.078<.35$.
Any offending row would therefore have $.770<d<.820$. Label its cell one. Its companions
satisfy the required lower bounds, and $w>.860$. The tilt condition
on each remaining \texttt{b} rectangle is $p\ge A$ for the
coefficient $A$ in the table, where
\[
 0\le A\le .35+l/3-.947\sqrt{1-l^2}.
\]
Indeed $n_*\cdot u>.35$ implies
\[
 .35+d/3 < \sqrt{8/9}\,d p+
  \sqrt{1-d^2}\sqrt{(\sqrt{8/9}+p/3)^2+q_1^2}.
\]
The last square root is at most $.947+p/3$ by the tilt bound.
The coefficient of $p$ on the resulting right side is positive and
at most one by Cauchy--Schwarz, giving the stated condition.
The tests therefore exclude this possibility.

Finally every southern row with $d>.915$ has latitude between
$-.915/3-\sqrt{8(1-.915^2)/9}-.078>-.80$ and
$-.915/3+\sqrt{8(1-.915^2)/9}+.078<.155$.
For a possible exceptional row $w>.650$ gives
$v_0\cdot u\ge-1/3$, also sufficient for the lower bound.
Thus all southern latitudes exceed $-.80$, the largest is
at most $.35$ and the second largest is at most $.155$.
\section{A reduction for seventeen rows}\label{Tred17}
Use $\delta=.002226690$ and $.932\le r_i^2\le1.054$.
The two-dimensional check \texttt{bound17.cpp} uses the
rectangle $[0,1]\times[0,.17]$ in $(C,R)$, since
$.087R^2<\delta$. Visiting 3389 boxes it proves
\[
 C<.179,\qquad .4593R+1.5\overline D+\eta<.129 .
\]
Hence each fitted tetrahedral cell has strictly between
$17(.25-.129)$ and $17(.25+.129)$ rows, so there are four
possible lists of counts up to permutation,
\[
 (6,5,3,3),\quad (6,4,4,3),\quad (5,5,4,3),\quad (5,4,4,4).
\]
The uncharged projection test rules out the first three lists.
Use the same radial estimate as for fifteen rows, with
$d_1=\tau_*(1.9987-|\kappa|)$ since $(r_i-1)^2<.0013$.
Here $\tau_*=L_{17}/17$ belongs to
$[.680786013536,.680786013537]$ by the cubic.
On a range $C_{\min}\le C\le C_{\max}$ replace the bound
for $C$ in the projection test by $C_{\max}$ and use
$Z=C_{\min}-c$ in the pointwise inequality.
Then $\langle Z\rangle\le0$, as required.
Each line of \texttt{caps17.dat} uses the uncharged format
for 21 rows with no label. The sixth and seventh entries
instead give $C_{\min},C_{\max}$, and the final two multipliers
before the group data apply to $c$ and $Z$.
The script \texttt{check17.py} checks the group counts,
full cell domains and coverage of $[0,.179]$, then calls
\texttt{seventeen.cpp} to verify each witness.
Thus the counts are $(5,4,4,4)$.

For clarity, the projection only requires $\beta>0$ and a valid
polynomial majorant. In the last four witnesses we use
$(a,b)=(.05521,.063)$, and split $C$ at $.105,.133,.151$.
The matrices $L,H_0$ were found by optimizing the lower bound
over their entries along with the linear coefficients. They need
not interpolate the moments at the tetrahedron. Only the positive
pivots and the resulting inequalities are used.
\paragraph{A near competitor for $n=17$.}
Consider four groups of four rows, numbered $1,2,3,4$, and a
singleton. Set all entries within each group and all entries
meeting the singleton equal to one. Use one between the first two
groups and minus one between the last two groups. For
$i=1,2$ and $j=3,4$ set the block from $i$ to $j$ equal to
$\exp(\mathrm i(-1)^{i+j}\phi)$ and use conjugates in the reverse
direction, where $c=\cos\phi\in[0,1]$.
On the normalized group indicators take sums and differences within
the pairs $(1,2)$ and $(3,4)$. The nontrivial blocks are then
\[
 \begin{pmatrix}
 8&8c&\sqrt8\\
 8c&0&\sqrt8\\
 \sqrt8&\sqrt8&1
 \end{pmatrix},
 \qquad
 \begin{pmatrix}
 0&8\mathrm i\sin\phi\\
 -8\mathrm i\sin\phi&8
 \end{pmatrix}.
\]
The second eigenvalue of the first block is below four by interlacing,
and the larger eigenvalue of each block is at least eight.
Thus the second eigenvalue of the full matrix is the smaller of
the two largest roots of
\[
 t^3-9t^2-(8+64c^2)t+64(1-c)^2=0,
 \qquad t^2-8t-64(1-c^2)=0,
\]
taking one largest root per polynomial.
The first largest root increases in $c$ by positivity of its eigenvector
and the second decreases. At $c=.59512842$ both polynomials are
negative at $11.5718305$ and positive at $11.5718307$.
Hence even the best choice of $c$ in this family has second eigenvalue
between those two numbers, just below $11.5733622<L_{17}$.
\paragraph{A limitation of the axial trace for $n=17$.}
A broad extension of the axial trace method in Proposition~\ref{Ttilt21}
would need more than the axial boost and a tangent correction on
the exceptional row. Here is a test frame with four northern
latitudes above $.99$, a fifth equal to $.85$, and all southern
latitudes below $-.37$. Write $s(t)=\sqrt{1-t^2}$ and take
\[
 (h,f,a,b,\rho)=(.85,.967,-.372,-.407,1.04),\qquad
 z=s(f s(h)/4),\qquad w=-s(a)/(2\rho s(b)).
\]
Use the five Bloch vectors
\[
 (-f s(h)/4,0,z),\quad (s(h),0,h),\quad (s(a),0,a),
 \quad(s(b)w,\pm s(b)s(w),b)
\]
with multiplicities $m=(4,1,4,4,4)$, respectively.
Use squared lengths proportional to $(1,f,\ell,\rho\ell,\rho\ell)$
where $\ell=(4z+fh)/(-4a-8\rho b)$, normalized by
$\sum_i m_i r_i^2=17$. These lie in $[.932,1.054]$.
The weighted centroid vanishes by construction, so the associated
$U$ has orthonormal columns. The north group consists of the
first two types, with axis the third coordinate.

Write $\delta_{ij}=\mathbf 1_{i=2}+\mathbf 1_{j=2}$ and put
\[
 E(k,t)=
 \sum_{i,j=1}^5\frac{m_i m_j r_i r_j}{17}
 \left|x_i^*\big((1-ht\delta_{ij})I+
 (k+t\delta_{ij})\sigma_z\big)x_j\right|-L_{17}.
\]
The tilted bound of Proposition~\ref{Ttilt21} applied to this
frame would have right side $L_{17}+E(k,t)$ for some $t$.
Indeed, with $D_*=(I+k\sigma_z)^{1/2}$ and $z_f=(h+k)/(1+kh)$,
\[
 D_*(\sigma_z-z_f I)D_*=
 \frac{1-k^2}{1+kh}(\sigma_z-hI).
\]
In fact $E(k,t)>.000013$ for every $|k|\le1$ and every real $t$.
To check this, use convexity as a sum of norms of affine maps.
At $k_0=-.085817$ and $t_-=.0538$, $t_+=.0539$ compute
the two supporting planes $A_\pm+B_\pm(k-k_0)+C_\pm t$.
One has $C_-<0<C_+$. Take their convex combination with
weight $C_+/(C_+-C_-)$ on the first, yielding
$A+B(k-k_0)$ with $A-(1-k_0)|B|>.000013$.

Replacing the matrix inside the modulus by
$I-.08\sigma_z-.0228\sigma_x$ gives an excess below $-.002$.
All these numerical comparisons are checked by \texttt{wall17.py}
using integer intervals on the grid $10^{-45}$, via
\[
 |x_i^*(cI+d\cdot\sigma)x_j|^2
 =c^2p+c\,d\cdot(u_i+u_j)+(1-p)\|d\|^2+
 (d\cdot u_i)(d\cdot u_j),\qquad p=(1+u_i\cdot u_j)/2.
\]
The example limits the axial trace estimate on this larger set
of frames. It does not give a matrix $S$ with $\lambda>L_{17}$.
The full three-parameter trace bound admits an exact minimax
interpretation. For fixed $U$ with orthonormal columns, let
$S$ range over all Hermitian matrices with $|S_{ij}|\le 1$.
For $D=(I+d\cdot\sigma)/2$ the ball $\|d\|\le1$ parametrizes
all density matrices on $\mathbb C^2$. Hence
\[
 \min_{\|d\|\le1}\frac1n\sum_{i,j}r_i r_j
 |x_i^*(I+d\cdot\sigma)x_j|
 =\min_D\max_S\operatorname{tr}(D U^*S U)
 =\max_S\lambda_{\min}(U^*S U).
\]
The first identity optimizes the entry phases independently.
The second is finite-dimensional bilinear minimax on two compact
convex sets. Maximizing over $U$ gives $\max_S\lambda_2(S)$ by
the variational principle, with eigenvalues in decreasing order.
\section{Localization with a tilted test matrix}
Here we give the verification for $n=26$. We work in the original
Bloch coordinates of the cubic-maximizing frame. Write $u=(x,y,z_0)$,
$Y=(y+z_0)/\sqrt2$ and $Z=(y-z_0)/\sqrt2$. Order the four vertices
by their signs $+++,+--,-+-,--+$. By a signed permutation preserving
$xyz_0$, the first two cells can be taken to have seven rows each,
the last two six each. Denote their unions by $H_*,L_*$, respectively.
All expectations in this section use $\nu$, with subscripts for
conditioning. Set $c(u)=1-3\sqrt3 xyz_0$, so $C=\mathbb E c$.

\paragraph{A lower bound including radial errors.}
Let $\tau=L_n/n$, $k\in\{-.024,-.030,-.036\}$ and use the test
matrix $W_k=I+k\sigma_1$ along the first coordinate. Define
$D=1+kx$, $h=1-1/r$, and
\[
 v=\frac{(x+k,\sqrt{1-k^2}\,y,\sqrt{1-k^2}\,z_0)}{D}.
\]
Thus $v$ is the Bloch vector of the spinor obtained by applying
$W_k^{1/2}$ and normalizing. This follows directly in a basis
diagonalizing $\sigma_1$. For two independent draws, using primes
for the second, put
$T_k=\sqrt{DD'(1+v\cdot v')/2}$. This is the modulus of the matrix
element of $W_k$ between the original unit spinors.
Then
\[
 \mathbb E T_k\ge \tau+
 \mathbb E\big[2\tau k x h+\alpha h^2\big],
 \qquad \alpha=\tau(1.9995-|k|).
 \tag{B1}
\]
Indeed, with $D_r=\operatorname{diag}(r_i)$,
$A=U^*D_rU$, $B_r=U^*D_r^2U$,
\[
 \mathbb E T_k\ge\frac1{2n}\operatorname{tr}
 (U^*D_r S D_r U W_k)
 \ge\frac{\lambda}{2n}\operatorname{tr}((2A^2-B_r)W_k).
\]
The first inequality follows term by term. The second uses
$S\succeq\lambda(2UU^*-I)$, which follows from $SU=\lambda U$
and $\|S\|_F^2\le n^2<3\lambda^2$.
Dropping $2(A-I)^2$ gives half-trace at least
$1+\mathbb E [(2(r-1)-(r-1)^2)(1+kx)]>0$.
Now use $2(r-1)-(r-1)^2=2h+(2r-r^2)h^2$,
$2\mathbb E h=\mathbb E h^2$, and $(r-1)^2<.0005$.

\paragraph{A quartic upper bound.}
For $s=v\cdot v'$, $f=(1+3s)/4$, put
\[
 A_0+A_1s-A_2s^2+A_3s^3-A_4s^4
 =\tfrac58+\tfrac38s+\tfrac{6\sqrt3-9}{16}(1-s^2)
 -f^2(1-f)(.05521+.063(1-f)).
\]
All $A_j$ are positive, and this polynomial majorizes
$\sqrt{(1+s)/2}$ by the same one-variable inequality used for alignment.
Use the symmetric tensor coordinates
$V_m(v)=(\sqrt{m!/(i!j!l!)}v_1^iv_2^jv_3^l)_{i+j+l=m}$
in increasing order of $i$, then $j$. Use column vectors
\[
 P=\sqrt D\, (\sqrt{A_2}V_2,\sqrt{A_4}V_4),\qquad
 N=\sqrt D\, (\sqrt{A_0},\sqrt{A_1}v,\sqrt{A_3}V_3).
\]
Writing bars for expectations gives
$\mathbb E T_k\le\|\bar N\|^2-\|\bar P\|^2$.
Let $a(u)=(1,u,(u_i(u_j^2-u_l^2))_{i=1}^3)$ in cyclic order,
so $\bar a=e_0$ by centering and stationarity.
Each tilt uses matrices $L\in\mathbb R^{21\times14}$,
$H_0\in\mathbb R^{7\times14}$ from the certificate.
Put $J=I-L^\top L\succ0$, $R=I-LL^\top\succ0$,
$w=N-L^\top P$, $m=H_0^\top e_0$, $e=w-H_0^\top a$.
Direct multiplication gives
\[
 \|\bar P\|^2-\|\bar N\|^2=
 \|\bar P-L\bar N\|_{R^{-1}}^2-\|\bar w\|_{J^{-1}}^2,
 \qquad \|u\|_M^2=u^\top M u .
\]
Bound the first square from below by its tangent with arbitrary
vector $b$. For the second square use $\bar w=m+\bar e$,
$C\le C_*$ and Cauchy--Schwarz with weight $c(u)+B$, $B=.0002$.
Thus (B1) gives
\[
 0\ge \mathbb E [F(u)+2\tau k x h+\alpha h^2],
\quad
\begin{aligned}
 F={}&\tau+2b^\top(P-LN)-b^\top R b+
 \|m\|_{J^{-1}}^2-2m^\top J^{-1}w\\
 &-\frac{C_*+B}{c+B}\|e\|_{J^{-1}}^2.
\end{aligned} \tag{B2}
\]

\paragraph{The certificate.}
Use either four classes, one per cell, or five by separating one
marked row from its cell. Denote class counts by $n_i$.
For a moment test suppose $\mathbb E f_0\ge0$ and for a marked test
put $f_0=0$. Each row of the certificate supplies
$\rho\in\mathbb R$, $b\in\mathbb R^{21}$, $\ell\in\mathbb R^6$,
$\gamma,\mu\ge0$, and one scalar $\beta_i<\alpha$ per class.
It verifies $\sum n_i\beta_i>n\rho$ and on each class
\[
 F+\rho+\ell\cdot(a_1,\ldots,a_6)+\gamma(c-C_*)-\mu f_0
 -\beta_i-\frac{(\tau k x+\beta_i)^2}{\alpha-\beta_i}>0 .
 \tag{B3}
\]
Adding $2\tau k x h+\alpha h^2$ and completing the square shows
that the first five terms with the radial correction exceed
$\beta_i(1-h)^2=\beta_i/r^2$. Their mean is at most $\rho$ by (B2),
whereas $\mathbb E(\beta_i/r^2)=\sum n_i\beta_i/n>\rho$.

Let $d_H,d_L$ be the least dot products with assigned vertices.
At each stage the following marked tests exclude
$d_H\le d_H^{\rm new}$ or $d_L\le d_L^{\rm new}$ using the input
bounds. Then $f_0=c-C^{\rm new}$ uses the new dot products
and the input bound on $C$.
\[
\begin{array}{c|ccc|ccc}
 k&C_*&d_H&d_L&d_H^{\rm new}&d_L^{\rm new}&C^{\rm new}\\\hline
 -.024&.058&1/3&1/3&.800&.890&\text{--}\\
 -.030&.058&.800&.890&\text{--}&\text{--}&.041\\
 -.030&.041&.800&.890&.880&.930&.031\\
 -.036&.031&.880&.930&.915&.955&.026
\end{array}
\]
In the last stage the two marked tests use the input dot products,
as in the preceding stage. For a marked row in $H_*$ one can take
cell zero and $y\ge z_0$, by negating both $y,z_0$ and by exchanging
them as needed. In $L_*$ take cell two. These symmetries preserve all
input bounds, counts and identities.

Use the final bounds with $k=-.036$ for three marked tests excluding
$x\le.280$, $x\ge.780$ in $H_*$, and $x\ge-.380$ in $L_*$.
In $L_*$ also
$-x\le.955/\sqrt3+\sqrt{(2/3)(1-.955^2)}<.794$.
Six further moment tests give
\[
\begin{aligned}
 |\mathbb E_{H_*}Y|&<.024\mathbb E_{H_*}x,&
 |\mathbb E_{H_*}Z|&<.022\mathbb E_{H_*}x,\\
 \mathbb E_{H_*}(x-.543)^2&<.005,&
 \mathbb E_{L_*}(x+.626)^2&<.005,\\
 \mathbb E_{H_*} Z^2&<.012,&
 \mathbb E_{L_*} Y^2&<.0045 .
\end{aligned}
\]
Here $f_0$ is the expression on the left minus the expression on the
right, inside the conditional expectation and multiplied by its class
indicator. For the first two tests use the positive sign and symmetry.

\paragraph{Arithmetic.}
The pair \texttt{boost26.cpp}, \texttt{boost26.rows} verifies these
eighteen tests. Its first six input lines give $L,H_0$ by rows
for each tilt in order. All witness entries are the binary64
numbers read. Cholesky factorization verifies $J\succ0$ and triangular
solves evaluate its inverse quadratic forms. The program uses
interval arithmetic with each elementary operation enlarged by
$2^{-47}|x|+2^{-975}$, where $x$ is the rounded endpoint.
For each cell, write $Q=1+s^2+t^2$ and multiply the entries of the vector below by the respective signs of its vertex.
\[
 Q u=\left(\frac{2-Q}{\sqrt3}+2t\sqrt{2/3},
 \frac{2-Q}{\sqrt3}-\frac{2t}{\sqrt6}+\sqrt2 s,
 \frac{2-Q}{\sqrt3}-\frac{2t}{\sqrt6}-\sqrt2 s\right).
\]
This covers the whole cell on $[-.71,.71]^2$ because its assigned
dot product is at least $1/3$. The checker multiplies (B3)
by $Q^{19}D^8(c+B)>0$. For terms linear in $\sqrt D$ it substitutes
$\sum_{i=0}^5\binom{1/2}i(kx)^i+[-1,1]k^6/20$, valid by Taylor's
formula for $|kx|\le.036$. All other factors have cleared denominators.
After collecting bivariate coefficients, alternating bisections
discard boxes violating a cell or marked constraint and otherwise
verify positivity by interval Horner evaluation.

\paragraph{The axis of the actual mean.}
In coordinates $(x,Y,Z)$ let $n_*$ be the unit direction of
$\mathbb E_{H_*}u$, proportional to $(1,p,q)$, where
$|p|<.024$, $|q|<.022$. Thus $\|n_*-(1,0,0)\|<.033$.
For $z=n_*\cdot u$ we get
\[
 .246<z<.802\quad(H_*),\qquad
 -.816<z<-.345\quad(L_*).
\]
For the upper bounds on $|z|$ use $|x|+.033\sqrt{1-x^2}$.
In each class, with $z_c=.543,-.626$, respectively,
$\mathbb E_i(z-z_c)^2<(\sqrt{.005}+.033)^2<.0108$.
Write $S=\sqrt{1-z^2}$. Its pointwise lower bounds are $.595,.578$
respectively, so that
\[
 \mathbb E_i S\ge 1-\frac{(|z_c|+\sqrt{.005}+.033)^2}{1+S_{\min}}
 >.737,\ .662
\]
respectively. Use as transverse coordinates in the plane orthogonal
to $n_*$ the unit components $W_H=(Z-qx)/\sqrt{1+q^2}$ and
$W_L=(Y-px)/\sqrt{1+p^2}$ in the respective classes.
They have conditional mean zero by centering. Their root mean squares
are at most $\sqrt{.012}+.022\sqrt{.005}$ and
$\sqrt{.0045}+.024\sqrt{.005}$, by the triangle inequality
for standard deviations. With azimuth $\theta$ and expectation
$\mathbb E_{i,S}$ reweighted by $S$, it follows that
\[
 1-|\mathbb E_{i,S}\exp(2\mathrm i\theta)|^2
 \le 4\frac{\mathbb E_i W_i^2}{S_{\min}\mathbb E_i S}
 <.114,\ .050
\]
respectively, by measuring azimuth from the line perpendicular to
the transverse coordinate in the horizontal plane.
\section{Localization for twenty-two rows}
Use the conventions of the 26-row localization, including coordinates
$(x,y,z_0)$ and $(x,Y,Z)$, $n_*$ pointing toward the heavy pair, and
$z=n_*\cdot u$.
Here $n=22$, $r_i^2\in[.953,1.037]$ and $C<.084$. We give the
details of the extension of (B1)--(B3), including two ways in which a
marked row is used.

\paragraph{Vector tilts and a marked residual.}
The test matrix now has the form $I+\boldsymbol{k}\cdot\sigma$,
$k=\|\boldsymbol{k}\|<.055$. Replace $kx$ by
$\boldsymbol{k}\cdot u$ throughout, $\alpha$ by
$\tau(1.9993-k)$ since $(r-1)^2<.0007$, and use
\[
 v=\frac{g u+(1+\boldsymbol{k}\cdot u/(1+g))\boldsymbol{k}}
 {1+\boldsymbol{k}\cdot u},\qquad g=\sqrt{1-k^2}.
\]
This is the same change of variables after rotation. For each marked
test, let $I_F$ indicate the marked index, so
$\mathbb E(I_F/r^2)=1/n$. For any vector $s\in\mathbb R^{14}$,
\[
 \bar w=\left(m+\frac{s}{n}\right)
   +\mathbb E\left(e-\frac{I_F s}{r^2}\right).
\]
Thus one can replace $m$ in (B2) by $m+s/n$, using in place of the
last term of $F$ the expression
\[
 -\frac{C_*+B-.953\,a_*/22}{c+B-a_*I_F}
   \left\|e-I_F s/r^2\right\|_{J^{-1}}^2.
\]
Here $a_*\ge0$, and we check positivity of the denominator
on the marked domain. This follows by the same weighted Cauchy--Schwarz
inequality. By convexity in $1/r^2$ one need only check (B3)
for the two endpoint substitutions in this expression.
Ordinary tests have $a_*=0$ and $s=0$.

\paragraph{Organization of the tests.}
The 53 calls in \texttt{boost22.cpp} with \texttt{boost22.rows}
verify (B3). Each new basis specifies $1000\boldsymbol{k}$ in the
original coordinates and consumes two input lines $L,H_0$.
A call gives, after the basis, $1000 C_*$ and the two lower bounds on
$d_H,d_L$ in thousandths, with zero denoting $1/3$.
These are followed by the test and threshold, a signed cutoff on $y$,
$1000a_*$, the counts before marking, and an optional qualifier.
A positive cutoff $j$ specifies $y\ge j/1000$ at the marked row,
a negative cutoff $y\le |j|/1000$, and zero imposes no condition.
When $a_*>0$ the next input line is $s$, followed in all cases by the
usual witness line. Arithmetic is as above. The degree-five Taylor
error is still bounded by $k^6/20$ for $k<.055$.
The tests are independent implications and may be used in any
order consistent with their hypotheses.

The cell counts lie between four and seven. The pair bound already
excludes $(7,7,4,4)$. The first three tests take $f_0=c$, whose
expectation is nonnegative, and directly exclude
$(7,5,5,5),(6,6,6,4),(7,6,5,4)$. Signed permutations preserving the
cubic realize every permutation of the vertices. We therefore have
$(6,6,5,5)$. The tests named \texttt{dh}, \texttt{dl} mark a row
whose assigned dot is at most the specified threshold, in the heavy
or light class respectively. Use the same marked symmetries as for
26 rows. A test \texttt{C} takes $f_0=c-C^{\rm new}$.
The following sequence lists the resulting strict conclusions.
\[
\begin{array}{c|ccc}
 \text{calls (numbered from one)}&d_H>&d_L>&C<\\\hline
 4\text{--}8 &.720&.860&.077\\
 9\text{--}12&.780&.900&.069\\
 13\text{--}15&.820&.900&.061\\
 16\text{--}19&.855&.925&.055\\
 20\text{--}22&.870&.925&.050\\
 23,24,35,25,26&.880&.935&.048
\end{array}
\]
Each split on $y$ covers both sides of its cutoff. In the last row
call 24 has qualifier \texttt{split} and takes $f_0=c-.040$,
so applies when $C\ge.040$. Call 35 supplies the complementary case.

\paragraph{Means and latitudes.}
As before write $n_*=(1,p,q)/\sqrt{1+p^2+q^2}$ in $(x,Y,Z)$.
Calls 27--34, 36--38 give
\[
\begin{aligned}
 |p|&<.027,& |q|&<.031,&\mathbb E_{H_*}x&<.560,\\
 x&<.725\ (H_*),&x&<-.440\ (L_*),&
 \mathbb E_{L_*}Y^2&<.0057,\\
 \mathbb E_{L_*}(x+.626)^2&<.0061,&
 \mathbb E_{H_*}(x-.543)^2&<.0085,&
 \mathbb E_{H_*} Z^2&<.0272 .
\end{aligned}
\]
For $p,q$ use the same moment tests as before.
The two pointwise tests mark the offending row.
Test \texttt{NS} uses $1_{H_*}(x-.560)$.
The remaining ordinary moment tests again subtract the asserted bound
inside the conditional expectation. The last two tests
\texttt{mh2}, \texttt{ml2} in this group give
\[
 \mathbb E_i(x+.027Y+.031Z-z_c)^2<.0097,
 \qquad z_c=.538,-.627\quad(i=H_*,L_*).
\]
Sign changes of $Y,Z$ are symmetries and convexity gives the same
result for $x+pY+qZ$. Normalization changes this coordinate by less
than $.00085$, so $\mathbb E_i(z-z_c)^2<.010$.
The axis displacement is less than $.042$.
On $L_*$ the assigned dot gives $-x<.830$.
Using $|z|\le |x|+.042\sqrt{1-x^2}$ for these upper endpoints
gives $z<.76$ on $H_*$ and $z>-.86$ on $L_*$.

For the two inner endpoints put $b=\mathbb E 1_{H_*}x$.
The preceding bounds give
$b\ge 12(.953)(.543-\sqrt{.0085})/22>.234>4.9\nu_F$.
Calls 39 and 41 exclude $x_F\le.294$ for a heavy marked row.
If $z_F\le.29$ then $x_F<.335$ and
$x_F+pY_F+qZ_F\le.291$. For a light marked row with
$z_F\ge-.41$ we have $x_F>-.455$ and
$x_F+pY_F+qZ_F\ge-.411$.
In the heavy case choose the usual representative with $y_F\ge z_{0,F}$
in cell zero, and in the light case choose cell two.
Calls 40, 42 and 43 use
\[
 f_0=1_{H_*}(e_*x-aY-b'Z)+4.9 I_F
 \begin{cases}
 .291-x& (F\in H_*),\\
 .411+x& (F\in L_*),
 \end{cases}
\]
with the following constants.
\[
\begin{array}{c|rrr|rr}
 &a&b'&e_*&Y_F&Z_F\\\hline
 H_*,\ y_F\le.850&.920&.157&.007&[.888,.957]&[0,.314]\\
 H_*,\ y_F\ge.850&.875&.380&.006&[.840,.911]&[.291,.455]\\
 L_*&0&-.855&.012&[-.359,.359]&[.823,.899]
\end{array}
\]
The displayed ranges follow by the circle equation at fixed $x_F$.
For the second row use also $x_F+\sqrt2 Y_F\ge.880\sqrt3$,
and for the last $-x_F+\sqrt2 Z_F\ge.935\sqrt3$.
The bounds show that $ap+b'q$ differs by at most $e_*$ from
$pY_F+qZ_F$ in the first two cases or its negative in the last.
Consequently $\mathbb E f_0\ge0$ in the putative bad case,
using $b>4.9\nu_F$ and the negative sign of each marked summand.
This gives
\[
 .29<z<.76\quad(H_*),\qquad -.86<z<-.41\quad(L_*).
\]

\paragraph{Angular tests.}
Take $S=\sqrt{1-z^2}$ and $V_i=1-|\mathbb E_{i,S} e^{2\mathrm i\theta}|^2$.
Since $\mathbb E_{H_*}z<.561$, the square bounds above imply
\[
 \mathbb E_{H_*} S\ge 1-\frac{2(.538)(.561)-.538^2+.010}{1+.649}>.803,
 \qquad
 \mathbb E_{L_*} S\ge 1-\frac{(.627+.1)^2}{1+.510}>.649 .
\]
On $L_*$ use $W_L$ as in the 26-row argument. Thus
$V_L\le4(\sqrt{.0057}+.027\sqrt{.0061})^2/(.510\cdot.649)<.085$.
For $H_*$ set $G=1+.95(x+.042)^2$. The remaining tests verify
\[
 \mathbb E_{H_*}\big[G Z^2\pm.062(.716-xG)Z\big]<.026.
\]
The tests \texttt{Vp}, \texttt{Vm} use the indicated expressions
minus $.026$ on $H_*$ and zero on $L_*$, clearing one more factor
of $Q$ for degree four. For $d_H\ge.925$, call 44 verifies the
positive sign and symmetry gives the other sign. For
$.880<d_H\le.900$, mark a heavy row attaining $d_H$ and use calls
46--49 with both signs on each side of $y_F=.800$. For
$.900<d_H\le.925$, call 45 first gives $C<.045$, then calls
50--53 apply. Taking both signs is essential when the marked
representative is fixed.

Since $1/S=1+z^2/(S(1+S))\le G$ on $H_*$, $xG<1.432$ there,
and $\mathbb E_{H_*} Z=q\mathbb E_{H_*}x$, we obtain
\[
 \mathbb E_{H_*}(W_H^2/S)
 \le\mathbb E_{H_*} G(Z-qx)^2
 \le\mathbb E_{H_*}\big[G Z^2+2q(.716-xG)Z\big]<.026.
\]
Interpolation between the two sign tests justifies the last
inequality. Hence $V_H<4(.026)/.803<.13$.
\section{A stronger inner latitude bound for twenty-two rows}
We retain all conclusions of the preceding 22-row localization, and
now prove
\[
                    z>.352\qquad \text{on }H_* .
\]
The key extra charge comes from the entire opposite heavy cell.
It can be separated into a term on the marked row and a term on
each of the other rows.

\paragraph{A separable bound on the excess.}
Let $\Psi(s)$ be the quartic majorant from the tilted test minus
$\sqrt{(1+s)/2}$. On $[-1,1]$,
\[
 \Psi(s)\ge0,\qquad \Psi(s)\ge a_0+b_0s,
 \qquad a_0=-.015651,\quad b_0=-.029713 .
\]
For the second estimate \texttt{tag22poly.py} uses
$s=2t^2-1$, rounds $(6\sqrt3-9)/4$ down to $.348076$ in the term
multiplying $t^2(1-t^2)$, and checks the resulting degree-eight
polynomial by rational Bernstein subdivision on $[0,1]$.

Mark a heavy row in cell zero with original Bloch vector $F$.
Let $J$ be cell one, with six rows, and write $u$ for any row
in $J$. Here $k=\|\boldsymbol{k}\|<.045$. Put
\[
 A=\frac{a_0+b_0}{1.045},\qquad
 B_0=\frac{-b_0(1-k^2)}{1.045},\qquad
 P(u,F)=A D_u D_F+B_0(1-u\cdot F).
\]
The excess over the true kernel for this pair is at least $P(u,F)$.
Indeed
$D_uD_F(1-v_u\cdot v_F)=(1-k^2)(1-u\cdot F)$.
When the affine minorant is positive replace the denominator
$\sqrt{D_uD_F}$ by $1.045$. Otherwise use nonnegativity.
For fixed vectors $u_*,F_*$ set $M=(B_0+|A|k^2)/2$, $r_*=.6$.
Then $P(u,F)\ge P_0(u)+P_1(F)$, where
\[
\begin{aligned}
 P_0(u)&=P(u,F_*)-M r_*\|u-u_*\|^2,\\
 P_1(F)&=(F-F_*)\cdot(A D_{u_*}\boldsymbol{k}-B_0u_*)
       -\frac M{r_*}\|F-F_*\|^2 .
\end{aligned}
\]
This is the bilinear expansion with the mixed term bounded by
$2M\|u-u_*\|\|F-F_*\|$.

Set $q_0=.953/22$. Count both orders of each of these pairs,
replacing $\nu_F$ by $q_0$ before minorizing the nonnegative excess.
We may consequently add to the pointwise left side of (B3)
\[
 \begin{cases}
  2q_0 P_0(u),&u\text{ in }J,\\
  (12/22)\,g_*P_1(F),&\text{at the marked row},\\
  0,&\text{elsewhere},
 \end{cases}
 \quad
 g_*\in\left[\frac{.953^2}{1.037},1.037\right],
\]
provided we check both endpoints at the marked row.
Indeed the required value is
$g_*=(22\nu(J)/6)(q_0/\nu_F)$, which lies in this interval.
The extra term has mean at most the excess discarded in (B2).

\paragraph{Using the mean axis.}
If $z_F\le.352$ then $.294<x_F<.394$ and
$x_F+pY_F+qZ_F\le.353$. Use the same symmetry as before
to take $Z_F\ge0$. Since $Y_F\ge(.880\sqrt3-x_F)/\sqrt2$,
\[
 Z_F^2\le 1-x_F^2-(.880\sqrt3-x_F)^2/2<.49^2
\]
by monotonicity of the right side on the indicated interval.
Let $b=\mathbb E 1_{H_*}x$. The preceding bounds give
$4.9\nu_F<b<7.4\nu_F$, using $\mathbb E_{H_*}x<.560$
for the upper bound. Use the test function
\[
 f_0=1_{H_*}(e_*x-aY-b'Z)
      +I_F\max\{4.9(.353-x),7.4(.353-x)\}.
\]
On each of the seven intervals for $Z_F$ choose constants with
$.027|Y_F-a|+.031|Z_F-b'|\le e_*$.
Then $\mathbb E f_0\ge b(.353-x_F-pY_F-qZ_F)\ge0$.

The checker \texttt{tag22.cpp}, with \texttt{tag22.rows},
uses the same witnesses and arithmetic conventions as for
\texttt{boost22.cpp}. The seven intervals have endpoints
$0,.10,.20,.30,.36,.40,.435,.49$. The last six integer
parameters of each \texttt{fine} test are
$1000$ times the two endpoints, $353$, $1000e_*$,
$10000a$, $10000b'$, respectively. The elementary bound
on $e_*$ is checked in \texttt{tag22poly.py} by squaring
endpoints for $Y_F=\sqrt{1-x_F^2-Z_F^2}$.
For the pair charge take
$u_*=(7,-\sqrt{60},-\sqrt{60})/13$ in the original coordinates,
and $F_*=(.357,\sqrt{1-.357^2-(b')^2},b')$ in
$(x,Y,Z)$ coordinates. The marked tests split at $x_F=.353$
and check both endpoints of $g_*$ as well as both radial
endpoints in the shifted residual. Thus every possible marked
row violates the assumption $z_F\le.352$.
\section{A restricted list for eighteen rows}
We first localize the cells for $n=18$. The possible counts in
the cubic-maximizing frame reduce to $(5,5,4,4)$.
In addition, in the original coordinates, the two light cells
are contained in $x<-.20$.
Section~\ref{Thor} will sharpen these bounds.

Use the vector-tilt test for 22 rows, now with
$r^2\in[.942,1.046]$, $C<.134$, and
$\alpha=\tau(1.999-k)$ in (B1), since $(r-1)^2<.001$.
There is no shifted residual in this test. The files
\texttt{pre18.cpp} and \texttt{pre18.rows} contain six checks.
The cell counts lie between three and six, and
$(6,6,3,3)$ is excluded by the pair bound. The first two checks
exclude $(6,4,4,4)$ and $(6,5,4,3)$ by taking $f_0=c$ in (B3).
Suppose the counts were $(5,5,5,3)$. If a member of one of the
first three cells has assigned dot at most $.66$, a permutation of
those three cells puts it in cell zero. The next two checks exclude
this marked row, with no additional coordinate ordering.
Call three uses $f_0=c-.119$ for $C\ge.119$ and call four applies
for $C\le.119$. The fifth check uses the resulting dot bound on
cells zero and one and $f_0=c$ to exclude these counts entirely.
The sixth then marks a row with $x\ge-.20$ in cell two of
$(5,5,4,4)$, without loss of generality among the two light cells,
and excludes it.

We also have $d>.700$ in both four-row cells, with $d$
the dot product with the assigned vertex. This follows by the
uncharged test of Section~\ref{Tred17}, using the 18-row values of
$\tau_*=L_{18}/18$ and $C_{\max}=.134$. The witness
\texttt{light18.dat} in \texttt{cap17} has
$\beta=.003$, $(a,b)=(.05521,.063)$ and separates one row
of cell two with $d\le.700$. The label of this cell is arbitrary
among the two light cells.
\section{A sharp bound for an odd number of rows}\label{Tsec:latodd}

This section proves a conditional result. The hypothesis specifies
the separation of one group of rows from the others, counted with
multiplicity. No repetitions or preassigned groups within its
complement are assumed.

\begin{proposition}\label{Toddlatitude}
Write $n=P+3Q$ with $P$ and $Q$ as in the table, and let $L$
be the largest root of
\[
 (L-P)^2(L-2Q)=3PQ(L-P-Q).
\]
Suppose $U$ has two orthonormal columns, $SU=\lambda U$,
$S=S^*$ and $|S_{ij}|\le1$. Write
$U^*e_i=\sqrt{2/n}\,r_i x_i$ with $r_i>0$ and
$x_i x_i^*=(I+u_i\cdot\sigma)/2$ in Bloch coordinates.
Choose $P$ rows, called north, with nonzero
$\sum_{\rm north}r_i^2u_i$. Write $n_*$ for the unit vector in
the direction of this sum, $v_i=n_*\cdot u_i$, and call the
other $3Q$ rows south. Suppose the indicated bounds hold.
\[
\begin{array}{c|cc|c|cc}
 n&P&Q&r_i^2&v_{\rm south}&v_{\rm north}\\\hline
 15&3&4&[.958,1.040]&[-.953,.087]&[.857,1]\\
 17&5&4&[.932,1.054]&[-1,.275]&[.985,1]\\
 21&6&5&[.950,1.039]&[-1,.239]&[.924,1]\\
 25&7&6&[.960,1.031]&[-1,.210]&[.894,1]
\end{array}
\]
For $n=25$ one north row may have $v_i$ as low as $.777$.
Then $\lambda\le L$. If equality holds, the directions have
multiplicities $P,Q,Q,Q$ and, in the coordinates specified below,
form a pole and a regular triangle on a circle of latitude.
\end{proposition}

\paragraph{Change of coordinates.}
Set $m_0=3Q$, $v=L-P$, and $D=\sqrt{4v^2-3P^2}$. Define
\begin{align*}
 \zeta&=-P/D,& d&=1-\zeta^2,& t&=\sqrt{(1+\zeta)/2},&
 s&=\tfrac12\sqrt{1+3\zeta^2}=v/D,\\
 m&=(1+2s)/3,& r&=Pt/v,& p&=m_0t/v,&
 \kappa&=(pr+\zeta)/(1+pr).
\end{align*}
Then $m+rt=L/m_0$, $t+r=Lp/m_0$ and $r=-t\zeta/s$.
Indeed $m+rt=1/3+P/(2v)+D/(6v)$ and
\[
 \big(2v(L-Q)-3PQ\big)^2-Q^2D^2
    =4L\big(v^2(L-2Q)-3PQ(L-P-Q)\big)=0 .
\]
Both square roots are positive, as can be checked from
$\lfloor2n/3\rfloor<L<\lfloor2n/3\rfloor+2$.

Apply $D_*=(I+\kappa n_*\cdot\sigma)^{1/2}$ to each column lift
$r_\ell x_\ell$. Write $q_\ell$ for the new length and
$(\mathbf p_\ell,z_\ell)$ for the new unit Bloch vector, in coordinates
along $n_*^\perp$ and $n_*$. In an eigenbasis of $n_*\cdot\sigma$,
the two lift coordinates are scaled by $\sqrt{1\pm\kappa}$. Thus,
with $v_\ell=n_*\cdot u_\ell$,
\[
 z_\ell=\frac{v_\ell+\kappa}{1+\kappa v_\ell},\qquad
 q_\ell^2=r_\ell^2(1+\kappa v_\ell)
     =r_\ell^2\frac{1-\kappa^2}{1-\kappa z_\ell},\qquad
 q_\ell^2\mathbf p_\ell=r_\ell^2\sqrt{1-\kappa^2}\,(u_\ell-v_\ell n_*).
\]
It follows that $\sum q_\ell^2=n$, $\sum q_\ell^2 z_\ell=n\kappa$,
and $\sum q_\ell^2\mathbf p_\ell=0$ separately in each class, by the
choice of pole. For the new overlaps $T_{\ell k}$, the trace of
$(UD_*)^*S(UD_*)=\lambda(UD_*)^*(UD_*)$ gives
\begin{equation}\label{Tlat:trace}
 \lambda\sum_\ell q_\ell^2\le\sum_{\ell,k}q_\ell q_k T_{\ell k}.
\end{equation}

In order of increasing $n$ the transformed intervals and the
radial deviation bounds used below are
\[
\begin{array}{c|ccc|c}
 n&z_{\rm south}&z_{\rm north}&\max |x|&\text{table}\\\hline
15&[-.95,.123]&[.866,1]&.043&\texttt{M15}\\
17&[-1,.16]&[.98,1]&.10&\texttt{V17}\\
21&[-1,.16]&[.91,1]&.07&\texttt{V21}\\
25&[-1,.15]&[.88,1]&.052&\texttt{R25}
\end{array}
\]
For $n=25$, a single north row of transformed latitude in
$[.75,.88]$ is handled by table \texttt{TR5}.
Here $b$ is the southern mean of $q_\ell$.
With classes $i=0,1$ for south and north, respectively, set
$c=(1,p)$ and write $q_\ell=b c_i(1+x)$.
The latitude bounds follow from monotonicity in $v_\ell$.
For the last column of numerical bounds, use the displayed
formula for $q_\ell^2$ to enclose the two classes of lengths, say
by $[l_i,h_i]$ for each class. Then
\[
 \frac{n-P h_1^2}{m_0}-\frac{(h_0-l_0)^2}{4}
 \le b^2\le\frac{n-P l_1^2}{m_0}
\]
by the variance bound on a bounded interval.
For the extra north row, take $z_{\rm north}\in[.75,1]$
when bounding all the northern lengths. The routine
\texttt{radial} verifies these substitutions.

\paragraph{An integral with a sign.}
Give each row of class $i$ mass $c_i/m_0$ in a measure $\omega$.
The class masses are $1,r$. Use variables $(i,z,x,\mathbf p)$ for
the first row and $(j,u,y,\mathbf p')$ for the second. A prime on
a one-row function means evaluation at the second row. Put
\[
 Z=(\zeta,1),\quad E=(-r,1),\quad
 A=c_i\big[z-Z_i+(2+x)x(z-\kappa)\big],\qquad
 K=\begin{pmatrix}m&t\\t&1\end{pmatrix}.
\]
We will use
\[
 \int E_i\,d\omega=\int(1-i)x\,d\omega=\int A\,d\omega=0,\qquad
 \int_{\text{class }i}(1+x)^2\mathbf p\,d\omega=0 .
\]
For $A$ this follows by writing the bracket as
$(1+x)^2(z-\kappa)-(Z_i-\kappa)$ and using
$\zeta-\kappa+rp(1-\kappa)=0$. Also
$\int K_{ij}\,d\omega'=Lc_i/m_0$. Hence
\begin{align*}
 \frac{\sum_{\ell,k}q_\ell q_k T_{\ell k}-L\sum_\ell q_\ell^2}{(m_0b)^2}
 &=\iint F\,d\omega\,d\omega',\\
 F&=(1+x)(1+y)(T-K_{ij})+ijxy\\
 &\hspace{8mm}-\tfrac L{2m_0}\big[c_i x^2(1-j)+c_j y^2(1-i)\big].
\end{align*}
Indeed, only the north--north term survives in the integral of
$K_{ij}xy$, and $\int(1-i)\,d\omega=1$.

Write $w=\mathbf p\cdot\mathbf p'=2T^2-1-zu$,
$\Pi=(1-z^2)(1-u^2)$ and $\mathcal G=\Pi-w^2\ge0$.
The certificate polynomial is
\begin{align}
 \mathcal R={}&(U+\theta_{90+i}x^2)E_j+(U'+\theta_{90+j}y^2)E_i
           +AV'+A'V+H(1-j)y+H'(1-i)x \notag\\
 &+w\big[B_{ij}(1+y)^2+B'_{ji}(1+x)^2-DD'\big]
                       -CC'(2w^2-\Pi)-F . \label{Tlat:poly}
\end{align}
Here $U,V,H,B_{ij},C,D$ are scalar polynomials of the first row,
with the indicated class dependence. All added terms integrate to
zero by the displayed moment equations except for two negative
squares. The first gives $-\|\int D\mathbf p\,d\omega\|^2$.
For the second use
$\Phi(\mathbf p)=(p_1^2-p_2^2,2p_1p_2)$, so that
$2w^2-\Pi=\Phi(\mathbf p)\cdot\Phi(\mathbf p')$.
It follows that $\mathcal R\ge0$ pointwise implies
$\iint F\,d\omega\,d\omega'\le0$. In view of \eqref{Tlat:trace} and
$\lambda\ge L$ (which we may now assume), this forces $\lambda=L$ and $\mathcal R=0$ on every
pair, including every diagonal pair.

\paragraph{Polynomial data.}
The following specifies the polynomials in \eqref{Tlat:poly} and
the exact cancellations used by \texttt{latitude.py}. Take the
115 decimals $\theta_0,\ldots,\theta_{114}$ from
the corresponding ordinary table.
Write $[k;f]=\sum_{\ell=0}^{\dim f-1}\theta_{k+\ell}f_\ell$,
indexing vectors from zero. Set $a=z-\zeta$ in the south and $a=1-z$
in the north, and define
\begin{align*}
 f&=(a,a^2,a^3,a^4,x,ax,a^2x,x^2,ax^2),\\
 g&=(a^2,a^3,a^4,a^5,ax,a^2x,a^3x,x^2,ax^2),\qquad
 e=(1,a,a^2,x,ax,x^2).
\end{align*}
Let $\gamma_*=1/(4t)$, $J=d/(4s)$ and
$M=4(s+3J/2-1)/9$. A dot denotes one half of the derivative
with respect to $\zeta$, treating $d,s,J,M$ as functions of $\zeta$.
Define
\[
 P_0=\frac{J-M}{2d},\quad
 P_1=\frac{\dot J-\dot M+2\zeta P_0}{d},\quad
 C_*=\frac{\sqrt{M/2}}d,\quad
 C_{**}=\left(\frac{\dot M}{M}+\frac{2\zeta}d\right)C_* .
\]
With the class as subscript, use
\begin{align*}
 U_0&=\gamma_* a+[0;g],\qquad U_1=[9;f]-\theta_{13}x,\\
 V_i&=[18+9i;f],\qquad H_i=[36+9i;f],\\
 B_{00}&=P_0+P_1a+[54;g],\qquad B_{11}=1/8+[81;f],\\
 B_{01}&=\gamma_*/2+[63;f],\qquad B_{10}=\gamma_*/2+[72;f],\\
 C_0&=C_*(1+x)+C_{**}a+.014a^2-.026a^3+.11ax+[92;(a^2,a^3,ax,x^2)],\\
 C_1&=.26+.055a+.25x+[96;e],\\
 D_0&=.322a+.225a^2+[102;(a,a^2,a^3,x,ax,a^2x,x^2)],\qquad
 D_1=[109;e].
\end{align*}

\paragraph{The four contacts.}
For an ordinary table take $i\le j$ by symmetry.
We verify strict positivity except at the following contacts,
where $x=y=0$. In each local test $W$ denotes a nonnegative
polynomial subtracted from $\mathcal R$. A displacement from
the center is denoted by $\Delta$.
\[
\begin{array}{c|cc|ccc|c}
 &i&j&z&u&T&W\\\hline
 0&0&0&\zeta&\zeta&s&0\\
 1&0&0&\zeta&\zeta&1&
 \mathcal G\big[\beta+2\Delta T+B(\Delta z+\Delta u)+C(x+y)\big]\\
 2&0&1&\zeta&1&t&\mathcal G(\alpha+\ell\cdot\Delta)\\
 3&1&1&1&1&1&\varepsilon(2T-z-u)
\end{array}
\]
At contact 1 set $\beta=\mathcal R_T/\mathcal G_T$,
where $\mathcal G_T=-8d$.
Take $B,C$ to cancel the coefficients of
$\Delta z\Delta T,x\Delta T$, respectively, in $\mathcal R-W$.
This simply divides those coefficients in
$\mathcal R-\beta\mathcal G$ by $\mathcal G_T$.
At contact 2 set $\alpha=\mathcal R_u/\mathcal G_u$,
where $\mathcal G_u=-2d$. Choose the five coefficients of $\ell$
so the quadratic terms in $\mathcal R-W$ involving $\Delta u$
reduce to $.03(\Delta u)^2$, again by division by $\mathcal G_u$.
For both cases the verifier checks positive multipliers throughout
the displacement box of radius $.00025$.
At contact 3 take $\varepsilon=.003$ or $.0005$ as recorded
by the checker. We have $2T\ge z+u$ since $2T$ is the norm of
the sum of the two unit Bloch vectors.

We now show exactly that $\mathcal R-W$ has zero constant term
and no linear term other than those in the one-sided variables $z,u,T$ of contact 3.
For two south rows use the azimuthal cosine
$\xi=w/\sqrt{\Pi}$ as coordinate in place of $T$ near each contact.
When $z=u=\zeta$ and $x=y=0$, $\mathcal R$ is the difference
\[
 I(\xi)-T,\qquad
 I(\xi)=m+(J-M)\xi-M(\xi^2-1/2),\qquad
 T=\sqrt{(1+\zeta^2+d\xi)/2}.
\]
Indeed $2dP_0=J-M$ and $2d^2C_*^2=M$.
The quadratic agrees with $T$ at $\xi=-1/2,1$ and has derivative
$J$ at $-1/2$. The $x$ and $y$ derivatives of $\mathcal R$ at this
specialization also equal $I(\xi)-T$, by the $1+x$ term in $C_0$
and the squared factors multiplying $B_{00}$.

For the latitude derivatives, hold $\xi$ fixed. On varying $z=u$
together, the constant term of the interpolant has half derivative
$-r\gamma_*=\zeta/(4s)=\dot m$ from $U E_j+U'E_i$. Its linear and
second harmonic coefficients have half derivatives
$\dot J-\dot M$ and $-\dot M$ by the definitions of $P_1,C_{**}$.
Indeed $\dot d=-\zeta$, so these derivatives are
$dP_1-2\zeta P_0$ and $-2d^2 C_* C_{**}+4\zeta d C_*^2$.
Thus each individual latitude derivative of the difference vanishes
at both contacts by symmetry and interpolation. At contact 0 the
full gradient vanishes. At contact 1, $\mathcal G=\Pi(1-\xi^2)$
has only a $\xi$ derivative in these coordinates, so the remaining
derivative cancels exactly with that of $\beta\mathcal G$.

At contact 2, holding $u=1$ gives $\Pi=0$, $w=2T^2-1-z$.
The linear terms of $\mathcal R$ are
$\gamma_*\Delta z+\gamma_*(4t\Delta T-\Delta z)-\Delta T=0$,
and $\mathcal G$ has order at least two in these variables.
The coefficient of $\Delta u$ cancels by the choice of $\alpha$.
At contact 3, fixing $z=u=T=1$ leaves no constant or linear terms
in $x,y$. In both cases this uses the removal of $\theta_{13}x$
from $U_1$.

\paragraph{Local positivity.}
The routine \texttt{checklocal} uses fixed-point interval arithmetic
in units of $10^{-45}$. After the algebraic cancellations, factor
out one one-sided displacement from any monomial containing one.
The other factors are bounded by interval arithmetic. Together
with the corresponding linear coefficients this gives strictly
negative intervals, which multiply nonpositive displacements.
From the remaining terms retain two displacements and bound
all further factors by $[-.00025,.00025]$. Split mixed coefficients
equally across a symmetric matrix. For contact 2 at $n=25$, center each off-diagonal
interval and subtract its radius from both corresponding diagonal
entries, using $2|xy|\le x^2+y^2$. In all tests, each pivot may be replaced by its lower endpoint before
taking an interval Schur complement, since this decreases the form.
The checker verifies strictly positive pivots throughout. Thus $\mathcal R-W$ is strictly positive in
the feasible local box off the center. The consistency checks for
tiny residuals at the centers do not replace the algebraic proof
of the zero constant and linear terms.

\paragraph{One distinguished row for $n=25$.}
For \texttt{TR5} distinguish the single north row in $[.75,.88]$
as class 2, and write $\iota(i)=\min(i,1)$ for its original
class designation. The masses are $(1,r-p/m_0,p/m_0)$.
The trace formula, $F$, and $A$ are unchanged, using $\iota$
for the two original classes. In place of $E$ we have two
zero-mean vectors
\[
 E^0=(-r+p/m_0,1,0),\qquad E^1=(-p/m_0,0,1).
\]
Use \eqref{Tlat:poly}, replacing $(U+\theta_{90+i}x^2)E_j$ by
$U_i^0 E^0_j+U_i^1 E^1_j$, and likewise in the transposed term.
The second class index of $B$ is always $\iota(j)$ or $\iota(i)$,
so the original two horizontal moment conditions still suffice.
All other occurrences of a class in $F$ or $1-i,1-j$ refer to
its original designation. The sign of the integral follows exactly
as before.

Here are the 182 coefficients in the order used by \texttt{tagged}.
Write $a=z-\zeta,1-z,z-.815$ in the three classes, respectively,
and put
\begin{align*}
 f_0&=(1,a,a^2,a^3,a^4,x,ax,a^2x,x^2,ax^2),\\
 f_1&=f_2=(1,a,a^2,a^3,x,ax,x^2),\\
 g_1&=g_2=(1,a,a^2,x,xa,x^2),\qquad g_0=(g_1,a^3).
\end{align*}
For $j=0,\ldots,5$ the polynomials
$U_i^0,U_i^1,V_i,H_i,B_{i0},B_{i1}$ in this order are
$[24j+o_i;f_i]$, where $o=(0,10,17)$.
With $w_i^*$ the entries of $(0,7,13)$, take
\[
 C_i=\widetilde C_i+[144+w_i^*;g_i],\quad
 D_i=\widetilde D_i+[163+w_i^*;g_i],
\]
where the base terms are
\begin{align*}
 \widetilde C_0&=C_*(1+x)+C_{**}a+.014a^2-.026a^3+.11ax,&
 \widetilde D_0&=.322a+.225a^2,\\
 \widetilde C_1&=(1+x)/(64t^3 C_*),&
 \widetilde C_2&=.25,\qquad \widetilde D_1=\widetilde D_2=0 .
\end{align*}
All these inequalities are strict. The class $2,2$ test is
particularly simple because there is only one such row.
Substitute $u=z$, $y=x$, $T=1$ and certify positivity by
rational interval Bernstein subdivision of bidegree $(10,4)$.
No local contact test is needed for this table.

\paragraph{Verification on the remaining region.}
Run \texttt{bash run.sh} in the certificate directory, using
Python 3.10 or newer with assertions enabled, and C++17.
The code uses the displayed algebraic identities to determine
the local zeros and bisection and outward-rounded integer square
roots for numerical enclosures. On the remaining region the
Python script writes tensor Bernstein coefficients of degrees
$(6,6,4)$ in $z,u,T$ for the angular constraint $\mathcal G$
and for each monomial $x^a y^b$ of $\mathcal R$,
$0\le a,b\le2$. In the ordinary tests, the south--south overlap
interval splits at $.86$, the mixed pair uses $[0,1]$, and
the north--north pair uses $[\min z_{\rm north},1]$. The last
restriction follows from $2T\ge z+u$. Ordinary tests use coordinates
centered on the corresponding contact. For \texttt{TR5} use
$[0,1]$ throughout and uncentered coordinates.

On each box \texttt{deep.cpp} seeks a common $\tau\ge0$ such
that every Bernstein coefficient of $\mathcal R-\tau\mathcal G$
is strictly positive throughout the radial square. Given lower
bounds $l$ on the radial polynomials and upper bounds $g$ on
the corresponding coefficients of $\mathcal G$, it intersects
$l>\tau g$ with $0\le\tau\le200$. This suffices by nonnegativity
of the Bernstein basis and its partition of unity. Failure leads
to subdivision by de Casteljau averaging. In a box inside the
ordinary local neighborhood in the first three variables it
suffices to check four radial strips outside the square of radius
$1/4096$. North--north boxes outside $2T\ge z+u$ may be discarded.

The radial half-width is rounded up to the next multiple of
$2^{-25}$. All subrectangle widths and centers through 26 midpoint
splits are exact in binary64. Expand a radial polynomial about
a subrectangle center, with displacements $X,Y$ and widths $D,E$.
Bound $|X^2Y|$ by $(E/2)X^2$, $|XY^2|$ by $(D/2)Y^2$ and
$X^2Y^2$ by $(DE/4)(X^2+Y^2)$. For the resulting quadratic
$A X^2+BXY+C Y^2$ plus affine terms, use
$2|XY|\le s X^2+Y^2/s$ with $s=1$ and, when applicable,
$s=\sqrt{A/C}$. The resulting one-variable minima are bounded
using endpoints or completion of a square. When positive definite,
the original quadratic also has an unrestricted two-variable
minimum that supplies another lower bound. Radial subdivision
can improve these estimates. The stopping threshold for this
subdivision only affects efficiency.

Assume IEEE 754 binary64 round-to-nearest, correctly rounded
basic operations and square root, no contraction and no fast math.
The program checks that initial coefficients have magnitudes below
14 and conversion errors below $10^{-14}$. At most $84\cdot6$
successive averages contribute to any coefficient, each adding
at most $10^{-15}$ absolute error without amplifying previous
errors. The code allows $1.2\cdot10^{-12}$ on each side for the
radial coefficients, $1.5\cdot10^{-12}$ on the upper side for
angular coefficients and a further $3\cdot10^{-12}$ on the
final radial lower bound. Interval operations pad endpoints by
$2^{-49}(1+|x|)$, including the cost of rounding the padding.
The guards of $10^{-11}$ or larger for box boundaries cover
conversion and midpoint errors.

\paragraph{Equality.}
Thus the ordinary polynomial is nonnegative everywhere feasible
and zero only at the four stated contacts. The distinguished-row
case is strictly positive. Equality in the trace estimate then
forces all $P$ north rows to be the pole, all southern lengths
to be equal, and all southern latitudes to be $\zeta$. Relative
to any one southern azimuth the others differ by $0$ or
$\pm2\pi/3$. Vanishing of the southern horizontal sum forces
the three counts to coincide. Each is $Q$. This proves
Proposition~\ref{Toddlatitude}. \qed
\subsection{A tilted trace for six northern rows}\label{Tsec:tilt21}
For $n=21$ a single exceptional row can be treated with a
different test of the eigenvector equation. Throughout this
subsection $v_i$ is the original, untransformed latitude.

\begin{proposition}\label{Ttilt21}
At $n=21$ the conclusion of Proposition~\ref{Toddlatitude}
holds under its hypotheses with the latitude bounds replaced by
\[
 v_{\rm south}\le .211,\qquad
 v_{\rm north}\ge .8882\text{ on five rows},\qquad
 v_{\rm north}\ge .816\text{ on the sixth}.
\]
\end{proposition}

\begin{proof}
Choose a northern row $f$ minimizing $v_i$ in the north.
If $v_f\ge .924$ the ordinary test already applies.
Otherwise keep the constants $\zeta,t,s,m,r,p,\kappa,L$ of
Proposition~\ref{Toddlatitude}, but use
$D_*=(I+k n_*\cdot\sigma)^{1/2}$ for a new $k$ from the
following table. Write $q_i y_i$ for the transformed column lifts
with $\|y_i\|=1$. Use classes $0,1,2$ for the southern rows, the
five remaining northern rows, and row $f$, respectively.
\[
\begin{array}{c|c|r|ccc}
 &v_f&k&z_0&z_1&z_2\\\hline
 \texttt{TQ}&[.816,.924]&-.059&[-1,.154]&[.875,1]&[.795,.917]
\end{array}
\]
For a row $\ell$ of class $i$, write $q_\ell=b c_{\iota(i)}(1+x)$ with the same normalization as
before, using $\iota(i)=\min(i,1)$.
The radial intervals are
\[
\begin{array}{c|c|c}
 &x_0&x_1, x_2\\\hline
 \texttt{TQ}&[-.054,.054]&[-.012,.064]
\end{array}
\]
These enclosures follow from the earlier variance bound,
using $q_\ell^2=r_\ell^2(1+kv_\ell)$ in each class. The zero-mean
polynomial $A$ becomes
\[
 A=c_{\iota(i)}\big((1+x)^2(z-k)-(Z_{\iota(i)}-\kappa)\big),
\]
since the new axial sum is $nk$.

Let $\eta$ be the last entry of the corresponding 183-entry coefficient file,
$|\eta|<1$, and write $\sigma_z=n_*\cdot\sigma$.
In the real trace test, replace the left lift $q_f y_f$ by
\[
 q_f\left(I+\frac{2\eta}{1+\eta z_f}
 (\sigma_z-z_f I)\right)y_f.
\]
The right lifts stay unchanged, so the eigenvector equation
still applies. The diagonal pairing at row $f$ is unchanged
since $y_f^*\sigma_z y_f=z_f$. Pair off the two ordered
summands involving $f$ and any other row $i$.
Using $S_{fi}=\overline{S_{if}}$, the real part of their sum
is at most
\[
 2 q_i q_f\frac{|y_i^*(I+\eta\sigma_z)y_f|}{1+\eta z_f}.
\]
Thus the trace bound holds with this quotient replacing the
overlap on these mixed pairs. All other overlaps stay unchanged.

Use the distinguished-row polynomial of
Proposition~\ref{Toddlatitude}, with $a$ in class $2$ now measured
from the midpoint of its listed $z_2$ interval. 
For pairs $i<j=2$, let $T$ denote the modulus in the numerator of
the quotient above. In the overlap term of $F$ use $T/(1+\eta u)$.
Expansion in the eigenbasis of $\sigma_z$ gives
\[
 w=\frac{2T^2-(1+\eta^2)(1+zu)-2\eta(z+u)}{1-\eta^2},
 \qquad 0\le T\le1+|\eta|.
\]
Multiply the residual by $1+\eta u>0$ before the pointwise
Bernstein test. This step preserves the sign of each value.
For all other pairs use the ordinary variables, with $T=1$
on class $2,2$.

The scripts \texttt{cert.py} and \texttt{deep.cpp} in
\texttt{north21} check strict positivity as for \texttt{TR5}.
For the radial square, the northern interval is represented by
an increasing affine change of variable from the southern
interval. The strict bound implies $\lambda<L$ when $v_f<.924$,
as claimed.
\end{proof}
\subsection{A distinguished southern row for fifteen rows}\label{Tsec:tilt15}
\begin{proposition}\label{Ttilt15}
At $n=15$ the conclusion of Proposition~\ref{Toddlatitude}
holds with the following replacement of the latitude hypotheses.
Suppose $v_i\ge .90$ on the three northern rows and $v_i\ge-.80$
on the twelve southern rows. If $h,h_2$ are the largest and second
largest southern latitudes, counting multiplicity, assume that
one row of this table holds.
\[
\begin{array}{cc}
 h&h_2\\\hline
 \le .28&\le .20\\
 \le .315&\le .17\\
 \le .35&\le .155
\end{array}
\]
\end{proposition}

\begin{proof}
When $h\le .087$ the ordinary bound applies. Otherwise select a
southern row $f$ with $v_f=h$. Use the tilted trace of
Section~\ref{Tsec:tilt21} with this row. Classes $0,1,2$ are the
remaining eleven southern rows, all three northern rows, and
the single row $f$. Thus $\iota(0)=\iota(2)=0$, $\iota(1)=1$.
Here are the intervals for the transformed latitudes.
\[
\begin{array}{c|c|c|ccc}
 &v_f&k&z_0&z_1&z_2\\\hline
 \texttt{UA}&[.087,.21]&.024&[-.80,.224]&[.904,1]&[.108,.235]\\
 \texttt{UB}&[.21,.28]&.019&[-.80,.219]&[.903,1]&[.227,.300]\\
 \texttt{VA}&[.28,.315]&.018&[-.795,.188]&[.903,1]&[.296,.332]\\
 \texttt{WD}&[.315,.35]&.017&[-.795,.172]&[.903,1]&[.330,.365]
\end{array}
\]
The radial intervals, computed as in the preceding proof, are
\[
\begin{array}{c|cc}
 &x_0,x_2&x_1\\\hline
 \texttt{UA}&[-.036,.036]&[-.049,.006]\\
 \texttt{UB}&[-.034,.034]&[-.051,.003]\\
 \texttt{VA}&[-.032,.032]&[-.051,.0013]\\
 \texttt{WD}&[-.032,.032]&[-.052,.001]
\end{array}
\]
Now the masses are $11/12,r,1/12$. Accordingly use
\[
 E^0=(-r,11/12,0),\qquad E^1=(-1/12,0,11/12).
\]
Keep $b$ equal to the mean length of all twelve southern
rows, so the radial mean condition is still
$\int (1-\iota(i))x\,d\omega=0$. Likewise the horizontal
moment condition combines classes $0$ and $2$.
The class indices in the moment $A$, in $F$ and on the second index
of $B$ use this new $\iota$. The coefficient polynomials,
the tilted overlap and the sign argument apply unchanged.
In particular class $2$ uses its own polynomial basis with
$a$ measured from the midpoint of the listed $z_2$ interval.
Strict positivity of all the tilted tests is certified by
\texttt{cert.py} and \texttt{deep.cpp} in \texttt{south15}.
Hence equality occurs only in the ordinary case.
\end{proof}
\section{A sharp bound for 26 rows}\label{Teven}
Take the two classes $H_*,L_*$ from the localization argument,
indexed by $i=0,1$. Their cardinalities are $2p,2q$ with $p=7$, $q=6$.
Use the axis $n_*$ of the first class mean. Define
\begin{align*}
 h&=(L/p-1)/3,& k&=(L/q-1)/3,& t&=1/\sqrt3,\\
 Z&=(h,-k),& c&=(1,2pt/(L-q(1+k))),&
 r&=qc_1/p,\qquad \kappa=(h-rc_1 k)/(1+rc_1).
\end{align*}
Here $L=L_{26}$, $hk=1/3$ and $r=t/k=h/t$. Use the same
change of coordinates as for the odd case with this $\kappa$.
Write $v=n_*\cdot u$ for an original latitude, $z=(v+\kappa)/(1+\kappa v)$
for the new one, $s(z)=\sqrt{1-z^2}$ and $s_i=s(Z_i)$.
Let $\theta$ denote azimuth. Use $b$ for the mean of the new lengths
$q_\ell$ over class zero, and write $q_\ell=b c_i X$ with $X=1+x$.
For a second row use $j,u,Y=1+y,\theta'$ with $u$ now a scalar.
Put
\[
 a=z-Z_i,\quad a'=u-Z_j,\quad \xi=\cos(\theta-\theta'),\quad
 w=s(z)s(u)\xi,\quad T^2=(1+zu+w)/2 .
\]
The measure $\omega$ gives each row of class $i$ mass $c_i/(2p)$,
so the two class masses are $1,r$. Let $E_i$ denote ordinary
conditional averaging within a class in this section.
For a one-row function $f$ write $f'$ for the second-row value.

\paragraph{Data from localization.}
Our two classes satisfy the bounds below, with
$\alpha_i=X^2s(z)/s_i$ and $M_{i,j}=E_i[\alpha_i e^{\mathrm i j\theta}]/E_i\alpha_i$.
\[
\begin{array}{c|ccccc}
 i& v& |x|&E_i a^2& M_{i,1} & 1-|M_{i,2}|^2 \\ \hline
 0 &[.246,.802]&\le.054&\le.018&0&\le.12\\
 1 &[-.816,-.345]&\le.054&\le.017&0&\le.055
\end{array}                                                       \tag{E1}
\]
Indeed, $\alpha_i$ is proportional within class to
$r_\ell^2\sqrt{1-v^2}$, which proves the angular assertions.
Here and in this paragraph $r_\ell$ is the original row length.
For the radial bounds, let $l_i,h_i$ bound the new lengths using
$q_\ell^2=r_\ell^2(1+\kappa v)$. Then
\[
 \frac{26-12h_1^2}{14}-\frac{(h_0-l_0)^2}{4}\le b^2\le
 \frac{26-12l_1^2}{14}.
\]
For the second moments, put $f(v)=(v+\kappa)/(1+\kappa v)$ and
$v_i^*=.543,-.626$ respectively. Let $\nu_i$ denote conditional
$\nu$ in class $i$ for this calculation. By localization,
\[
 (E_{\nu_i} a^2)^{1/2}\le |f(v_i^*)-Z_i|
  +\frac{(1-\kappa^2)\sqrt{.0108}}
  {(1+\kappa v_i^*)\min(1+\kappa v)}
 <\begin{cases}.111& i=0,\\ .101&i=1.\end{cases}
\]
Multiplication of the squared bounds by $1.030/.961$ suffices.
Also $|a|<.31$ and
\[
 E_i(\alpha_i |a|^m)\le l_m E_j\alpha_j,
 \qquad (l_1,l_2,l_3)=(.19,.029,.010) .                    \tag{E2}
\]
To check this divide $1.030/(.961s_i)$ by
$E_{\nu_j}\sqrt{1-v^2}/(s_j c_j^2)$, multiply by $1/c_i^2$
and then by the conditional $\nu_i$ bound on $E_{\nu_i}|a|^m$
from the preceding display, using $|a|^3\le.31a^2$.
Use the respective lower bounds $.737,.662$ for the two horizontal
means. Here $l_m$ in (E2) is independent of the earlier length bounds.

\paragraph{The two-point inequality.}
Put $e=(-r,1)$ and
\[
 A=c_i[a+(2+x)x(z-\kappa)],\qquad
 K=\begin{pmatrix}(1+h)/2&t\\t&(1+k)/2\end{pmatrix}.
\]
As in the odd case $\int e_i=\int A=\int(1-i)x=0$ with measure
$\omega$, and $\int K_{ij}\,d\omega'=Lc_i/(2p)$.
For each class $\int X^2s(z)e^{\mathrm i\theta}=0$ separately.
In particular, the normalized ordinary trace excess has integrand
\[
 F=XY(T-K_{ij})+ijK_{11}xy
 -\frac L{4p}\big[c_i x^2(1-j)+c_j y^2(1-i)\big].
\]

Here we test the eigenvector equation more flexibly.
Let $B,D$ be scalar functions specified below. Set
\begin{align*}
 C_0&=1+D+D'-Bz-B'u,\qquad C_1=B+B',\\
 \widehat T^2&=C_0^2 T^2+C_0 C_1(z+u)+C_1^2(T^2-w).
\end{align*}
Write $\sigma_z$ for the Pauli matrix along $n_*$ and $\xi_\ell$
for the unit transformed spinors. Multiply the eigenvector equation
for row $\ell$ by the test spinor
$q_\ell[(1+2D)I+2B(\sigma_z-z I)]\xi_\ell$.
Taking real parts and combining the two orders of each pair gives
\[
 \lambda\sum q_\ell^2(1+2D)
 \le\sum_{\ell,m}q_\ell q_m\widehat T_{\ell m}.
\]
Indeed $\widehat T$ is the absolute matrix element of
$C_0 I+C_1\sigma_z$, by expansion in an eigenbasis.
We have $|D|<.4$ throughout (E1) by summing the absolute monomial
bounds below. Thus $\lambda\ge L$ gives $\iint F_*\ge0$ for
\begin{align*}
 F_*={}&F+XY(\widehat T-T)-P_{ij}B-P_{ji}'B'
                        -Q_{ij}D-Q_{ji}'D',\\
 P_{ij}={}&
 \begin{cases}
 (-1)^i(s_i^2-wY^2)/2&i=j,\\
 (Z_i+Z_j)/(2t)-Z_i t&i\ne j,
 \end{cases}\\
 Q_{ij}={}&K_{ij}+\mathbf1_{i=j}\frac{wY^2}{2(1+|Z_i|)}
                +\frac{L}{2p}c_i(1-j)(X^2-1).
\end{align*}
For clarity, prime on a two-row expression interchanges both rows.
Conditional horizontal centering and $r=h/t$ give
$\int P_{ij}\,d\omega'=0$ and $\int Q_{ij}\,d\omega'=Lc_i X^2/(2p)$.
This proves the claimed integral inequality by division by $(2pb)^2$.

\paragraph{The certificate.}
Use the entries $o_0,\ldots,o_{294}$ of \texttt{cert26}, with
$[j;f]$ as in the odd proof and with $a=z-Z_i$ in both classes.
Let
\begin{align*}
 f&=(a,a^2,a^3,a^4,x,ax,a^2x,x^2,ax^2),\\
 g&=(a^2,a^3,a^4,a^5,ax,a^2x,a^3x,x^2,ax^2),\qquad
 m=(a,a^2,a^3,x,ax,x^2),\\
 U&=[9i;g]-a/(4r^{1-i}),\quad V=[9(i+2);f],\quad H=[9(i+4);f].
\end{align*}
Let $J_{ij}=[9(6+2i+j);g]$ if $i=j$, and use $f$ instead
of $g$ otherwise. Add $1/(8t)$ to $J_{ij}$ for $i\ne j$.
For $i=j$, add
\[
 b_i+a(2Z_i b_i-(-1)^i/4)/s_i^2,\qquad b_i=1/(4(1+|Z_i|)).
\]
The five functions $G,W,R,B,D$ in that order are
$[231+13j+6i;m]$ for $j=0,\ldots,4$. Put
$d_0=\sqrt r,d_1=1/\sqrt r$, $\chi=\mathbf1_{i=j}$, and
$\epsilon=(-1)^{i+j}$. The basic correction is
\begin{align*}
 \mathcal B={}&Ue_j+U'e_i+AV'+A'V+H(1-j)y+H'(1-i)x\\
 &+w(J_{ij}Y^2+J_{ji}'X^2-WW')-RR'\\
 &+o_{93}\big[(\chi-\xi^2)(d_i+G)(d_j+G')-\epsilon GG'/2\big].
\end{align*}
Its integral is nonpositive. The only contributions are negative
squares. In the last line use $2\xi^2-1=\cos(2(\theta-\theta'))$,
$2\chi-1=\epsilon$ and $\int(-1)^i d_i=0$.

Two further corrections enter the bound. First set
\[
 D_{ij}^*=
 \begin{cases}
  (a^2-u_i)\big[\beta_{ij}(a')^2(1+2a')^2+
             \gamma_{ij}(a')^2(1-2a')^2\big]&i\le j,\\
  0&i>j,
 \end{cases}
\]
where $u_0=.018,u_1=.017$ and
$(\beta_{00},\beta_{01},\beta_{11},\gamma_{11})=
(o_{95},o_{120},o_{170},o_{171})$, all other entries zero.
By (E1) this integrates to a nonpositive number.

The other correction uses the third harmonic. Put $V_i^*=1-|M_{i,2}|^2$.
A consequence of $M_{i,1}=0$ is
\[
 |M_{i,3}|=
 \left|\frac{E_i\big[\alpha_i e^{-\mathrm i\theta}
   (e^{2\mathrm i\theta}-M_{i,2})^2\big]}{E_i\alpha_i}\right|
 \le V_i^*.
\]
Write $A_0^*=.12,A_1^*=.055$, and
$\alpha\alpha'=X^2Y^2s(z)s(u)/(s_i s_j)$. Define
\[
 P^*_{00}(a)=o_{196}a^2,\qquad
 P^*_{01}(a)=-o_{203}a+o_{204}a^2+o_{206}a^3,\quad
 P^*_{10}=0,\quad P^*_{11}(a)=o_{218}a.
\]
Let $p_{ij,m}$ be the coefficient of $a^m$ here.
Use $b_{00}^*=o_{90}$, $b_{11}^*=o_{91}$ and
$b_{01}^*=b_{10}^*=o_{92}$. Put
\begin{align*}
 T_i^*&=\tfrac12 A_i^*
 (b_{ii}^*+r^{1-2i} b_{01}^*)+
 \sum_{j=0}^1 r^{j-i}\sum_{m=1}^3 l_m |p_{ji,m}|,\\
 \mathcal H&=\alpha\alpha'\big[(\xi^3-\chi\xi)
  (b_{ij}^*+P^*_{ij}(a)+P^*_{ji}(a'))-
               \chi T_i^*(1-\xi^2)\big].
\end{align*}
Then $\iint\mathcal H\le0$. Indeed under the normalized
$\alpha$-weighted averages, the linear cosine integrates to zero in
either variable, and the conditional average of $\xi^3$ in class $j$
has absolute value at most $V_j^*/4$ by the triple-angle identity.
Averaging $1-\xi^2$ over two draws in class $i$ gives $V_i^*/2$.
Thus each ordered monomial and its transpose are paid for by (E2)
and the second term of $T_i^*$, accounting for the class masses $1,r$.
For the constants the double average of $\xi^3$ is bounded above by
$V_i^*V_j^*/4$. Use $(V_i^*)^2\le A_i^*V_i^*$ and, for the mixed terms,
$2uv\le u^2+v^2$ with $u=V_0^* E_0\alpha_0$ and $v=V_1^*E_1\alpha_1$.
This gives exactly the first allowance in $T_i^*$.

\paragraph{Pointwise verification.}
The verified inequality is
\[
 \mathcal R=\mathcal B+D_{ij}^*+(D_{ji}^*)'+\mathcal H-F_*\ge0.
 \tag{E3}
\]
It is strict except if $a=a'=x=y=0$ and $\xi^2=\chi$.
We give the details of the calculation to specify the role of
the computer. Use one coordinate $v$ per latitude, defined here by
\[
 z=\frac{Z_i(1-v^2)+2s_i v}{1+v^2},\qquad
 s(z)=\frac{s_i(1-v^2)-2Z_i v}{1+v^2}.
\]
Thus $v$ is the tangent of half the difference of the latitude
angles. The two intervals $[-.16730,.194]$ and $[-.139,.160]$
cover (E1) after transformation, with strict slack at each endpoint.
Write $\mathcal R=Q-XY\widehat T$ and
$J=(1+v^2)^6(1+(v')^2)^6$. Both $JQ$ and
$J^2X^2Y^2\widehat T^2$ are polynomials in $v,v',\xi,x,y$.
The checker proves
\[
 (JQ)^2-J^2X^2Y^2\widehat T^2>0
\]
except at the stated contacts. This also determines the sign of $Q$
by continuity, since $Q$ is positive at the contacts and removing
finitely many points leaves each box connected.

At a same-class contact write $\xi=\pm(1-w_*)$, $0\le w_*\le1$.
At a mixed contact use $\xi=\pm w_*$. The constant term vanishes
and there are no linear terms except possibly in $w_*$ for equal
classes. To see the cancellations, at equal classes and $\xi=1,-1$
respectively the overlap is $1,|Z_i|$ and its $z$ derivative is
$0,(-1)^i/2$. At the mixed contact the derivatives in $z,\xi$
are $Z_j/(4t), s_i s_j/(4t)$. Substitute these in $U,J_{ij}$
using $r=h/t$. The $x$ derivative cancels by
$T-K_{ij}=2w b_i$ for like classes at contact.
The derivatives with respect to $B,D$ cancel by $P_{ij},Q_{ij}$
at the contact. All higher corrections have zero first derivatives
in these variables. The local test on the cube of radius $2^{-12}$
bounds monomials containing $w_*$ by their contribution to its
linear coefficient for equal classes. For every other monomial of
degree at least two it retains two factors and bounds the remaining
factors by intervals. Positive interval pivots of the resulting
quadratic form and positivity of the one-sided linear coefficient
give strict positivity off the contact.

Away from this cube, split at zero in the first two coordinates and
use Bernstein coefficients of degrees $(24,24,6)$ in $v,v',w_*$.
Each coefficient is a radial polynomial in $x,y$. A term of degree
$m>4$ is bounded below by minus its absolute coefficient times
$.054^{m-4}$ times a dividing monomial from $x^4,x^2y^2,y^4$.
For the remaining quartic, the code uses quadratic lower bounds,
first by absorbing higher terms in the two diagonal entries, then
by interval Taylor expansion about subrectangle centers.
For $A+B x+C y+D x^2+E xy+F y^2$, use the unrestricted
minimum when the matrix is positive definite, or use
$2|xy|\le x^2+y^2$ and separate the two one-dimensional minima.
On $x^2+y^2\ge r_0^2$ we may first add
$\lambda_0(r_0^2-x^2-y^2)$ with $\lambda_0\ge0$.
When all three outer coordinates are in the local cube, only the
four radial strips outside its radial square need testing.
The checker may test a block of Bernstein coefficients at once,
taking a lower polynomial for each of the four radial sign choices
by using the minimum or maximum of each coefficient according to
the sign of its monomial. Otherwise it bisects by de Casteljau
averaging. The Bernstein basis is nonnegative and sums to one.

The Python program uses integer interval endpoints with denominator
$10^{45}$ and bounds errors in exported coefficients by
$10^{-15}(1+|x|)$. The C++ program assumes round-to-nearest binary64
with no fast math or contraction, and correctly rounded basic
arithmetic. Intervals are enlarged by $2^{-49}|x|+10^{-80}$
per endpoint. The chart substitutions use only powers through 24,
with nonzero factors in the basis changes exceeding $10^{-55}$.
After formation of Bernstein coefficients the constant radial
coefficient is always rounded down. The other coefficients have
error allowance equal to the largest initial width among coefficients
of monomials with an odd exponent, plus $5\cdot10^{-13}$ times
the largest initial magnitude and $10^{-16}$. Indeed each subdivision
path uses at most $64\cdot24$ successive binary averages and each
adds at most $2^{-52}$ times that magnitude, up to negligible
underflow. For monomials with both exponents even we may start from
the lower endpoint. A relative guard of $10^{-5}$ on the local
box and the slack in the input bounds cover endpoint rounding.

Integrating (E3) gives equality throughout, including in the
row-dependent trace test. Every diagonal pair is a contact.
Within each class there are just two opposite azimuths with equal
counts by horizontal centering. The mixed contact forces perpendicular
horizontal diameters. This proves the two-latitude assertion.
\subsection{Applying the angular inequality to twenty-two rows}
\label{Ttwentytwo}
In dimension $20$ take $p=6$, $q=5$, $L=15$ and $\kappa=-1/19$.
The preceding proof of the angular inequality applies with the
following changes. Here $z=(19v-1)/(19-v)$ is the transformed latitude. The
stronger inner bound $v>.352$ gives $z>.305$ throughout $H_*$.
The other bounds are also consequences of localization.
\[
\begin{array}{c|ccccc}
 i&v&|x|&E_i a^2&M_{i,1}&1-|M_{i,2}|^2\\\hline
 0 &[.29,.76]&\le.061&\le.013&0&\le.13\\
 1 &[-.86,-.41]&\le.061&\le.012&0&\le.085
\end{array}
\]
Use the formula for the bounds on $b^2$ with $26,12,14$
replaced by $22,10,12$. For the latitude moment substitute
$.538,-.627$ for the centers, $.010$ for $.0108$ and
$1.037/.953$ for $1.030/.961$. The resulting bounds before
squaring and changing measure are $.1074,.1033$.
Only $i=0,j=1$ is needed in (E2), where we use $l_1=.17$
and $l_2=.019$, with horizontal mean at least $.649$.
The file \texttt{bridge.py} checks these arithmetic steps.
Replace $(u_0,u_1)$ by $(.013,.012)$ and
$(A_0^*,A_1^*)$ by $(.13,.085)$. Use $.061$ for the radius
in the radial truncation. Use the table \texttt{cert22} with the same indexing as
\texttt{cert26}. Only $\beta_{00},\gamma_{11}$ occur in $D^*$,
and the only nonzero polynomial $P^*_{ij}$ is
$P^*_{01}(a)=-o_{203}a+o_{204}a^2$.
The chart intervals are $[-.107245,.15371]$ and
$[-.16839,.13073]$. For the mixed test the local cube has
radius $2^{-15}$. The procedure gives the same rigidity conclusion.
\section{A transverse perturbation and the cost of a displaced row}
\label{Thor}
We now treat the two remaining sizes, $n=17,18$. We use the cell
counts already proved. A heavy cell contains five rows and a light
cell contains four. Rows at the same location are always counted
separately. If a row moves away from the heavy vertex toward a
light vertex, a test axis fixed at the heavy vertex can lose too
much. Our test matrix will depend on which light vertex the row
approaches. This is the horizontal perturbation.

Here is the projected moment inequality used in the rest of the proof.
Bars now denote uniform averages over the $n$ rows. Use the original
$r_i,u_i$, and write $c(u)=1-3\sqrt3 u_1u_2u_3$. We have
$\overline{r^2c}=C$ and
\[
 J=(1,u,(u_i(u_j^2-u_k^2))_{\rm cyclic}),\qquad
 \overline{r^2 J}=(1,0,\ldots,0).
\]
Fix $C_-\le C\le C_+$, let $\tau_*=L_n/n$ and choose a vector
$k$ of norm less than $.16$. Use $W=I+k\cdot\sigma$ on the two
columns and put
\[
 D=1+k\cdot u,\qquad
 v=\frac{\gamma u+(1+(k\cdot u)/(1+\gamma))k}{D},
 \qquad \gamma=\sqrt{1-\|k\|^2}.
\]
The argument for (B1), rotating the tilt direction and using
$(r-1)^2<.0013$, gives
\begin{align}
 \tau_*+\overline{\mathcal R}
 &\le \mathbb E_{i,j}\,r_i^2 r_j^2\sqrt{D_iD_j}
                 \sqrt{(1+v_i\cdot v_j)/2},\label{Thtrace}\\
 \mathcal R&=\tau_*\left[(1.9987-\|k\|)(r-1)^2
                  +2(k\cdot u)r(r-1)\right].\nonumber
\end{align}
The indices in this expectation are independent and uniform.
In particular there is no normalization by the size of any cell.

\paragraph{A polynomial and its two sets of moments.}
Take three distinct numbers $t\in(0,1)$ specified by the verification
files. Interpolate $f(s)=\sqrt{(1+s)/2}$ once at $1$ and to first
order at the three points $2t^2-1$. The interpolant $p_6$ of degree
at most six majorizes $f$. Indeed $f^{(7)}>0$ and the product in
the interpolation remainder has sign $s-1$. Continuity covers $-1$.
Write $a_j$ for its coefficients in the Legendre basis normalized by
$P_j(1)=1$. Use real spherical harmonics normalized so that
$Y_j(v)Y_j(w)^\top=P_j(v\cdot w)$.
Define the row vectors
\[
 P=r^2\sqrt D\,(\sqrt{-a_j}Y_j(v))_{a_j<0},
 \qquad
 N=r^2\sqrt D\,(\sqrt{a_j}Y_j(v))_{a_j>0}.
\]
The upper bound on the right of \eqref{Thtrace} is
$\|\bar N\|^2-\|\bar P\|^2$.
For reproducibility the code takes the zonal term, followed by
$\sqrt2$ times real and imaginary parts of the orders $m>0$.
Starting with $Y_{00}=1$ it uses
\[
 Y_{mm}=\sqrt{\frac{2m-1}{2m}}(v_1+\mathrm i v_2)Y_{m-1,m-1},
 \qquad
 Y_{jm}=\frac{(2j-1)v_3Y_{j-1,m}-\sqrt{(j-1)^2-m^2}\,Y_{j-2,m}}
                 {\sqrt{j^2-m^2}}
\]
for $j>m$, omitting the zero term.

\paragraph{Using the counts.}
A group $g$ is a cell, a marked row removed from a cell,
or the remainder of that cell. Write $m_g$ for the group size.
Choose a matrix $A$ with $I-A^\top A$ positive definite and set
$T=(I-A^\top A)^{-1}$. Choose a matrix $H$, one row vector $Z_g$
per group and a row vector $p$. Set
\[
 q=pA+H_{0,\cdot}+\sum_g\frac{m_g}n Z_g,\qquad
 E=N-PA-r^2JH-Z_g.
\]
The row indexed by zero corresponds to the constant in $J$.
Since $\bar E=\bar N-q-(\bar P-p)A$, completing the square gives
\[
 \|\bar P\|^2-\|\bar N\|^2\ge
 2\bar Pp^\top-2\bar N q^\top-\|p\|^2+\|q\|^2-\bar E T\bar E^\top.
\]
In fact the last term bounds the minimum of
$\|X\|^2-\|XA+\bar E\|^2$ over $X$.
The group constants $Z_g$ are important here. They allow the
residual to be small in four different neighborhoods and at a
displaced point, while their average is known exactly.

Use a positive weight $b=\beta+r^2 c$ with $\beta>0$, replacing it
by $\beta+w$ on each marked group with a specified lower bound
$c_g$ for $c$. Marking for this purpose is optional.
For $\ell=.932$ or $.942$ in the two cases, we have
\[
 \bar b\le B=\beta+C_++\sum_{\rm marked}\frac{m_g}{n}(w-\ell c_g),
 \qquad
 \bar E T\bar E^\top\le B\,\overline{ET E^\top/b}.
\]
The second inequality is Cauchy--Schwarz. In the chart at a vertex,
$d$ denotes the assigned dot and $\phi$ the azimuth toward the
reference neighbor, with positive tangent given by the cross product
of the vertex with the direction toward that neighbor. We have
\[
 c=1-(5d^3-3d)/2-(1-d^2)^{3/2}\cos(3\phi)/\sqrt2.
\]
Replace $\cos(3\phi)$ by the maximum of zero and the largest value
of $4x^3-3x$ on the specified interval of $x=\cos\phi$.
The resulting function is concave for $d\ge .33$ by differentiation.
Take $c_g$ to be the maximum of zero and the smaller endpoint value.

\paragraph{The sufficient test.}
Write $J_*=(J,c-C_+,C_--c)$ and let $a$ be a column with the last
two entries nonnegative. The following pointwise inequalities in
each group and one scalar inequality exclude a configuration.
\begin{align}
 2Pp^\top-2Nq^\top+\mathcal R+r^2J_*a-a_0
               -B\,ETE^\top/b&\ge l_g,\label{Thlocal}\\
 \tau_*-\|p\|^2+\|q\|^2+\sum_g m_g l_g/n&>0.\label{Thgoal}
\end{align}
Indeed the left side of \eqref{Thgoal} is at most
$\tau_*+\overline{\mathcal R}+\|\bar P\|^2-\|\bar N\|^2\le0$.
We can replace the last component of $J_*$ by any function whose
$r^2$-weighted mean is nonpositive under the hypothesis being
excluded. This will give estimates for the orientations within
the two classes.

\paragraph{Polynomial verification.}
The files in \texttt{polar} specify $n$, group count, mode $1$,
$k,C_+,C_-,\beta,w$, the seven Legendre coefficients, $A,H,p,a$
and, per group, vertex, count, mark flag, two endpoints for $d$,
two for $\cos\phi$, $l_g$ and $Z_g$. The scale is $10^{12}$.
A positive mark flag also activates the azimuth bounds. Flags
$1,2,3$ allow positive, negative or either sign for $\sin\phi$,
respectively, including zero. The Python checks recompute the
Legendre interpolation by rational elimination. The compiled
check encloses each coefficient within $2\cdot10^{-12}$ of
the specified center, verifies positive Cholesky pivots, and
computes $q$ from its defining expression.

To see how the pointwise check works, write
$u=U/d_0$ in stereographic coordinates $(x,y)$ centered at a
cell vertex, with $d_0=1+x^2+y^2$ and $U$ having components
$1-x^2-y^2,2x,2y$ in the chart frame. Put $G=d_0+k\cdot U$.
The harmonic numerators are obtained by multiplying $Y_j(v)$
by $G^6$. Thus the common denominator of $P,N$ is
$G^5\sqrt{Gd_0}$. Multiply the difference in \eqref{Thlocal}
by the positive quantity $b d_0^6 G^{11}$.
The sole nonpolynomial factor in the cross terms can be written
as $d_0^8 (1+k\cdot u)^{11/2}$.
Expand the power through order eight. After factoring out $d_0^8$,
the absolute error is at most
\[
 \left|\binom{11/2}{9}\right|\frac{\|k\|^9}{1-\|k\|},
\]
by the ratio of successive terms. This gives interval polynomials
of total degree at most 34 in the two chart variables and degree
at most four in $r$. The check uses tensor Bernstein coefficients
on signed quadrants, discarding boxes disjoint from the stated
cell and angular range. It bisects the chart variables alternately.

For clarity, at each Bernstein index the resulting lower bound is
a quartic on each side of $r=1$. With $t=|r-1|\le u_0$, replace
the cubic and quartic by their negative parts bounded below using
$t^3\le u_0t^2$ and $t^4\le u_0^2 t^2$. The quadratic is checked
by endpoints and its vertex when interior. A second test bounds
the quartic by interval Horner evaluation on 16 subintervals.
The endpoints $u_0$ in \texttt{check.cpp} enclose the full
square-root ranges. Interval coefficients use binary extended
precision with at least 64 significand bits, round to nearest,
and outward padding $2^{-57}(|x|+10^{-80})$ per operation.
The lower coefficients used in subdivision are rounded downward
with padding $10^{-15}(|x|+10^{-70})$ in conversion and after
each binary64 average. The quadratic and Horner comparisons
reserve respectively $10^{-13}$ and $10^{-12}$ times the absolute
term bounds in the code. These cover fewer than 50 elementary
operations per comparison, with the quadratic coefficient first
decreased by its own error bound. Use correctly rounded square
roots and compile without contraction or fast math.

\subsection{Distinguishing two displaced rows for seventeen points}
In the fitted tetrahedron label the cell of size five by zero
and the three of size four by $1,2,3$. Call these heavy and light,
respectively. Write $a\le b$ for the two smallest assigned dot products in
the heavy cell and $e$ for the smallest assigned dot product in the
light cells. Rows are counted with multiplicity.
The following tests give
\[
  a>.55,\qquad e>.54,\qquad e>\min(.92,a),\qquad b>.85.
\]
For these tests $C\le .179$. We use the $r^2$ form of the
projected estimate. All interpolants have the endpoint $x=1$ and
three double contacts at $x=2t^2-1$. The triples of $t$ in the
three tests, in order, are
$(.490,.609,.875)$, $(.483,.624,.893)$, $(.460,.620,.870)$.
The last extension \texttt{plus.dat} to the second test uses the first triple.
The seventh derivative of $\sqrt{(1+x)/2}$ is positive on
$(-1,1]$, hence Hermite interpolation gives a majorant,
also at $-1$ by continuity.
The script \texttt{cover.py} computes the coefficients
in the Legendre basis by rational elimination and checks all
domains. The checker reads the same rounded coefficients
with the indicated error interval.

For a point in cell $j$, write $d$ for its assigned dot product and
$x=\cos\phi$ for the azimuth cosine, measured toward
vertex one if $j=0$, vertex zero otherwise.
Permuting the three light vertices allows a distinguished
heavy row to have $0\le\phi\le\pi/3$.
For a distinguished light row in cell one,
we can arrange $0\le\phi\le\pi$ by interchanging cells two and three.
These relabelings preserve the maximizing cubic, since they
are realized by signed coordinate permutations preserving $xyz$.
At $d<1$ the nearest-cell condition gives
\[
  \max\{x,-x/2+\sqrt{3(1-x^2)}/2\}
       \le \sqrt{2}d/\sqrt{1-d^2}.
\]
Thus for $a\le.55$ we need only test $1/2\le x\le .9316$.
For $e\le.54$ test $[-1,-.813]\cup[-.098,.910]$.
Indeed the second term in the maximum is concave in $x$
and exceeds $.909$ on the intervening gap by checking its endpoints.
These are the six witnesses of \texttt{basic.dat}.

If $e\le\min(.92,a)$, mark a light row attaining $e$. All other
assigned dots are at least $e$. The 48 witnesses of
\texttt{light.dat} and 12 of \texttt{plus.dat} cover all boxes in $(e,x,C)$,
thereby excluding this possibility.

Finally suppose $b\le .85$. Mark two heavy rows attaining $a,b$
in this order. All three unmarked heavy rows have dot at least $b$
and all light rows have dot at least $a$. Normalize the first azimuth
to $[0,\pi/3]$, keeping both signs for the second azimuth.
The 72 witnesses of \texttt{pair.dat} cover the ordered domain in
$(a,b,x_1,x_2,C)$ for each sign.
One simplification is that $b\le .72$ implies $C>.09$.
Indeed, each marked row contributes at least
\[
 \frac{.932}{17}\left(1-\frac{5d^3-3d}{2}
              -\frac{(1-d^2)^{3/2}}{\sqrt2}\right)
\]
to $C$. On $[.55,.72]$ the parenthesis is concave, so
the assertion follows from its two endpoint values.

\paragraph{Testing the light minimum against a displaced heavy row.}
For $q=.85,.92$, respectively, we use the implications
\[
  b>.85 \ \Longrightarrow\ e>.85,\qquad
  b>.92\text{ and }e>.85\ \Longrightarrow\ e>.92.
\]
They follow from two applications of the same projected estimate.
For a contradiction assume $e\le q$. Since $e>\min(.92,a)$,
we have $.55<a<e$. Mark rows realizing $a$ and $e$ in cells
zero and one, respectively. All four remaining heavy rows have
assigned dot at least $q$, while the remaining light rows,
of counts $3,4,4$, have dot at least $e$. Interchange the last
two cells if necessary to make the light azimuth nonnegative.
The heavy azimuth can still have either sign.

The files \texttt{lm85.dat} and \texttt{lm92.dat} use the triple
$(.460,.620,.870)$ and the $r^2$ form of the estimate.
For each sign of the heavy azimuth, \texttt{lightcover.py}
checks all boxes in
\[
  .55\le a\le e,\qquad w\le e\le q,\qquad
  -1\le x_H,x_L\le1,\qquad 0\le C\le .179,
\]
where $w=.55,.85$, respectively, and $x_H,x_L$ are the two
azimuth cosines. When $e\le .72$, the same two-row cost
bound as before allows $C\ge .09$ in this check.
The mark codes $1,2,3$ mean nonnegative, nonpositive, and
unrestricted azimuth in $[-\pi,\pi]$. Each code retains the
given cosine interval and the marked cost estimate.
For the ordered pair $(a,e)$, the script takes both sets of
interval endpoints as cuts in both variables. Thus each square
meeting the diagonal is covered in full, including both edges.
Apply the first implication now, giving $e>.85$. The two applications are separated by the test in
\texttt{last.dat} giving $b>.92$ once $e>.85$.

\paragraph{A further test after improving the light bound.}
Once $e>.85$ is known, the same two-row test gives $b>.92$.
Indeed, it suffices to cover $.85\le b\le .92$ with
$.55\le a\le b$. Every unmarked heavy row has dot at least
$b$ and every light row has dot at least $\max(.85,\min(.92,a))$.
With the same degree-six interpolant and both signs for the
second azimuth, the 83 witnesses in \texttt{last.dat} cover this
domain, as checked by \texttt{last.py}. Applying the second
implication now gives $e>.92$.

\paragraph{The last displaced heavy row.}
The preceding tests for seventeen rows in \texttt{pairs17} give $b>.92$ and $e>.92$.
Assume that $a\le .975$ and mark a heavy row attaining $a$. Its
azimuth can be taken in $[0,\pi/3]$. Each of the remaining four
heavy rows has assigned dot at least $\max(a,.92)$, and the
light rows have assigned dot at least $.92$.
The 68 lines of \texttt{polar/17.dat} cover the remaining domain
\[
 .55\le a\le .975,\qquad .5\le\cos\phi\le1,\qquad 0\le C\le.179 .
\]
For example, the line for $.55\le a\le.63$, $.99\le\cos\phi\le1$,
$C\le.09$ takes
\[
 k=(-.064425749076,-.001490576585,-.001490576585).
\]
At the spherical midpoint between the first two tetrahedral vertices the
Bloch vector is $(1,0,0)$. The tilt is nearly parallel to that
vector, so it has a large horizontal component relative to the first
vertex. Each of the other sixteen rows may vary within its cell. Each group bound is applied separately to every row.
The integrated margins \eqref{Thgoal} are all greater than
$2.8\cdot10^{-7}$. Thus $a>.975$.

\subsection{The last displacement for eighteen rows}
Here $d_H,d_L$ denote the smallest assigned dots among rows in
the heavy and light cells, respectively. We already know
$d_L>.70$. Suppose $d_H\le.95$. We may take a minimizing row in
cell zero, with $\phi\in[0,\pi]$ by permuting the two light vertices.
All remaining heavy rows have assigned dot at least $d_H$.
For $d_H\ge.85$ the first line of \texttt{polar/extra18.dat} gives
$C<.09$ by excluding $.09\le C\le.134$.
We can now use the 119 lines in \texttt{polar/18.dat}. They exclude
the entire remaining region
\[
 1/3\le d_H\le .95,\qquad -1\le\cos\phi\le 1,
\]
using $C\le .134$ or the improved bound just obtained.
For example, for $.562\le d_H\le .600$ and
$-.425\le\cos\phi\le-.305$, one test uses
$k=(-.024519514899,-.000901777789,.023643393794)$.
All integrated margins exceed $4.3\cdot10^{-8}$.

Both single-row coverings are checked in \texttt{polar/audit.py}.
The intervals in the files give closed rectangles. The script
partitions the cosine range at their endpoints and uses only
witnesses valid on the entire resulting interval. It partitions the
dot range likewise and checks coverage in $C$. It can discard an
angular box disjoint from the nearest cell. To compute the minimum
of $\max(x,-x/2+\sqrt{3(1-x^2)}/2)$, it suffices to test the
endpoints and $1/2$ when present, by concavity on each piece.
These tests include all ties in the cell assignment.

We have proved $d_H>.95$. The next three lines of
\texttt{extra18.dat} therefore give $C<.05$, by excluding
$[.05,.073],[.073,.10],[.10,.134]$.
The final line excludes a row in cell two with assigned dot in
$[.70,.94]$ and arbitrary azimuth, by separating its group
from the other three rows there. This row keeps the ordinary
weight $b=\beta+r^2c$. The two light cells are interchangeable.
Thus $d_L>.94$.

\subsection{Five northern rows}\label{Tsec:tilt17}
The same tilted trace gives a sharp result for $n=17$ whenever
\[
 .967\le v_{\rm north}\le1,\qquad -.77\le v_{\rm south}\le.191,
 \qquad .932\le r_i^2\le1.054.
\]
Here and below the axis $n_*$ is the direction of the
$\nu$-centroid of the five northern rows and $v_i=n_*\cdot u_i$
uses the original Bloch vectors. The conclusion and equality
conditions are those of Proposition~\ref{Toddlatitude}.

Indeed, if all northern latitudes are at least $.985$, the
ordinary test applies. Otherwise take $f$ minimizing $v_i$ in
the north and use the argument of Proposition~\ref{Ttilt21}
with $P=5$, $Q=4$, $m_0=12$. Classes $0,1,2$ have sizes
$12,4,1$ and masses $1,r-p/12,p/12$, respectively.
The substitutions for the tilted test are
\[
\begin{array}{c|c|r|ccc}
 &v_f& k& z_0&z_1&z_2\\\hline
 \texttt{P97}&[.967,.985]&-.105&[-.83,.088]&[.959,1]&[.959,.983]
\end{array}
\]
and $x_0\in[-.076,.076]$, $x_1,x_2\in[-.027,.064]$.
These inclusions and strict positivity on the resulting boxes
are verified by \texttt{cert.py} and \texttt{deep.cpp} in
\texttt{north17}, using the 183 entries of \texttt{P97}.
Thus equality can occur only in the ordinary test.

\paragraph{The heavy centroid for seventeen rows.}
Suppose all five rows in cell zero have $v_0\cdot u_i\ge .975$
and each row of every other cell has $v_j\cdot u_i\ge .90$
in its own cell. Use $C_{\max}=.179$ and write
$B=(3v_1+v_0)/\sqrt8$. The two projected moment tests in
\texttt{tilt17} prove
\[
 \left\langle\mathbf1_{\text{cell zero}}
   (.028v_0\pm B)\cdot u\right\rangle>0.
\]
Use the unmarked test with $\beta=.003$, Hermite nodes
$t=.46,.61,.88$ and the usual endpoint $t=1$. Replace the last
auxiliary function $C_{\min}-c$ by the function inside the
brackets, whose mean is nonpositive under the hypothesis to be
excluded. The corresponding multiplier is nonnegative.
The $C_{\min}$ input slot now indicates the choice of sign,
zero for minus and one for plus. The rational interpolation and
group data are checked by \texttt{audit.py}, which calls
\texttt{check28.cpp} for the pointwise and integrated inequalities.

Let $n_*$ be the direction of the $\nu$-centroid of cell zero,
which has positive projection on $v_0$. Relabeling cells one to
three gives six equally spaced transverse directions, hence
the angle $\theta$ from $v_0$ to $n_*$ satisfies
$\tan\theta<.028/\cos(\pi/6)<.03234$. In particular the five
northern latitudes are at least
\[
 \frac{.975-.03234\sqrt{1-.975^2}}{\sqrt{1+.03234^2}}>.967 .
\]
For each southern row,
$|v_0\cdot u+.90/3|\le\sqrt{8(1-.90^2)/9}$ by the spherical
triangle inequality. Since $\|n_*-v_0\|<.03234$, the southern
latitudes lie in $[-.77,.191]$. Thus the sharp test of
Section~\ref{Tsec:tilt17} applies.

\section{Four spinor charts for eighteen rows}
Set $L=(18+\sqrt{964})/4$, $h=(L/5-1)/3$, $k=(L/4-1)/3$,
$c=10/(\sqrt3(L-4(1+k)))$, $\kappa=(5h-4c^2k)/(5+4c^2)$.
In the cell order $H_+,H_-,L_+,L_-$, indexed from zero, use
\[
 Z_i=(h,h,-k,-k)_i,\quad c_i=(1,1,c,c)_i,\quad
 w_i=(1,-1,\mathrm i,-\mathrm i)_i.
\]
Write $s_i=\sqrt{1-Z_i^2}$ and $X_i=(Z_i-\kappa)/(1-\kappa Z_i)$.
The original model vertices $v_i$ in coordinates $(x,Y,Z)$ have
latitude $X_i$ and horizontal complex coordinate
$\sqrt{1-X_i^2}w_i$. Here $Y=(y+z)/\sqrt2,\ Z=(y-z)/\sqrt2$.
This change of coordinates reverses orientation. We can conjugate
the spinors and $S$ together to implement a reflection, so that the
displayed coordinates may be used as an oriented frame.
Assume the counts $(5,5,4,4)$, $d_H\ge .95,d_L\ge .94,C\le .05$.

\paragraph{Orientation.}
Write $A=\mathbb E_\nu 1_H u,\ D=\mathbb E_\nu(1_{H_+}-1_{H_-})u$.
The projection tests in \texttt{cvtest.cpp}, in order from zero, give
\begin{align*}
 |A_Y|,\ |A_Z|&<.0210001 A_x,& |D_Z|+.0219999|D_x|&<.0210001D_Y,\\
 \mathbb E_\nu 1_L(1-v_i\cdot u)&<.001801,&
 \mathbb E_\nu (1-((I+K)v_i)\cdot u)&<.005101,\\
 \mathbb E_\nu 1_{H_+} Z^2&<.007101,&
 \mathbb E_\nu 1_{H_+}(x-.532)^2&<.001401 .
\end{align*}
Here $K$ is skew with entries of magnitude at most $.023$.
Independent sign changes of $Y,Z$ and the corresponding cell exchanges
reduce the cube of skew matrices to two corners by convexity, with
$K_{12}=K_{13}=.023,\ K_{23}=\pm.023$ in one-based indices.
The symmetries give the absolute values and the same last two bounds on
$H_-$. The calls replace the lower cubic constraint by the indicated
upper bound minus the quantity, assumed to have nonpositive expectation.
In the second input line six coefficients per cell multiply
$1,x,y,z,(y-z)^2,x^2$. The displayed tolerances absorb rounding.

Let $n_*=A/\|A\|$, let $e$ point along the projection of $D$ on
$n_*^\perp$, and $f=n_*\times e$ in the displayed coordinate order.
Write $R=(n_*,e,f)$, so $n_*\parallel(1,P,Q)$ and
$f\parallel(-Q-PS,S,1)$ with $|P|,|Q|,|S|<.0210001$ since
$S=(QD_x-D_Z)/(D_Y-PD_x)$.
Thus $R$ is a rotation with off-diagonal entries of magnitude
less than $.023$ and $\|I-R\|_{\rm op}<.039$.
Indeed $\|I-R\|_{\rm op}^2=\sum_j(1-R_{jj})$, and the two
off-diagonal entries in each column are smaller than $.0215$
using $e=f\times n_*$. Thus $\Delta=\|u-Rv_i\|$ satisfies
\[
 \mathbb E_\nu\Delta^2<2(.005101+.039^2/2)<.01173
\]
by $K=(R-R^\top)/2$ and $I-(R+R^\top)/2=(I-R)^\top(I-R)/2$.
On $L$, $\Delta<\sqrt{36(.001801)/.942}+.039<.302$.
On $H$, $\Delta<\sqrt{.1}+.055+.039<.411$ by the assigned dot.
Also $|v-X_i|<.204$ on $H$, where $v=n_*\cdot u$, since
$\sqrt{18(.001401)/.942}+.031+.00004<.204$.

\paragraph{Chart bounds.}
Use the positive matrix change along $n_*$ with tilt $\kappa$.
Write $p_i=\sqrt{(1+Z_i)/2},q_i=\sqrt{(1-Z_i)/2}$ and
$y_i=(p_i,w_i q_i)^\top,\ t_i=(-q_i,w_i p_i)^\top$.
After choosing each phase and dividing by a common factor $b_0$,
the spinors are $c_i(y_i+W)$ with
\[
 W=\xi y_i+(a+\mathrm i b)t_i,\qquad \sum_\ell c_i^2 \xi=0.
\]
With $r$ the original length, $A_i=1-\kappa Z_i$,
and $\rho=a^2+b^2$, transformation of squared determinants and lengths gives
\[
 b_0^2 c_i^2\rho=r^2 A_i\Delta^2/4,\qquad
 b_0^2 c_i^2(1+\xi)^2=r^2(1+\kappa v-A_i\Delta^2/4).
\]
In particular $.917<b_0(1+\xi)<1.021$ by the individual bounds.
By the variance bound on this interval
\[
 .9758^2 < \frac{18-18(1.032)(.01173)/4}{\sum_\ell c_i^2}
              -\frac{(.104)^2}4
 \le b_0^2\le\frac{18}{\sum_\ell c_i^2}<.979^2 .
\]
Thus $|\xi|<.070$, $\sum\rho<.060$ and $|a|,|b|<.18$ on $L$.
On $H$,
\[
 2s_i(1+\xi)a=
 -\frac{r^2 A_i}{b_0^2}
 \left[v-X_i+Z_i\Delta^2/2\right],
\]
so $|a|<.205$. The conditional variance of $f\cdot u$ in either
heavy cell, times the cell mass, is at most
\[
 \left(\sqrt{.007101}+.02145\sqrt{.001401}
              +.0210001\sqrt{2(.005101)}\right)^2 < .00761.
\]
Indeed one may subtract the model values of $x,Y$ and use $K=0$.
Both heavy centroids lie in the plane spanned by $A$ and $D$,
since their unnormalized vectors are $(A+D)/2$ and $(A-D)/2$.
Hence each of these cells has mean $f\cdot u$ zero, and
$r^2(f\cdot u)^2\le(1-.942/(5\cdot1.046))18(.00761)$
by Cauchy--Schwarz on the other four. Now
\[
 |b|=\frac{\sqrt{1-\kappa^2}\,r|f\cdot u|}
 {2b_0\sqrt{1+\kappa v-A_i\Delta^2/4}}<.180 .
\]

This choice of orientation has a second benefit. In either heavy
cell the transformed horizontal coordinate along $f$ gives
\[
 \sqrt{1-\kappa^2}\,r^2 f\cdot u
 = 2w_i b_0^2 c_i^2(1+\xi)b .
\]
Here $w_i=\pm1$ is constant in the cell. Summing gives the
identity $\sum(1+\xi)b=0$ separately in each heavy cell.
Consequently one of the five rows cannot account for all of the
transverse variation. We use this observation even when all five
rows in the cell are distinct.

\paragraph{A two-row bound with a discrete fourth moment.}
We describe how to read the finite certificate. The program
\texttt{spoly.py} defines its polynomials, using zero-based indices
into \texttt{cert10}. Write $X=(\xi,a,b)$ for a chart variable, and use primes
for the second row in cell $j$. Let
\[
 F=(\xi,a,b,\xi^2,\xi a,\xi b,a^2,ab,b^2).
\]
Write $m$ for the concatenation of the four sums of $F$ over their cells.
The seven linear forms $Am$ specified by \texttt{row} vanish.
The first is the normalization of $\xi$. The second sums
$c_i^2[(Z_i-\kappa)(2\xi+\xi^2)-2s_i(1+\xi)a-(Z_i+\kappa)\rho]$,
which is zero by the transformed frame identity. The next four
are the real and imaginary parts of horizontal centering on each
class, after rotation by the class azimuth. The last uses the
separate centering of $(1+\xi)b$ in both heavy cells.

The function \texttt{matrix} forms a symmetric matrix $H$ with
$9$-by-$9$ blocks $H_{ij}$ and checks $10^{10}A^\top A-H\succ0$
by positive pivots. Its four blocks in the symmetry basis correspond
to independent reflections of the horizontal axes. Each reflection
interchanges the corresponding two cells and negates $b$ in all
cells. In particular $m^\top Hm\le0$.

Let $D=d_1 y_i+(d_2+\mathrm i d_3)t_i$ where $(d_1,d_2,d_3)$
is the triple returned in \texttt{side}. These polynomials have no
constant term. Multiply the row eigenvector equation by the test
spinor $c_i(y_i+W+2D)$. The summed diagonal pairing is positive
by the bounds on the chart and coefficients. Let
$\sigma=\operatorname{ph}(y_i^*y_j)$ and define
\begin{align*}
 T_2&=\bar\sigma(W^*W'+D^*W'+W^*D'),\\
 T&=T_2+|y_i^*y_j|+\bar\sigma[(W+D)^*y_j+y_i^*(W'+D')].
\end{align*}
Taking real parts, averaging the two orders, bounding each
matrix entry in modulus by one and using $\lambda\ge L$ gives
\[
 0\le\sum_{\ell,m}c_i c_j\big(|T|-\Re T+\Re T_2\big)
 - L\sum_\ell c_i^2(\|W\|^2+2\Re D^* W).
\]
The constant and linear terms cancel by the construction
$\sum_m c_j y_j\bar\sigma=L c_i y_i$, verified in the attainment argument.

Write $r_{ij}(X,X')$ for the first output of \texttt{side}.
The crucial pointwise inequality is
\[
 B+\Re T\ge |T|,\qquad
 B=\frac{r_{ij}+r'_{ji}+F H_{ij}(F')^\top}{c_i c_j}-\Re T_2.
\]
It is strict unless both chart variables vanish. The last term of
$r_{ij}$ supplies $L c_i^2(\|W\|^2+2\Re D^* W)/36$.
All earlier terms have nonpositive sum, as follows.
The two polynomials with offsets $38\lfloor i/2\rfloor$ and
$38\lfloor i/2\rfloor+19$ cancel by the cell counts. The
mixed terms with offsets 78 and 91 are odd in $b$. For a general
mixed pair use the sign $(-1)^{i+j}$ relative to pair $(0,2)$,
as prescribed by the reflections. Hence these terms cancel too.
The terms with offsets 104 through 135 are nonnegative
multiples of a square in the first row times either
$\rho'-.06/18$ or $(\xi')^2-.0049$, and sum nonpositively.

The terms with indices 76 and 77 use
$\sum b^4\le\gamma(\sum b^2)^2$ within each cell, with $\gamma=1$
for light cells and $\gamma=.74$ for heavy cells. Indeed in a heavy
cell $\sum(1+\xi)b=0$ gives
$\max b^2/\sum b^2\le 4(1.07)^2/(4(1.07)^2+.93^2)<.842$
when the denominator is nonzero. Thus the sum of squares of those
five proportions is at most $.842^2+.158^2<.74$.
This proves the required sign, since the corresponding pair term
before symmetrization is $(b^4-18\gamma 1_{i=j} b^2(b')^2)/2$.
All the coefficients used for these one-sided estimates are
nonnegative. Summing the pointwise bound now forces $X=0$ on
every row and $\lambda=L$. Since $D=0$ there, equality in the
entrywise modulus bound forces the phases of the model.

\paragraph{Verification of the chart inequality.}
The script \texttt{geometry.py} checks the scalar estimates for
the chart bounds and the fourth moment by integer intervals.
The script \texttt{coverage.py} checks the cell domains, the exact
Legendre coefficients to within $2\cdot10^{-12}$ using the three
overlaps $.51,.625,.91$ for Hermite interpolation, and the auxiliary
tests with target coefficients accurate to $10^{-12}$. For the first
three ratios the rounding is absorbed because $A_x>.1,D_Y>.1$ from
the assigned dots. For radial lower bounds the projection code
can use interval Horner evaluation on 512 or 256 equal subintervals.
The same script checks nonnegativity of the indicated coefficients
and $\|D\|<.40$, sufficient for positive diagonal pairing since
$\|y_i+W\|\ge1+\xi>.93$.

The integer interval arithmetic in \texttt{spinQ.py} uses denominator
$10^{350}$. The three polynomials $B,R_0=\Re T,I_0=\Im T$
have degrees at most $6,3,3$, with $B$ starting in degree two
and $I_0$ in degree one. Use each chart variable divided by its
bound as coordinate, so all six coordinates range over $[-1,1]$.
Transposition and the two reflections leave the five cell pairs
$00,01,02,22,23$. Only for $01$ does the test discard boxes in which
the sum of the two values of $\rho$ exceeds $.060000001$ throughout.
The indices are necessarily distinct there.

The program \texttt{spin.cpp} bisects boxes, changing the polynomial
coefficients by the binomial theorem to the new centered coordinates
on $[-1,1]^6$. Choose a slope $t$ approximating $I_0/R_0$ at the center,
clamped to $[-2,2]$, or zero if the center denominator is too small.
For $L_0$ a positive lower bound on $R_0+tI_0$, obtained by summing
absolute nonconstant coefficients, and $v_0=\sqrt{1+t^2}$, check the
following polynomial is positive.
\[
 B+\frac{t^2 R_0}{v_0(1+v_0)}
       -\frac{t I_0}{v_0}
       -\frac{(I_0-tR_0)^2}{2v_0 L_0}.
\]
This suffices by resolving the modulus parallel and perpendicular to
$(1,t)$. If the lower bound is too small, use instead
$|T|\le d/2+(R_0^2+I_0^2)/(2d)$ with a chosen $d\ge.1$.
For each monomial $z^\alpha$ of degree $s\ge3$ in the
new box coordinates,
$|z^\alpha|\le \sum\alpha_i z_i^2/s$ by the arithmetic-geometric
mean inequality. Positive terms with all exponents even can be dropped.
The remaining quadratic is tested by bounding cross terms separately
with $2|z_i z_j|\le z_i^2+z_j^2$ and minimizing in each coordinate,
or by positive pivots after adding
$\sum\lambda_i(z_i^2-1)$ with chosen $\lambda_i\ge0$.
In a small cube centered at the origin take $t=0$ and use
the original coordinates, gaining the cube radius to power $s-2$
in the monomial bound. Positive pivots of the homogeneous quadratic
part then suffice for strictness off the origin.

Here are details of the rounding allowances for binary64
round-to-nearest arithmetic without contraction.
Write $z$ for the largest absolute coordinate on the box in
original units of the rescaled cube.
In each input polynomial the sum of the absolute values of nonconstant
coefficients is below one, the whole sum is below two and each exported
coefficient has error below $10^{-15}$.
Whenever $z$ falls below $.8$ times its value $z_*$ at the last
refresh, the program expands the original polynomial directly
in the new coordinates and resets $z_*=z$. This is unnecessary
inside the local cube, whose radius is always larger than $.0004$.
All box endpoints are exact dyadics. A monomial of degree $j$
contributes at most $z_*^j$ times its absolute coefficient in
this sum at a refresh. Subsequent half-box substitutions are
nonexpanding by the binomial theorem. Count at most
$6\cdot24+111\cdot8$ basic roundings per path since the last
direct expansion, including the expansion itself, as each half-box
coefficient uses at most seven terms with exact dyadic factors.
The resulting relative bound per path is $1.3\cdot10^{-13}$.
Thus, including the export errors on fewer than 300 coefficients
per polynomial, the absolute coefficient errors of $B,R_0,I_0$
sum to less than $10^{-12}$ times $z^2,1,z$, respectively,
using $z_*\le1.25 z$.

The bound $L_0$ is reduced by $10^{-10}$ before use.
The center slope can be treated as fixed. It satisfies
$|t|\le 7z$, since for $z\le.3$ the real center is at least
$.484-.3$ and otherwise $|t|\le 2$.
Thus the rotated square has input coefficient sum below $16z$
and error below $9\cdot10^{-12}z$. After squaring and division
the contribution to the error is below $2.1\cdot10^{-9}z^2$
using $L_0>.079$ and at most 84 products per output coefficient.
The fallback test only occurs for $z\ge.12$, since otherwise
$R_0+t I_0$ has center at least $.484-z$ and varying part
of absolute sum at most $(1+|t|)z$.
The fallback involves at most $1/(2d)\le5$ times the sum of
the two squares. Using $z\ge.12$, their total error is below
$2.5\cdot10^{-9}z^2$.
The code reserves $4\cdot10^{-9}z^2$ on the constant
and $2\cdot10^{-10}z^2$ on each quadratic diagonal.
These margins also cover the remaining operations, including
the sums of at most 924 terms per diagonal, using the absolute
coefficient sum below $2500z^2$ in the rotated test and
$40$ in the fallback test. In detail, the six sums of diagonal charges
share a single bound on their total absolute mass since
$\sum_i\alpha_i/s=1$. Their combined summation error is at most
$1.04\cdot10^{-13}$ times that mass, below $3\cdot10^{-10}z^2$
in either case. This can be debited to the constant guard as
each squared box coordinate is at most one. At a successful positive pivot
the remaining diagonals decrease and stay positive, so the
eliminated rank-one update is bounded entrywise by the largest
original diagonal up to rounding. The six such steps thus consume
less than the diagonal guard. In the local test rounding is
absorbed by the $10^{-8}$ diagonal guard. All underflow errors
are negligible on these scales.

\section{Attainment and equality}
Here is the common construction and the equality argument.
For all seven sizes, use the four directions described by the sharp inequalities,
in their transformed coordinates, with the stated counts. For 17 rows use the odd formulas with $(P,Q)=(5,4)$, and for 18 use the even formulas with $(p,q)=(5,4)$.
Let $y_i$ be a unit spinor at each of the $n$ positions and
$c_i$ the prescribed relative length, using the class of row $i$.
Thus in the odd case $c_i=1$ on the triangle and $c_i=p$
at the pole, with $p$ as in Section~\ref{Tsec:latodd}.
In the even case use $c=(1,c_1)$ of Section~\ref{Teven}.
Form $S_{ij}=\ph(y_i^* y_j)$ with $\ph(z)=z/|z|$
and let $Y$ have rows $c_i y_i^*$.

We claim $SY=LY$. Its radial component is
$\sum_j c_j|y_i^*y_j|=Lc_i$, by the identities for $m,t,r$
in the odd case and $K$ in the even case.
For the other component it suffices to check that the potential
$\sum_j c_j |y^*y_j|$ is stationary at $y_i$ on the unit sphere,
holding all points of the list fixed. Indeed its real gradient is
$\sum_j c_j y_j\ph(y_j^* y_i)$, and its component parallel to
$y_i$ has the stated real coefficient. Phase invariance allows us
to check stationarity in Bloch coordinates. In the odd case symmetry
gives this at the pole and kills the azimuthal derivative on the
triangle. The remaining derivative is
$3Q\zeta/(4s)+Pp/(4t)=0$. In the even case reflection kills
the azimuthal derivative on each diameter. The derivatives with
respect to the absolute height on the two diameters are
$(p-qc_1 k/t)/2$ and $(qc_1-ph/t)/2$, both zero.

Thus $L$ has multiplicity at least two and $\|S\|_F^2=n^2<3L^2$
bounds every remaining eigenvalue in absolute value by a number
strictly less than $L$. Hence
\[
                 G=(LI-S)/(L-1)
\]
is a positive semidefinite Gram matrix of rank $n-2$, with unit
diagonal and off-diagonal moduli $1/(L-1)$.

Conversely, for $n=15$ the bounds for the three-row group and
the two largest southern latitudes give the hypotheses of
Proposition~\ref{Ttilt15}. For $n=17$ the centroid estimate
gives the hypotheses of Section~\ref{Tsec:tilt17}. For $n=18$ the spinor
chart argument gives the required equality directly.
For $n=21$ the projected estimates give the hypotheses
of Proposition~\ref{Ttilt21}. For $n=25$ the projected estimates give the hypotheses
of Proposition~\ref{Toddlatitude}, including the possible exceptional
row. For $n=22$ the stronger inner bound gives the
hypotheses of Section~\ref{Ttwentytwo}, since
$(19\cdot.352-1)/(19-.352)>.305$. For $n=26$ the tilted estimates
give (E1) and (E2). In each case the sharp inequality forces $\lambda=L$ and the indicated four
directions with their relative lengths. In the odd case equality
in the ordinary trace gives $S_{ij}=\ph(y_i^*y_j)$ on every pair
because each overlap is positive. In the even case the row-dependent
test has zero corrections at the contacts, giving the same conclusion.
A choice of phases of the lifts conjugates $S$ by a diagonal
unitary. An orthogonal change of Bloch coordinates comes from a
unitary or an antiunitary map on the lifts, since rotations are
implemented by the Pauli matrices and complex conjugation gives
a reflection. This proves Theorem~\ref{Tmain}.

\clearpage\part{The threshold and local stability}\label{local}
\section{Local stability in dimension 13 and above}\label{Sall}

The local tests suggest a more general question. What happens when
all four groups can split at once? We give a proof for every $n\ge15$
that uses no interval computations. Put
\[
  \Phi(v_1,\ldots,v_n)=
  \lambda_{\max}\Big[\sqrt{(1+v_i\cdot v_j)/2}\Big]_{i,j=1}^n ,
       \qquad v_i\in\sph^2.
\]
Write $v^*$ for the balanced array \emph{after} the central
transformation of Section~\ref{Sboundary}, with the counts specified
below. Although the packing problem is a minimization problem, the
relevant critical point of $\Phi$ is a saddle. The positive directions
are precisely accounted for by changes of basis in the Gale dual.

\begin{theorem}[Local stability]\label{Sstable}
For $n=d+2\ge15$, the Hessian of $\Phi$ at $v^*$ has inertia
\[
     (n_+,n_-,n_0)=(3,2n-6,3).
\]
Let $\mathcal O$ be the set of Gram matrices of the balanced packing
under permutations, individual phases and conjugation. There exist
$C,\varepsilon>0$ depending on $n$ such that every packing Gram matrix
$G$ in dimension $d$ with $\operatorname{dist}_F(G,\mathcal O)<\varepsilon$
satisfies
\[
   \max_{i\ne j}|G_{ij}|\ \ge\
       \frac1{L_n-1}+C\operatorname{dist}_F(G,\mathcal O)^2 .
\]
Thus the balanced packing is a strict local minimizer modulo its
equivalences, even against perturbations splitting every group.
\end{theorem}

\begin{proof}
For odd $n$, take $q$ nearest to $n/4$, $p=n-3q$ and the cubic
of \eqref{cubic}. For even $n$, take $q=\lfloor n/4\rfloor$,
$p=n/2-q$ and the positive root of $L^2-(n/2)L-2pq=0$.
In both cases $L=L_n$ satisfies
\[
                         .68n<L<.684n.
\]
For odd $n$ put $x=p/q\in[3/4,5/4]$. At $.68n$ the cubic, with all
terms moved to the left and divided by $q^3$, is
$(x+3)(1088x^2-2072x+867)/15625$, negative by checking both endpoints
of the convex quadratic. The even lower bound follows from the
quadratic formula. The upper bound follows from $L\le(1+\sqrt3)n/4$,
also immediate from the two traces of the four-block construction
in Section~\ref{four}.

For odd $n$ place the vertex of count $p$ at the north pole, and
the other three vertices of count $q$ on an equilateral triangle
of height $c=-p/\sqrt{4(L-p)^2-3p^2}$. For even $n$ take the two
vertices of count $p$ at height $h=(L/p-1)/3$ and the two of count
$q$ at height $-k=-(L/q-1)/3$, on perpendicular horizontal diameters.
These are exactly the configurations of Section~\ref{Sboundary}
with general $p,q$, including $p=q$ when $4\mid n$. The same
eigenvalue and stationarity computations apply. In the odd identity
the sign follows from $2(L-p)(L-q)>3pq$, using $L>.68n$ and
$3/4\le p/q\le5/4$.

All overlaps at $v^*$ are positive, so $\Phi$ is smooth there by
simplicity. Take unit lifts $x_i$ and a positive Perron vector $r$.
Let $Y$ have rows $r_i x_i^*$, and set
$S_{\rm bal}=[\ph(x_i^*x_j)]_{ij}$. Then
\[
                    S_{\rm bal}Y=LY .
\]
Indeed, differentiating the Perron Rayleigh quotient in $x_i$ along
the complex orthogonal complement of $x_i$ shows that
$\sum_j r_j\overline{\ph(x_i^*x_j)}x_j$ is parallel to $x_i$.
Its coefficient is $Lr_i$ by the Perron equation. Since
$3L^2>n^2$, the columns of $Y$ span the full top eigenspace. The
four-block classification identifies $(LI-S_{\rm bal})/(L-1)$ with
the balanced Gram matrix.

\paragraph{The six projective directions.}
The orbit of $\mathrm{PGL}_2(\C)$ has real dimension six since three
distinct points have trivial common stabilizer. The Hessian is
nonnegative on its tangent space by Lemma~\ref{Schange}. Infinitesimal
rotations are in its kernel by rotation invariance and stationarity.
For the other three directions take $T(s)=(I+s a\cdot\sigma)^{1/2}$
with $a\in\R^3$ nonzero. Write $Z=YT(s)$ and $B=ZZ^*$. The Rayleigh
quotient gives
\[
 \big(\Phi(T(s)v^*)-L\big)\norm Z_F^2
 \ \ge\ \sum_{i,j}\big(|B_{ij}|-
             \Rea(\overline{(S_{\rm bal})_{ij}} B_{ij})\big),
\]
where $T(s)$ acts on lines. The summands are nonnegative, and at
least one has a positive quadratic coefficient. Indeed
$\Ima(\overline{x_i^*x_j}\,x_i^*(a\cdot\sigma)x_j)$ equals
$a\cdot(v_j^*\times v_i^*)/2$ by the Pauli identity.
The cross products span $\R^3$ because the four central directions
span $\R^3$. This proves positivity on the three nonrotational
directions.

\paragraph{Moving the four groups.}
Let $E$ be the eight-dimensional space of tangent vectors constant
within each group. The projective orbit accounts for six dimensions
of $E$, so its negative index is at most two. We show it is two
by temporarily treating the six phases as variables.

Index the four groups by $a,b$, with counts $m_a$, central Bloch
vectors $u_a$ and corresponding lifts and Perron entries $x_a,r_a$.
Let $B(\theta)$ be Hermitian with diagonal $m_a$ and upper entries
$\sqrt{m_a m_b}\exp(\mathrm i\theta_{ab})$. Consider the real function
\[
              \mathcal F(\theta,Z)=
              \tr\big(Z^*(B(\theta)-LI)Z\big),\qquad Z\in\C^{4\times2}.
\]
At the central phases $\exp(\mathrm i\theta_{ab})=\ph(x_a^*x_b)$
and the matrix $Z_*$ with rows $\sqrt{m_a}r_a x_a^*$, this function
is stationary. The pure $Z$ Hessian is negative definite on the
eight real dimensions whose columns are orthogonal to
$\operatorname{ran} Z_*$. It vanishes on $Z_* H$ for any $2\times2$
matrix $H$.

Restrict $H$ to $a'\cdot\sigma$ with $a'\in\R^3$, and vary only
the three phases among groups $2,3,4$. The mixed Hessian between
these two triples of variables is invertible. Indeed the derivative
of $ZZ^*$ along $Z_*H$ is $2Z_*HZ_*^*$, so by the same Pauli
identity its pairing with each phase derivative is a nonzero constant
times $a'\cdot(u_a\times u_b)$. Any three of our four Bloch vertices
are linearly independent. Eliminating the eight negative variables
therefore leaves a block form
$\left(\begin{smallmatrix}0&C\\C^\top&D\end{smallmatrix}\right)$
with $C$ invertible, of inertia $(3,3,0)$. The negative index of
the full Hessian of $\mathcal F$ is at least eleven.

Maximizing over all six phases removes six negative directions by
the Schur complement, since each cosine has a strict nondegenerate
maximum. The resulting function, in terms of the row lengths $b_a$
of $Z$ and its four unit row directions, is
\[
    b^\top\big([\sqrt{m_a m_b}\,t_{ab}]_{a,b}-LI\big)b .
\]
The four row phases disappear. The overall scale is a null direction
at this zero-valued critical point. Maximizing next over lengths with
fixed squared sum removes three negative directions by simplicity
of the Perron eigenvalue. This gives a positive multiple of
$\Phi-L$ restricted to configurations constant within groups.
Consequently the negative index on $E$ is at least $11-6-3=2$.

\paragraph{Splitting the groups.}
The orthogonal complement of $E$ consists of displacements $z_i$
summing to zero within each group. Averaging over permutations
within groups shows that the Hessian has no mixed term between this
space and $E$. To compute its restriction, put
\[
 P_a=I-u_a u_a^\top,\qquad
 A_a=\sum_b m_b r_b
       \frac{(P_a u_b)(P_a u_b)^\top}{4t_{ab}^3}
                    \quad\text{on }u_a^\perp.
\]
Let $T$ be the full $n\times n$ overlap matrix along the corresponding
great circles. Then $T'r=0$ at the center. Terms from moving the
observation in a row vanish by the zero sums, and terms from moving
that row vanish by stationarity. Hence
$\Phi''=r^\top T''r/\norm r^2$. For $i,j$ in groups $a,b$ the
second derivative of $t_{ij}$ is
\[
 \frac{2z_i\cdot z_j-(u_a\cdot u_b)(\norm{z_i}^2+\norm{z_j}^2)}{4t_{ab}}
 -\frac{(z_i\cdot u_b+u_a\cdot z_j)^2}{16t_{ab}^3}.
\]
Mixed terms sum to zero. Using
$\tr A_a=\sum_b m_b r_b(1-t_{ab}^2)/t_{ab}$, we obtain
\[
 \Phi''=-\frac{1}{2\norm r^2}
 \sum_a r_a\sum_{i\text{ in }a}
 z_i^\top\big((Lr_a-\tr A_a)I+A_a\big)z_i .
\]
Since $A_a$ acts on a plane, it suffices to prove
$\lambda_{\max}(A_a)<Lr_a$.

\paragraph{Odd $n$.}
Write $y=-c$, $D=\sqrt{1+3y^2}$, $t=\sqrt{(1-y)/2}$.
We have $1/5<y<.51$ by the bounds on $L/n$ and $p/q$.
Use $r_q=1$, $r_p=3qt/(L-p)$, so $p/(L-p)=2y/D$ and
$L/q=1+(1+3y)/D$. At the pole $A_p$ is scalar with value
$3q(1+y)/(4t)$. The desired inequality is
\[
                  (3y-1)D<4y(1-y).
\]
This is immediate for $y\le1/3$. Otherwise the left side is below
$.71$ and the right side is at least $8/9$.

At a triangle vertex the meridian and its perpendicular diagonalize
$A_q$. The projections of the other two triangle vertices have
components $-3y\sqrt{1-y^2}/2$ and $\pm\sqrt{3(1-y^2)}/2$ in these
coordinates, with the meridian pointing north. The two eigenvalues
of $A_q/q$ are therefore
\[
       \frac{3y(1+y)}D+\frac{9y^2(1-y^2)}{D^3},
       \qquad \frac{3(1-y^2)}{D^3}.
\]
Subtracting these from $L/q$ and multiplying by $D^3$ gives
\[
       D^3+1-9y^2,\qquad D^3-2+3y+6y^2+9y^3.
\]
Both are positive by $D^3\ge1+9y^2/2$ and $1/5<y<.51$.

\paragraph{Even $n$.}
Here $hk=1/3$, so the cross overlap is $t=1/\sqrt3$ and
$q r_q/(p r_p)=h/t$. Both $h$ and $k$ are between $.48$ and $1$,
by $1\le p/q\le5/4$ and the bounds on $L/n$.
At a vertex of count $p$ the other vertex of count $p$ projects onto
its meridian. The opposite pair projects with meridional component
of magnitude $k\sqrt{1-h^2}$ and transverse components
$\pm\sqrt{1-k^2}$. Thus $A_p/(p r_p)$ has eigenvalues
\[
    \frac{1-h^2}{h}+\frac{h k^2(1-h^2)}{2t^4}
          =\frac{3(1-h^2)}{2h},
    \qquad \frac{h(1-k^2)}{2t^4}=\frac{9h(1-k^2)}2 .
\]
Both are below $L/p=1+3h$, since $9h^2+2h-3>0$ and
$(1-h)(1+3h)>0$. Interchange $p,h$ with $q,k$ for the other pair.

The negative index is now $2+(2n-8)=2n-6$. The three positive
directions and three rotations account for the rest, as claimed.

\paragraph{Returning to packing Gram matrices.}
Take a smooth local slice $v(s)$ through $v^*$ tangent to a negative
subspace of dimension $2n-6$. It is transverse to the projective
orbit. By the inverse function theorem every nearby labeled array can
be put on the slice by a projective change near the identity. Shrinking
the slice if necessary gives $\Phi(v(s))\le L-c_3\norm s^2$.

By the equivalences it suffices to work near
$G_*=(LI-S_{\rm bal})/(L-1)$. A nearby packing Gram matrix $G$
has rank exactly $d$ by continuity and the rank constraint. Project
the columns of $Y$ onto $\ker G$ to obtain a nearby basis. Make the
projective change just described on this basis, and denote the resulting
matrix by $Y'$, normalized to Frobenius norm one. All row lengths
and overlaps are bounded below. Set $\mu=\max_{i\ne j}|G_{ij}|$,
$S=I+(I-G)/\mu$, $\lambda'=1+1/\mu$ and $B=Y'(Y')^*$.
Since $SY'=\lambda'Y'$, we have
\begin{align*}
 L-\lambda' &\ge c_3\norm s^2+
       \sum_{i,j}(|B_{ij}|-\Rea(\overline{S_{ij}}B_{ij}))\\
 &\ge c_3\norm s^2+\tfrac12\sum_{i,j}
                       |B_{ij}|\,|S_{ij}-\ph(B_{ij})|^2 .
\end{align*}
The first step uses $\sum|B_{ij}|\le\Phi(v(s))$.
The second uses $|S_{ij}|\le1$. Choosing smooth unit lifts on the
slice, the phase matrix of $B$ is within $O(\norm s)$ of
$S_{\rm bal}$ up to diagonal unitary conjugation. It follows that
$S$ is within $O(\sqrt{L-\lambda'})$ of the same orbit. Finally
$G=I+\mu(I-S)$ and $\mu-1/(L-1)=\mu(L-\lambda')/(L-1)$ give the
claimed inequality. This proof gives no numerical radius.
\end{proof}

\subsection{Why the local threshold is 13}\label{instability}

For $d=11,12$ define $L_n$ by the same cubic and quadratic, respectively.
The balanced four-block construction still exists, since the same
stationarity computations give $S_{\rm bal}Y=L_nY$ with $L_n>2n/3$.

\begin{proposition}\label{Sbelow}
In both dimensions there are equiangular packings arbitrarily close
to the balanced packing with strictly smaller coherence.
\end{proposition}

\begin{proof}
In the odd case $n=13$, $p=4$, $q=3$, the cubic has largest root in
$(8.82,8.83)$ by substitution and convexity. Hence $y>.59$ and
$(3y-1)\sqrt{1+3y^2}>1\ge4y(1-y)$. In the even case $n=14$,
$p=4$, $q=3$, we get $h<.47$ and $9h^2+2h-3<0$.
Thus in both cases $\lambda_{\max}(A_p)>Lr_p$.
The splitting calculation in Theorem~\ref{Sstable} gives
$r^\top T''r>0$ for some zero-sum displacement of that group.
For example, move two rows with opposite velocities along the
eigendirection of the smaller eigenvalue of $A_p$.

Here is how to realize this improvement while keeping the top
eigenvalue double. Lift the motion smoothly, using the same local
section for all rows in the group. Let $Y(s)$ have these moving
rows with the original lengths $r_i$ and set
$S(s)=\ph(Y(s)Y(s)^*)$ entrywise. Then
\begin{align*}
 Y(0)^* S'(0) Y(0)&=0,\\
 \tr\big(Y(s)^*(S(s)-LI)Y(s)\big)
     &=r^\top(T(s)-LI)r
       =\tfrac12s^2 r^\top T''(0)r+o(s^2).
\end{align*}
Here $T(s)$ is the moving overlap matrix. The first identity follows
because the derivatives of the entries in each block sum to zero.

Choose one row from each of three distinct groups. On the three
edges between those rows add independent phase offsets
$\theta\in\R^3$, maintaining Hermitian symmetry. Write $S(s,\theta)$
for the resulting matrix. Take $V$ with orthonormal columns spanning
$\operatorname{ran}(Y(0))^\perp$. In the basis $[Y(s),V]$ write
\[
 [Y(s),V]^*(S(s,\theta)-\ell I)[Y(s),V]
        =\begin{pmatrix}B&C\\ C^*&D\end{pmatrix}.
\]
Near $(s,\theta,\ell)=(0,0,L)$ the block $D$ is negative definite.
Impose $B-CD^{-1}C^*=0$ in the four-dimensional real space of
Hermitian $2\times2$ matrices. At the center $B=C=0$. The three
phase derivatives of the Schur complement are traceless and
independent by the cross-product calculation of Theorem~\ref{Sstable}.
The $\ell$ derivative is $-Y(0)^*Y(0)$ and has nonzero trace.
The implicit function theorem gives smooth solutions $\theta(s)$
and $\ell(s)$. The partial derivative in $s$ vanishes by the first
identity above and the kernel equation, so $\theta(s)=O(s^2)$ and
$\ell(s)=L+O(s^2)$.

At these solutions $B=CD^{-1}C^*\preceq0$. In its trace the phase
correction is $o(s^2)$ because the three phase derivatives have zero
trace at the center. Consequently
\[
 (\ell(s)-L)\norm{Y(0)}_F^2
      \ge \tfrac12s^2 r^\top T''(0)r+o(s^2)>0
\]
for all sufficiently small nonzero $s$. The block factorization gives
a double largest eigenvalue $\ell(s)$, so
$(\ell(s)I-S(s,\theta(s)))/(\ell(s)-1)$ gives the desired Gram matrices.
\end{proof}

\clearpage
\section{Proofs of the main results}\label{last}

\begin{proof}[Proof of Theorem~\ref{main}]
Corollary~\ref{balance} supplies the upper bound on coherence.
The global inequalities have been divided according to the order $n$.
Theorem~\ref{Wmain} handles $4\mid n$ and the three tails of the other
residue classes. Theorem~\ref{Emain} extends this to all $d\ge29$ and
$d=25$. For $13\le d\le28$, excluding $14,18,22,25,26$, the orders
are precisely
\[
 \underbrace{23,29,30}_{\text{Theorem~\ref{Sresult}}},\qquad
 \underbrace{19}_{\text{Theorem~\ref{Nmain}}},\qquad
 \underbrace{15,17,18,21,22,25,26}_{\text{Theorem~\ref{Tmain}}}.
\]
In each case equality forces the four multiplicities in the
statement and determines the Gram matrix up to diagonal phases,
permutations and possibly complex conjugation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{smallmain}]
For $d=1$ the answer is immediate. For $d=2,6$ use Theorem~\ref{main}
with $n=4,8$. Sections~\ref{five} and~\ref{six} give
$(\sqrt{13}-1)/6$ and $\sqrt{3/28}$ for $d=3,4$, respectively.
The remaining two cases follow from Theorems~\ref{five:main}
and~\ref{seven:thm}. Section~\ref{polys} verifies the minimal
polynomials and the displayed digits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{equality}]
For $d=1$ normalize all columns to one. The kernel is the plane
of zero coordinate sum, with three distinct projective rows.
For $d\ge2$, Proposition~\ref{supportprop} proves the assertions
about rank and nonzero rows. Equiangularity in the four-direction
cases follows from the equality statements used in Theorem~\ref{main}.
In dimensions $3,4,5,7$ the contact claims follow from the explicit
optimizers and their uniqueness up to the stated operations and
conjugation. Theorem~\ref{angle:main} proves the remaining four cases,
and Section~\ref{threshold} rules out four directions in those cases.
In dimension three any three columns of the example are independent.
Indeed this follows from the distinct powers of $\omega$ when we
use a coordinate vector and from the three Fourier modes otherwise.
Thus any two Gale rows are independent, since a dependence would give
a nonzero kernel vector supported on the complementary three indices.
In dimensions $4,5,7$ the six directions are distinct as drawn in
Figure~\ref{fig:rows}.

It remains to dispose of conjugation. Two vector families with the
same Gram matrix differ by a unitary, since the map taking one
family to the other preserves the norm of every linear combination.
It therefore suffices to compare Gram matrices up to diagonal phases
and permutations. In \eqref{fiveexample} conjugation just replaces
$j$ by $-j$. The same is true of the ring of five in
Theorem~\ref{five:main} and both triangles in Theorem~\ref{seven:thm}.
For the prism of Section~\ref{six}, reflection in a meridian permutes
the vertices and induces conjugation up to phases and a unitary on
the lifts. Taking entrywise phases preserves this equivalence.

For the four groups, consider the scaled Bloch vectors in the proof
of Proposition~\ref{det}. Let $D$ be their Gram matrix, and put
\[
 A=2L\diag(L-2m_a)+2mm^\top,\qquad b=L\one-m.
\]
We have $A\succ0$ and $D=A-bb^\top$ of rank three. Every permutation
preserving the multiplicities fixes $A^{-1}b$ and commutes with $D$.
Since $\ker D=\operatorname{span}(A^{-1}b)$, the induced orthogonal
map of the three-dimensional span has determinant equal to the sign
of the permutation. There are always two equal multiplicities. Their
transposition therefore gives an orientation-reversing symmetry.
An orientation-reversing map on the sphere is a rotation composed with
conjugation on the lifts. Passing back through $B=LI-Q$ and expanding
the blocks now identifies the conjugate packing with the original one.
\end{proof}

\section{Symmetries and stability}\label{symmetries}

Suppose the vectors carry labels, so that we can apply a unitary and
change phases, but the order of the columns matters. A permutation is
a \emph{symmetry} if it can be realized by a unitary and individual
phases. These permutations form a subgroup $\Gamma_d$ of the symmetric
group on $n$ letters.

\begin{corollary}\label{labelled}
For $d\notin\{8,9,11,12\}$ there are $n!/|\Gamma_d|$ distinct labelled
optimizers modulo unitaries and phases. For $d=1,3,4,5,7$ the
respective orders $|\Gamma_d|$ are $6,6,6,10,24$. In the cases of
Theorem~\ref{main} with multiplicities $m_1,\ldots,m_4$ we have
\[
 |\Gamma_d|=\Big(\prod_{a=1}^4m_a!\Big)
 \begin{cases}
 12 & n\equiv0\pmod4,\\
 3  & n\text{ odd},\\
 2  & n\equiv2\pmod4.
 \end{cases}
\]
\end{corollary}

\begin{proof}
The count follows from orbit-stabilizer and Theorem~\ref{equality}.
The normalization in dimension one permits every permutation. In
dimension three the orthogonal pair must be preserved as a set.
The remaining three columns in \eqref{fiveexample} have equal positive
mutual inner products, so their three phases in a symmetry must agree.
Their first coordinates now force the permutation of the three indices
to be $j\mapsto j+k$ if the orthogonal pair is fixed pointwise, or
$j\mapsto -j+k$ if it is interchanged. The required unitaries are
diagonal or a diagonal followed by the coordinate interchange.

In every dimension a symmetry acts on the kernel by a change of basis,
hence on its projective rows by a fractional linear map. It preserves
multiplicities. In the four-group case we can freely permute indices
within a group. A symmetry between groups can only use phases constant
on each group, since the entries of $S$ there are one. It therefore
induces a symmetry of $B$ up to diagonal phases. Passing to $LI-B$
shows that the induced orthogonal map of the scaled Bloch vectors
must be a rotation. Conversely each such rotation lifts to a unitary
and gives a symmetry. By the determinant argument above, precisely the
even permutations preserving the counts work. The three possible
numbers of these permutations are $4!/2$, $3!/2$ and $2!2!/2$.

For $d=4$ the six lifts of the prism have frame operator $3I$, so
after division by $\sqrt3$ the two columns of their row matrix form
an orthonormal basis of the kernel. A symmetry therefore acts by a
rotation of the sphere. The three vertical pairs are characterized
by their squared overlap $16/21$, strictly larger than any other
off-diagonal squared overlap. A rotation must preserve their common
axis up to sign. Three rotations preserve the poles and three exchange
them. All six lift to symmetries by the phase formula for $S$.

For $d=5$ put the double pole at infinity in a complex affine chart.
The five remaining points form a regular pentagon centered at zero.
Every allowed fractional linear map fixes infinity, hence is affine,
and fixes the centroid. The resulting five rotations all lift by the
diagonal unitaries in the two coordinates of the construction.
The two pole indices can be interchanged independently.

For $d=7$ the doubled directions are $a\omega^j$ and the single
directions are $b\omega^j$. A fractional linear map is determined
by its values at three distinct points, as follows by sending them
to $0,1,\infty$. The six maps permuting the first triangle are
$z\mapsto\omega^k z$ and $z\mapsto a^2\omega^k/z$. Only the first
three preserve the second triangle since $a\ne b$. They give
symmetries by the explicit formula for $Z$. With the three independent
interchanges this gives $3\cdot2^3=24$.
\end{proof}

\clearpage\begin{corollary}[Quadratic growth]\label{growth}
For each $d\ge13$ let $\mathcal O_d$ be the set of Gram matrices of
the optimal packing under permutations and phase changes. There is
$c_d>0$ such that every family of $d+2$ unit vectors in $\C^d$ satisfies
\[
       \mu(V)-\theta(d)\ \ge\
           c_d\,\operatorname{dist}_F(V^*V,\mathcal O_d)^2 .
\]
\end{corollary}
\begin{proof}
Theorem~\ref{Sstable} gives the inequality in a neighborhood of
$\mathcal O_d$, since conjugation preserves this set. On the compact
complement of that neighborhood within the set of packing Gram
matrices the ratio of the left side to the squared distance is
continuous and positive by Theorem~\ref{equality}. If the complement
is nonempty, take the smaller of its minimum and the local constant.
\end{proof}

\section{Reproducing the finite checks}\label{verification}

The verification archive contains the source code, integer data,
coefficient tables and coverage records. From a writable extracted copy,
run \texttt{bash verify.sh full} for the complete computation.
For the arithmetic of Theorem~\ref{smallmain} alone,
\texttt{python3 smallpoly.py} suffices. It requires no data files.
The following commands identify the individual pieces of the proof.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Command from the root of the archive & Coverage\\
\midrule
\texttt{bash small/run.sh} & Five and six vectors, spectral and row bounds\\
\texttt{bash seven\_lines/run.sh} & Seven vectors, including both global comparisons\\
\texttt{(cd three\_parameters \&\& python3 match.py)} & Identification of the two triangles\\
\texttt{bash nine\_lines/basic.sh} & Nine vectors, including the global comparison\\
\texttt{python3 smallpoly.py} & Coherence polynomials and real roots\\
\texttt{python3 angle/check.py} & Supporting phases in the four outstanding dimensions\\
\texttt{bash groups/verify.sh all} & Parts~\ref{large}--\ref{single}\\
\texttt{bash nineteen\_checks/run.sh} & Part~\ref{north}\\
\texttt{bash core/run.sh} & Part~\ref{final}\\
\texttt{bash lean/check.sh} & Formal proofs listed in Section~\ref{lean}\\
\bottomrule
\end{tabular}
\end{center}
Filenames in Parts~\ref{large}--\ref{rel} refer to
\texttt{groups/previous}. The two largest comparisons also admit a
short coverage audit. The command \texttt{bash verify.sh audit}
checks the algebraic data, local inequalities for seven and nine
vectors, and supporting phases, then verifies that every required
initial region for seven and nine vectors has a successful completion
record. A record contains the index of a region and the summary of
its subdivision. To check all inequalities inside the subdivisions,
use the full run. The intermediate command \texttt{bash verify.sh standard}
runs the audit and all other verification suites.
For this version the audit, all the other suites and the full
traversals for seven and nine vectors were run again. Every check
passed, and the two traversals reproduced the recorded counts of
$549076268$ and $1340541592$ boxes.

Use Python 3.10 or later with assertions enabled, SymPy for the
minimal-polynomial calculation, Bash and GNU C++17 with OpenMP on
x86-64 Linux. The calculations use IEEE binary64, round to nearest,
gradual underflow, correctly rounded square roots and at least 64 bits
of significand in \texttt{long double}. Preserve the compiler flags,
including the prohibition on contraction. The driver permits a
64 MiB stack. The largest computations can take hours.
The bounds used for exclusion are independent of the success of
any numerical optimization. Choices of test vectors may affect the
number of subdivisions.

\section{Formal verification in Lean}\label{lean}

The directory \texttt{lean} contains a development in Lean~4
(version 4.37.1, with the library Mathlib at a pinned revision) of the parts
of the paper that do not depend on large computations. The command
\texttt{bash lean/check.sh} builds it. The proofs contain no
unproved placeholder and no appeal to compiled evaluation. Lean reports
that they use only its three standard axioms, namely propositional
extensionality, choice and quotient soundness.

\paragraph{Definitions.}
A reader who trusts Lean and Mathlib needs to check only that
the definitions say what is intended. For a family
$v$ of $n$ vectors in $\C^d$, \texttt{coherence v} is the supremum of
$|\ip{v_i}{v_j}|$ over pairs $i\ne j$. The set \texttt{coherences n d}
consists of the coherences of all families of $n$ unit vectors in $\C^d$,
and \texttt{theta d} is the infimum of \texttt{coherences (d+2) d}.
The number \texttt{Ln n} is $L_n$ of Theorem~\ref{main}. For odd $n$
it is the supremum of the real roots of \eqref{cubic} with $q$ nearest
to $n/4$. The development proves that this supremum is a largest root.
Two families are \texttt{Equivalent} if their Gram matrices agree after
a permutation and multiplication of the vectors by unimodular scalars.
Families with equal Gram matrices differ by a unitary, so this is the
equivalence of Theorem~\ref{equality}.

\begin{theorem}[Verified in Lean]\label{leanthm}
Put $n=d+2$.
\begin{enumerate}
\item Every family of $n$ unit vectors in $\C^d$ has coherence at least
$1/(\alpha n-1)$. If equality holds the family is equiangular and
$4\mid n$. In particular the inequality is strict for every
family when $4\nmid n$.
\item If $4\mid n$, then $1/(\alpha n-1)$ is the minimum coherence, and
any two minimizers are equivalent.
\item If $d\ge13$, there is an equiangular family with coherence
$1/(L_n-1)$, and
$\theta(d)\le(1+1.1/n^2)/(\alpha n-1)$.
\item Let $d\ge13$. Suppose that whenever $S\in\K_n$ and
$SU=LU$ with $U$ an isometry on $\C^2$, one has $L\le L_n$.
Then the minimum coherence is $1/(L_n-1)$.
\item $\theta(1)=1$, $\theta(3)\le(\sqrt{13}-1)/6$ and
$\theta(4)\le\sqrt{3/28}$.
\end{enumerate}
\end{theorem}

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Item & Names in the development & Place in this paper\\
\midrule
1 & \texttt{lower\_bound}, \texttt{lower\_bound\_eq}, \texttt{lower\_bound\_strict}
  & Lemma~\ref{uniformbound}\\
2 & \texttt{optimal\_of\_four\_dvd}, \texttt{unique\_of\_four\_dvd}
  & Theorems~\ref{main}, \ref{equality}, $4\mid n$\\
3 & \texttt{exists\_Ln}, \texttt{theta\_bounds}, \texttt{theta\_within}
  & Corollary~\ref{balance}, Section~\ref{coordinates}\\
4 & \texttt{optimal\_of\_spectral} & Section~\ref{four}\\
5 & \texttt{theta\_one}, \texttt{theta\_three\_le}, \texttt{theta\_four\_le}
  & Theorem~\ref{smallmain}, upper bounds\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{How the formal proofs differ.}
The lower bound follows Lemma~\ref{uniformbound}, with the eigenvalue
estimate $S\succeq\lambda(2UU^*-I)$ obtained from the Frobenius norm of
$S-\lambda UU^*$. For uniqueness, equality makes every row of $U$ have
the same length and every normalized overlap equal to $1$ or
$1/\sqrt3$. Hence parallelism is an equivalence relation with four
classes of size $n/4$. After rephasing, the identity $P^2=P$ for
$P=UU^*$ leaves two possible matrices of phases among the four classes,
and exchanging two classes interchanges them. This gives uniqueness
directly, without a separate argument to remove complex conjugation.

For the constructions the formal proof avoids spherical coordinates.
Two groups of $p$ and two of $q$ use the phases
$\exp(\pm\mathrm i\phi)$ between unlike groups, $+1$ within the first
pair and $-1$ within the second, with
\[
 4pq\cos^2\phi=L^2-2pL,\qquad 4pq\sin^2\phi=L^2-2qL .
\]
These are compatible exactly when $L^2=(p+q)L+2pq$. For one group of
$p$ and three of $q$, all phases to the first group are one and the
other three are $\exp(\mathrm i\psi)$ in cyclic order. With
$A=L/q-1$ and $B=A-3p/(L-p)$, take
$\cos\psi=B/2$ and $\sin\psi=-(A+B/2)/\sqrt3$. Then
$A^2+AB+B^2=3$ is equivalent to \eqref{cubic}, and the two
eigenvectors are $(3q,L-p,L-p,L-p)$ and
$(0,1,\omega,\omega^2)$ on the groups, $\omega=e^{2\pi\mathrm i/3}$.

\paragraph{What is not formally verified.}
The hypothesis in item~4 is the global eigenvalue bound $M_n\le L_n$.
For $4\nmid n$ it is proved in
Parts~\ref{large}--\ref{final} and has not been checked in Lean. The
same is true of the optimality and uniqueness proofs for
$d=3,4,5,7$, the constructions for $d=5,7$, the bounds in Table~\ref{smalltable}, and the
stability results of Part~\ref{local}. These proofs use exact integer
and interval computations, some with more than $10^9$ boxes. The
smallest of them, the test for five vectors in Lemma~\ref{torus} with
$129409$ boxes in integer arithmetic, is a natural next target, as is
the range of large $n$ in Part~\ref{large}.

\clearpage\appendix
\section{Rational functions for the two triangles}\label{app:data}
For a list of $35$ integers $c_0,\ldots,c_{34}$ use the convention
\[
       \frac{\sum_{j=0}^{17} c_j x^j}{\sum_{j=0}^{16}c_{18+j}x^j}.
\]
The three lists below specify the functions $\rho,u,v$ used in
Section~\ref{polys}. The horizontal rule separates numerator from
denominator. These integers are also included in \texttt{smallpoly.py}.
\subsection*{Coefficients for $\rho(x)$}
\begingroup
\centering
\fontsize{7}{11.8}\selectfont
\begin{tabular}{@{}r@{\quad}r@{}}
\toprule
{\normalsize $j$} & {\normalsize $c_j$}\\
\midrule
0 & \texttt{-773442515956655350367385865505594293395835641215530031273243305114484969850113431705503}\\
1 & \texttt{11743313675598051969811696301734365892742183166009282258331043274077638288406900973974310}\\
2 & \texttt{-23249415889593673974214297762741709589671329420326183449229994840315260740782680821682927}\\
3 & \texttt{-460648453160509476940400982563726226518186947703479003371730073168001743751618482817688236}\\
4 & \texttt{2288458806438240202107687525479581084930653021370779063469313523902832943799761753397154468}\\
5 & \texttt{4897441125125523124187714858249340208509981199290563330546752890109036490786950603509389826}\\
6 & \texttt{-49616503020646500691047552933197111813322729385863341103122188371698119235783219553771877242}\\
7 & \texttt{23554833279326696214577202879362782751749913090043355014712727747789212417130693358464390584}\\
8 & \texttt{453042696443707544651599330184302377613521431807518413447867800214673747117533870912269985525}\\
9 & \texttt{-806998190781455451003305614662891045434839537925999198466945618394223969585387444400964375614}\\
10 & \texttt{-1587110020040879582967075164595607125120728535981523965622246357074105241929224432895575117475}\\
11 & \texttt{5569702446792554204221287736988529841279586984492958735486865111810805878578704890905795753084}\\
12 & \texttt{-1082147812095547631931968512316584715276041496338933149185254093137854344916000267636608995546}\\
13 & \texttt{-13894555604666260453914507987731339567990370583517988219177655178654954695910534296023945592794}\\
14 & \texttt{17340192585366064239939994287840776534418893326554253560141085830331608560851977900004923343284}\\
15 & \texttt{5141107650686234539279542359535120021326041216500606012693616573314693056147542486768799502792}\\
16 & \texttt{-24128780812002917999782464962622251843409147177211868504286283607175850611336512406916293899112}\\
17 & \texttt{13550431063101387534988713744601769476906067536963707453601177817838527705725523232348094437120}\\
\midrule
18 & \texttt{147863786839304381791078957684084273809231990540149543348593114638964298245700640454133}\\
19 & \texttt{-2261641245706363140553539083361029707233124860923692305289913924358439268232868926930850}\\
20 & \texttt{5894736558059972987293847848279442451512414209127958804614423715582584074092778628719709}\\
21 & \texttt{68738570492446219334534015481367882305935785414193225279822034037473519994671461848496492}\\
22 & \texttt{-384094291906570885295766189748021952765574927654408861469154709305767739490796718719802572}\\
23 & \texttt{-489373757625771201348990306295170829786539759417379539741824875623608726777090790120514246}\\
24 & \texttt{6716644533605808122063298909165468014950308322576156617820118067181260635840575729882806366}\\
25 & \texttt{-4538295501903112058872450576631167197760041621151513150932245383810417664564314177539151704}\\
26 & \texttt{-53136515295439526607418499353294202352681179740515425772114885599322117721226924863820579175}\\
27 & \texttt{86023073823525282275033438909805820897470061454284601624717544771840167317137430898604070538}\\
28 & \texttt{198572971412335494703269443722910037235789684123560852622532518465319432439602173827275731673}\\
29 & \texttt{-490748378823904724854623042283323436032620447222358014415283595944707106498117225785402763468}\\
30 & \texttt{-261637170046714887422766202878185360217055318596376518668869677786258073747498359874973270242}\\
31 & \texttt{1221324709503415021425049080340129768684617559491887695157640612490359351168466198842535286606}\\
32 & \texttt{-268595432912831513979548385108678827381954260458192982823657949952163844641514863567691854764}\\
33 & \texttt{-1051037996749418348728902444458943123295459846925652951585325762535068187202531609846422650200}\\
34 & \texttt{604307415733601731952305258956229863963013469458786220110333255909229878027854327521203734936}\\
\bottomrule\end{tabular}\par\endgroup
\clearpage
\subsection*{Coefficients for $u(x)$}
\begingroup
\centering
\fontsize{7}{11.8}\selectfont
\begin{tabular}{@{}r@{\quad}r@{}}
\toprule
{\normalsize $j$} & {\normalsize $c_j$}\\
\midrule
0 & \texttt{-122755388212438618603376213254682541505027038632411335676223080804947965172497575953735203268045634}\\
1 & \texttt{3409468411039980195460899105447736593761307959493468924325636414235680465674708295727484646493778799}\\
2 & \texttt{-29477500043101177382492271976459448586168694451095159582527589817475308684186543196500255756862176394}\\
3 & \texttt{30500714307039821352861144661629359828118778723445996261522163177648008149455693317896403922677458479}\\
4 & \texttt{871247130847226328728584093851853279571307875377752348985025054446829854849764024121381438356986708526}\\
5 & \texttt{-3889830363917619664880646059591509851001100585455340635009964548081012831982000425842707432920684755632}\\
6 & \texttt{-4891176341578332285336715922007843929091035190656351473021089294107609131017143461358052594094020235078}\\
7 & \texttt{64682192036098123497946726288567048442235051331774549555767304805426747755872050219839634084535695887298}\\
8 & \texttt{-67214309407591083724339364145822656908328593908094018861571947731022599107609860274758020802047760181158}\\
9 & \texttt{-433587009662515557060977962361325667794409900717872853832782992046382463756162635276204744755588204166605}\\
10 & \texttt{978975877370862535042031013270235413473409963628332898514796441938589817787076355157399902919592203481258}\\
11 & \texttt{1155365918845886439330209582669628590414789836851614526932172376889525380785653600240758797878141335057291}\\
12 & \texttt{-4795280081588295400430216206134918894805124267620422460629288165194726386790393651308594918478763100418966}\\
13 & \texttt{241159601724436721645315707519991662069378679681042241455705917300709445524047150392327690367444684662534}\\
14 & \texttt{9937652294008378338986425284950153310313079086346489631243898937918501024157894558916261767512365399108902}\\
15 & \texttt{-5928240648075141405910447865335277466839687124833517750094614101478106258118599616944281308035988487322612}\\
16 & \texttt{-6157573902208125055541557108274804526615769717528887872976815012694349910339319526443246793405682653994064}\\
17 & \texttt{5078380912676977473845346373476791966372940140898611741125177581996278719217769240908481197284707859312608}\\
\midrule
18 & \texttt{-276168863285480027460336514357923730488958540033217722612527760985273305944975517942807074690342018}\\
19 & \texttt{2631225146225925420439103999766357411841794134889898553418925995495272672054475099240352091117211873}\\
20 & \texttt{9925169334224934226052138620832804018570167785061400701983564754793622333321806774714580191717278670}\\
21 & \texttt{-161166270361713258207292675533379112800234233982699879780543526860313755443099478717173412897716746359}\\
22 & \texttt{63323355660845098370688087796865463060805947214534180380995444867420000362152662026396590310992230410}\\
23 & \texttt{3695737358571429433877272871087876416563435606503064856773210129857703603503853276811545748068949107480}\\
24 & \texttt{-7183242086536512717175008717435703718950082207292174406432740384144394792635974353843921332417549244626}\\
25 & \texttt{-38878955779796002174253676889858593743637609353603824948918827463995054642191183814470586910836604056978}\\
26 & \texttt{119474589766815896947484358247737294984901566792354155645346401642752252846283711693617719594366937873858}\\
27 & \texttt{173512674669771060611443967687078473236676951663662663489459617332628997288305937456020762361644615630621}\\
28 & \texttt{-846527077374941491732146024786349147009437942839307570438755798043911758809200929473791413442438763899142}\\
29 & \texttt{-77686808235644073343733502679689040544710692536018391441947550810640025332637816404817191507735337684003}\\
30 & \texttt{2615060535806909866364707204151253797605338953569270494078281680650644983485847070962202218637113513144598}\\
31 & \texttt{-1270215793267280624207953102538299701558217926509880929628370044486510809411016215441750836310331364018830}\\
32 & \texttt{-2764703666353410908329062184232111864576714778874894702018496611343716117855383165333675503344563234811958}\\
33 & \texttt{1387672385608011267434971695608753183013788554539667872612434131201833119687534601057340203823787537108164}\\
34 & \texttt{998291396066258328907196378445446128947837716694429885877295023875231042032893943606588444791979521070336}\\
\bottomrule\end{tabular}\par\endgroup
\clearpage
\subsection*{Coefficients for $v(x)$}
\begingroup
\centering
\fontsize{7}{11.8}\selectfont
\begin{tabular}{@{}r@{\quad}r@{}}
\toprule
{\normalsize $j$} & {\normalsize $c_j$}\\
\midrule
0 & \texttt{-12942740422343783039073224762244672736779122110393177452316657601316843741898230413383107213289283}\\
1 & \texttt{204040591529149790127010212564933429441155890333574981558048654676312696143200743281546626832919956}\\
2 & \texttt{-586768990460389116502651979597732186865323522430604286056967560996944189584588874369909975524268699}\\
3 & \texttt{-6011726515079901399148740347029941094757160886201903030735317353345848438915470597147916132210298230}\\
4 & \texttt{35064223302560473791629546368321839109839936594462765365817449179798915230609136527220763899606819824}\\
5 & \texttt{50028248723352178545497799698332896672342647262293667626861940556340601039361434753809617657483177126}\\
6 & \texttt{-621412294876584120596812903870649755828013072320443769058737143102357366634331860267847195829428137382}\\
7 & \texttt{62725792007801579219561961783260526624524275071421360831337693323658282989651975927246385317481960976}\\
8 & \texttt{5615770537244701795650613716738243996016090753731232532900795060776351194235249891168938810980945547849}\\
9 & \texttt{-2647355204598025319039627375515272177129179962250157053479509402026995615642420913807754684526372038056}\\
10 & \texttt{-30222206678867684158799637097640103263130091151724569375713245320199656648391194032179388091060566268711}\\
11 & \texttt{13419904434741843959810969867695415194591291519114511164375546284651367072796175401949348844253847754058}\\
12 & \texttt{101282110380953803505431325702249149960111684796637176908102182675101705482930286680073326550985060747466}\\
13 & \texttt{-42776815102092773181504547208997681687001829912728706104333031422151945485807000646912777916659411234162}\\
14 & \texttt{-192163170449668026341360086804675321299984330602876790369715647473772064894609891664418084972662456792928}\\
15 & \texttt{113637622184668810036698736844576133895573445966674101164361907996275298967623275705714519046516089423132}\\
16 & \texttt{120490666477120210478170844724266883917874444340510889759342372480255384479205623160628657086541545611784}\\
17 & \texttt{-86222972262613183663950978289716237313129950952292810764902904032989431726782387758696099211341212646688}\\
\midrule
18 & \texttt{-13843823156919039888491292842848614988944587505178836266208453214366465018026218176855867678271469}\\
19 & \texttt{14157984042626492432826860505257028650550086014361031572500875104158895135561612216051324258191980}\\
20 & \texttt{1365094037764837196007496151174782163029539850768261422538912427742490179087945006743270506274920931}\\
21 & \texttt{-2754964218784129589587855309420697771217799033734909187367289180217136825899537134070559011373409034}\\
22 & \texttt{-44468297157088702476890094319379279460836491364404259037606586481528853756215637076563164584768596712}\\
23 & \texttt{110798134034344023513202304383757449891137123623601082348426127199950562064811040857356698301493247898}\\
24 & \texttt{655616705712107587761498475054666086726442014142831205952307300970457456003551498292569311151762381238}\\
25 & \texttt{-1921032999280521450733789227790075228706894784322959686655466664806301406999849107865445384624470107320}\\
26 & \texttt{-4593513212404157139741459611184544289118765500964426103915589882894970760515089372901311000893096914529}\\
27 & \texttt{16676901309129208405466386499366814199737039835279313139774620990983120740036991412609317340304433735824}\\
28 & \texttt{13206276923726273845245608162710848875468097059850622995903556987427169052801257196471908212207463555079}\\
29 & \texttt{-71833696409868524596534438304073077001568563518061273730597745605876963312251858951572832084869394196738}\\
30 & \texttt{1347774800049132133722102039360408392808949384906296108011461256468783542430333824586958670761914934006}\\
31 & \texttt{139830794834742458074701345342558669132226553704737110273425015157265618648837061348785359725473917510922}\\
32 & \texttt{-66329565917635285986819151796284276123955203771945133242810725358442966770876463409864607088316292850776}\\
33 & \texttt{-84454572789372736188104269292963952257315257483829632354159993244507584409176625846765529884451133156892}\\
34 & \texttt{58557445094131000630719862406046792992755871485167173525486352544069452964346609190719220123051615432632}\\
\bottomrule\end{tabular}\par\endgroup

\clearpage

\phantomsection
\end{document}